\documentclass[10pt]{article}
\usepackage[paperwidth=265mm,paperheight=330mm,margin=17mm]{geometry}
\usepackage{amsmath,amssymb,booktabs,array,calc,longtable,graphicx,url}
\newcommand{\tightlist}{}
\newcommand{\mathscr}{\mathcal}
\newcommand{\href}[2]{#2 (\url{#1})}
\newcommand{\texorpdfstring}[2]{#1}
\allowdisplaybreaks
\newcommand{\zhglyph}[1]{\leavevmode\ifcsname zhbox#1\endcsname\else\expandafter\newsavebox\csname zhbox#1\endcsname\global\expandafter\setbox\csname zhbox#1\endcsname=\hbox{\includegraphics[page=#1,width=10pt]{zh.pdf}}\fi\raisebox{-.17em}{\expandafter\copy\csname zhbox#1\endcsname}\allowbreak}
\DeclareUnicodeCharacter{3001}{\zhglyph{1}}
\DeclareUnicodeCharacter{3002}{\zhglyph{2}}
\DeclareUnicodeCharacter{300A}{\zhglyph{3}}
\DeclareUnicodeCharacter{300B}{\zhglyph{4}}
\DeclareUnicodeCharacter{4E00}{\zhglyph{5}}
\DeclareUnicodeCharacter{4E03}{\zhglyph{6}}
\DeclareUnicodeCharacter{4E07}{\zhglyph{7}}
\DeclareUnicodeCharacter{4E09}{\zhglyph{8}}
\DeclareUnicodeCharacter{4E0A}{\zhglyph{9}}
\DeclareUnicodeCharacter{4E0B}{\zhglyph{10}}
\DeclareUnicodeCharacter{4E0D}{\zhglyph{11}}
\DeclareUnicodeCharacter{4E0E}{\zhglyph{12}}
\DeclareUnicodeCharacter{4E13}{\zhglyph{13}}
\DeclareUnicodeCharacter{4E14}{\zhglyph{14}}
\DeclareUnicodeCharacter{4E22}{\zhglyph{15}}
\DeclareUnicodeCharacter{4E24}{\zhglyph{16}}
\DeclareUnicodeCharacter{4E25}{\zhglyph{17}}
\DeclareUnicodeCharacter{4E2A}{\zhglyph{18}}
\DeclareUnicodeCharacter{4E2D}{\zhglyph{19}}
\DeclareUnicodeCharacter{4E32}{\zhglyph{20}}
\DeclareUnicodeCharacter{4E34}{\zhglyph{21}}
\DeclareUnicodeCharacter{4E3A}{\zhglyph{22}}
\DeclareUnicodeCharacter{4E3B}{\zhglyph{23}}
\DeclareUnicodeCharacter{4E3E}{\zhglyph{24}}
\DeclareUnicodeCharacter{4E43}{\zhglyph{25}}
\DeclareUnicodeCharacter{4E48}{\zhglyph{26}}
\DeclareUnicodeCharacter{4E49}{\zhglyph{27}}
\DeclareUnicodeCharacter{4E4B}{\zhglyph{28}}
\DeclareUnicodeCharacter{4E4E}{\zhglyph{29}}
\DeclareUnicodeCharacter{4E58}{\zhglyph{30}}
\DeclareUnicodeCharacter{4E5D}{\zhglyph{31}}
\DeclareUnicodeCharacter{4E5F}{\zhglyph{32}}
\DeclareUnicodeCharacter{4E66}{\zhglyph{33}}
\DeclareUnicodeCharacter{4E86}{\zhglyph{34}}
\DeclareUnicodeCharacter{4E89}{\zhglyph{35}}
\DeclareUnicodeCharacter{4E8B}{\zhglyph{36}}
\DeclareUnicodeCharacter{4E8C}{\zhglyph{37}}
\DeclareUnicodeCharacter{4E8E}{\zhglyph{38}}
\DeclareUnicodeCharacter{4E8F}{\zhglyph{39}}
\DeclareUnicodeCharacter{4E92}{\zhglyph{40}}
\DeclareUnicodeCharacter{4E94}{\zhglyph{41}}
\DeclareUnicodeCharacter{4E9B}{\zhglyph{42}}
\DeclareUnicodeCharacter{4EA4}{\zhglyph{43}}
\DeclareUnicodeCharacter{4EA6}{\zhglyph{44}}
\DeclareUnicodeCharacter{4EA7}{\zhglyph{45}}
\DeclareUnicodeCharacter{4EAB}{\zhglyph{46}}
\DeclareUnicodeCharacter{4EBA}{\zhglyph{47}}
\DeclareUnicodeCharacter{4EC0}{\zhglyph{48}}
\DeclareUnicodeCharacter{4EC5}{\zhglyph{49}}
\DeclareUnicodeCharacter{4ECB}{\zhglyph{50}}
\DeclareUnicodeCharacter{4ECD}{\zhglyph{51}}
\DeclareUnicodeCharacter{4ECE}{\zhglyph{52}}
\DeclareUnicodeCharacter{4ED6}{\zhglyph{53}}
\DeclareUnicodeCharacter{4ED8}{\zhglyph{54}}
\DeclareUnicodeCharacter{4EE3}{\zhglyph{55}}
\DeclareUnicodeCharacter{4EE4}{\zhglyph{56}}
\DeclareUnicodeCharacter{4EE5}{\zhglyph{57}}
\DeclareUnicodeCharacter{4EEC}{\zhglyph{58}}
\DeclareUnicodeCharacter{4EF6}{\zhglyph{59}}
\DeclareUnicodeCharacter{4EF7}{\zhglyph{60}}
\DeclareUnicodeCharacter{4EFB}{\zhglyph{61}}
\DeclareUnicodeCharacter{4EFD}{\zhglyph{62}}
\DeclareUnicodeCharacter{4EFF}{\zhglyph{63}}
\DeclareUnicodeCharacter{4F18}{\zhglyph{64}}
\DeclareUnicodeCharacter{4F1A}{\zhglyph{65}}
\DeclareUnicodeCharacter{4F20}{\zhglyph{66}}
\DeclareUnicodeCharacter{4F30}{\zhglyph{67}}
\DeclareUnicodeCharacter{4F34}{\zhglyph{68}}
\DeclareUnicodeCharacter{4F38}{\zhglyph{69}}
\DeclareUnicodeCharacter{4F3C}{\zhglyph{70}}
\DeclareUnicodeCharacter{4F46}{\zhglyph{71}}
\DeclareUnicodeCharacter{4F4D}{\zhglyph{72}}
\DeclareUnicodeCharacter{4F4E}{\zhglyph{73}}
\DeclareUnicodeCharacter{4F4F}{\zhglyph{74}}
\DeclareUnicodeCharacter{4F53}{\zhglyph{75}}
\DeclareUnicodeCharacter{4F55}{\zhglyph{76}}
\DeclareUnicodeCharacter{4F59}{\zhglyph{77}}
\DeclareUnicodeCharacter{4F5C}{\zhglyph{78}}
\DeclareUnicodeCharacter{4F73}{\zhglyph{79}}
\DeclareUnicodeCharacter{4F7F}{\zhglyph{80}}
\DeclareUnicodeCharacter{4F8B}{\zhglyph{81}}
\DeclareUnicodeCharacter{4F9B}{\zhglyph{82}}
\DeclareUnicodeCharacter{4F9D}{\zhglyph{83}}
\DeclareUnicodeCharacter{4FA7}{\zhglyph{84}}
\DeclareUnicodeCharacter{4FBF}{\zhglyph{85}}
\DeclareUnicodeCharacter{4FDD}{\zhglyph{86}}
\DeclareUnicodeCharacter{4FE1}{\zhglyph{87}}
\DeclareUnicodeCharacter{4FEE}{\zhglyph{88}}
\DeclareUnicodeCharacter{500D}{\zhglyph{89}}
\DeclareUnicodeCharacter{5012}{\zhglyph{90}}
\DeclareUnicodeCharacter{5019}{\zhglyph{91}}
\DeclareUnicodeCharacter{503C}{\zhglyph{92}}
\DeclareUnicodeCharacter{503E}{\zhglyph{93}}
\DeclareUnicodeCharacter{5047}{\zhglyph{94}}
\DeclareUnicodeCharacter{504F}{\zhglyph{95}}
\DeclareUnicodeCharacter{505A}{\zhglyph{96}}
\DeclareUnicodeCharacter{505C}{\zhglyph{97}}
\DeclareUnicodeCharacter{5076}{\zhglyph{98}}
\DeclareUnicodeCharacter{507F}{\zhglyph{99}}
\DeclareUnicodeCharacter{5085}{\zhglyph{100}}
\DeclareUnicodeCharacter{50A8}{\zhglyph{101}}
\DeclareUnicodeCharacter{50CF}{\zhglyph{102}}
\DeclareUnicodeCharacter{513F}{\zhglyph{103}}
\DeclareUnicodeCharacter{5141}{\zhglyph{104}}
\DeclareUnicodeCharacter{5143}{\zhglyph{105}}
\DeclareUnicodeCharacter{5145}{\zhglyph{106}}
\DeclareUnicodeCharacter{5148}{\zhglyph{107}}
\DeclareUnicodeCharacter{5149}{\zhglyph{108}}
\DeclareUnicodeCharacter{514B}{\zhglyph{109}}
\DeclareUnicodeCharacter{514D}{\zhglyph{110}}
\DeclareUnicodeCharacter{5165}{\zhglyph{111}}
\DeclareUnicodeCharacter{5168}{\zhglyph{112}}
\DeclareUnicodeCharacter{516B}{\zhglyph{113}}
\DeclareUnicodeCharacter{516C}{\zhglyph{114}}
\DeclareUnicodeCharacter{516D}{\zhglyph{115}}
\DeclareUnicodeCharacter{5171}{\zhglyph{116}}
\DeclareUnicodeCharacter{5173}{\zhglyph{117}}
\DeclareUnicodeCharacter{5176}{\zhglyph{118}}
\DeclareUnicodeCharacter{5177}{\zhglyph{119}}
\DeclareUnicodeCharacter{5178}{\zhglyph{120}}
\DeclareUnicodeCharacter{517C}{\zhglyph{121}}
\DeclareUnicodeCharacter{5185}{\zhglyph{122}}
\DeclareUnicodeCharacter{518D}{\zhglyph{123}}
\DeclareUnicodeCharacter{5197}{\zhglyph{124}}
\DeclareUnicodeCharacter{5199}{\zhglyph{125}}
\DeclareUnicodeCharacter{51B3}{\zhglyph{126}}
\DeclareUnicodeCharacter{51B5}{\zhglyph{127}}
\DeclareUnicodeCharacter{51C0}{\zhglyph{128}}
\DeclareUnicodeCharacter{51C6}{\zhglyph{129}}
\DeclareUnicodeCharacter{51CF}{\zhglyph{130}}
\DeclareUnicodeCharacter{51E0}{\zhglyph{131}}
\DeclareUnicodeCharacter{51E1}{\zhglyph{132}}
\DeclareUnicodeCharacter{51ED}{\zhglyph{133}}
\DeclareUnicodeCharacter{51F8}{\zhglyph{134}}
\DeclareUnicodeCharacter{51F9}{\zhglyph{135}}
\DeclareUnicodeCharacter{51FA}{\zhglyph{136}}
\DeclareUnicodeCharacter{51FD}{\zhglyph{137}}
\DeclareUnicodeCharacter{5200}{\zhglyph{138}}
\DeclareUnicodeCharacter{5206}{\zhglyph{139}}
\DeclareUnicodeCharacter{5207}{\zhglyph{140}}
\DeclareUnicodeCharacter{5212}{\zhglyph{141}}
\DeclareUnicodeCharacter{5217}{\zhglyph{142}}
\DeclareUnicodeCharacter{5219}{\zhglyph{143}}
\DeclareUnicodeCharacter{521A}{\zhglyph{144}}
\DeclareUnicodeCharacter{521B}{\zhglyph{145}}
\DeclareUnicodeCharacter{521D}{\zhglyph{146}}
\DeclareUnicodeCharacter{5220}{\zhglyph{147}}
\DeclareUnicodeCharacter{5224}{\zhglyph{148}}
\DeclareUnicodeCharacter{5229}{\zhglyph{149}}
\DeclareUnicodeCharacter{522B}{\zhglyph{150}}
\DeclareUnicodeCharacter{5230}{\zhglyph{151}}
\DeclareUnicodeCharacter{5236}{\zhglyph{152}}
\DeclareUnicodeCharacter{523B}{\zhglyph{153}}
\DeclareUnicodeCharacter{524A}{\zhglyph{154}}
\DeclareUnicodeCharacter{524D}{\zhglyph{155}}
\DeclareUnicodeCharacter{5256}{\zhglyph{156}}
\DeclareUnicodeCharacter{5269}{\zhglyph{157}}
\DeclareUnicodeCharacter{526A}{\zhglyph{158}}
\DeclareUnicodeCharacter{526F}{\zhglyph{159}}
\DeclareUnicodeCharacter{5272}{\zhglyph{160}}
\DeclareUnicodeCharacter{529B}{\zhglyph{161}}
\DeclareUnicodeCharacter{529E}{\zhglyph{162}}
\DeclareUnicodeCharacter{529F}{\zhglyph{163}}
\DeclareUnicodeCharacter{52A0}{\zhglyph{164}}
\DeclareUnicodeCharacter{52A1}{\zhglyph{165}}
\DeclareUnicodeCharacter{52A3}{\zhglyph{166}}
\DeclareUnicodeCharacter{52A8}{\zhglyph{167}}
\DeclareUnicodeCharacter{52A9}{\zhglyph{168}}
\DeclareUnicodeCharacter{52D2}{\zhglyph{169}}
\DeclareUnicodeCharacter{52FF}{\zhglyph{170}}
\DeclareUnicodeCharacter{5300}{\zhglyph{171}}
\DeclareUnicodeCharacter{5305}{\zhglyph{172}}
\DeclareUnicodeCharacter{5316}{\zhglyph{173}}
\DeclareUnicodeCharacter{5339}{\zhglyph{174}}
\DeclareUnicodeCharacter{533A}{\zhglyph{175}}
\DeclareUnicodeCharacter{5341}{\zhglyph{176}}
\DeclareUnicodeCharacter{5343}{\zhglyph{177}}
\DeclareUnicodeCharacter{5347}{\zhglyph{178}}
\DeclareUnicodeCharacter{534A}{\zhglyph{179}}
\DeclareUnicodeCharacter{534F}{\zhglyph{180}}
\DeclareUnicodeCharacter{5355}{\zhglyph{181}}
\DeclareUnicodeCharacter{5360}{\zhglyph{182}}
\DeclareUnicodeCharacter{5361}{\zhglyph{183}}
\DeclareUnicodeCharacter{5370}{\zhglyph{184}}
\DeclareUnicodeCharacter{5373}{\zhglyph{185}}
\DeclareUnicodeCharacter{5374}{\zhglyph{186}}
\DeclareUnicodeCharacter{5375}{\zhglyph{187}}
\DeclareUnicodeCharacter{5377}{\zhglyph{188}}
\DeclareUnicodeCharacter{5386}{\zhglyph{189}}
\DeclareUnicodeCharacter{538B}{\zhglyph{190}}
\DeclareUnicodeCharacter{539F}{\zhglyph{191}}
\DeclareUnicodeCharacter{53BB}{\zhglyph{192}}
\DeclareUnicodeCharacter{53C2}{\zhglyph{193}}
\DeclareUnicodeCharacter{53C8}{\zhglyph{194}}
\DeclareUnicodeCharacter{53C9}{\zhglyph{195}}
\DeclareUnicodeCharacter{53CA}{\zhglyph{196}}
\DeclareUnicodeCharacter{53CC}{\zhglyph{197}}
\DeclareUnicodeCharacter{53CD}{\zhglyph{198}}
\DeclareUnicodeCharacter{53D1}{\zhglyph{199}}
\DeclareUnicodeCharacter{53D6}{\zhglyph{200}}
\DeclareUnicodeCharacter{53D7}{\zhglyph{201}}
\DeclareUnicodeCharacter{53D8}{\zhglyph{202}}
\DeclareUnicodeCharacter{53E0}{\zhglyph{203}}
\DeclareUnicodeCharacter{53E3}{\zhglyph{204}}
\DeclareUnicodeCharacter{53E5}{\zhglyph{205}}
\DeclareUnicodeCharacter{53E6}{\zhglyph{206}}
\DeclareUnicodeCharacter{53EA}{\zhglyph{207}}
\DeclareUnicodeCharacter{53EF}{\zhglyph{208}}
\DeclareUnicodeCharacter{53F2}{\zhglyph{209}}
\DeclareUnicodeCharacter{53F3}{\zhglyph{210}}
\DeclareUnicodeCharacter{53F6}{\zhglyph{211}}
\DeclareUnicodeCharacter{53F7}{\zhglyph{212}}
\DeclareUnicodeCharacter{5404}{\zhglyph{213}}
\DeclareUnicodeCharacter{5408}{\zhglyph{214}}
\DeclareUnicodeCharacter{540C}{\zhglyph{215}}
\DeclareUnicodeCharacter{540D}{\zhglyph{216}}
\DeclareUnicodeCharacter{540E}{\zhglyph{217}}
\DeclareUnicodeCharacter{5411}{\zhglyph{218}}
\DeclareUnicodeCharacter{5417}{\zhglyph{219}}
\DeclareUnicodeCharacter{5426}{\zhglyph{220}}
\DeclareUnicodeCharacter{542B}{\zhglyph{221}}
\DeclareUnicodeCharacter{542F}{\zhglyph{222}}
\DeclareUnicodeCharacter{5438}{\zhglyph{223}}
\DeclareUnicodeCharacter{544A}{\zhglyph{224}}
\DeclareUnicodeCharacter{5468}{\zhglyph{225}}
\DeclareUnicodeCharacter{5473}{\zhglyph{226}}
\DeclareUnicodeCharacter{547D}{\zhglyph{227}}
\DeclareUnicodeCharacter{548C}{\zhglyph{228}}
\DeclareUnicodeCharacter{54CD}{\zhglyph{229}}
\DeclareUnicodeCharacter{54EA}{\zhglyph{230}}
\DeclareUnicodeCharacter{552F}{\zhglyph{231}}
\DeclareUnicodeCharacter{5546}{\zhglyph{232}}
\DeclareUnicodeCharacter{5668}{\zhglyph{233}}
\DeclareUnicodeCharacter{56DB}{\zhglyph{234}}
\DeclareUnicodeCharacter{56DE}{\zhglyph{235}}
\DeclareUnicodeCharacter{56E0}{\zhglyph{236}}
\DeclareUnicodeCharacter{56F0}{\zhglyph{237}}
\DeclareUnicodeCharacter{56F4}{\zhglyph{238}}
\DeclareUnicodeCharacter{56FA}{\zhglyph{239}}
\DeclareUnicodeCharacter{56FE}{\zhglyph{240}}
\DeclareUnicodeCharacter{5706}{\zhglyph{241}}
\DeclareUnicodeCharacter{5708}{\zhglyph{242}}
\DeclareUnicodeCharacter{5728}{\zhglyph{243}}
\DeclareUnicodeCharacter{5730}{\zhglyph{244}}
\DeclareUnicodeCharacter{573A}{\zhglyph{245}}
\DeclareUnicodeCharacter{5747}{\zhglyph{246}}
\DeclareUnicodeCharacter{574F}{\zhglyph{247}}
\DeclareUnicodeCharacter{5750}{\zhglyph{248}}
\DeclareUnicodeCharacter{5757}{\zhglyph{249}}
\DeclareUnicodeCharacter{575A}{\zhglyph{250}}
\DeclareUnicodeCharacter{5782}{\zhglyph{251}}
\DeclareUnicodeCharacter{578B}{\zhglyph{252}}
\DeclareUnicodeCharacter{57DF}{\zhglyph{253}}
\DeclareUnicodeCharacter{57FA}{\zhglyph{254}}
\DeclareUnicodeCharacter{589E}{\zhglyph{255}}
\DeclareUnicodeCharacter{58C1}{\zhglyph{256}}
\DeclareUnicodeCharacter{58F0}{\zhglyph{257}}
\DeclareUnicodeCharacter{5904}{\zhglyph{258}}
\DeclareUnicodeCharacter{5907}{\zhglyph{259}}
\DeclareUnicodeCharacter{590D}{\zhglyph{260}}
\DeclareUnicodeCharacter{5916}{\zhglyph{261}}
\DeclareUnicodeCharacter{591A}{\zhglyph{262}}
\DeclareUnicodeCharacter{591F}{\zhglyph{263}}
\DeclareUnicodeCharacter{5927}{\zhglyph{264}}
\DeclareUnicodeCharacter{592A}{\zhglyph{265}}
\DeclareUnicodeCharacter{592E}{\zhglyph{266}}
\DeclareUnicodeCharacter{5931}{\zhglyph{267}}
\DeclareUnicodeCharacter{5934}{\zhglyph{268}}
\DeclareUnicodeCharacter{5939}{\zhglyph{269}}
\DeclareUnicodeCharacter{5947}{\zhglyph{270}}
\DeclareUnicodeCharacter{5957}{\zhglyph{271}}
\DeclareUnicodeCharacter{597D}{\zhglyph{272}}
\DeclareUnicodeCharacter{5982}{\zhglyph{273}}
\DeclareUnicodeCharacter{59CB}{\zhglyph{274}}
\DeclareUnicodeCharacter{59FF}{\zhglyph{275}}
\DeclareUnicodeCharacter{5B50}{\zhglyph{276}}
\DeclareUnicodeCharacter{5B54}{\zhglyph{277}}
\DeclareUnicodeCharacter{5B57}{\zhglyph{278}}
\DeclareUnicodeCharacter{5B58}{\zhglyph{279}}
\DeclareUnicodeCharacter{5B64}{\zhglyph{280}}
\DeclareUnicodeCharacter{5B83}{\zhglyph{281}}
\DeclareUnicodeCharacter{5B88}{\zhglyph{282}}
\DeclareUnicodeCharacter{5B89}{\zhglyph{283}}
\DeclareUnicodeCharacter{5B8C}{\zhglyph{284}}
\DeclareUnicodeCharacter{5B9A}{\zhglyph{285}}
\DeclareUnicodeCharacter{5B9C}{\zhglyph{286}}
\DeclareUnicodeCharacter{5B9E}{\zhglyph{287}}
\DeclareUnicodeCharacter{5BB9}{\zhglyph{288}}
\DeclareUnicodeCharacter{5BBD}{\zhglyph{289}}
\DeclareUnicodeCharacter{5BC6}{\zhglyph{290}}
\DeclareUnicodeCharacter{5BDF}{\zhglyph{291}}
\DeclareUnicodeCharacter{5BF8}{\zhglyph{292}}
\DeclareUnicodeCharacter{5BF9}{\zhglyph{293}}
\DeclareUnicodeCharacter{5BFB}{\zhglyph{294}}
\DeclareUnicodeCharacter{5BFC}{\zhglyph{295}}
\DeclareUnicodeCharacter{5C01}{\zhglyph{296}}
\DeclareUnicodeCharacter{5C04}{\zhglyph{297}}
\DeclareUnicodeCharacter{5C06}{\zhglyph{298}}
\DeclareUnicodeCharacter{5C0F}{\zhglyph{299}}
\DeclareUnicodeCharacter{5C11}{\zhglyph{300}}
\DeclareUnicodeCharacter{5C16}{\zhglyph{301}}
\DeclareUnicodeCharacter{5C1A}{\zhglyph{302}}
\DeclareUnicodeCharacter{5C1D}{\zhglyph{303}}
\DeclareUnicodeCharacter{5C24}{\zhglyph{304}}
\DeclareUnicodeCharacter{5C31}{\zhglyph{305}}
\DeclareUnicodeCharacter{5C3A}{\zhglyph{306}}
\DeclareUnicodeCharacter{5C3D}{\zhglyph{307}}
\DeclareUnicodeCharacter{5C3E}{\zhglyph{308}}
\DeclareUnicodeCharacter{5C40}{\zhglyph{309}}
\DeclareUnicodeCharacter{5C42}{\zhglyph{310}}
\DeclareUnicodeCharacter{5C45}{\zhglyph{311}}
\DeclareUnicodeCharacter{5C55}{\zhglyph{312}}
\DeclareUnicodeCharacter{5C5E}{\zhglyph{313}}
\DeclareUnicodeCharacter{5D4C}{\zhglyph{314}}
\DeclareUnicodeCharacter{5DE6}{\zhglyph{315}}
\DeclareUnicodeCharacter{5DE8}{\zhglyph{316}}
\DeclareUnicodeCharacter{5DEE}{\zhglyph{317}}
\DeclareUnicodeCharacter{5DF1}{\zhglyph{318}}
\DeclareUnicodeCharacter{5DF2}{\zhglyph{319}}
\DeclareUnicodeCharacter{5DF4}{\zhglyph{320}}
\DeclareUnicodeCharacter{5E03}{\zhglyph{321}}
\DeclareUnicodeCharacter{5E0C}{\zhglyph{322}}
\DeclareUnicodeCharacter{5E26}{\zhglyph{323}}
\DeclareUnicodeCharacter{5E2D}{\zhglyph{324}}
\DeclareUnicodeCharacter{5E38}{\zhglyph{325}}
\DeclareUnicodeCharacter{5E3D}{\zhglyph{326}}
\DeclareUnicodeCharacter{5E42}{\zhglyph{327}}
\DeclareUnicodeCharacter{5E45}{\zhglyph{328}}
\DeclareUnicodeCharacter{5E72}{\zhglyph{329}}
\DeclareUnicodeCharacter{5E73}{\zhglyph{330}}
\DeclareUnicodeCharacter{5E74}{\zhglyph{331}}
\DeclareUnicodeCharacter{5E76}{\zhglyph{332}}
\DeclareUnicodeCharacter{5E7F}{\zhglyph{333}}
\DeclareUnicodeCharacter{5E8F}{\zhglyph{334}}
\DeclareUnicodeCharacter{5E93}{\zhglyph{335}}
\DeclareUnicodeCharacter{5E94}{\zhglyph{336}}
\DeclareUnicodeCharacter{5E95}{\zhglyph{337}}
\DeclareUnicodeCharacter{5EA6}{\zhglyph{338}}
\DeclareUnicodeCharacter{5EF6}{\zhglyph{339}}
\DeclareUnicodeCharacter{5EFA}{\zhglyph{340}}
\DeclareUnicodeCharacter{5F00}{\zhglyph{341}}
\DeclareUnicodeCharacter{5F02}{\zhglyph{342}}
\DeclareUnicodeCharacter{5F0F}{\zhglyph{343}}
\DeclareUnicodeCharacter{5F13}{\zhglyph{344}}
\DeclareUnicodeCharacter{5F15}{\zhglyph{345}}
\DeclareUnicodeCharacter{5F1B}{\zhglyph{346}}
\DeclareUnicodeCharacter{5F20}{\zhglyph{347}}
\DeclareUnicodeCharacter{5F26}{\zhglyph{348}}
\DeclareUnicodeCharacter{5F27}{\zhglyph{349}}
\DeclareUnicodeCharacter{5F2F}{\zhglyph{350}}
\DeclareUnicodeCharacter{5F31}{\zhglyph{351}}
\DeclareUnicodeCharacter{5F3A}{\zhglyph{352}}
\DeclareUnicodeCharacter{5F52}{\zhglyph{353}}
\DeclareUnicodeCharacter{5F53}{\zhglyph{354}}
\DeclareUnicodeCharacter{5F55}{\zhglyph{355}}
\DeclareUnicodeCharacter{5F62}{\zhglyph{356}}
\DeclareUnicodeCharacter{5F71}{\zhglyph{357}}
\DeclareUnicodeCharacter{5F7C}{\zhglyph{358}}
\DeclareUnicodeCharacter{5F80}{\zhglyph{359}}
\DeclareUnicodeCharacter{5F81}{\zhglyph{360}}
\DeclareUnicodeCharacter{5F84}{\zhglyph{361}}
\DeclareUnicodeCharacter{5F85}{\zhglyph{362}}
\DeclareUnicodeCharacter{5F88}{\zhglyph{363}}
\DeclareUnicodeCharacter{5F8B}{\zhglyph{364}}
\DeclareUnicodeCharacter{5F97}{\zhglyph{365}}
\DeclareUnicodeCharacter{5FAA}{\zhglyph{366}}
\DeclareUnicodeCharacter{5FAE}{\zhglyph{367}}
\DeclareUnicodeCharacter{5FC3}{\zhglyph{368}}
\DeclareUnicodeCharacter{5FC5}{\zhglyph{369}}
\DeclareUnicodeCharacter{5FD8}{\zhglyph{370}}
\DeclareUnicodeCharacter{5FEB}{\zhglyph{371}}
\DeclareUnicodeCharacter{5FF5}{\zhglyph{372}}
\DeclareUnicodeCharacter{5FFD}{\zhglyph{373}}
\DeclareUnicodeCharacter{6001}{\zhglyph{374}}
\DeclareUnicodeCharacter{600E}{\zhglyph{375}}
\DeclareUnicodeCharacter{6015}{\zhglyph{376}}
\DeclareUnicodeCharacter{6027}{\zhglyph{377}}
\DeclareUnicodeCharacter{603B}{\zhglyph{378}}
\DeclareUnicodeCharacter{6052}{\zhglyph{379}}
\DeclareUnicodeCharacter{6062}{\zhglyph{380}}
\DeclareUnicodeCharacter{606F}{\zhglyph{381}}
\DeclareUnicodeCharacter{6070}{\zhglyph{382}}
\DeclareUnicodeCharacter{60C5}{\zhglyph{383}}
\DeclareUnicodeCharacter{60F3}{\zhglyph{384}}
\DeclareUnicodeCharacter{610F}{\zhglyph{385}}
\DeclareUnicodeCharacter{6162}{\zhglyph{386}}
\DeclareUnicodeCharacter{61C2}{\zhglyph{387}}
\DeclareUnicodeCharacter{6210}{\zhglyph{388}}
\DeclareUnicodeCharacter{6211}{\zhglyph{389}}
\DeclareUnicodeCharacter{6216}{\zhglyph{390}}
\DeclareUnicodeCharacter{622A}{\zhglyph{391}}
\DeclareUnicodeCharacter{6240}{\zhglyph{392}}
\DeclareUnicodeCharacter{6247}{\zhglyph{393}}
\DeclareUnicodeCharacter{624B}{\zhglyph{394}}
\DeclareUnicodeCharacter{624D}{\zhglyph{395}}
\DeclareUnicodeCharacter{6251}{\zhglyph{396}}
\DeclareUnicodeCharacter{6253}{\zhglyph{397}}
\DeclareUnicodeCharacter{6263}{\zhglyph{398}}
\DeclareUnicodeCharacter{6267}{\zhglyph{399}}
\DeclareUnicodeCharacter{6269}{\zhglyph{400}}
\DeclareUnicodeCharacter{626B}{\zhglyph{401}}
\DeclareUnicodeCharacter{6270}{\zhglyph{402}}
\DeclareUnicodeCharacter{6279}{\zhglyph{403}}
\DeclareUnicodeCharacter{627E}{\zhglyph{404}}
\DeclareUnicodeCharacter{627F}{\zhglyph{405}}
\DeclareUnicodeCharacter{628A}{\zhglyph{406}}
\DeclareUnicodeCharacter{6295}{\zhglyph{407}}
\DeclareUnicodeCharacter{6297}{\zhglyph{408}}
\DeclareUnicodeCharacter{6298}{\zhglyph{409}}
\DeclareUnicodeCharacter{629B}{\zhglyph{410}}
\DeclareUnicodeCharacter{62A5}{\zhglyph{411}}
\DeclareUnicodeCharacter{62B5}{\zhglyph{412}}
\DeclareUnicodeCharacter{62BD}{\zhglyph{413}}
\DeclareUnicodeCharacter{62C5}{\zhglyph{414}}
\DeclareUnicodeCharacter{62C6}{\zhglyph{415}}
\DeclareUnicodeCharacter{62C9}{\zhglyph{416}}
\DeclareUnicodeCharacter{62D2}{\zhglyph{417}}
\DeclareUnicodeCharacter{62D3}{\zhglyph{418}}
\DeclareUnicodeCharacter{62DF}{\zhglyph{419}}
\DeclareUnicodeCharacter{62E5}{\zhglyph{420}}
\DeclareUnicodeCharacter{62E9}{\zhglyph{421}}
\DeclareUnicodeCharacter{62EC}{\zhglyph{422}}
\DeclareUnicodeCharacter{62FC}{\zhglyph{423}}
\DeclareUnicodeCharacter{62FF}{\zhglyph{424}}
\DeclareUnicodeCharacter{6301}{\zhglyph{425}}
\DeclareUnicodeCharacter{6307}{\zhglyph{426}}
\DeclareUnicodeCharacter{6309}{\zhglyph{427}}
\DeclareUnicodeCharacter{6311}{\zhglyph{428}}
\DeclareUnicodeCharacter{6321}{\zhglyph{429}}
\DeclareUnicodeCharacter{6325}{\zhglyph{430}}
\DeclareUnicodeCharacter{635F}{\zhglyph{431}}
\DeclareUnicodeCharacter{6362}{\zhglyph{432}}
\DeclareUnicodeCharacter{636E}{\zhglyph{433}}
\DeclareUnicodeCharacter{6389}{\zhglyph{434}}
\DeclareUnicodeCharacter{6392}{\zhglyph{435}}
\DeclareUnicodeCharacter{63A2}{\zhglyph{436}}
\DeclareUnicodeCharacter{63A5}{\zhglyph{437}}
\DeclareUnicodeCharacter{63A7}{\zhglyph{438}}
\DeclareUnicodeCharacter{63A8}{\zhglyph{439}}
\DeclareUnicodeCharacter{63CF}{\zhglyph{440}}
\DeclareUnicodeCharacter{63D0}{\zhglyph{441}}
\DeclareUnicodeCharacter{63D2}{\zhglyph{442}}
\DeclareUnicodeCharacter{63ED}{\zhglyph{443}}
\DeclareUnicodeCharacter{641C}{\zhglyph{444}}
\DeclareUnicodeCharacter{642C}{\zhglyph{445}}
\DeclareUnicodeCharacter{6446}{\zhglyph{446}}
\DeclareUnicodeCharacter{6487}{\zhglyph{447}}
\DeclareUnicodeCharacter{6491}{\zhglyph{448}}
\DeclareUnicodeCharacter{649E}{\zhglyph{449}}
\DeclareUnicodeCharacter{64CD}{\zhglyph{450}}
\DeclareUnicodeCharacter{652F}{\zhglyph{451}}
\DeclareUnicodeCharacter{6536}{\zhglyph{452}}
\DeclareUnicodeCharacter{6539}{\zhglyph{453}}
\DeclareUnicodeCharacter{653E}{\zhglyph{454}}
\DeclareUnicodeCharacter{6545}{\zhglyph{455}}
\DeclareUnicodeCharacter{6548}{\zhglyph{456}}
\DeclareUnicodeCharacter{655B}{\zhglyph{457}}
\DeclareUnicodeCharacter{6563}{\zhglyph{458}}
\DeclareUnicodeCharacter{6570}{\zhglyph{459}}
\DeclareUnicodeCharacter{6574}{\zhglyph{460}}
\DeclareUnicodeCharacter{6587}{\zhglyph{461}}
\DeclareUnicodeCharacter{6599}{\zhglyph{462}}
\DeclareUnicodeCharacter{659C}{\zhglyph{463}}
\DeclareUnicodeCharacter{65AD}{\zhglyph{464}}
\DeclareUnicodeCharacter{65B0}{\zhglyph{465}}
\DeclareUnicodeCharacter{65B9}{\zhglyph{466}}
\DeclareUnicodeCharacter{65BD}{\zhglyph{467}}
\DeclareUnicodeCharacter{65CB}{\zhglyph{468}}
\DeclareUnicodeCharacter{65CF}{\zhglyph{469}}
\DeclareUnicodeCharacter{65E0}{\zhglyph{470}}
\DeclareUnicodeCharacter{65E2}{\zhglyph{471}}
\DeclareUnicodeCharacter{65E5}{\zhglyph{472}}
\DeclareUnicodeCharacter{65E6}{\zhglyph{473}}
\DeclareUnicodeCharacter{65E7}{\zhglyph{474}}
\DeclareUnicodeCharacter{65E9}{\zhglyph{475}}
\DeclareUnicodeCharacter{65F6}{\zhglyph{476}}
\DeclareUnicodeCharacter{660E}{\zhglyph{477}}
\DeclareUnicodeCharacter{6613}{\zhglyph{478}}
\DeclareUnicodeCharacter{661F}{\zhglyph{479}}
\DeclareUnicodeCharacter{6620}{\zhglyph{480}}
\DeclareUnicodeCharacter{662F}{\zhglyph{481}}
\DeclareUnicodeCharacter{663E}{\zhglyph{482}}
\DeclareUnicodeCharacter{666E}{\zhglyph{483}}
\DeclareUnicodeCharacter{666F}{\zhglyph{484}}
\DeclareUnicodeCharacter{6682}{\zhglyph{485}}
\DeclareUnicodeCharacter{66B4}{\zhglyph{486}}
\DeclareUnicodeCharacter{66F2}{\zhglyph{487}}
\DeclareUnicodeCharacter{66F4}{\zhglyph{488}}
\DeclareUnicodeCharacter{66FE}{\zhglyph{489}}
\DeclareUnicodeCharacter{66FF}{\zhglyph{490}}
\DeclareUnicodeCharacter{6700}{\zhglyph{491}}
\DeclareUnicodeCharacter{6708}{\zhglyph{492}}
\DeclareUnicodeCharacter{6709}{\zhglyph{493}}
\DeclareUnicodeCharacter{671B}{\zhglyph{494}}
\DeclareUnicodeCharacter{671D}{\zhglyph{495}}
\DeclareUnicodeCharacter{671F}{\zhglyph{496}}
\DeclareUnicodeCharacter{672A}{\zhglyph{497}}
\DeclareUnicodeCharacter{672B}{\zhglyph{498}}
\DeclareUnicodeCharacter{672C}{\zhglyph{499}}
\DeclareUnicodeCharacter{672F}{\zhglyph{500}}
\DeclareUnicodeCharacter{673A}{\zhglyph{501}}
\DeclareUnicodeCharacter{6742}{\zhglyph{502}}
\DeclareUnicodeCharacter{6743}{\zhglyph{503}}
\DeclareUnicodeCharacter{675F}{\zhglyph{504}}
\DeclareUnicodeCharacter{6761}{\zhglyph{505}}
\DeclareUnicodeCharacter{6765}{\zhglyph{506}}
\DeclareUnicodeCharacter{677E}{\zhglyph{507}}
\DeclareUnicodeCharacter{677F}{\zhglyph{508}}
\DeclareUnicodeCharacter{6781}{\zhglyph{509}}
\DeclareUnicodeCharacter{6784}{\zhglyph{510}}
\DeclareUnicodeCharacter{6790}{\zhglyph{511}}
\DeclareUnicodeCharacter{679A}{\zhglyph{512}}
\DeclareUnicodeCharacter{679C}{\zhglyph{513}}
\DeclareUnicodeCharacter{67B6}{\zhglyph{514}}
\DeclareUnicodeCharacter{67D0}{\zhglyph{515}}
\DeclareUnicodeCharacter{67E5}{\zhglyph{516}}
\DeclareUnicodeCharacter{67EF}{\zhglyph{517}}
\DeclareUnicodeCharacter{6807}{\zhglyph{518}}
\DeclareUnicodeCharacter{680F}{\zhglyph{519}}
\DeclareUnicodeCharacter{6811}{\zhglyph{520}}
\DeclareUnicodeCharacter{6821}{\zhglyph{521}}
\DeclareUnicodeCharacter{6837}{\zhglyph{522}}
\DeclareUnicodeCharacter{6838}{\zhglyph{523}}
\DeclareUnicodeCharacter{6839}{\zhglyph{524}}
\DeclareUnicodeCharacter{683C}{\zhglyph{525}}
\DeclareUnicodeCharacter{6846}{\zhglyph{526}}
\DeclareUnicodeCharacter{6848}{\zhglyph{527}}
\DeclareUnicodeCharacter{68AF}{\zhglyph{528}}
\DeclareUnicodeCharacter{68C0}{\zhglyph{529}}
\DeclareUnicodeCharacter{68F5}{\zhglyph{530}}
\DeclareUnicodeCharacter{692D}{\zhglyph{531}}
\DeclareUnicodeCharacter{695A}{\zhglyph{532}}
\DeclareUnicodeCharacter{6982}{\zhglyph{533}}
\DeclareUnicodeCharacter{69DB}{\zhglyph{534}}
\DeclareUnicodeCharacter{6A21}{\zhglyph{535}}
\DeclareUnicodeCharacter{6A2A}{\zhglyph{536}}
\DeclareUnicodeCharacter{6B21}{\zhglyph{537}}
\DeclareUnicodeCharacter{6B27}{\zhglyph{538}}
\DeclareUnicodeCharacter{6B62}{\zhglyph{539}}
\DeclareUnicodeCharacter{6B63}{\zhglyph{540}}
\DeclareUnicodeCharacter{6B64}{\zhglyph{541}}
\DeclareUnicodeCharacter{6B65}{\zhglyph{542}}
\DeclareUnicodeCharacter{6B67}{\zhglyph{543}}
\DeclareUnicodeCharacter{6B7B}{\zhglyph{544}}
\DeclareUnicodeCharacter{6B8A}{\zhglyph{545}}
\DeclareUnicodeCharacter{6BB5}{\zhglyph{546}}
\DeclareUnicodeCharacter{6BCD}{\zhglyph{547}}
\DeclareUnicodeCharacter{6BCF}{\zhglyph{548}}
\DeclareUnicodeCharacter{6BD4}{\zhglyph{549}}
\DeclareUnicodeCharacter{6BD5}{\zhglyph{550}}
\DeclareUnicodeCharacter{6C0F}{\zhglyph{551}}
\DeclareUnicodeCharacter{6C34}{\zhglyph{552}}
\DeclareUnicodeCharacter{6C42}{\zhglyph{553}}
\DeclareUnicodeCharacter{6CA1}{\zhglyph{554}}
\DeclareUnicodeCharacter{6CBF}{\zhglyph{555}}
\DeclareUnicodeCharacter{6CD5}{\zhglyph{556}}
\DeclareUnicodeCharacter{6CE2}{\zhglyph{557}}
\DeclareUnicodeCharacter{6CE8}{\zhglyph{558}}
\DeclareUnicodeCharacter{6CF0}{\zhglyph{559}}
\DeclareUnicodeCharacter{6D3B}{\zhglyph{560}}
\DeclareUnicodeCharacter{6D41}{\zhglyph{561}}
\DeclareUnicodeCharacter{6D4B}{\zhglyph{562}}
\DeclareUnicodeCharacter{6D6E}{\zhglyph{563}}
\DeclareUnicodeCharacter{6D82}{\zhglyph{564}}
\DeclareUnicodeCharacter{6D88}{\zhglyph{565}}
\DeclareUnicodeCharacter{6D89}{\zhglyph{566}}
\DeclareUnicodeCharacter{6DB5}{\zhglyph{567}}
\DeclareUnicodeCharacter{6DF1}{\zhglyph{568}}
\DeclareUnicodeCharacter{6DF7}{\zhglyph{569}}
\DeclareUnicodeCharacter{6DFB}{\zhglyph{570}}
\DeclareUnicodeCharacter{6E05}{\zhglyph{571}}
\DeclareUnicodeCharacter{6E10}{\zhglyph{572}}
\DeclareUnicodeCharacter{6E90}{\zhglyph{573}}
\DeclareUnicodeCharacter{6EA2}{\zhglyph{574}}
\DeclareUnicodeCharacter{6ED1}{\zhglyph{575}}
\DeclareUnicodeCharacter{6EE1}{\zhglyph{576}}
\DeclareUnicodeCharacter{6F0F}{\zhglyph{577}}
\DeclareUnicodeCharacter{70B9}{\zhglyph{578}}
\DeclareUnicodeCharacter{7136}{\zhglyph{579}}
\DeclareUnicodeCharacter{7167}{\zhglyph{580}}
\DeclareUnicodeCharacter{7247}{\zhglyph{581}}
\DeclareUnicodeCharacter{7248}{\zhglyph{582}}
\DeclareUnicodeCharacter{7269}{\zhglyph{583}}
\DeclareUnicodeCharacter{7279}{\zhglyph{584}}
\DeclareUnicodeCharacter{72B6}{\zhglyph{585}}
\DeclareUnicodeCharacter{72EC}{\zhglyph{586}}
\DeclareUnicodeCharacter{731C}{\zhglyph{587}}
\DeclareUnicodeCharacter{732E}{\zhglyph{588}}
\DeclareUnicodeCharacter{7387}{\zhglyph{589}}
\DeclareUnicodeCharacter{73AF}{\zhglyph{590}}
\DeclareUnicodeCharacter{73B0}{\zhglyph{591}}
\DeclareUnicodeCharacter{7403}{\zhglyph{592}}
\DeclareUnicodeCharacter{7406}{\zhglyph{593}}
\DeclareUnicodeCharacter{751A}{\zhglyph{594}}
\DeclareUnicodeCharacter{751F}{\zhglyph{595}}
\DeclareUnicodeCharacter{7528}{\zhglyph{596}}
\DeclareUnicodeCharacter{7531}{\zhglyph{597}}
\DeclareUnicodeCharacter{753B}{\zhglyph{598}}
\DeclareUnicodeCharacter{754C}{\zhglyph{599}}
\DeclareUnicodeCharacter{7559}{\zhglyph{600}}
\DeclareUnicodeCharacter{7565}{\zhglyph{601}}
\DeclareUnicodeCharacter{767E}{\zhglyph{602}}
\DeclareUnicodeCharacter{7684}{\zhglyph{603}}
\DeclareUnicodeCharacter{7686}{\zhglyph{604}}
\DeclareUnicodeCharacter{76CA}{\zhglyph{605}}
\DeclareUnicodeCharacter{76D2}{\zhglyph{606}}
\DeclareUnicodeCharacter{76D6}{\zhglyph{607}}
\DeclareUnicodeCharacter{76D8}{\zhglyph{608}}
\DeclareUnicodeCharacter{76EE}{\zhglyph{609}}
\DeclareUnicodeCharacter{76F4}{\zhglyph{610}}
\DeclareUnicodeCharacter{76F8}{\zhglyph{611}}
\DeclareUnicodeCharacter{76FE}{\zhglyph{612}}
\DeclareUnicodeCharacter{7701}{\zhglyph{613}}
\DeclareUnicodeCharacter{770B}{\zhglyph{614}}
\DeclareUnicodeCharacter{771F}{\zhglyph{615}}
\DeclareUnicodeCharacter{7740}{\zhglyph{616}}
\DeclareUnicodeCharacter{77AC}{\zhglyph{617}}
\DeclareUnicodeCharacter{77DB}{\zhglyph{618}}
\DeclareUnicodeCharacter{77E5}{\zhglyph{619}}
\DeclareUnicodeCharacter{77E9}{\zhglyph{620}}
\DeclareUnicodeCharacter{77ED}{\zhglyph{621}}
\DeclareUnicodeCharacter{7801}{\zhglyph{622}}
\DeclareUnicodeCharacter{7814}{\zhglyph{623}}
\DeclareUnicodeCharacter{7834}{\zhglyph{624}}
\DeclareUnicodeCharacter{7840}{\zhglyph{625}}
\DeclareUnicodeCharacter{786E}{\zhglyph{626}}
\DeclareUnicodeCharacter{788D}{\zhglyph{627}}
\DeclareUnicodeCharacter{78B0}{\zhglyph{628}}
\DeclareUnicodeCharacter{793A}{\zhglyph{629}}
\DeclareUnicodeCharacter{79BB}{\zhglyph{630}}
\DeclareUnicodeCharacter{79CD}{\zhglyph{631}}
\DeclareUnicodeCharacter{79E9}{\zhglyph{632}}
\DeclareUnicodeCharacter{79EF}{\zhglyph{633}}
\DeclareUnicodeCharacter{79F0}{\zhglyph{634}}
\DeclareUnicodeCharacter{79FB}{\zhglyph{635}}
\DeclareUnicodeCharacter{7A0B}{\zhglyph{636}}
\DeclareUnicodeCharacter{7A0D}{\zhglyph{637}}
\DeclareUnicodeCharacter{7A20}{\zhglyph{638}}
\DeclareUnicodeCharacter{7A33}{\zhglyph{639}}
\DeclareUnicodeCharacter{7A3F}{\zhglyph{640}}
\DeclareUnicodeCharacter{7A76}{\zhglyph{641}}
\DeclareUnicodeCharacter{7A77}{\zhglyph{642}}
\DeclareUnicodeCharacter{7A7A}{\zhglyph{643}}
\DeclareUnicodeCharacter{7A7F}{\zhglyph{644}}
\DeclareUnicodeCharacter{7A84}{\zhglyph{645}}
\DeclareUnicodeCharacter{7ACB}{\zhglyph{646}}
\DeclareUnicodeCharacter{7AD6}{\zhglyph{647}}
\DeclareUnicodeCharacter{7ADE}{\zhglyph{648}}
\DeclareUnicodeCharacter{7ADF}{\zhglyph{649}}
\DeclareUnicodeCharacter{7AE0}{\zhglyph{650}}
\DeclareUnicodeCharacter{7AEF}{\zhglyph{651}}
\DeclareUnicodeCharacter{7B14}{\zhglyph{652}}
\DeclareUnicodeCharacter{7B26}{\zhglyph{653}}
\DeclareUnicodeCharacter{7B2C}{\zhglyph{654}}
\DeclareUnicodeCharacter{7B49}{\zhglyph{655}}
\DeclareUnicodeCharacter{7B54}{\zhglyph{656}}
\DeclareUnicodeCharacter{7B56}{\zhglyph{657}}
\DeclareUnicodeCharacter{7B5B}{\zhglyph{658}}
\DeclareUnicodeCharacter{7B7E}{\zhglyph{659}}
\DeclareUnicodeCharacter{7B80}{\zhglyph{660}}
\DeclareUnicodeCharacter{7B97}{\zhglyph{661}}
\DeclareUnicodeCharacter{7BA1}{\zhglyph{662}}
\DeclareUnicodeCharacter{7BC7}{\zhglyph{663}}
\DeclareUnicodeCharacter{7C7B}{\zhglyph{664}}
\DeclareUnicodeCharacter{7C97}{\zhglyph{665}}
\DeclareUnicodeCharacter{7CBE}{\zhglyph{666}}
\DeclareUnicodeCharacter{7CFB}{\zhglyph{667}}
\DeclareUnicodeCharacter{7D20}{\zhglyph{668}}
\DeclareUnicodeCharacter{7D22}{\zhglyph{669}}
\DeclareUnicodeCharacter{7D27}{\zhglyph{670}}
\DeclareUnicodeCharacter{7D2F}{\zhglyph{671}}
\DeclareUnicodeCharacter{7EA4}{\zhglyph{672}}
\DeclareUnicodeCharacter{7EA6}{\zhglyph{673}}
\DeclareUnicodeCharacter{7EA7}{\zhglyph{674}}
\DeclareUnicodeCharacter{7EAF}{\zhglyph{675}}
\DeclareUnicodeCharacter{7EB2}{\zhglyph{676}}
\DeclareUnicodeCharacter{7EB3}{\zhglyph{677}}
\DeclareUnicodeCharacter{7EB5}{\zhglyph{678}}
\DeclareUnicodeCharacter{7EBF}{\zhglyph{679}}
\DeclareUnicodeCharacter{7EC4}{\zhglyph{680}}
\DeclareUnicodeCharacter{7EC6}{\zhglyph{681}}
\DeclareUnicodeCharacter{7EC8}{\zhglyph{682}}
\DeclareUnicodeCharacter{7ECF}{\zhglyph{683}}
\DeclareUnicodeCharacter{7ED3}{\zhglyph{684}}
\DeclareUnicodeCharacter{7ED5}{\zhglyph{685}}
\DeclareUnicodeCharacter{7ED9}{\zhglyph{686}}
\DeclareUnicodeCharacter{7EDC}{\zhglyph{687}}
\DeclareUnicodeCharacter{7EDD}{\zhglyph{688}}
\DeclareUnicodeCharacter{7EDF}{\zhglyph{689}}
\DeclareUnicodeCharacter{7EE7}{\zhglyph{690}}
\DeclareUnicodeCharacter{7EE9}{\zhglyph{691}}
\DeclareUnicodeCharacter{7EED}{\zhglyph{692}}
\DeclareUnicodeCharacter{7EF4}{\zhglyph{693}}
\DeclareUnicodeCharacter{7F00}{\zhglyph{694}}
\DeclareUnicodeCharacter{7F13}{\zhglyph{695}}
\DeclareUnicodeCharacter{7F16}{\zhglyph{696}}
\DeclareUnicodeCharacter{7F18}{\zhglyph{697}}
\DeclareUnicodeCharacter{7F1D}{\zhglyph{698}}
\DeclareUnicodeCharacter{7F29}{\zhglyph{699}}
\DeclareUnicodeCharacter{7F3A}{\zhglyph{700}}
\DeclareUnicodeCharacter{7F51}{\zhglyph{701}}
\DeclareUnicodeCharacter{7F6E}{\zhglyph{702}}
\DeclareUnicodeCharacter{7FA4}{\zhglyph{703}}
\DeclareUnicodeCharacter{7FFB}{\zhglyph{704}}
\DeclareUnicodeCharacter{8003}{\zhglyph{705}}
\DeclareUnicodeCharacter{8005}{\zhglyph{706}}
\DeclareUnicodeCharacter{800C}{\zhglyph{707}}
\DeclareUnicodeCharacter{8017}{\zhglyph{708}}
\DeclareUnicodeCharacter{8033}{\zhglyph{709}}
\DeclareUnicodeCharacter{8054}{\zhglyph{710}}
\DeclareUnicodeCharacter{805A}{\zhglyph{711}}
\DeclareUnicodeCharacter{80CC}{\zhglyph{712}}
\DeclareUnicodeCharacter{80DA}{\zhglyph{713}}
\DeclareUnicodeCharacter{80DC}{\zhglyph{714}}
\DeclareUnicodeCharacter{80FD}{\zhglyph{715}}
\DeclareUnicodeCharacter{811A}{\zhglyph{716}}
\DeclareUnicodeCharacter{8170}{\zhglyph{717}}
\DeclareUnicodeCharacter{817F}{\zhglyph{718}}
\DeclareUnicodeCharacter{81C2}{\zhglyph{719}}
\DeclareUnicodeCharacter{81EA}{\zhglyph{720}}
\DeclareUnicodeCharacter{81F3}{\zhglyph{721}}
\DeclareUnicodeCharacter{81F4}{\zhglyph{722}}
\DeclareUnicodeCharacter{820D}{\zhglyph{723}}
\DeclareUnicodeCharacter{822C}{\zhglyph{724}}
\DeclareUnicodeCharacter{8272}{\zhglyph{725}}
\DeclareUnicodeCharacter{8282}{\zhglyph{726}}
\DeclareUnicodeCharacter{82B1}{\zhglyph{727}}
\DeclareUnicodeCharacter{82E5}{\zhglyph{728}}
\DeclareUnicodeCharacter{8303}{\zhglyph{729}}
\DeclareUnicodeCharacter{8328}{\zhglyph{730}}
\DeclareUnicodeCharacter{83B7}{\zhglyph{731}}
\DeclareUnicodeCharacter{83F1}{\zhglyph{732}}
\DeclareUnicodeCharacter{843D}{\zhglyph{733}}
\DeclareUnicodeCharacter{8457}{\zhglyph{734}}
\DeclareUnicodeCharacter{8574}{\zhglyph{735}}
\DeclareUnicodeCharacter{8584}{\zhglyph{736}}
\DeclareUnicodeCharacter{8651}{\zhglyph{737}}
\DeclareUnicodeCharacter{867D}{\zhglyph{738}}
\DeclareUnicodeCharacter{8693}{\zhglyph{739}}
\DeclareUnicodeCharacter{86AF}{\zhglyph{740}}
\DeclareUnicodeCharacter{8712}{\zhglyph{741}}
\DeclareUnicodeCharacter{873F}{\zhglyph{742}}
\DeclareUnicodeCharacter{884C}{\zhglyph{743}}
\DeclareUnicodeCharacter{8854}{\zhglyph{744}}
\DeclareUnicodeCharacter{8861}{\zhglyph{745}}
\DeclareUnicodeCharacter{8865}{\zhglyph{746}}
\DeclareUnicodeCharacter{8868}{\zhglyph{747}}
\DeclareUnicodeCharacter{8870}{\zhglyph{748}}
\DeclareUnicodeCharacter{88AB}{\zhglyph{749}}
\DeclareUnicodeCharacter{88C2}{\zhglyph{750}}
\DeclareUnicodeCharacter{88C5}{\zhglyph{751}}
\DeclareUnicodeCharacter{897F}{\zhglyph{752}}
\DeclareUnicodeCharacter{8981}{\zhglyph{753}}
\DeclareUnicodeCharacter{8986}{\zhglyph{754}}
\DeclareUnicodeCharacter{89C1}{\zhglyph{755}}
\DeclareUnicodeCharacter{89C2}{\zhglyph{756}}
\DeclareUnicodeCharacter{89C4}{\zhglyph{757}}
\DeclareUnicodeCharacter{89C6}{\zhglyph{758}}
\DeclareUnicodeCharacter{89D2}{\zhglyph{759}}
\DeclareUnicodeCharacter{89E3}{\zhglyph{760}}
\DeclareUnicodeCharacter{89E6}{\zhglyph{761}}
\DeclareUnicodeCharacter{8A00}{\zhglyph{762}}
\DeclareUnicodeCharacter{8BA1}{\zhglyph{763}}
\DeclareUnicodeCharacter{8BA4}{\zhglyph{764}}
\DeclareUnicodeCharacter{8BA8}{\zhglyph{765}}
\DeclareUnicodeCharacter{8BA9}{\zhglyph{766}}
\DeclareUnicodeCharacter{8BAE}{\zhglyph{767}}
\DeclareUnicodeCharacter{8BB0}{\zhglyph{768}}
\DeclareUnicodeCharacter{8BB8}{\zhglyph{769}}
\DeclareUnicodeCharacter{8BBA}{\zhglyph{770}}
\DeclareUnicodeCharacter{8BBE}{\zhglyph{771}}
\DeclareUnicodeCharacter{8BBF}{\zhglyph{772}}
\DeclareUnicodeCharacter{8BC1}{\zhglyph{773}}
\DeclareUnicodeCharacter{8BC4}{\zhglyph{774}}
\DeclareUnicodeCharacter{8BC6}{\zhglyph{775}}
\DeclareUnicodeCharacter{8BCD}{\zhglyph{776}}
\DeclareUnicodeCharacter{8BD1}{\zhglyph{777}}
\DeclareUnicodeCharacter{8BD5}{\zhglyph{778}}
\DeclareUnicodeCharacter{8BDD}{\zhglyph{779}}
\DeclareUnicodeCharacter{8BE5}{\zhglyph{780}}
\DeclareUnicodeCharacter{8BEF}{\zhglyph{781}}
\DeclareUnicodeCharacter{8BF4}{\zhglyph{782}}
\DeclareUnicodeCharacter{8BFA}{\zhglyph{783}}
\DeclareUnicodeCharacter{8BFB}{\zhglyph{784}}
\DeclareUnicodeCharacter{8C01}{\zhglyph{785}}
\DeclareUnicodeCharacter{8C03}{\zhglyph{786}}
\DeclareUnicodeCharacter{8C08}{\zhglyph{787}}
\DeclareUnicodeCharacter{8C10}{\zhglyph{788}}
\DeclareUnicodeCharacter{8C13}{\zhglyph{789}}
\DeclareUnicodeCharacter{8C31}{\zhglyph{790}}
\DeclareUnicodeCharacter{8C61}{\zhglyph{791}}
\DeclareUnicodeCharacter{8D1D}{\zhglyph{792}}
\DeclareUnicodeCharacter{8D1F}{\zhglyph{793}}
\DeclareUnicodeCharacter{8D21}{\zhglyph{794}}
\DeclareUnicodeCharacter{8D23}{\zhglyph{795}}
\DeclareUnicodeCharacter{8D25}{\zhglyph{796}}
\DeclareUnicodeCharacter{8D28}{\zhglyph{797}}
\DeclareUnicodeCharacter{8D2A}{\zhglyph{798}}
\DeclareUnicodeCharacter{8D34}{\zhglyph{799}}
\DeclareUnicodeCharacter{8D39}{\zhglyph{800}}
\DeclareUnicodeCharacter{8D44}{\zhglyph{801}}
\DeclareUnicodeCharacter{8D4B}{\zhglyph{802}}
\DeclareUnicodeCharacter{8D56}{\zhglyph{803}}
\DeclareUnicodeCharacter{8D70}{\zhglyph{804}}
\DeclareUnicodeCharacter{8D77}{\zhglyph{805}}
\DeclareUnicodeCharacter{8D85}{\zhglyph{806}}
\DeclareUnicodeCharacter{8D8A}{\zhglyph{807}}
\DeclareUnicodeCharacter{8D8B}{\zhglyph{808}}
\DeclareUnicodeCharacter{8DB3}{\zhglyph{809}}
\DeclareUnicodeCharacter{8DC3}{\zhglyph{810}}
\DeclareUnicodeCharacter{8DDD}{\zhglyph{811}}
\DeclareUnicodeCharacter{8DE8}{\zhglyph{812}}
\DeclareUnicodeCharacter{8DEF}{\zhglyph{813}}
\DeclareUnicodeCharacter{8DF3}{\zhglyph{814}}
\DeclareUnicodeCharacter{8E2A}{\zhglyph{815}}
\DeclareUnicodeCharacter{8EAB}{\zhglyph{816}}
\DeclareUnicodeCharacter{8F68}{\zhglyph{817}}
\DeclareUnicodeCharacter{8F6C}{\zhglyph{818}}
\DeclareUnicodeCharacter{8F6D}{\zhglyph{819}}
\DeclareUnicodeCharacter{8F6E}{\zhglyph{820}}
\DeclareUnicodeCharacter{8F74}{\zhglyph{821}}
\DeclareUnicodeCharacter{8F7B}{\zhglyph{822}}
\DeclareUnicodeCharacter{8F7D}{\zhglyph{823}}
\DeclareUnicodeCharacter{8F83}{\zhglyph{824}}
\DeclareUnicodeCharacter{8F85}{\zhglyph{825}}
\DeclareUnicodeCharacter{8F90}{\zhglyph{826}}
\DeclareUnicodeCharacter{8F93}{\zhglyph{827}}
\DeclareUnicodeCharacter{8FB9}{\zhglyph{828}}
\DeclareUnicodeCharacter{8FBE}{\zhglyph{829}}
\DeclareUnicodeCharacter{8FC7}{\zhglyph{830}}
\DeclareUnicodeCharacter{8FD0}{\zhglyph{831}}
\DeclareUnicodeCharacter{8FD1}{\zhglyph{832}}
\DeclareUnicodeCharacter{8FD4}{\zhglyph{833}}
\DeclareUnicodeCharacter{8FD8}{\zhglyph{834}}
\DeclareUnicodeCharacter{8FD9}{\zhglyph{835}}
\DeclareUnicodeCharacter{8FDB}{\zhglyph{836}}
\DeclareUnicodeCharacter{8FDC}{\zhglyph{837}}
\DeclareUnicodeCharacter{8FDD}{\zhglyph{838}}
\DeclareUnicodeCharacter{8FDE}{\zhglyph{839}}
\DeclareUnicodeCharacter{8FEB}{\zhglyph{840}}
\DeclareUnicodeCharacter{8FF0}{\zhglyph{841}}
\DeclareUnicodeCharacter{8FF9}{\zhglyph{842}}
\DeclareUnicodeCharacter{8FFD}{\zhglyph{843}}
\DeclareUnicodeCharacter{9000}{\zhglyph{844}}
\DeclareUnicodeCharacter{9001}{\zhglyph{845}}
\DeclareUnicodeCharacter{9002}{\zhglyph{846}}
\DeclareUnicodeCharacter{9003}{\zhglyph{847}}
\DeclareUnicodeCharacter{9006}{\zhglyph{848}}
\DeclareUnicodeCharacter{9009}{\zhglyph{849}}
\DeclareUnicodeCharacter{9010}{\zhglyph{850}}
\DeclareUnicodeCharacter{9012}{\zhglyph{851}}
\DeclareUnicodeCharacter{901A}{\zhglyph{852}}
\DeclareUnicodeCharacter{901F}{\zhglyph{853}}
\DeclareUnicodeCharacter{9020}{\zhglyph{854}}
\DeclareUnicodeCharacter{903C}{\zhglyph{855}}
\DeclareUnicodeCharacter{9042}{\zhglyph{856}}
\DeclareUnicodeCharacter{9047}{\zhglyph{857}}
\DeclareUnicodeCharacter{904D}{\zhglyph{858}}
\DeclareUnicodeCharacter{9053}{\zhglyph{859}}
\DeclareUnicodeCharacter{9057}{\zhglyph{860}}
\DeclareUnicodeCharacter{907F}{\zhglyph{861}}
\DeclareUnicodeCharacter{90A3}{\zhglyph{862}}
\DeclareUnicodeCharacter{90BB}{\zhglyph{863}}
\DeclareUnicodeCharacter{90E8}{\zhglyph{864}}
\DeclareUnicodeCharacter{90FD}{\zhglyph{865}}
\DeclareUnicodeCharacter{914D}{\zhglyph{866}}
\DeclareUnicodeCharacter{91C7}{\zhglyph{867}}
\DeclareUnicodeCharacter{91CA}{\zhglyph{868}}
\DeclareUnicodeCharacter{91CC}{\zhglyph{869}}
\DeclareUnicodeCharacter{91CD}{\zhglyph{870}}
\DeclareUnicodeCharacter{91CF}{\zhglyph{871}}
\DeclareUnicodeCharacter{9488}{\zhglyph{872}}
\DeclareUnicodeCharacter{949D}{\zhglyph{873}}
\DeclareUnicodeCharacter{94FE}{\zhglyph{874}}
\DeclareUnicodeCharacter{9501}{\zhglyph{875}}
\DeclareUnicodeCharacter{9510}{\zhglyph{876}}
\DeclareUnicodeCharacter{9519}{\zhglyph{877}}
\DeclareUnicodeCharacter{951A}{\zhglyph{878}}
\DeclareUnicodeCharacter{9525}{\zhglyph{879}}
\DeclareUnicodeCharacter{952E}{\zhglyph{880}}
\DeclareUnicodeCharacter{955C}{\zhglyph{881}}
\DeclareUnicodeCharacter{957F}{\zhglyph{882}}
\DeclareUnicodeCharacter{95E8}{\zhglyph{883}}
\DeclareUnicodeCharacter{95ED}{\zhglyph{884}}
\DeclareUnicodeCharacter{95EE}{\zhglyph{885}}
\DeclareUnicodeCharacter{95F4}{\zhglyph{886}}
\DeclareUnicodeCharacter{9605}{\zhglyph{887}}
\DeclareUnicodeCharacter{9608}{\zhglyph{888}}
\DeclareUnicodeCharacter{9632}{\zhglyph{889}}
\DeclareUnicodeCharacter{9635}{\zhglyph{890}}
\DeclareUnicodeCharacter{9636}{\zhglyph{891}}
\DeclareUnicodeCharacter{963B}{\zhglyph{892}}
\DeclareUnicodeCharacter{9644}{\zhglyph{893}}
\DeclareUnicodeCharacter{9645}{\zhglyph{894}}
\DeclareUnicodeCharacter{964D}{\zhglyph{895}}
\DeclareUnicodeCharacter{9650}{\zhglyph{896}}
\DeclareUnicodeCharacter{9664}{\zhglyph{897}}
\DeclareUnicodeCharacter{968F}{\zhglyph{898}}
\DeclareUnicodeCharacter{9690}{\zhglyph{899}}
\DeclareUnicodeCharacter{9694}{\zhglyph{900}}
\DeclareUnicodeCharacter{9699}{\zhglyph{901}}
\DeclareUnicodeCharacter{969C}{\zhglyph{902}}
\DeclareUnicodeCharacter{96BE}{\zhglyph{903}}
\DeclareUnicodeCharacter{96C5}{\zhglyph{904}}
\DeclareUnicodeCharacter{96C6}{\zhglyph{905}}
\DeclareUnicodeCharacter{96F6}{\zhglyph{906}}
\DeclareUnicodeCharacter{9700}{\zhglyph{907}}
\DeclareUnicodeCharacter{9732}{\zhglyph{908}}
\DeclareUnicodeCharacter{9759}{\zhglyph{909}}
\DeclareUnicodeCharacter{975E}{\zhglyph{910}}
\DeclareUnicodeCharacter{9760}{\zhglyph{911}}
\DeclareUnicodeCharacter{9762}{\zhglyph{912}}
\DeclareUnicodeCharacter{978B}{\zhglyph{913}}
\DeclareUnicodeCharacter{9876}{\zhglyph{914}}
\DeclareUnicodeCharacter{9879}{\zhglyph{915}}
\DeclareUnicodeCharacter{987A}{\zhglyph{916}}
\DeclareUnicodeCharacter{987B}{\zhglyph{917}}
\DeclareUnicodeCharacter{9884}{\zhglyph{918}}
\DeclareUnicodeCharacter{9891}{\zhglyph{919}}
\DeclareUnicodeCharacter{9898}{\zhglyph{920}}
\DeclareUnicodeCharacter{989C}{\zhglyph{921}}
\DeclareUnicodeCharacter{989D}{\zhglyph{922}}
\DeclareUnicodeCharacter{9996}{\zhglyph{923}}
\DeclareUnicodeCharacter{9A7B}{\zhglyph{924}}
\DeclareUnicodeCharacter{9A8C}{\zhglyph{925}}
\DeclareUnicodeCharacter{9AA4}{\zhglyph{926}}
\DeclareUnicodeCharacter{9AD8}{\zhglyph{927}}
\DeclareUnicodeCharacter{9ED8}{\zhglyph{928}}
\DeclareUnicodeCharacter{9F13}{\zhglyph{929}}
\DeclareUnicodeCharacter{9F50}{\zhglyph{930}}
\DeclareUnicodeCharacter{FF08}{\zhglyph{931}}
\DeclareUnicodeCharacter{FF09}{\zhglyph{932}}
\DeclareUnicodeCharacter{FF0C}{\zhglyph{933}}
\DeclareUnicodeCharacter{FF1B}{\zhglyph{934}}
\DeclareUnicodeCharacter{FF1F}{\zhglyph{935}}
\begin{document}

\begin{center}
{\Large Bounds and support structure for Moser's worm problem}\\[5pt]
wearewell124578
\end{center}
\section{最优容器的支撑结构与两类蚯蚓的共同取等}

\textbf{Moser 蚯蚓问题 · 第二十八稿 · 2026 年 12 月 27 日}

一条蚯蚓是平面内长至多一的可求长路径，允许折返和自交。一个紧凸集若能分别容纳每一条这样的路径，就称为万能容器。每条路径都可独立地平移、转动、翻面。用
\(\alpha\) 表示万能容器的最小面积，\(\alpha_k\) 表示只检验至多 \(k\)
段折线时的最小面积。容器是凸的，因此对单条路径，放进其像与放进其凸包是等价的。证明强制经过某点时仍要回到路径本身。

\subsection{任一最优体都像目前的九边形吗}

\textbf{有共同的支撑结构，但已证精度尚不足以把九边形附近的下界搬到全局。}
具体地，以第 28 篇给出的 Choi 九边形 \(P\)
为参照。下列结论适用于每一个面积不超过 \(.243674\) 的万能凸体
\(K\)，包括所有全局最优体。

第一，记 \(s(K)\) 为让平移后的 \(-K/s\) 放入 \(K\) 所需的最小
\(s\ge1\)。把这个最小倍率下两体共用支撑线的方向标出来。标出的方向恰好分成三组。从每组各挑一条，就得到一组三角形支撑，所有极大反射切三角形也都这样得到。\textbf{只需摆正一次}，便可使每组的全部方向同时落在
\(P\) 的第 \(0,3,8\) 面外法向各自左右 \(40^\circ\)
的区间中。三个闭区间两两分开。若只要求摆正一个指定三角形，误差小于
\(15^\circ\)。

第二，对整个支撑函数，可以找到同一个刚体运动 \(g\)，使 \[
 \sup_{u\in\mathbb S^1}|h_K(u)-h_{gP}(u)|<.095,
 \qquad h_K(u)=\max_{x\in K}x\cdot u .
\] 另有 \(g'\) 使
\(K\subset g'(1.30P)\)。这两次对齐与第一项的角度对齐可以不同。直径小于
\(1.02734375\)，全部长度至少一的弦的无向角度同时落在宽度小于 \(.135\)
弧度的区间内。若取最大内接四边形，它已占去超过 \(90.06\%\) 的面积。

第三，要直接用现有外框证书提高全局下界，足够条件之一是 \(K\)
经运动可放入 \(1.001P\)。已证的 \(1.30\)
离这里还远。三组反射活跃方向只给出少数支撑线的几何，尚不能确定其余方向在哪儿接触。图中展示一个确切可用的上界形状及其方向参照。对齐定理本身没有假定最优体有这些边。

\subsection{面积区间缩短了多少}

\[
 \boxed{.2417<\alpha_3,\qquad
 .24185<\frac{136149446234945}{562949953421312}<\alpha_4
 \le\alpha<.243663182130958184.}
\]

\begingroup\small\begin{longtable}[]{@{}lrr@{}}
\toprule\noalign{}
量 & 第 27 稿 & 本稿 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
全局严格下界 & .24108000235204 & .24185 \\
全局严格上界 & .243673832470990066 & .243663182130958184 \\
区间宽度，约 & .00259383012 & .00181318213 \\
宽度除以下端，约 & 1.0759\% & .7497\% \\
\end{longtable}\endgroup

区间宽度缩小约 \(30.10\%\)。第 23
篇从一条单位线段和一条两段折线出发，按仍可能的摆法挑选下一条折线。角度、平移和曲线参数先用于搜索，再对见证和分支做整数检验。加入一条四段折线的宽度信息，便能把
\(.2417\) 提高到 \(.24185\)。后一个结论总计用到 \(20\,953\,416\)
个节点，最弱的第 9 号初始分支决定了目前报出的统一数值。

第 28 篇从上一次已经覆盖全部路径的 \(D_6\)
继续削切，把每次可能失去覆盖的路径转化成必须满足的接触和长度条件。最后一刀有
\(367\,279\) 个叶分支，先得到二十八边形
\(D_{20}\)。再逐叶保留分数，算出同一证书可以多切的深度，得
\(D_{20}(r_*)\)。下标记切割进度。和按有限条见证筛选多边形相比，这里还必须证明任意可求长路径都能通过这最后一刀。

\begingroup\small\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.4286}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5714}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
对万能体附加的条件
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
在该条件下的严格面积下界
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
无 & .24185 \\
可放入 \(1.001P\) & .2423006785807 \\
可放入 \(P\)，允许任意曲边 & .24356018 \\
从 \(P\) 加入固定三刀及 \(n_4,n_7\) 张成的锥内任意多条切线 &
.24364366957438003 \\
\end{longtable}\endgroup

最后一行的族包含这两个二十八边形，其余量不足
\(.000019513\)。这说明继续在该族内削切的收益有限。首行与末行的落差说明，取得显著进展还要检验哪些容器真正离得开这组支撑线。

\subsection{两条蚯蚓如何同时取等}

取一个能完全算清的模型。在九边形上允许连续改变一组支撑线，把两尾长度上限记作
\(t\)，对长中段及其附近的路径施加第 14、15 篇的限制。存在唯一的临界参数
\[
 .208662391502539<\tau<.208662391502542 .
\] 在 \(t=\tau\)，一条 U 形和一条 Z
形三段折线，无论各自怎样成功摆放，都必须经过同一个暴露点。一条经过它的是端点，另一条经过它的是折点。随着
\(t\) 略微超过阈值，最小面积的增长首项与 \((t-\tau)^{3/2}\)
成正比，原先的取等点附近出现两段非零直边。

这个模型揭示了共同朝向不等式如何决定形状。它的最优面积约为
\(.240407821\)，小于前面已证的普适下界。第 29
篇的双圆弧例子给出具体的遗漏。图中的滑块用于读懂第 12 至 15
篇的几何，证书运算不依赖显示精度。

\subsection{两种收缩区间的方法是否会在有限步取等}

第一种方法给出 \(b_m\le\alpha\le u_m\)。其中 \(b_m\) 要求对任意至多
\(m\) 条支撑线，对应外包区域都能容纳全部路径，每次可以重选摆法。\(u_m\)
则优化至多 \(m\) 边的万能多边形。第 27
篇先把最大内接四边形以外的面积分成四份，再用相邻切线节省两条方向预算。得到
\[
 \boxed{\alpha/b_{15}-1<.7367\%,\quad
 u_{16}/b_{16}-1<.6735\%,\quad u_{18}/b_{18}-1<.4961\%.}
\]

因此解出 \(b_{15}\) 一端，或解出 \(b_{16},u_{16}\)
任意一端，都足以得到比本稿全局区间更窄的相对保证。这些估计没有求出上述极值。尤其是第一项只有
\(\alpha\) 作分子。

第二种方法从单位线段和等边三角形的两条边开局。每次看到先前摆法后出一条新路径，另一方摆放它，过去的摆法保持不动。双方分别最大化与最小化最后凸包面积，记再出
\(n\) 次的值为 \(\beta_n\)。第 23 篇给出逐轮收敛和判据
\(\beta_n=\beta_{n+1}\iff\beta_n=\alpha\)。第 24 至 27
篇用同一个量控制两种方法， \[
 C(K)=\frac{\left(\int_{\partial K}\kappa^{1/3}\,ds\right)^3}{24|K|},\qquad C_+=\sup_{K\ {\rm 最优}} C(K)<1.24586 .
\] \[
 \limsup_{m\to\infty}m^2(u_m/b_m-1)\le C_+,\qquad
 \limsup_{n\to\infty}n^2(1-\beta_n/\alpha)\le108 C_+ .
\]
这里的曲率取转向测度相对于弧长的密度。若所有最优体的曲率积分都为零，两个误差分别为
\(o(m^{-2})\) 和 \(o(n^{-2})\)。

第 26 篇 (D') 还给出一条适用于所有竞争容器的限制。取任意长为 \(d\)
的直径，令 \(e\) 垂直于它，\(H\) 为该方向宽度。满足
\(\kappa H<|N\cdot e|\) 的平缓部分总长超过 \(1.02d\)，直径两侧各有超过
\(.309d\) 的投影。这在没有任何取等假设时已经成立。

若进一步要求有限轮取等，圆弧的圆心也受到限制。\textbf{若有限轮就能取等，每个最优体至少有两条直边。}
如果直边或角点中有一类为有限集，整个边界必由有限条直段和真圆弧组成，且直边总长严格超过直径的
\(1.02\) 倍。只要存在一个严格凸的最优体，即使它不光滑，也必有
\(\beta_n<\beta_{n+1}<\alpha\) 对每个 \(n\)
成立。这里的有限轮、单条路径的有限段数、限制容器的边数是三个不同的概念。

\subsection{证明与复核索引}

\begingroup\small\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
想核查的问题
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
先读
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
再读
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
怎样从任意最优体中找到三组支撑 & 第 2、18、22 篇 & 第 1、4、5、7 至 9
篇 \\
面积的下端与上端怎样获得 & 第 23、28 篇 & 第 3、10、29、30 篇 \\
临界三段折线能同时决定什么 & 第 15 篇 & 第 11 至 14 篇 \\
合力之外，零力矩限制了什么 & 第 17、20 篇 & 第 16、19、21 篇 \\
能否在有限轮得到精确面积 & 第 26 篇第 8 至 11 节 & 第 23
篇的逐条递推、第 26 篇第 1 至 7 节 \\
先求多大规模的有限问题值得 & 第 27 篇，尤其 (89d) & 第 6、24、25 篇 \\
\end{longtable}\endgroup

各篇保留局部符号。主线公式至
(89d)，压力、谱界、曲率、计算证书等篇内另有局部编号。第 23 篇的 \(b(w)\)
表示附加宽度条件的极小面积，与有限方向量 \(b_m\) 分开使用。第 28
篇使用的基本九边形坐标列于该篇表首。第 30
篇保留了较早的直接内接法，以便比较第 28
篇引入力矩和对偶证书后多得到的部分。

\textbf{资料与适用范围。} 基础外框和覆盖起点见 Junhui Choi 的
\href{https://hexagonmath.org/pdf/2612.06126v1}{Hexagon 预印本，定理 1.1
与表 2}。仿射周长及多边形逼近的背景可参阅
\href{https://dmg.tuwien.ac.at/ludwig/alength.pdf}{M. Ludwig
关于仿射长度的论文}，照明体的背景可参阅
\href{https://doi.org/10.4064/sm-110-3-257-269}{E. Werner
关于照明体与仿射表面积的论文}。第 24
篇单独给出所用的平面论证，特别区分固定凸体与随尺度变化的凸体。复核包中附前两稿、所用程序和运行说明。本文为研究稿，结论包括依赖计算证书的证明，尚未经过独立同行评议。

\section{第 1
篇 用同一个量衡量覆盖、面积和丢失的法向}

\subsection{1 从三个方向到全部方向}

先固定一个三角形 \(T\)，顶点为 \(V_1,V_2,V_3\)，重心坐标为
\(\lambda_i\)。设 \(K\subset T\)
是有内点的紧凸集，三边都与它接触。给定任意正张成平面的三个外法向，都能对
\(K\)
做此构造。相应三角形的朝向与形状已经固定，位置和尺度由三个支撑数决定。以下
\(i,j,k\) 始终按 \(1,2,3\) 循环。

用三个一元函数记录 \(K\) 的全部斜支撑线， \[
 f_i(u)=\min_{p\in K}\{u\lambda_j(p)+(1-u)\lambda_k(p)\},\qquad 0\le u\le1.
\] 设 \(a_i=f_i'(0+)\)，\(b_i=-f_i'(1-)\)。这两个数分别是边 \(ij,ik\) 从
\(V_i\) 起到首个接触点的距离除以相应边长。例如在 \(u=0\) 处，最小化先取
\(\lambda_k=0\)，右导数再取该边上最小的 \(\lambda_j\)。这一结论也可取
\(u\downarrow0\) 的一列极小点，由紧性直接证明。

\textbf{重构定理。} 三函数的全部相容条件为

\begin{itemize}
\tightlist
\item
  每个 \(f_i\) 凹，两端为零，单侧斜率有限。
\item
  每条边满足 \(a_i+b_j\le1\)。
\end{itemize}

允许所得凸集退化。重构取 \(T\) 内所有满足 \[
 u\lambda_j+(1-u)\lambda_k\ge f_i(u)
\] 的点。并且 \[
 \boxed{\frac{|K|}{|T|}=1-\mathcal E(f),\qquad
 \mathcal E(f)=\sum_{i=1}^3\int_0^1 f_i'(u)^2\,du.} \tag{1}
\]

\textbf{证明。} 必要性由边上的接触区间得到。充分性可逐个顶点处理。在
\((x,y)=(\lambda_j,\lambda_k)\) 坐标下，由凹性 \[
 f_i(u)\le \min\{ua_i,(1-u)b_i\}.
\] 故第 \(i\) 组限制只可能切掉顶点小三角形
\(\operatorname{conv}\{(0,0),(a_i,0),(0,b_i)\}\)
内的点。任意两个这样的小三角形内点不交。在其共用的边 \(ij\)
上取一分隔点，连到 \(V_k\) 即可。若某腿为零，整组函数为零。

对内点 \(u\) 的任一上梯度 \(q\)，仿射上支撑线给出一个候选点 \[
 x=f_i(u)+(1-u)q,\qquad y=f_i(u)-u q .
\] 它非负且满足全部第 \(i\) 组限制。为检查它确在小三角形内，令
\(u_*=b_i/(a_i+b_i)\)。当 \(u\le u_*\) 时，\(x/a_i+y/b_i\) 随 \(q\)
非减，代入 \(q\le f_i(u)/u\) 得上界 \(1\)。另一半代入
\(q\ge-f_i(u)/(1-u)\)。在其他小三角形的斜边上不会违反相应约束，故该点也满足其他两组限制。边
\(ij\) 的剩余闭区间正是
\(\lambda_j\in[a_i,1-b_j]\)，三侧均有接触。所有给定支撑数已实现。

先设 \(f_i\) 分段线性。斜率在 \(u\) 从 \(q_-\) 降到
\(q_+\)，上式两点与原点张成的三角形占整个 \(T\) 的面积比恰为
\(f_i(u)(q_--q_+)\)。按法向次序拼接得到被切掉的整个角，求和再分部积分得
\(\int f_i'^2\)。一般情形取逐次加密、网长趋零的分割并作折线插值。所得外包凸集递减至
\(K\)，插值的导数几乎处处收敛且绝对值不超过一。由面积的上连续性和控制收敛得到
(1)。证毕。

\subsection{2 绝对面积误差正好等于平方误差}

记 \(\langle f,g\rangle_E=\sum_i\int f_i'g_i'\)。若 \(K,L\) 都接触同一个
\(T\) 的三边，分别有数据 \(f,g\)，则 Minkowski
平均的三函数恰为其算术平均。极化 (1) 得 \[
 \frac{V(K,L)}{|T|}=1-\langle f,g\rangle_E,\qquad
 \|f-g\|_E^2=\frac{2V(K,L)-|K|-|L|}{|T|}. \tag{2}
\] 特别地，若 \(K\subset L\)，由 \(V(K,L)\le |L|\)， \[
 \|f-g\|_E^2\le\frac{|L|-|K|}{|T|},\qquad
 |f_i(u)-g_i(u)|\le\sqrt{u(1-u)}\,\|f-g\|_E .
\] 末式只需把函数值写成导数与 \(\mathbf1_{[0,u]}-u\) 的内积。

现在保留三边法向和若干任意指定的法向，沿这些方向紧外包 \(K\)，得
\(P_D(K)\)。每个斜法向对应唯一一个
\(u\)，端点一律保留。外包体的函数是相邻保留值间的弦，记作
\(I_D f\)。这是因为中间的不等式正由左右两条相加给出，插值仍凹且不会增加端点腿长。因此
\[
 \boxed{|P_D(K)|-|K|
 =|T|\|f-I_D f\|_E^2
 =|T|\sum_{i,I}\int_I\left(f_i'-\frac1{|I|}\int_I f_i'\right)^2.} \tag{3}
\] \(I\)
遍历每个角相邻保留参数间的开区间。也可保留一整段甚至任意闭法向集，\(I\)
遍历其补集各连通分支。此时两函数在保留集上相等，导数几乎处处相等，公式不变。

若 \(\omega_I=f_i'(\inf I+)-f_i'(\sup I-)\)，每一项至多
\(|I|\omega_I^2/4\)。由区间上任意随机变量的方差不超过值域长度平方的四分之一即得。漏掉的法向若不承担斜率下降，损失为零。反过来，只控制有多少条法向落在短弧内，仍须控制它们对应的边长或方向导数。

\textbf{一次插入的精确收益。} 在一个间隙 \((u,v)\) 中再保留
\(w\)，面积下降 \[
 |T|\frac{v-u}{(w-u)(v-w)}\bigl(f_i(w)-I_Df_i(w)\bigr)^2. \tag{4}
\]
这是将一个区间拆成两个后平均值平方的增量。若同时间隙两端可以改变，必须更新弦线。若对若干互异的旧间隙各插入一条，收益直接相加。

\subsection{3 如何把共同朝向放回
(1)}

固定 \(T\)。对一条路径 \(\gamma\) 及正交变换 \(Q\)，令 \[
 d_j(t)=\lambda_j(Q\gamma(t))-\min_\tau \lambda_j(Q\gamma(\tau)),\qquad
 R=1-\sum_j d_j(t).
\] \(R\) 与 \(t\) 无关。再记
\(F_i(u)=\min_t\{u d_j(t)+(1-u)d_k(t)\}\)。路径能按此朝向平移进
\(K\)，当且仅当存在 \[
 w_j\ge0,\qquad \sum_jw_j=R,\qquad
 f_i(u)\le F_i(u)+u w_j+(1-u)w_k\quad(\text{所有 }i,u). \tag{5}
\]
平移在重心坐标上的增量恰遍历分量和为零的平面。把平移后三个坐标的最小值取为
\(w_j\) 就给出双向证明。切勿给三个角分别选择 \(Q\) 或 \(w\)。

于是任一固定形状、尺度、朝向的 \(T\) 下，设 \(\mathcal F_T\)
为满足重构条件且每条路径都有一组记录通过 (5)
的函数组。只在三边都紧的容器中求最优值，当该类非空时，精确答案为 \[
 |T|\left(1-\sup_{f\in\mathcal F_T}\mathcal E(f)\right).
\] 再对 \(T\)
的尺度取下确界即可求全局值。甚至不必变动三角形形状，因为每个可能的 \(K\)
都能用这三个法向紧外包。若尝试证明全局下界
\(A\)，目标成为对所有相关尺度和所有通过 (5) 的 \(f\) 证明
\(\mathcal E(f)\le1-A/|T|\)。若能找到一个 \(f\)
使此式取等并对每条路径给出 (5)，就同时闭合两界。

对面积局部最小的 \(K\)，任选每条路径的一个成功朝向，令 \(g\)
为另一组在同一 \(T\) 中、允许重调平移后沿这些朝向全部可行的数据。由于
(5) 联立 \(w\) 是线性的，\((1-t)f+tg\) 在 \([0,1]\) 上可行。故 \[
 g\ne f\quad\Longrightarrow\quad \langle f,g-f\rangle_E<0. \tag{6}
\] 事实上若左边内积非负，能量增加至少 \(t^2\|g-f\|_E^2\)。若 \(K\)
是全局最优，甚至对独立重选朝向的任意可行 \(g\) 都有 \[
 -2\langle f,g-f\rangle_E\ge\|g-f\|_E^2 .
\] 以上精确二次余项来自面积恒等式，无须假设边界光滑。

\section{第 2
篇 每个竞争面积内的容器都有一组三角形支撑}

\subsection{1 直径越长，中心不对称度越大}

以下 \(A_0=0.243674\)。若 \(K\) 是面积 \(A\le A_0\) 的万能凸容器，记 \[
 s=s(K)=\min\{S\ge1:\exists z,\ z-K/S\subseteq K\},\qquad d=\operatorname{diam}K .
\] 由第 23 稿 122 段折线可取 \(W=.438925\)
为各方向宽度下界。直径与上下两个极点张成的两个三角形给出
\(1\le d\le 2A_0/W<1.111\)。有如下不需要大规模搜索的结论， \[
 \boxed{s\ge 2+\frac{\sqrt{3(d^2-16A_0^2)}/4-A_0}{W/2}.} \tag{7}
\]

\begingroup\small\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1304}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1739}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1739}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1739}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1739}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1739}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
直径下限
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(1\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(1.02\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(1.05\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(1.08\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(1.10\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(s\) 的严格下界 & \(1.33072\) & \(1.48280\) & \(1.66010\) & \(1.80745\)
& \(1.89568\) \\
\end{longtable}\endgroup

\textbf{证明。} 取直径 \(O=(0,0),D=(d,0)\)。放入边长 \(1/2\)
的等边三角形的两条邻边，以其中最接近水平的一条三角形边为底，允许翻转两坐标。三顶点写为
\[
 A_1=(x,-y),\quad B=(x+\ell,b-y),\quad C=(X,Z)=(x+g,t-y),
\] \[
 0\le b\le1/4,\quad \ell=\sqrt{1/4-b^2},\quad
 g=(\ell-\sqrt3 b)/2,\quad t=(\sqrt3\ell+b)/2,\quad E=\ell t-bg=\sqrt3/8.
\] 所有横坐标在 \([0,d]\) 内。由 \(dt\le2A_0\) 及
\(t(.147)>.487348\)，知 \(b<.147\)。上边界用 \(O,C,D\)
插值，下边界的相反数用 \(O,A_1,B,D\) 插值，积分给出 \[
 L=bx+\ell y,\qquad
 \Delta=2A-d(t-b)-L\ge0,\qquad
 \ell Z=E-L+bX\ge E+d(t-b)-2A_0+bX>0.
\] 令 \(n=(b,-\ell),\,m=(-Z,X),\,p=(Z,d-X)\)，写 \[
 \eta=h_K(n)-L,\quad \beta=h_K(-n)-(E-L),\quad
 \mu=h_K(m),\quad \nu=h_K(p)-dZ.
\] 四个数均非负，并且 \[
 \eta+\beta\ge W/2-E,\qquad \eta+\mu+\nu\le\Delta.
\] 第一式为宽度。第二式的上半平面部分，取
\(J=K\cap\{Y\ge0\}\)，\(H=\triangle OCD\)。由混合面积单调性，\(2|J|\ge2V(H,J)=dZ+\mu+\nu\)。两斜法向在
\(J\) 上的最大值与 \(K\) 相同，因 \(0\le X'\le d\)。下半平面部分，在
\([x,x+\ell]\) 上将下边界相反数减去 \(A_1 B\)
的相应仿射函数，所得凹函数两端非负。若 \(n\)
方向最远点横坐标在该区间内，增加的二倍积分至少为
\(\eta\)。若它在区间外，连到区间另一端，所得三角形在区间内的增量可能不足
\(\eta\)，这时需连同外侧一段计算。

具体地，若该横坐标 \(z<x\)，从它连到 \(B\)，在 \(x\)
处下边界相反数至少升到 \(y+\eta/(x+\ell-z)\)。重新对 \(0,x,x+\ell\)
插值，二倍积分至少增加 \((x+\ell)\eta/(x+\ell-z)\ge\eta\)。右侧用
\(A_1\) 和 \(d\) 同理。此论证不要求 \(A_1,B\) 在直径同侧。

取 \[
 a=\frac{E-L+bd}{dZ},\qquad c=\frac{E-L}{dZ}.
\] 则 \(n+am+cp=0\)，且
\(0<c\le \ell/d\)。对这三个法向相加，平移项消掉。由
\(z-K/s\subseteq K\)，并用 \(D,O\) 分别估计 \(h_K(-m),h_K(-p)\)，得 \[
 s(E+\eta+a\mu+c\nu)\ge 2(E-L)+bd+\beta .
\] 代入 \(\Delta\) 后 \[
 (2-s)E+(2-s)\eta+(2-sa)\mu+(2-sc)\nu+\beta
 \le 4A-d\sqrt3\ell . \tag{8}
\] 令 \(S_*=2+(d\sqrt3\ell-4A_0)/(W/2)\)。有 \(S_*\le2-db/(W/2)\)。又 \[
 a=\ell/d+b(d-X)/(dZ)
 \le \ell/d+\frac{b\ell}{E+t-b-2A_0+bg}.
\] 逐段用 \(\ell,g,t-b\) 单调递减即可核对下表。第一段可删去分母中的
\(bg\)。

\begingroup\small\begin{longtable}[]{@{}lrr@{}}
\toprule\noalign{}
\(b\) 区间 & \(a\) 上界 & \(S_*\) 上界 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\([0,.10]\) & \(.99\) & \(2\) \\
\([.10,.12]\) & \(1.09\) & \(1.545\) \\
\([.12,.147]\) & \(1.36\) & \(1.454\) \\
\end{longtable}\endgroup

所以 \(S_*a\le2\)。若 \(s<S_*\)，(8) 左边至少
\((2-s)(E+\eta+\beta)\ge (2-s)W/2\)，矛盾。最后用 \(dt\le2A_0\) 及
\(\ell=\sqrt3t/2+\sqrt{1/4-t^2}/2\)。该式在 \(t\ge\sqrt3/4\)
上递减，代入端点 \(2A_0/d\) 即得 (7)。

\subsection{\texorpdfstring{2 选择外接三角形后，三角缺额之和恰为
\(2-s\)}{2 选择外接三角形后，三角缺额之和恰为 2-s}}

对任意紧外接三角形 \(T\)，令
\(m_i=\max_K\lambda_i\)，\(r_i=1-m_i=2f_i(1/2)\)。则 \[
 s\ \ge\ \sum_i m_i-1 =2-\sum_i r_i .
\] 当 \(s>1\) 时，某个三角形必取等。为见此，考察 \(-K\subset z'+SK\)
的全部支撑不等式，取平衡概率测度相加消去平移。以 \(K\)
内点为原点，则分母严格正，最小可行 \(S\) 是 \(\int h_K(-u)\,d\mu(u)\) 与
\(\int h_K(u)\,d\mu(u)\)
的最大比值。等价地，在临界平移处，紧约束法向的凸包必须含零，否则小幅移动再缩小即矛盾。可取至多三条平衡法向，两条反向者仅给出
\(1\)，故须有三条正张成平面。用它们紧外接
\(T\)，在重心坐标下临界反射恰为 \[
 R(X)=(m-X)/s,\qquad m=(m_1,m_2,m_3)^t,\qquad R(K)\subset K. \tag{9}
\] 其中 \(X\) 为坐标列向量。由于分量和为一，有
\(\sum m_i=s+1\)。对任意其他 \(T\)，同一反射的分子中只须把 \(m_i\)
换成某个不小于 \(m_i\)
的数，故有前述一般上界。以下称取等者为极大反射三角形。它优化的是不对称度，不要求其面积最小。

在 \(T\) 内取 \(X_i\in K\) 使 \((X_i)_i=m_i\)，置
\(Y_i=R(X_i)\)。后者在对边。于是 \[
 a_i\le (Y_k)_j\le m_j/s,\qquad b_i\le (Y_j)_k\le m_k/s .
\] 记 \(q_i=(X_i)_j-(X_i)_k\)，它是 \(f_i\)
在中点的上梯度。导数在前半落于 \([q_i,a_i]\)，后半落于
\([-b_i,q_i]\)。分别用弦控制平方函数，再用两半导数积分为
\(\pm r_i/2\)，得 \[
 r_i^2\le\int_0^1 f_i'^2\le
 \frac{(a_i+b_i)r_i+(b_i-a_i)q_i}{2}
 \le r_i\max(a_i,b_i)\le r_i/s .
\] 左端为两次 Cauchy 不等式。合并即得 \[
 \boxed{\frac{2(s-1)}s\ \le\ \frac{|K|}{|T|}
 \ \le\ 1-\sum_i r_i^2\ \le\ 1-\frac{(2-s)^2}{3}.} \tag{10}
\]

当 \(s>3/2\) 时还有一个几何加强。此时三个 \(m_i\ge s-1>1/2\)。记
\(X=[X_1\ X_2\ X_3]\)，\(r_*=\min r_i\)，则 \[
 \boxed{\frac{|K|}{|T|}\ge\frac{2\det X}{s}
 \ge \frac{2}{s}\left[s-1+r_*(2-s-r_*)\right].} \tag{11}
\] 为证第二步，行列式逐列仿射，故只须令每个 \(X_i\) 的非对角质量 \(r_i\)
全放在一个位置。若构成三循环，行列式是
\(\prod m_i+\prod r_i\)。若有二循环 \(i,j\)，行列式是
\(m_k(m_im_j-r_ir_j)=s-1+r_k(2-s-r_k)\)，最小值在 \(r_k\)
最小时达到。前一种结果不小于后一种。故 \(\det X>0\)。

第一步用六个点 \(X_i,Y_i\)。它们沿边界依次为
\(X_1,Y_3,X_2,Y_1,X_3,Y_2\)，允许相邻重合。事实上 \(X_i\) 在第 \(i\)
个半角区，且 \(Y_k\) 在 \(ij\) 边，若两点同边，则由 \(\lambda_i\le m_i\)
保证次序。也可直接按外法向 \(-n_i,n_k,-n_j\) 的循环序看出。施加坐标变换
\(X^{-1}\) 后，\(X_i\) 变成 \(e_i\)，\(Y_i\) 变成
\((X^{-1}m-e_i)/s\)。六边形的有向面积除以坐标三角形面积，按行列式展开恰为
\(2/s\)，其中 \(X^{-1}m\) 项相消。变换回来即证。等号要求 \(K\)
就是这六点的凸包，并且行列式达到上述下限。

还可读出 \(K\) 与 \(T\) 各方向支撑的相对关系。若 \(u\) 在 \(V_i\) 取到
\(T\) 的最大支撑值，则 \[
 h_T(u)-h_K(u)\le r_i\,\operatorname{width}_T(u).
\] 对 \(X_i\) 取投影即可。这种估计控制的是随 \(K\)
自行转动与变形的三角形。要用于固定模板，仍须比较三角形间的形状。

\section{第 3
篇 在十七边形上检验自由法向}

本篇的外包对象固定为第 27 稿的 \(D_6\)，采用原来的面号。记 \(C_m\)
为包含整个 \(D_6\) 的至多 \(m\)
边凸多边形的最小面积。这里允许所有边的方向自由选择。\(C_m\) 是至多 \(m\)
边万能容器最小面积的上界，推广到不用包含 \(D_6\)
的容器后没有同样的下界。特别要把这里的``外包''与后文``在一个固定外框内切''分开。

\subsection{1 任意多边形的最优法向如何离散化}

先要求一组三个正张成的法向在外包体上紧支撑给定凸多边形
\(P\)。以此三方向定 \(T\)，应用
(3)。要使面积尽量小，等价于将每个角的单调阶梯函数 \(f_i'\)
分成若干区间，用各段平均值逼近，令平方误差和尽量小。若三角形外再允许
\(m-3\) 条线，三个区间合计可分成 \(m\) 段。

\textbf{离散化引理。} 存在最优方案，全部新增法向均为 \(P\)
的边法向。事实上先固定任一分割的近似常数，对每个阶梯值改选最接近它的常数，遇到相等按固定次序。由于阶梯值单调，同一常数接到的区间连续，可以舍去空段。最后重新计算各段均值。两次操作都不增加误差，所得分点只在原有跳跃处。

设一个角的参数表为 \(x_0<\cdots<x_N\)，对应值为
\(h_a=f_i(x_a)\)。从起点到第 \(b\) 个节点分 \(k\) 段的最大保留能量满足
\[
 B(b,k)=\max_{k-1\le a<b}\left(B(a,k-1)+\frac{(h_b-h_a)^2}{x_b-x_a}\right),\quad B(0,0)=0 .
\] 不可行项略去。三个角按分段数相加，最后用 (1)
换回面积。此法也能处理曲线边界的逐次精化，并由 (3) 保留误差。

\subsection{2 为什么这里连固定三法向也可取消}

最小外包多边形存在。取 \(P\)
内一个固定圆盘，则面积上界给出最远点距离上界，取收敛子列即可。每条非冗余边都支撑
\(P\)。如果只在一个顶点 \(v\) 支撑，\(v\) 必为外包边的中点。否则绕 \(v\)
轻微转动，面积变化的一阶项为两支长度平方差的一半乘转角，取适当符号即可减小面积。因接触是唯一顶点，足够小的双向转动都保持包含。

对 \(P=D_6\) 的有向边 \(AB\)，取 \(c=(1-\theta)A+\theta B\) 及外法向
\(u\)，\(|u|=|AB|\)。沿射线 \[
 p(t)=c+t\,u/|u|^2,\qquad t\ge0
\] 取其离开最优外包体的点。以 \(AB\) 为底即可知额外面积至少
\(t/2\)。若经过此点的一条外包边并不沿 \(AB\)，分两种情形。

\begin{itemize}
\tightlist
\item
  若该边与 \(P\) 的另一条边共线，则相应支撑线与射线相交，\(t\)
  有显式下界。
\item
  若只接触 \(P\) 的一个顶点 \(v\)，由中点条件 \(2v-p(t)\)
  也属于外包体。置 \[
   F(y)=2\bigl(|\operatorname{conv}(P\cup\{y\})|-|P|\bigr)
   =\sum_{[q,r]\text{ 为逆时针边}}[\det(y-q,r-q)]_+ .
  \] 额外面积至少 \(\tfrac12\max\{t,F(2v-p(t))\}\)。对有限个顶点逐个在
  \(t\ge0\) 取最小。只需检查仿射项变号的位置和各段内与 \(t\)
  的交点，最后半无穷区间亦同。
\end{itemize}

以下是两类偏离分别必须付出的额外面积的严格下界，均用有理数计算。

\begingroup\small\begin{longtable}[]{@{}lrrr@{}}
\toprule\noalign{}
面 & \(\theta\) & 与别的边共线 & 只接触一个顶点 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(0\) & \(.50\) & \(.30615\) & \(.06731\) \\
\(3\) & \(.85\) & \(.00286\) & \(.00824\) \\
\(8\) & \(.50\) & \(.01593\) & \(.00995\) \\
\end{longtable}\endgroup

直接保留面 \(0,3,6,8\) 所得四边形只多用 \(0.00257955\)
以下的面积。因此对每个 \(m\ge4\)，每个最优外包方案均有面
\(0,3,8\)。上一节的离散化遂给出自由法向的最优值。

\subsection{3 自由外包的代价表}

为处理 \(m=3\)，先说明必有一个最优外接三角形至少两边与 \(P\)
的边共线。若不足两边，取另两条只触及顶点的支撑线，它们的接触点均是相应边的中点。固定余下一边所在的底线。平行于底线平移顶端，两底端反向平移同样距离，保持两个中点不动，底长和高度均不变。在接触点法锥允许的闭区间内整个三角形仍包含
\(P\)。位移有界，因三角形必须在底线上覆盖一个给定接触点。到达端点时至少一个活动边与
\(P\) 的边共线。如果从零条共线边开始，按需再做一次。

枚举两条共线边，以其交点为原点，沿两射线取基。若第三边方程为
\(l x+r y=1\)，则 \(l,r>0\) 且每个顶点满足 \(lx+ry\le1\)，面积与
\(1/(lr)\) 成正比。最大化 \(lr\) 只需检查两行交点及在单行取等时的
\(lx=ry=1/2\)。这补齐了三边一行。

下表保留到小数点后 15 位，向下截断。加 \(10^{-15}\)
即为严格上界。最优法向给出一组，允许并列解。

\begingroup\small\begin{longtable}[]{@{}rrl@{}}
\toprule\noalign{}
\(m\) & \(C_m\) & 一组解的面号 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
3 & .283452969436120 & 0, 3 共线，第三边以面 7 和 8 的交点为中点 \\
4 & .246253376610075 & 0, 3, 6, 8 \\
5 & .244465888644677 & 0, 1, 3, 6, 8 \\
6 & .243797777339329 & 0, 1, 3, 12, 6, 8 \\
7 & .243755359229348 & 0, 1, 3, 4, 5, 6, 8 \\
8 & .243720524732006 & 0, 1, 2, 3, 4, 5, 6, 8 \\
9 & .243697588773540 & 原 0 至 8 \\
10 & .243682906137879 & 九面去掉 5，加 13, 14 \\
11 & .243679098801976 & 上行加 12 \\
12 & .243675433899718 & 上行加 11 \\
13 & .243674661032643 & 上行加 16 \\
14 & .243674339437079 & 上行加 5 \\
15 & .243674040965077 & 上行加 9 \\
16 & .243673891038971 & 上行加 15 \\
17 & .243673832470990 & 上行加 10 \\
\end{longtable}\endgroup

有两处值得留心。第六面选 \(12\)，第七面方案反而舍去
\(12\)。九变十时也须拿掉一条旧边才能获得表中收益。逐条挑面积收益最大的刀，不能保证每一步都达到同样面数的最优结果。若只需面积损失低于
\(10^{-6}\)，外包 \(D_6\) 至少需要 13 面，低于 \(10^{-7}\) 则至少要 16
面。这里的最小面数结论同样允许任意法向。

复算用 \texttt{main28/Energy.py} 与
\texttt{main28/Force.py}，二者调用同一份第 27 稿原始数据。 \#\#
4 把面积差换成弧长与压力

设 \(P\) 含有一个三角形，底为其一条支撑边 \(AB\)，边长 \(L\)，高
\(H\)，垂足在 \(AB\) 上。记 \(n\) 为该边外单位法向，\(e\) 为边上从 \(A\)
到 \(B\) 的单位向量。取任意有内点的凸体 \(K\)，不要求嵌套。令 \[
 \delta=|P\setminus K|,\quad \varepsilon=[h_K(n)-h_P(n)]_+,\quad
 C_z=\{u\in S^1:|e\cdot u|\le z(n\cdot u)\},\quad z>0 .
\] 则 \[
 \boxed{\int_{C_z}(n\cdot u)\,dS_K(u)
 \ge L-\frac{2\varepsilon}{z}
 -\sqrt{2\delta\left(\frac2z+\frac LH\right)}.} \tag{12}
\] 如果只知道外凸包的面积超额
\(\delta_+=|\operatorname{conv}(P\cup K)|-|P|\)，也可取
\(\varepsilon\le 2\delta_+/L\)。

\textbf{证明。} 取 \(A=(0,0),B=(L,0)\)，第三点为
\((a,-H)\)，内侧向下。考察 \(n-ze,n+ze\)
两个支撑面的最左与最右接触横坐标
\(x_-,x_+\)，分别选左面最左与右面最右。其差 \(x_+-x_-\) 正是法向在
\(C_z\)
上的边界弧的水平投影长，即左端积分。此式对折线逐段成立，对一般凸边界可按弧长积分切向量，端法向的整条支撑面均计入。

若 \(x_->\varepsilon/z\)，左支撑线迫使 \(P\) 丢掉一个沿底长
\(\ell=x_- -\varepsilon/z\) 的左角。若
\(x_+<L-\varepsilon/z\)，右侧同理，底长
\(r=L-x_+-\varepsilon/z\)。负值置零。两长度按需缩小，令它们之和等于
\([L-(x_+-x_-)-2\varepsilon/z]_+\)。这个和不超过
\(L\)，相应小三角形互不重叠。精确相交于两条腰所得的面积给出 \[
 2\delta\ge \frac{\ell^2}{1/z+a/H}+\frac{r^2}{1/z+(L-a)/H}
 \ge\frac{(\ell+r)^2}{2/z+L/H}.
\] 这就证明了 (12)。若 \(\varepsilon>0\)，把最远点连到 \(AB\) 得到对
\(\delta_+\) 的估计。

\textbf{有条件的三方向定量结论。} 取 \(P\) 为第 27 稿面 \(0\) 至 \(8\)
构成的九边形。若万能凸容器 \(K\) 经刚体运动后包含于
\(P\)，用后文的固定外框下界得 \(\delta<0.00013741\)，且
\(\varepsilon=0\)。三个长边的中点沿内法向走 \(0.20\) 仍在 \(P\) 内。代入
(12)，得到下表的严格下界，取投影弧长或实际弧长都成立。

\begingroup\small\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2000}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2667}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2667}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2667}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
中心法向
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(z=.01\)，半角小于 \(0.573^\circ\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(z=.05\)，半角小于 \(2.863^\circ\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(z=.10\)，半角小于 \(5.711^\circ\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
0 & \(.309\) & \(.437\) & \(.466\) \\
3 & \(.248\) & \(.375\) & \(.405\) \\
8 & \(.362\) & \(.490\) & \(.519\) \\
\end{longtable}\endgroup

特别地，若 \(K\)
是面积局部最优体，这也是任一成功摆法选择所得总压力在三个方向区间内各自的下界。三个区间各有压力，并不自动推出有一条路径同时对它们施力。后者需要单条平衡记录的结构，下面另作研究。

\section{第 4
篇 固定模板的无条件角度控制}

在前面用极大反射三角形确定三组法向时，三角形可以随容器改变。这里改用第
27 稿写死的三个外法向，原面号为
\(0,3,8\)。允许一次共同的刚体运动，含翻面。记 \(I_i(z)\)
为以该方向为中心、半角 \(\arctan z\) 的闭区间，\(M_i(z)=S_K(I_i(z))\)
为落在这个区间内的边界弧长。\(z\le4/5\)
时三个区间两两不交，最小中心夹角大于 \(80^\circ\)。

\subsection{1 一根已知弦怎样迫使未知边界出现}

在 \(K\) 内找两个点 \(A,B\)，取坐标
\(A=(0,0),B=(L,0)\)。设在弦下面已经知道有面积不少于 \(A_-\)
的部分，于是弦上方的面积至多
\(\delta=A_0-A_-\)。具体做法是用已经放进容器的若干点，求其凸包被弦分到下侧的面积，哪怕
\(AB\) 并非这个凸包的边。这一点允许跨过中间的折点取较长的弦。

用两条法向 \((-l,1),(r,1)\) 框住弦的上法向，其中 \(l,r>0\)。记 \(M\)
为从左法向到右法向经上法向的短弧对应的 \(K\)
边界长度。则有两条可同时使用的下界， \[
 M\ge L-\frac{2\delta}{L}\left(\frac1l+\frac1r\right), \tag{13}
\] \[
 \boxed{M^2\ge\frac{4lrL^2}{(l+r)^2}-\frac{8\delta}{l+r}.} \tag{14}
\] 对称时，第二条变成 \(M^2\ge L^2-4\delta/l\)。

\textbf{证明。} 在左、右支撑面分别选最左与最右横坐标，依次记为
\(x_-,x_+\)。由支撑不等式相加，\(x_-\le x_+\)，且 \(M\ge x_+-x_-\)。已知
\(A,B\) 在内，左、右接触点的纵坐标分别不小于
\(lx_-,r(L-x_+)\)。任一点的纵坐标至多 \(2\delta/L\)，直接得到 (13)。

将 \(x_-,x_+\) 分别截在 \([0,L]\) 内，所得为 \(a,L-b\)，置
\(t=a+b\le L\)。在两处，上边界仍分别不低于
\(la,rb\)。越出区间时，从相应支撑点连到对面的弦端点即可。对上边界使用经过这两个点及
\(A,B\) 的折线插值下界，重合时取较高值，得到 \[
 2\delta\ge la(L-b)+rb(L-a)
 =laL+rbL-(l+r)ab .
\] 将 \(b=t-a\) 代入并对 \(a\) 配方，即得 \[
 2\delta\ge\frac{l+r}{4}(2Lt-t^2)
       -\frac{L^2(l-r)^2}{4(l+r)} .
\] 由 \(M\ge L-t\) 得 (14)。这里没有要求 \(A,B\)
是容器真边界点，也没有要求弦的两侧分别使用同一套支撑点。

\subsection{2 统一的有限检验}

仅假设 \(K\) 面积不超过 \(A_0\) 且能容纳单位线段和边长 \(1/2\)
的等边两段折线。取一条直径作为水平轴。等边三角形的水平投影在直径的投影内，长度至多
\(1/2\)，因而能选一段长一的水平子段覆盖该投影。平移后此段为
\([-1/2,1/2]\times\{0\}\)。等边三角形以最接近水平的边为底，必要时翻转坐标，设底与水平夹角为
\(\theta\ge0\)，第三点朝上。由前面的 \(b<.147\) 知
\(u=\tan(\theta/2)\in[0,1/4]\)。所有纵坐标绝对值至多
\(2A_0\)，故三角形重心 \((x,y)\) 属于 \([-1/2,1/2]^2\)。

在 \((x,y,u)\)
的一个参数盒中，构造对盒内每个可能容器都成立的五点内接多边形
\(J\)。端点固定，另三个点取中心姿态的等边三角形向内缩后近似。下面给出实际取整与余量，便于复核。

\begin{itemize}
\tightlist
\item
  网格分母 \(G=2^{20}\)。在格点单位中，设盒中心为
  \((x_0,y_0,u_0)\)，半径为
  \(r_x,r_y,r_u\)，\(r^2\ge r_x^2+r_y^2\)，取整数 \(m=G-7r-5r_u-35\)。若
  \(m\le0\) 就细分。
\item
  用 \(h=151348\)，满足 \(48h^2<G^2<48(h+1)^2\)。把
  \((-G/4,-h),(G/4,-h),(0,2h)\) 乘 \(m/G\)，按半角正切 \(u_0/G\)
  旋转。旋转矩阵分母 \(G^2+u_0^2\)，余弦与正弦的分子分别为
  \(G^2-u_0^2,2Gu_0\)。各坐标向零取整，再平移到 \((x_0,y_0)\)。
\item
  真三角形内切半径大于 \(1/7\)，缩小产生的每边余量以格点单位计大于
  \((G-m)/7\)。移心误差至多 \(r\)，角度误差不超过
  \(2r_u/G\)，乘上外接半径 \(G/\sqrt{12}\) 后小于 \(0.578r_u\)（当
  \(r_u=0\)
  时为零）。等边高度近似和最后取整合计不到四个格点。故这三点全部在盒内任一真三角形中。
\end{itemize}

取五点凸包。若横向越过所选子段，或纵向跨度超过 \(2A_0\)，或其面积已超过
\(A_0\)，该盒不可能发生。其余情形枚举 \(J\) 的有向顶点弦 \(AB\)，取沿
\(B\) 到 \(A\) 的内侧顶点链与弦围成的面积作 \(A_-\)。取整时把
\(2A_0G^2\) 向上取整才减去 \(2A_-G^2\)，不低估剩余面积。

对一个候选朝向，记模板中心法向 \(N\) 与弦外法向
\(\nu=(B_y-A_y,A_x-B_x)\) 的内积为 \(a\)、行列式为 \(b\)，只保留 \(a>0\)
且 \(|b|<za\) 的情形。置 \(q=b/a\)。两端斜率的无序对是 \[
 \{l,r\}=\left\{\frac{z-q}{1+zq},\frac{z+q}{1-zq}\right\}.
\] (14) 右端等价于 \[
 \frac{1-z^2 q^2}{z^2(1+q^2)^2}
 \left((z^2-q^2)L^2-4z\delta(1+q^2)\right). \tag{15}
\] (13) 中的
\(1/l+1/r=2z(1+q^2)/(z^2-q^2)\)。消去分母后均可做整数比较。(13)
两边平方前要先核对下界为正。模板实际采用的朝向对原法向 \((N_x,N_y)\)
统一作 \[
 (N_x,N_y)\mapsto (24\sigma N_x-k N_y,\ k\sigma N_x+24 N_y),
 \quad \sigma\in\{-1,1\},\quad |k|\le12 ,
\]
正的公共倍数不影响方向。浮点角度只用于寻找候选弦。最终每个接受的正下界都必须通过整数不等式，同一叶的三组方向共用一对
\((\sigma,k)\)。所有面积和点积在用普通数值类型的步骤都来自不超过
\(2^{53}\) 的整数运算，含高次幂的比较与三角形旋转的分子改用大整数。

\subsection{3 弧长占周长多少}

这里给出一个独立的面积、直径、周长不等式。设直径长 \(d\)，两侧最大高度为
\(H_+,H_-\)，\(H=\max(H_+,H_-)\)。则 \[
 \boxed{P(K)\le 2d+\frac{2|K|}{d}
  \left(1+\frac{H}{d+\sqrt{d^2+H^2}}\right).} \tag{16}
\]
证明只用直径方向两支撑线都经过直径端点。先在上半平面考虑多边形，\(h=H_+>0\)。高度
\(y\) 处的水平截段是 \([x(y),d-w(y)]\)，其中 \(x,w\)
从零出发且凸、非减，\(x(h)+w(h)\le d\)。以上侧面积 \(B\)、上侧边界弧长
\(p\) 和 \(\psi(v)=\sqrt{1+v^2}-v\) 记， \[
 B=dh-\int_0^h(x+w)\,dy,\qquad
 p-d=\int_0^h\{\psi(x')+\psi(w')\}\,dy.
\] 第二式已经包括顶边。因为两导数非负不减，\((x',w')\)
可分解成零函数与下列函数对的凸组合。选一侧，使其最后长度 \(b\)
的区间上恒为 \(d/b\)，其余一切为零。事实上，每次斜率增加
\(\Delta\)，就在相应剩余长度 \(b\) 上赋权 \(b\Delta/d\)，总和为
\((x(h)+w(h))/d\)。

\(p-d\) 对函数对是凸的，\(B\)
是仿射的，故只需检验这些基本函数。全零时比值 \((p-d)/B=2/d\)。非零时 \[
 \frac{p-d}{B}=\frac2d
 \left(1+\frac{\sqrt{b^2+d^2}-d}{2h-b}\right)
 \le \frac2d\left(1+\frac{h}{d+\sqrt{d^2+h^2}}\right).
\] 若 \(h=0\)，该侧贡献恰为
\(d\)。对两侧相加，任意凸体再用包含直径端点的内接多边形逼近即得 (16)。

应用 \(H\le2A_0/d\)，\(d\ge1\)，括号内小于
\(1.231\)。于是竞争面积中的万能容器满足 \[
 P(K)< 2d+0.600/d < 2.763 ,
\] 其中最后一步用了 \(d<1.111\)。所以总长度超过 \(1.50\)
已经意味着超过全部周长的
\(54.28\%\)。若对直径有独立的改进，可以直接代入前一式。 \#\#
4 四个角度使用同一套摆法

\textbf{定理。} 对每个符合本篇条件的
\(K\)，有一个共同刚体运动，使下表中的不等式全部成立。每个数字都是严格下界。第三列为
\(M_0(z)+M_3(z)+M_8(z)\)。

\begingroup\small\begin{longtable}[]{@{}rrrrrr@{}}
\toprule\noalign{}
\(z\) & 半角约值 & 总长度 & \(M_0\) & \(M_3\) & \(M_8\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(3/10\) & \(16.70^\circ\) & \(.68\) & & & \\
\(2/5\) & \(21.80^\circ\) & \(1.25\) & & & \\
\(1/2\) & \(26.57^\circ\) & \(1.50\) & \(.150\) & \(.250\) & \(.300\) \\
\(4/5\) & \(38.66^\circ\) & \(1.68\) & \(.241\) & \(.315\) & \(.390\) \\
\end{longtable}\endgroup

复算共 \(854287\) 个节点，\(84107\) 个面积或投影排除叶，\(343037\)
个方向验证叶，共 \(3688820\) 次正长度的整数比较。式 (13)、(14)
逐次取较大者，程序对每个正值检验严格大于某整数千分数，三方向相加后再检查总长度。程序中单项门槛用严格大于给定整数表示，例如超过
\(149\) 的整数至少是
\(150\)。总门槛则采用不小于。四行合用同一套旋转与翻面。只在宽角度上估到常数并不能说明所有法向都贴着这三条射线，也没有推出顶点位置。

对局部最优体，由第 27
稿的任意成功摆法定理，上表同时是每一套选择对应的法向总压力下界。这里的共同朝向指把整个容器和模板对齐的一次刚体运动。三组单项有质量，与一份基本平衡记录同时在三个组上有质量，仍需分开看。

\section{第 5
篇 不对称度的整数复验}

\subsection{1 两个阈值}

设 \(K\) 为面积不超过 \(0.243674\)
的万能凸容器。以下不要求局部最优。利用本稿的自适应折线检验，得到 \[
 \boxed{s(K)>1.535.} \tag{17}
\] 此外，不用四段见证，只用固定最小宽度折线和至多三段的辅助见证，已有
\(s(K)>1.5\) 的较快检验。主结果 (17)
的实际程序允许一类四段折线，因而不能把它直接写成仅三段的断言。

由 (9) 至 (11)，存在极大反射三角形 \(T\)，而且对每一个这样的 \(T\)，有
\[
 \sum_i r_i<.465,\quad m_i>.535\quad(i=1,2,3),\quad
 \frac{|K|}{|T|}>.69706,\quad |T|<.34957.
\] 所以三个顶角的三个接触点是不同的，且有明确余量。下文的三扇区论证还把
\(.535\) 变成同一摆法对三组法向同时施压的加权比例下界。

\subsection{2 把反射包含作成有限点约束}

若 \(s(K)\le S\)，由同心缩小可假定
\(z-K/S\subset K\)。具体说，原映射有不动点 \(c\in K\)，改用
\(X\mapsto c-(X-c)/S\) 即可。这样平面上每取到一个见证点
\(p\)，都立刻得到第二点
\(z-p/S\)，代价只有整棵树共用的一对未知坐标。覆盖约束仍允许每条折线各自平移、旋转和翻面。

取一条已放进来的单位线段，端点 \((\pm1/2,0)\)。由
\(d<1.111\)，全体点横坐标绝对值小于 \(.611\)，任意两点纵坐标之差不超过
\(.487348\)。故
\(|z_y|\le.49\)，\(|z_x|\le .611-1/(2S)<.33\)。本节验证器允许
\(1.4\le S\le1.75\)。

等边三角形 \(T_0\) 以重心 \((x_0,y_0)\) 为转心，未旋转的相对坐标为 \[
 (-1/4,-h),\ (1/4,-h),\ (0,2h),\qquad h=\sqrt3/12.
\] 按最接近水平的边与上下、左右反射，转角范围为 \([0,.300]\) 弧度。确实
\(\tfrac12\sin(\pi/3+.300)>.487348\)，且在 \([0,\pi/6]\)
上跨度单调。左右伸展各超过 \(.196\)，顶部相对高度超过 \(.275\)，底部低于
\(-.144\)。故可取 \(|x_0|\le.42,\ -.35\le y_0\le.22\)。

设其他见证的中心为 \((x,y_0+\eta)\)。坐标分母均为
\(2^{44}\)。初始折线除线段与 \(T_0\) 外只固定一条 \(Z\)，三分子为
\((7696581393662,6734508719455,1606570393813)\)。添加的形状为 \[
\begin{aligned}
 U&=(-a,c),\ (-b,-c),\ (b,-c),\ (a,c),\\
 Z&=(-a,0),\ (-b,-c),\ (b,c),\ (a,0),\\
 U_4&=(-a,c),\ (-b,-c),\ (0,-c-d'),\ (b,-c),\ (a,c).
\end{aligned}
\] 均依序连线。验证器实际储存 \(U_4\)
时，把居中下凸点放在列表末尾，核对长度用
\(2\sqrt{(a-b)^2+4c^2}+2\sqrt{b^2+(d')^2}\)。其余两类直接逐段上取整。任何添加都需重新核对长度至多一。

\begin{itemize}
\tightlist
\item
  对 \(U\) 及 \(U_4\)，程序检查前四个基本顶点包住以原点为心、半径
  \(.11\) 的圆盘。于是 \(|x|\le.52\)，\(\eta\in[-.12,.25]\)，取整周
  \([-3.15,3.15]\) 就包括翻面。
\item
  对 \(Z\)，有 \(2a\ge.76\)。长对角线的水平投影至少
  \(\sqrt{.76^2-.487348^2}>.58\)，故
  \(|x|\le.33\)，\(\eta\in[-.23,.36]\)。两种手性都枚举，中心对称允许只取半周，竖向跨度进一步把角度限制在
  \([-.71,.71]\)。初始 \(Z\) 满足 \(2a>.87\)，可用 \([-.61,.61]\)。
\end{itemize}

这些盒有比 \(2^{-44}\)
大得多的余量，故端点向最近网格点舍入后仍然覆盖所有可能。

\subsection{3 如何排除整个盒}

可参考全局面积下界一篇的有向圈检验。这里给出一份独立说明，以免验证 (17)
需要从旧证书推理。

\textbf{有向面积引理。} \(K\)
内任意至多五个点，任意次序形成的有向圈，其有向面积不超过
\(|K|\)。若点较多，只要存在一个方向使各边投影符号沿圈至多变化两次，仍有此结论。后一种情形拆成两条单调链积分即可，投影相同的竖边不贡献积分。

前一种情形将点逐个换成本次所有点的凸包顶点，不减有向面积，这利用了逐点仿射性。有重复点时可拆成两个圈，至多一个有三个或更多点。对互异顶点，若存在右转或平转，删去此点不减有向面积。否则设余下
\(m\) 点按凸包次序编号，圈的每一步沿逆时针向前跳 \(d_i\)
个位置。每两相邻步之和至多 \(m-1\)，而 \(\sum d_i\) 为 \(m\)
的倍数。除了按边界一次走完，唯一余下情形为 \(m=5\)
且每步跳二。五角星的有向面积为两倍凸包面积减五个耳三角形的面积和。只需证明耳面积之和不小于凸包面积。

将凸包逆时针顶点标为 \(0,1,2,3,4\)，仿射变换使
\(2=(0,0),3=(1,0),0=(0,1)\)，写 \(1=(p,a),4=(q,b)\)。中间三角形 \(023\)
与两耳 \(012,034\) 分割凸包。两耳 \(123,234\) 的二倍面积为 \(a,b\)，若
\(a+b\ge1\) 已足够。否则由凸性 \(p\le0,\ q\ge1-b\)，余下一耳 \(401\)
的二倍面积为 \(q(1-a)-p(1-b)\ge(1-a)(1-b)\ge1-a-b\)。引理得证。

\textbf{验证器。} 每个候选参数盒的变量以中点、半径写成标准变量。对转角
\(\theta=\theta_0+t,\ |t|\le h\)，以 \(\sin t\) 和 \(1-\cos t\)
展开旋转。前者以最大绝对值归一到 \([-1,1]\)，后者归一到
\([0,1]\)，在同一条折线的所有点间共用。忽略两变量的非线性联系仅扩大参数域。每个点成为一组仿射系数，反射点由同组系数与
\(z\) 直接得到。

对通过引理的有向圈，鞋带和至多
\(2A_0\)。展开后保留常数及主变量的一次项。单个平方项及两个非负变量的乘积项取其系数与零的较小者，其余乘积项取负绝对值，给出一个仿射下界。验证器读取一组这样的下界和非负权，检验其和在盒上处处严格大于相应的面积上限之和。也允许只排除盒的一侧薄层，继续对子盒分支。线性部分在其余坐标上逐项取最坏端点。遇到角度收缩，在单调范围内使用正弦值的区间，端点比较使用大整数。二分的两个子盒共用端面，添加
\(Z\) 形见证时两个手性分支都须通过。

网格为 \(Q=2^{48}\)，代码带溢出检查。乘法拆成两个 24
位部分，返回向下取整的固定点积。三角函数用 32 次 Taylor
展开，余项绝对值至多 \((16/5)^{33}/33!<1/Q\)。逐点核对仿射总误差至多
\(E=8192\) 个网格单位，坐标绝对值至多 \(8\)。反射继承的误差取
\(6000>E/1.4\)，再加上系数区间自己的宽度。每个行列式扣除 \(32E\)
个单位及每对系数一次叉积的舍入损失。面积阈值向上取整。所有拟议的浮点优化、见证选择和线性规划均在验证器以外，即使选得很差也不能令无效树通过。

\subsection{4 实际运行}

采用 \(S=307/200\)，两种手性分别完成。第一分支有 \(23\,342\,721\)
个节点，第二分支有 \(1\,081\,942\) 个节点，合计 \(24\,424\,663\)
个节点。终止叶分别为 \(7\,547\,431\) 个与 \(359\,103\)
个。第一个分支中提出了 \(4354\)
次下凸四段见证。复算脚本将生成器的二进制输出直接交给独立验证器，避免保存巨大的树文件。两者退出码及两个手性的整棵树都通过，才会报告通过。

随附代码中命令行参数 \(1535\) 表示 \(1.535\)，运行较慢。若要复查只用
\(U,Z\) 两族的门槛，可在另一对子程序中传
\(1500\)，不应从较大门槛自行推断见证复杂度。各次运行依赖的是验证器对所生成证书的接受，不要求浮点搜索器跨机器产生逐字节相同的树。

\section{第 6
篇 不对称度怎样压缩上下界的间隙}

这一篇使用
(1)、(3)、(9)、(17)，无需知道最佳外接三角形的具体形状。关键是给支撑斜率分配不等距的近似值。最优体远离中心对称，恰好意味着三个角的斜率都倾向于集中在各自的中位数附近。下面将这种集中转成外包面积的严格上界。

\subsection{1 有限问题的定义和结果}

沿用第 26 稿的 \(b_m,u_m\)。\(b_m\) 检验任意至多 \(m\)
条紧支撑线的半平面交是否万能，对全部通过者取面积下确界。\(u_m\) 是至多
\(m\) 边的万能多边形面积下确界。另设 \[
 \widehat b_m=\inf\{|K|: K\text{ 通过上述检验且 }s(K)\ge307/200\}.
\]
它多用了一条已经证明的全局必要条件。全局最优体的存在也可直接由紧性看出。沿面积不超过
\(A_0\) 的万能极小化序列，单位线段及宽度下界使直径有界，平移后取
Hausdorff 子列。对每条路径分别取摆法子列，极限仍万能。

令 \[
 a=\frac{121}{1200},\quad c=\frac34,\quad R^2=a+c^2,\quad
 \delta=\begin{cases}.118&m\ge18\\0&9\le m<18,\end{cases}\quad
 h=\frac{6\cdot .8583}{m-3+6\delta},\quad \rho_0=.697 .
\] 定义 \[
 \begin{aligned}
 \kappa&=ch^2/16,\\
 D_m&=\frac{h^2}{12}-\frac{h^4}{240}+\frac{h^6}{10080}
       +\left(\frac{3R^2}{\rho_0}-1\right)\frac{h^4}{320}\\
 &\quad+\frac{3\kappa^2-2\kappa\cdot1.785\,(h^2/24-h^4/1920)}{\rho_0}.
 \end{aligned}
\] \textbf{定理。} 对每个 \(m\ge9\)， \[
 \boxed{b_m\le\widehat b_m\le\alpha\le u_m\le(1+D_m)\widehat b_m.} \tag{18}
\] 尤其有 \(u_m/(1+D_m)\le\alpha\)。对于原定义的 \(b_m\)，下面还会证明
\[
 \boxed{\limsup_{m\to\infty}m^2(u_m/b_m-1)
 \le3\cdot .8583^2<2.211.} \tag{19}
\] (18) 的有限项用的是 \(\widehat b_m\)。不能仅因 \(K\) 通过了全部 \(m\)
方向检验，就自动对 \(K\) 本身套用任意蚯蚓的成功摆法结论。

\begingroup\small\begin{longtable}[]{@{}rrr@{}}
\toprule\noalign{}
\(m\) & 第 26 稿的相对误差上界 & \(D_m\) 的严格上界 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
12 & \(.033752\) & \(.027409\) \\
18 & & \(.008970\) \\
19 & & \(.007927\) \\
20 & \(.010079\) & \(.007056\) \\
24 & \(.006710\) & \(.004694\) \\
40 & \(.002223\) & \(.001555\) \\
100 & \(.000332\) & \(.000232\) \\
\end{longtable}\endgroup

这两列都可用于把 \(u_m\)
变成全局下界。若从下界端出发，则两列使用的有限问题不同。

\subsection{2 中位数恒等式}

取任意 \(s(K)\ge307/200\) 的凸体和它的一个极大反射三角形 \(T\)，沿用 (1)
的坐标。令 \(Y_i=f_i'\)，在 \((0,1)\) 的均匀分布下看成随机变量。取中位数
\(q_i\) 为中点处任一上梯度。由单调性和端点条件， \[
 \mathbb E Y_i=0,\qquad \mathbb E|Y_i-q_i|
   =\int_0^{1/2}(Y_i-q_i)-\int_{1/2}^1(Y_i-q_i)=r_i.
\] 故 \(\sum_i\mathbb E|Y_i-q_i|=2-s(K)\le .465\)，且
\(|q_i|\le r_i\)。由
(9)、(10)，\(|Y_i-q_i|\le1/s+r_i<9/8\)，\(\rho=|K|/|T|\ge\rho_0\)。设 \[
 g(x)=a+2c|x|-x^2 .
\] 由 (1) 得到选择 \(a,c\) 的核心原因， \[
 G:=\sum_i\mathbb E g(Y_i-q_i)
 =3a+2c(2-s)-\mathcal E(f)-\sum_i q_i^2
 \le 1-\mathcal E(f)=\rho. \tag{20}
\] 这把三个角共用的一次矩条件与面积中的二次矩恰好放在同一个不等式中。

\subsection{3 把三段斜率区间拼成一条网格}

取奇函数 \(F\)，在非负半轴上为 \[
 F(x)=\int_0^x\frac{dt}{\sqrt{a+2ct-t^2}},\quad
 F^{-1}(z)=\psi(z)=c(1-\cos z)+\sqrt a\sin z.
\] 逆函数也奇延拓，最后一个显式公式只用于 \(z\ge0\)。在 \([0,9/8]\)
上成立 \[
 F(x)\le F(1/2)+(x-1/2)F'(1/2),\qquad F(1/2)<.8583. \tag{21}
\] 事实上 \(F\) 先凹至 \(c\) 再凸，故只需在 \(9/8\)
处补检。\(\psi(.858)<.5<\psi(.8583)\)，\(\psi(1.65)>9/8\)，而
\(.858+(5/8)/.776>1.65\) 且
\(\sqrt{g(1/2)}<.776\)。这些小数比较均可用正弦和余弦的 16 次 Taylor
多项式及 \(1.65^{17}/17!\) 余量核对。

先设 \(\delta=0\)，对 \(m\ge18\) 的改动见第 5
节。将三个变量的整个斜率区间 \([-b_i,a_i]\) 分别平移 \(-q_i\)，再用
\(F\) 变换，所得三段首尾相接。六个半长在变换前总和为
\(\sum(a_i+b_i)\le3\)。由 (21) 变换后总长至多 \(6\cdot .8583\)。以间隔
\(h\)
在实轴上作均匀随机平移的网格，把每个变换后的斜率值配给最近的格点。三段内部的分界点合计几乎必然不超过
\(m-3\)
个。格点可以落在段外，用所在段自己的坐标反变换即可，无须在段端点截去。由
\(m\ge9\) 知正半轴上反变换只用到 \(z<1.65+h/2<2.08\)，此处 \(\psi\)
仍递增。

由于 \(Y_i\) 单调，每个格内的原参数是一段。按这些分段放置新支撑线，加上
\(T\) 的三个法向，总数至多
\(m\)。用每段真实均值代替所配格点反变换得到的斜率，只会减小平方误差。于是
(3) 只需估计随机舍入的均方误差。

\subsection{4 向中位数回调，使跨界误差非正}

采用下述小修正。记
\(D=c/16,\ \kappa=Dh^2\)。只为估计均方误差，把格点的反变换从 \(\psi(v)\)
改成 \[
 \widetilde\psi(v)=\psi(v)-\kappa\,\operatorname{sgn}(v).
\]
所有落在同一格的点使用同一估计。中位数两侧的修正会在零处相交，估计值不要求单调。分段是用\textbf{修正前}的最近格点确定，最后外包使用的是各段的真实均值，故此处没有凸性问题。

固定 \(x=|Y_i-q_i|\)，\(z=F(x)\ge0,\ k=h/2\)。格点偏差 \(e\) 在
\([-k,k]\) 均匀。先把正侧公式延续到负轴。由加法定理，估计误差为 \[
 \sqrt{g(x)}\sin e+(c-x)(1-\cos e)-\kappa.
\] 若 \(z+e=-w<0\)，改用真正的负侧公式，使其平方再增加 \[
 4\big(c(1-\cos w)-\kappa\big)(x+\sqrt a\sin w).
\] 在 \(0\le w\le b=k-z\) 上对此式积分，结果非正。事实上，\(1-\cos w\)
以 \(\sin w\) 为权的均值为
\((1-\cos b)/2\)，不加权的均值还更小，因为两个函数在此区间上同增。故与任何非负线性组合的权求均值，均至多
\(b^2/4\le h^2/16\)。这正是回调 \(\kappa\) 的理由。

记
\(C=\mathbb E\sin^2 e\)，\(A_1=\mathbb E(1-\cos e)\)，\(B_1=\mathbb E(1-\cos e)^2\)。交叉奇项积分为零，所得误差上界为
\[
 g(x)C+(c-x)^2B_1-2\kappa(c-x)A_1+\kappa^2. \tag{22}
\] 在 \(h\le .8583\) 时， \[
 C\le C_0=h^2/12-h^4/240+h^6/10080,\qquad
 A_1\ge A'_0=h^2/24-h^4/1920,\qquad B_1\le B'_0=h^4/320 .
\] 用 \(C=(1-\sin h/h)/2\)，\(A_1=1-\sin k/k\) 和 \(1-\cos e\le e^2/2\)
即得。注意最后代入 \(A_1\) 的下界时，须先把三段相加， \[
 \sum_i\mathbb E(c-|Y_i-q_i|)=3c-(2-s)\ge1.785.
\] 由 \(g(x)+(c-x)^2=R^2,\ C_0>B'_0\) 及 (20)，合计期望至多 \[
 C_0\rho+B'_0(3R^2-\rho)-2\kappa\cdot1.785\,A'_0+3\kappa^2
 \le \rho D_m .
\] 最后一步中，\(3R^2 B'_0-2\kappa\cdot1.785\,A'_0+3\kappa^2>0\)，可按
\(\rho\ge\rho_0\) 放缩。于是存在一套分割使外包面积不超过
\((1+D_m)|K|\)。通过 \(m\) 方向检验的体，这一外包多边形是万能的。

\subsection{5 十八个方向起再缩短网格}

以下
\(m\ge18,\ \delta=.118,\ p=1/2+\delta=.618,\ h<H=.328\)。把每一段的两端分别扩展到中位数两侧距离
\[
 T(x)=.8583+(x-1/2)F'(1/2)
\] 处，\(x\) 各为该侧未变换前的半长。由 (21) 总长度仍不超过
\(6\cdot.8583\)，各半长都超过 \(.213\)。

从扩展后三段的每一个端部各截去
\(\delta h\)，再将截短的三段首尾相接。现在总长至多
\((m-3)h\)。每个点先投影到自己截短的那一段，再在拼接坐标中取最近的随机格点。将格点还原成本段局部坐标，截到扩展后的整段内，再用
\(\widetilde\psi\)。分割仍只有至多 \(m-3\)
个内部断点。第一次投影不动的点在最后截断时不会增加误差。确实，从任一扩展端点到这类点在斜率坐标中的距离至少为
\(\sqrt a\,\delta h>\kappa\)，发生截断的格点与相应端点在中位数同侧，且该侧反变换在所用区间内递增。

对第一次投影移动了的点，设其到扩展端点距离为 \(th\)，其中
\(0\le t\le\delta\)。以向内为正，量化坐标偏差除以 \(h\) 后，随机变量
\(y\) 的分布是在 \([-t,p-t]\) 上密度一，另在 \(-t\) 处有质量 \(1-p\)。因
\(ph<.203\)，从端点向内全程不跨中位数。以 \(x\)
记原斜率到中位数的绝对差，置 \[
 U(y)=\frac{\sin(hy)}h,\quad W(y)=\frac{1-\cos(hy)}{h^2},\qquad
 P(y)=U(y)+\frac h{\sqrt{g(x)}}(D-(c-x)W(y)).
\] 除以 \(h^2g(x)\) 后，平方误差便是 \(P(y)^2\)。只要证明 \[
 \Delta(t)=\int_{-t}^{p-t}P(y)^2\,dy+(1-p)P(-t)^2
               -\int_{-1/2}^{1/2}P(y)^2\,dy\le0,
\] 就得到了 (22)。

\textbf{先把端部变为一维检验。} 固定 \(x,h\) 时 \(\Delta(t)\)
严格递减。由 \(Hc/\sqrt a<.775,\ DH/\sqrt a<.049\)，在 \([-\delta,p]\)
上 \(P'>0\)，且 \[
 P(p-t)\ge P(1/2)>.4,\qquad
 |P(-t)|<.124,\qquad |P'(-t)|<1.1.
\] 直接微分得 \(\Delta'\le .124^2-.4^2+2(1-p)\cdot.124\cdot1.1<0\)。若
\(x_*\) 是此侧原半长，则 \(th=T(x_*)-F(x)\ge T(x)-F(x)\)。由 \(T-F\) 在
\([0,c]\) 先减后增，在 \([c,9/8]\) 凹，能按下表给出 \(t\) 的下界
\(t_0\)。只需对下界非零的列检查两端，见附带的有理数计算。

\begingroup\small\begin{longtable}[]{@{}lrlr@{}}
\toprule\noalign{}
\(x\) 的区间 & \(t_0\) & \(x\) 的区间 & \(t_0\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\([0,.2]\) & \(.060\) & \([.55,.575]\) & \(.001\) \\
\([.2,.35]\) & \(0\) & \([.575,.6]\) & \(.002\) \\
\([.35,.45]\) & \(0\) & \([.6,.65]\) & \(.006\) \\
\([.45,.5]\) & \(0\) & \([.65,.75]\) & \(.012\) \\
\([.5,.55]\) & \(0\) & \([.75,1.125]\) & \(.030\) \\
\end{longtable}\endgroup

\textbf{十行有理数计算。} 对上表任一小区间 \([l,r]\)，取 \(z\) 为两端
\(\sqrt{g}\) 较小值的下界，\(b=c-r,\ B=\max(|c-l|,|c-r|)\)。记 \[
 M_j=\frac{(p-t_0)^{j+1}-(-t_0)^{j+1}}{j+1}+(1-p)(-t_0)^j.
\] 各行 \(M_2<1/12,\ M_3>0\)。以 \([x]_+=\max(x,0)\)，\(\Delta(t_0)\)
的一个上界是下列三项之和， \[
\begin{aligned}
 E_1&=M_2-\frac1{12}+H^2[1/240-.33M_4]_+,\\
 E_2&=\frac{2H}{z}\big[D(M_1+.0001)-bM_3/2+BH^2pM_4/8\big]_+,\\
 E_3&=\frac{H^2}{z^2}\left\{B^2[M_4/4-.99/320]_+
 +DB(1/12-M_2)+2DBH^2(M_4+1/80)/24\right\}.
\end{aligned}
\] 第一项来自 \(U^2\le y^2-.33h^2y^4\) 和对称积分下界
\(1/12-h^2/240\)。第二项用奇项在对称格上消失，\(U\le y+.0001\)，\(|UW-y^3/2|\le h^2|y|^5/8\)。第三项用
\(|W-y^2/2|\le h^2 y^4/24\) 及对称格上
\(\int W^2\ge.99/320\)。上述估计均由 \(|hy|\le .203\) 的正弦余弦 Taylor
界直接得到。十行的 \(E_1+E_2+E_3\) 都严格为负。

这就证明了 (18) 的端部修正。程序 \texttt{Quantize.py}
只需有理数、整数平方根及有限个 Taylor 多项式，逐项验证十行与误差表。

\subsection{6 原来的下界问题在充分大时也享有同一估计}

若有 \(m_j\to\infty\) 且
\(b_{m_j}<\widehat b_{m_j}\)，选通过检验且面积严格小于
\(\widehat b_{m_j}\) 的 \(K_j\)。必有
\(s(K_j)<307/200\)。两反向支撑线的交是条带，放入等边折线即知每一方向宽度至少为
\(\sqrt3/4\)。用直径与上下极点又得直径一致有界。平移后取 Hausdorff 极限
\(K\)，宽度仍有正下界。

取固定的递增有限方向表，含最初的四条坐标法向且并集稠密。对任意固定方向表，充分大的
\(j\) 都能将任意一条给定路径放进对应半平面交。由摆法紧性，极限 \(K\)
的该方向交也能容纳它。再对递增表取摆法子列，路径便能放入 \(K\)。所以
\(K\) 万能且 \(|K|\le\alpha\)。将 \(z_j-K_j/(307/200)\subset K_j\)
取极限，\(z_j\) 一致有界，故 \(s(K)\le307/200\)，与 (17) 矛盾。

因此充分大的 \(m\) 有 \(b_m=\widehat b_m\)，从 (18) 得
(19)。这一步没有给出两个下界开始相等的最早 \(m\)。对于给定的
\(18,19,20\) 等有限规模，使用 (18) 中的 \(\widehat b_m\) 或直接使用
\(u_m\) 即可。

\section{第 7
篇 从单位线段到直径的上界}

\textbf{定理。} 若 \(K\) 为面积不超过 \(A_0=.243674\) 的万能凸容器，则
\[
 \boxed{1\le d=\operatorname{diam}(K)<1.02734375.} \tag{23}
\]
只要它通过本节共同使用的折线族检验，就有同样结论。该结论对所有这样的容器同时有效，不用假定局部最优，也不预设包含于九边形。比如与
(16) 合用，将周长上界改进到 \(2.639\)，四个角度表中 \(z=1/2\)
的结论已超过全部周长的 \(56.8\%\)。

\subsection{1 含一根更长的直线段代价多大}

假定直径至少为 \(D=16832/16384\)。在直径上居中取长 \(D\)
的一段，端点置于 \((\pm D/2,0)\)。由 (7) 之前的粗估，横坐标绝对值至多
\(d/2<.556\)。记 \(h\) 为纵向跨度。由上述两端分别连到纵向极值点， \[
 h\le \frac{2A_0}{D}\le \frac{.487348}{16576/16384}<.482.
\] 这里把跨度放宽，以便 \(D\) 取其他值时也能复用代码。

沿用不对称度一篇的等边三角形重心记号 \((x_0,y_0)\)。底边转角 \(\theta\)
按两次翻面对齐，必有 \(0\le\theta<.268\)，因为
\(\sin(\pi/3+.268)/2>.482\)。左右伸展均大于 \(.19\)。顶点在重心上方至少
\(.278\)，最低点在重心下方至少 \(.144\)，所以 \[
 |x_0|\le .42,\qquad -.35\le y_0\le .22 .
\] 其他见证的中心写成 \((x,y_0+\eta)\)。\(U\) 型内含半径 \(.11\)
的圆盘，故 \(|x|\le .52\)，\(-.11\le\eta\le .24\)。\(Z\)
型关于中心对称，长对角线至少为 \(.76\)，水平方向投影至少
\(\sqrt{.76^2-.482^2}>.58\)。于是
\(|x|\le .33\)，\(-.21\le\eta\le .34\)。两手性分别取 \([-.71,.71]\)
的转角即可。

\subsection{2 验证如何复用面积下界}

取与全局三段下界一篇相同的初始 \(U,Z\) 和同样的 29
个参数根。将两个固定端点的间距改成 \(D\)，面积上限改成
\(A_0\)。全部坐标仍给同一组见证的完整摆法留足范围。每一个根都独立验证，追加的三段折线允许随参数盒变化。采用该篇对同一刚体转动的精确消去及混合项仿射下界。规则不要求长为
\(D\) 的直线段是单位蚯蚓，仅用到了假设给出的这两个点。

在整数验证器中，每一个根的成功都要求全部分支被严格面积矛盾排除。任何
\(D\) 至少为该阈值的直径都会包含所用居中线段。运行结果为 \(29\)
根、\(3424890\) 个节点，全部通过。没有以搜索超时作为排除依据。

\section{第 8
篇 同一容器内的单位弦不能分散}

\subsection{1 全部单位弦共享一个角区间}

\textbf{定理。} 若万能凸容器的面积不超过
\(.243674\)，则其任意两条单位弦之间的无向夹角严格小于 \(.135\)
弧度，约为 \(7.74^\circ\)。因此所有单位弦同时位于一个长度小于 \(.135\)
的方向区间内。这个结论也适用于全部长度至少为一的弦。

先证最后一步。取一条参考弦，其余弦的直线方向全可放到 \((-.135,.135)\)
内，区间长度小于
\(\pi/2\)，故两两的无向夹角就是参数差的绝对值。取极值即可，方向集由紧性为闭。长弦含有同向的单位子弦。

令全体方向的中间方向为横轴，\(a=.0675\)，记 \(L,R\)
为全部单位弦分别靠左和靠右的端点集合。两组点各自满足 \[
 \operatorname{osc}X\le d-\cos a<.02963,\qquad
 \operatorname{osc}Y\le(1+d)\sin a<.13675 .
\] 横坐标估计由所有右端点都不超过最左端点横坐标加 \(d\)
得到。为证纵向估计要留意，交叉连线未必是单位弦。但取两条弦
\(A_iB_i\)，两条交叉连线 \(A_1B_2,A_2B_1\) 的水平投影之和至少为
\(2\cos a\)。至少一条水平投影不小于
\(\cos a\)。若该连线长小于一，其纵向分量至多为
\(\sin a\)。若它长至少一，则与横轴夹角至多 \(a\)，纵向分量至多为
\(d\sin a\)。再用原弦的纵向分量至多为 \(\sin a\)，即可同时控制两对端点。

\subsection{2 角度下界的排除}

取第一条单位弦端点为
\((\pm1/2,0)\)。采用不对称度一篇的等边三角形及其他折线的参数区间，第一条弦无需取为直径。此处给验证器的初始
\(U,Z\) 与全局下界篇相同。\(Z\) 取两种手性，旋转均允许
\([-.71,.71]\)。假设还存在另一条单位弦，其角度偏离水平至少
\(.135\)。按从左到右的顺序，第二弦的转角须在 \[
 [-.55,-.135]\cup[.135,.55].
\] 事实上纵向分量的绝对值至多 \(.487348\)。第二弦的中点 \((x,y_0+\eta)\)
可以取 \(|x|\le.20,\ -.23\le\eta\le.36\)。这是因为 \[
 |x|\le .611-\tfrac12\sqrt{1-.487348^2}<.20,
\] 而纵向可以沿用中心对称 \(Z\) 的估计。

固定第二弦后仍允许它独立平移、转动。其两个端点按同一转动处理。四个初始分支为初始
\(Z\)
手性和第二弦偏角符号的全部组合。每个分支用全局下界篇的有向面积规则检验。这里添加的见证仍为单位折线，第二根弦只利用反设，它与第一根弦的相对角不再自由。

\begingroup\small\begin{longtable}[]{@{}lrr@{}}
\toprule\noalign{}
\(Z\) 分支编号 & 负角度的节点数 & 正角度的节点数 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(-1\) & \(250080\) & \(493225\) \\
\(-2\) & \(533184\) & \(621234\) \\
\end{longtable}\endgroup

四个分支共 \(1\,897\,723\) 个节点。验证器检查分支被全部排除。识别码为
\(28301\) 的证明流使用弦长分子 \(16384\)、角度千分数 \(135\)。\(-1,-2\)
的区别只在是否镜像初始 \(Z\)。

\section{第 9
篇 九边形与所有小面积万能容器的距离}

本篇直接比较支撑函数。仍记原九边形为 \(P\)，\(\mathbb B\)
为欧氏单位闭圆盘，\(\mathcal G\) 为允许翻面的刚体运动群。

\textbf{全方向比较。} 对任意万能凸容器 \(K\)，只要
\(|K|\le .243674\)，就有 \[
 \boxed{\min_{g\in\mathcal G}\ \max_{\|u\|=1}|h_K(u)-h_{gP}(u)|<.095.} \tag{23a}
\] 这是同一次运动同时满足所有方向、两个次序的比较，也就是 Hausdorff
距离。它对每个最优容器成立。这里给的是统一误差上界，没有确定最小可能的统一误差。

\textbf{单侧包络。} 在相同假设下，还存在可能不同的运动 \(g'\) 使 \[
             \boxed{K\subset g'(1.30 P).} \tag{23b}
\] (23b) 给出的是乘法放大，(23a) 是加法误差。后文把受限证书转成超过
\(.2418\) 的下界时，已经验证的一个充分条件是可放入
\(1.001P\)。因此两个结论都不足以直接搬用那条下界。与全方向比较独立的是反射方向的三组结构，也没有假定这两种比较取得同一组最佳方向。

\subsection{1 把任意额外边界点加入原证明树}

证明仍从 (23) 的单位线段、两边折线和自适应的 \(U,Z\)
摆法出发。区别在于允许出现一种新分支。只要当前见证凸包已有希望满足拟证的位置关系，搜索器便尝试给出一个位置
\(g\)。要排除这个位置，\(K\)
必须穿出一个已知的多边形。在每条可能被穿过的边上放一个坐标未知的点，作为下一个必须属于
\(K\)
的点。这样容器可以有任意多条边，甚至没有直边。新点之间只要求能同处一个凸体，不假定它们在同一条蚯蚓上。

单位线段固定为 \((\pm1/2,0)\)，原点属于 \(K\)。由 (23) 每一点满足 \[
 |X|\le d-1/2 < .52734375 .
\] 等边见证按 (23) 的方式定向，中心横坐标记
\(x_0\)。中心左右两侧的横向投影长度都至少为
\(\cos(.30)/4-\sqrt3\sin(.30)/12>.196\)，所以
\(|x_0|<.332\)。八个起始盒按 \(-.332+.083j\)
划分，\(0\le j\le8\)。内部端点用同一个舍入数，相邻盒共用端面，外端严格有余量。此处的单位线段给出纵向跨度至多
\(.487348\)。由 \(\sin(\pi/3+.30)/2>.487348\) 得
\(0\le\theta<.30\)。三角形在重心上下分别伸展至少 \(.275,.144\)，故
\(-.35<y_0<.22\)。\(U\) 内含半径 \(.11\) 的圆盘，故
\(|x|<.420,-.120<\eta<.250\)。\(Z\) 的长对角线至少 \(.76\)，横投影大于
\(.58\)，所以 \(|x|<.240,-.23<\eta<.36\)，两手性下仍用
\([-.71,.71]\)。加入 \(U,Z\)
的指令仍须当场验证折线长度、对称性和确定初始范围所需的几何条件。

记 \(B=2^{24},Q=2^{48}\)。运动记录由整数 \(\sigma=\pm1,c,s,x,y\) 给出，
\[
 M(X,Y)=\frac1B(\sigma(cX-sY),sX+cY)+2^{-44}(x,y).
\] 在 \(P\) 内预先取一个九边形 \(P_0\)，顶点为分母 \(2^{20}\)
的格点。检查器用原整数法向验证各顶点严格在内，按序严格凸。每个像点均为
\(1/Q\) 格点，且其两个整数坐标均可被 \(16\) 整除。

\subsection{2 如何证明双向误差}

对 (23a) 记 \(\delta=.095\)。核验 \(|c^2+s^2-B^2|\le4B\)。把 \(M\)
的线性部归一化得到真正的刚体运动 \(g\)，在 \(\|p\|\le2\)
的范围，偏差至多 \(8/B\)。两个方向的包含各有一个检验。

\textbf{由九边形向内看。} 由两行交点公式，检查 \(P\) 的每个顶点 \(v\) 与
\(P_0\) 的相应顶点 \(v_0\) 距离小于 \(.00002\)。每一个 \(M(v_0)\)
附带两个当前已知在 \(K\) 内的点的编号，以及一个分母 \(B\)
的凸组合系数。检验这个组合点到 \(M(v_0)\) 的距离在整个参数盒都小于
\(\delta-.00008\)。因此每一个 \(g(v)\) 到 \(K\) 的距离严格小于
\(\delta\)，由凸性 \(gP\subset K+\delta\mathbb B\)，且有严格余量。

具体地，每个见证点的两个坐标由盒中心值、各归一化变量的系数列和已核对的舍入误差组成。角度变量还包括有界的正弦和余弦增量。用各列欧氏范数之和加
\(2\cdot8192/Q\)
包围点偏离中心的距离。对两点中心的凸组合计算距离，再加两偏差的同权平均及
\(6/Q\)。范数上界的整数算法或取绝对值之和加一个末位，或把向下舍入的两平方和加两个末位，二分找平方足够大的整数。全程向安全侧取值。

\textbf{由容器向外看。} 用预置的 20 个向量，对 \(P_0\)
的若干顶点加偏移，偏移量严格小于 \(\delta-.00008\)。逐边验证所得多边形
\(R\) 凸，各顶点范数小于 \(2\)。于是 \(M(R)\) 在 \(gP+\delta\mathbb B\)
内且有严格余量。如果 \(K\subseteq M(R)\)，已经满足 (23a)。

\textbf{单侧版本的修改。} 在 (23b) 的证明中只核对
\((c^2+s^2)10^6\le 1300^2 B^2\)，使用 \(M(P_0)\)
的九条边，不需要反向的凸组合。若 \(K\subset M(P_0)\)，由于
\(P_0\subset P\)，可在保持相似中心不变的情况下把 \(M(P)\) 再扩大到比例
\(1.30\)，即得 (23b)。

\subsection{3 排除全部穿出位置}

两种检验中，检查器都对像多边形逐边验证原点严格在内。假设待证结论不成立，由
\(0\in K\) 及凸性，\(K\) 必与像多边形某条边相交。无需假定 \(K\)
边界的光滑性。对每条边 \([p,q]\) 依次追加一个变量， \[
         z=\tfrac12(p+q)+\tfrac12 t(q-p)\in K,\qquad -1\le t\le1.
\] 整条边若在 \(|X|\le.5274\) 之外便可跳过。部分相交时可缩短 \(t\)
区间，检查器用横坐标的仿射表达式检验删去的两侧均严格在外。其余分支必须全部继续。新点占用三个参数格中的一个，另两个系数恒为零。它的仿射表示可直接加入以面积矛盾为终点的原验证。

这类分支不具有把若干个拟合位置取平均的含义。每次都假设全部位置失败，从而可以随前面分支加入不同位置的额外点。整数检查器只要漏了一条应继续的边，树就不会通过。判据也允许交点落在端点。

在复核包中，\texttt{LocalizeG.py\ 95} 对应 (23a)，八根共 \(3\,107\,463\)
个节点。\texttt{LocalizeF.py\ 1300} 对应 (23b)，八根共 \(6\,817\,371\)
个节点。生成器使用当前见证凸包和剩余面积选择位置，验证器不依赖这些启发式。在当前算法中，更严门槛处未闭合的树不用于作任何推论。

\section{第 10
篇 所有四边形方向都有一个面积缺口}

\subsection{核验对象}

\textbf{定理。}
\(u_4>.244375\)。允许所有边的法向变化、包含三角形退化情形，所有见证各自允许转动、平移和翻面。严格的下确界结论用到存在性。固定内接等边三角形提供统一内圆，面积有界便给出直径界，故摆正后可取
Hausdorff 子列，极限仍有至多四边。

这里复用第十一稿的四参数消元，增加见证，并扩大角度网格。单独使用一条单位线段和第
23 稿宽度折线。此外 \texttt{Quad10.cjs} 存有 226
条记录，含内接的等腰三角形及 225
条辅助折线。记录数用于复核，未删去重复或没有用到的行。

\begin{itemize}
\tightlist
\item
  类型 1、2 各有 34、28 条，分别为不对称度一篇的 \(U,Z\)。类型 3 有 13
  条，为 \(U_4\)。类型 4 有 150
  条，以全部顶点坐标列出，关于竖轴对称，允许折返。
\item
  所有坐标单位均为
  \(2^{-44}\)。对每条辅助折线逐段求整数长度的平方根上界，再求和核对不超过
  \(2^{44}\)。内接等腰三角形只用其包含于边长 \(1/2\)
  的等边三角形这一事实。
\item
  最大顶点数为九，是辅助折线凸包的顶点数上限。宽度见证单独计入，不能据此声称只要八段蚯蚓。
\end{itemize}

\subsection{1 四边形的四个参数}

本章局部令 \(W=0.488750\)。若存在这样的四边形且面积至多
\(W/2\)，可作位似放大至恰好
\(W/2\)，保留原见证。取四个顶点中面积最大的三角形
\(OAB\)，把余下顶点记作 \(D\)，按 \(O,A,D,B\) 循环排列，并取 \(O=0\)。写
\(D=\alpha A+\beta B\)，由凸性和面积最大性有

\[
0<\alpha,\beta\le1,\qquad \alpha+\beta>1.
\]

对三角形直接取 \(\alpha=\beta=1/2\)。设

\[
r=(1-\alpha)/\beta,\quad s=(1-\beta)/\alpha,\quad
\lambda=1/(\alpha+\beta)
=1-\frac{(1-r)(1-s)}{2-r-s}.
\]

其中 \(r,s\in[0,1]\)，在 \((1,1)\) 取连续值 \(\lambda=1\)。若 \(r,s<1\)
则 \(\alpha=(1-r)/(1-rs)\)，\(\beta=(1-s)/(1-rs)\)。因此 \(\lambda\)
对二者均非降，\(\alpha\) 对 \(r\) 非增、对 \(s\) 非降，\(\beta\) 相反。

对 \(A,B\)
的对偶基，交换两点使第一个对偶向量较长或等长。再取正交坐标，使这两个向量为
\((1,0)/g,(u,v)/g\)，其中 \(g,v>0\) 且 \(u^2+v^2\le1\)。于是

\[
 A=g(1,-u/v),\qquad B=g(0,1/v),\qquad g^2=Wv\lambda .
\]

最后一式来自面积。记线性函数 \(X=x,\ Y=ux+vy\)。四边形恰由

\[
X,Y\ge0,\qquad X+rY\le g,\qquad sX+Y\le g \tag{Q1}
\]

给出。它在四条相应法向的宽度分别是 \(g\)
除以各法向的长度。本稿开头的最小宽度见证要求四个宽度都不小于
\(w_*=.438925\)，故 \(v\ge w_*^2/W>3/8\)。全部初始盒为

\[
[-1,1]\times[3/8,1]\times[0,1]\times[0,1].
\]

下文用 \(u_-,u_+\) 等表示各参数区间端点。

\textbf{直径检验。} 直径至多为 \(|OA|, |OB|, |AB|, |OD|\)
四者的最大值。事实上 \(D-A\) 在 \(0,-A,B,B-A\)
的凸包中，另一条边同理。除以 \(g/v\) 之后，前两者至多一，第三者为
\(\sqrt{(1+u)^2+v^2}\)。对最后一项，记

\[
a_*=\frac{1-r_-}{1-r_-s_+},\qquad
b_*=\frac{1-s_-}{1-r_+s_-}
\]

并将 \(0/0\) 取为一。它们分别是 \(\alpha,\beta\) 的上界。平方值
\((\beta-\alpha u)^2+\alpha^2v^2\) 对 \(\alpha,\beta\) 各自凸，其在
\([0,a_*]\times[0,b_*]\)
的最大值可在四角取到。前三角只有零项或一项，均至多一。余下角若
\(b_*-a_*u<0\)，值仍至多一，否则以 \(u_-,v_+\) 作上界。故单位线段需要

\[
W\lambda(r_+,s_+)\max\{1,(1+u_+)^2+v_+^2,
(b_*-a_*u_-)^2+(a_*v_+)^2\}\ge v_- . \tag{Q2}
\]

程序中 outerCheck 的第 1 项检验 \(u^2+v^2\le1\)，第 2 至 4 项用
\((1,0),(s+u,v),(1+ru,rv)\) 的长度下界检验最小宽度，第 5 项检验
(Q2)。所有拒绝均以整数严格不等式复核。

\subsection{2 消去平移并覆盖连续转角}

固定一组已旋转的见证点 \(p_i\)，记 \(X_i=X(p_i)\) 和 \(Y_i=Y(p_i)\)。由
\(v>0\)，平移可独立指定 \(X,Y\) 的增量。为满足
(Q1)，同时令两个最小值为零最有利。故能放入等价于对所有 \(i,j,l\) 均成立

\[
\begin{aligned}
 (X_i-X_j)+r(Y_i-Y_l)&\le g,\\
 s(X_i-X_j)+(Y_i-Y_l)&\le g.
\end{aligned} \tag{Q3}
\]

程序对一段角区间只选其中一行和同一组
\(i,j,l\)，并在两端验证该行左侧严格大于右侧。对固定的四参数，左侧为转角正余弦的线性组合。角区间长度至多
\(\pi/2\)，内部单位向量为两端单位向量的非负线性组合，系数和至少一。因此同一严格违反在整个区间成立。

\textbf{端点的参数盒检验。} 第一行只须把 \(s\) 固定为 \(s_+\)，因为
\(\lambda\) 对 \(s\) 非降。令 \(m=(v_-+v_+)/2\)，将右侧放大为

\[
\sqrt{W\lambda(r,s_+)}\,\frac{m+v}{2\sqrt m}. \tag{Q4}
\]

固定 \(s\) 时 \(\sqrt{\lambda(r,s)}\) 对 \(r\) 凸。写
\(p=1-r,\ q=1-s\)，则
\(\lambda'=q^2/(p+q)^2,\ \lambda''=2q^2/(p+q)^3\)， 且
\(4\lambda(p+q)\ge q^2\)，从而
\(2\lambda\lambda''\ge(\lambda')^2\)，边界由连续性处理。于是第一行左侧减
(Q4) 对 \(r\) 凹，对 \(u,v\) 各自仿射。逐变量取两端就可检验下界，\(u\)
只需按 \(x_i-x_l\) 的符号取最不利端。第二行对换 \(r,s\) 的角色，固定
\(r=r_+\)。

\textbf{整数实现。}
轴对称见证只需旋转整周，中心对称见证取两种手性各转半周。对 \(T\)
的角度检验用内接的等腰三角形，将高向下截成
\(7617640011283/2^{44}\)。四个象限任务各自用

\[
(\cos\theta,\sin\theta)=
\frac{(N-t,t)}{\sqrt{(N-t)^2+t^2}},\qquad 0\le t\le N=2^{20}
\]

参数化。只有所选区间的端点 \(t\) 必须是整数。checkArc
及其调用循环逐个核对起终点、连接、方向顺序和 (Q3) 的严格违反。

具体地，设 \(M=2^{24},D_0=2^{44}\)，用带帽符号记乘 \(M\)
后的参数端点。将原见证坐标乘 \(D_0\)，再用 \((N-t,t)\)
作未归一化旋转，所得整数坐标记为 \((x_i',y_i')\)。令

\[
 Z=\widehat u(x_i'-x_l')+\widehat v(y_i'-y_l'),\qquad
 E_1=M^2(x_i'-x_j')+\widehat r Z,\qquad
 E_2=M\widehat s(x_i'-x_j')+M Z .
\]

设
\(\lambda=a/b\)，\(\mu=\widehat v_-+\widehat v_+\)，\(d^2=(N-t)^2+t^2\)。要检验第
\(k\) 行左侧大于 (Q4) 或其对称式，只须检验 \(E_k>0\) 和

\[
8\cdot10^6\,\mu b E_k^2>
488750\,aD_0^2M^3(\mu+2\widehat v)^2 d^2 .
\]

所有参数盒以二进制中点切成两个闭盒，程序核对端点始终在 \(1/M\)
网格。浮点只提议分裂顺序、见证和角弧。每个叶的排除都由大整数计算复核。

本次整数验证共检查 \(494123\) 个节点。\(6505\)
个叶用外部几何条件排除，\(240557\) 个叶用特定见证覆盖全部角度，共
\(6056147\) 个角区间，最大深度
\(56\)。每次分裂都严查两盒共面且合为原盒。宽度折线以外的数据完全包含于
\texttt{Quad10.cjs}。

\subsection{3 把排除四边形转成任意容器的形状限制}

令 \(K\) 为任意万能容器，\(Q\) 为任意有内点的至多 \(m\) 边形。沿 \(Q\)
的全部边法向作 \(K\) 的紧外支撑，所得多边形 \(K'\) 仍然万能。注意
\(V(K,Q)=V(K',Q)\)，因为混合面积只看 \(Q\) 的边法向。由此得到 \[
 \boxed{\frac{V(K,Q)^2}{|Q|}\ge |K'|\ge u_m.} \tag{Q5}
\] 若 \(Q\subseteq K\)，由混合面积单调性
\(V(K,Q)\le |K|\)，这就反过来限制了最大内接多边形。于是对每个最优
\(K\)，由本章和后文上界， \[
 |Q|\le\frac{|K|^2}{u_4}<.24295994,\qquad
 \frac{|K\setminus Q|}{|K|}>.0028994\qquad(m=4).
\] 未要求四点是边界接触点，也未要求它们来自同一路径。只要 \(Q\)
有至多四个顶点，上述面积损失就是必需的。同时，一切外切四边形都至少多出
\(.244375-.243666442377882703>.00070855\)
的面积。用三个或四个方向逼住若干弦，仍然必须识别其余方向贡献的面积。

\section{第 11
篇 近直径曲线的一个精确极值与四条支撑线}

本篇解决一个具体的共同取等问题。只用模板的 \(0,3,4,8\)
四条支撑线就能给出一类曲线的\textbf{精确}最小容纳倍率。这个倍率在内侧十七边形与外侧四边形上完全相同。两种摆法需要一起估计，因为左、右尾巴允许长度不同、弯法不同。最后计算中留下的正余量，也说明了这族曲线的局限。

\subsection{1 四条线与路径族}

沿第 27 稿十七边形 \(D_6\) 的长对角线，左端点为面 \(3,4\)
的交点，右端点为面 \(8,0\)
的交点。把左端点置于原点，右端点放在水平轴正向，记长为
\(d_0\)。在此坐标中定义 \[
 Q(d)=\{(X,Y):-kX\le Y\le mX,\quad
                 -l(d-X)\le Y\le n(d-X)\}.
\] 四条边界依次来自 \(4,3,8,0\)。记 \(P=D_6/d_0\)，则
\(P\subset Q(1)\)。以下斜率以原始有理数输入为准，数值为 \[
 (m,k,n,l)\simeq(.6658110342,.2930615584,1.0692668602,.1268627547),
 \qquad d_0\simeq1.00062612008746 .
\] 记 \(E\) 为 \(Q(1)\) 落在 \(X\le.036\) 或 \(X\ge.96\)
的两块，以及矩形 \([.45,.55]\times[-.04,.06]\) 的并。有
\(E\subset P\)。这只需检验两顶点、四个截断点和四个矩形角。以下构造对\textbf{一切}满足
\(E\subset P'\subset Q(1)\) 的凸体 \(P'\) 都成立。

路径族 \(\mathscr W\) 的定义如下，以路径自己的坐标描述。

\begin{itemize}
\tightlist
\item
  取两个接点 \(A=(0,0)\)、\(B=(L,0)\)，\(L\ge .946\)。两接点间的路径留在
  \(A,B,(L/2,\pm L/40)\) 的凸包内。
\item
  在两接点各接一条长 \(t_i\le.027\)
  的尾巴。每条尾巴从接点向外，按弧长参数的速度几乎处处为
  \((\pm\sin\beta,\varepsilon_i\cos\beta)\)，水平符号左负右正，\(\varepsilon_i\in\{-1,1\}\)
  在本尾上固定。允许 \(\beta\)
  为任意可测函数，\(0\le\beta\le.60\)，角度以弧度计。总长至多一。
\end{itemize}

实际证明只用 \(.946\le L\le1-t_1-t_2\)。两接点间的整个菱形都能放入。

置 \[
 a=\frac{(1,m)}{m+k},\qquad b=\frac{(1,l)}{n+l},\qquad
 u=a+b,\qquad v=ka+nb .
\] 取 \(\lambda>0\) 使 \[
 \boxed{\|u-\lambda v\|=2\sqrt{1+\lambda^2},\qquad
 D_*=\sqrt{1+\lambda^2}.} \tag{24}
\] 因 \(\|u\|>2,\ \|v\|<2,\ u\cdot v>0\)，展开平方只有一个正根。记
\(\rho_{P'}(\gamma)\) 为在允许翻面的刚体运动后放进 \(rP'\) 所需最小
\(r\)。

\textbf{定理。} 同时有 \[
 \boxed{\max_{\gamma\in\mathscr W}\rho_{P'}(\gamma)=D_*,
 \qquad \max_{\gamma\in\mathscr W}\rho_{D_6}(\gamma)=D_*/d_0.} \tag{25}
\] \(D_*\) 在 \(1.0005626818458\) 与 \(1.0005626818459\)
之间，\(D_*/d_0\) 在 \(.9999366014534\) 与 \(.9999366014536\)
之间。最坏路径在刚体运动、反向读序及重参数化外唯一，恰是\textbf{对称三段
Z 形}。以下还给出它的精确构造。

这一结论可用于不预设边数的排除。如果某凸体 \(K\) 经运动后落在 \(Q(d)\)
中，则它要成为万能容器，必须有
\(d\ge D_*\)。单靠放入线段在这四个方向只要求
\(d\ge1\)。加入真曲线以后，本族的阈值仍然可算到取等。

\subsection{2 两端有相反的竖向符号}

记 \(R_\theta\) 为平面旋转。对每一尾令 \[
 w_i=\int_0^{t_i}(\cos\beta,\sin\beta)\,ds,\qquad
 T=t_1+t_2,\quad w=w_1+w_2,\quad \Delta=w_1-w_2 .
\] 先把左尾转在上方、右尾转在下方。两种摆法可分别把第 \(1\) 尾或第 \(2\)
尾放在左端。对顺序 \((i,j)\)，同时转动整条路径一个角 \(\theta\)，令 \[
 J_L=a\cdot R_\theta w_i,\qquad J_R=b\cdot R_\theta w_j .
\] 安排左接点为 \((J_L,-kJ_L)\)，左尾尖在上边。右接点为
\((d-J_R,nJ_R)\)，右尾尖在下边。两端要用同一个平移，恰须 \[
 L\sin\theta=kJ_L+nJ_R,\qquad
 d=L\cos\theta+J_L+J_R. \tag{26}
\] 第一式在 \([0,.040]\) 有唯一解。右端非负，至多
\(.027(k\|a\|+n\|b\|)<.035\)，左端在 \(.040\) 大于
\(.037\)，且左端减右端的导数大于 \(.90\)。两次解和所需长分别记为
\(\theta_+,d_+\) 及 \(\theta_-,d_-\)。

这些摆法可直接放进 \(dP'\)。事实上局部尾方向满足
\(0\le\beta+\theta\le .64\) 且
\(\cos(.64)>1.07\sin(.64)\)，在两斜边上的极值分别发生在接点和尾尖。整个尾离本端的水平深度至多
\(.027\cdot1.26<.036d\)，其中
\(d\ge .946\cos(.040)>.945\)。两接点中点的横坐标离 \(d/2\) 至多
\(.018\)，其纵坐标在 \([-.006,.024]\) 内。旋转后中间菱形的另两顶点均在
\(dE\) 的矩形中。由凸性得全部包含。

\subsection{3 为何不对称的尾不能把两种摆法同时变坏}

将 (26) 中等于零的差乘 \(\lambda\) 后加到第二式。用 \[
 \xi=\frac{u-\lambda v}{2D_*},\quad
 g=\frac{(1-\lambda k)a-(1-\lambda n)b}{2},\quad
 \eta=\frac{ka-nb}{2},\quad \theta_*=\arctan\lambda
\] 得到 \[
 d_\pm
 =D_*\{L\cos(\theta_\pm-\theta_*)+\xi\cdot R_{\theta_\pm}w\}
 \ \pm g\cdot R_{\theta_\pm}\Delta . \tag{27}
\] \(\xi\) 是单位向量。花括号至多为一。若
\(d_+,d_-\ge D_*\)，最后一项要求两次 \(g\) 投影一非负一非正。设
\(\Delta\ne0\)。由连续性，中间某角使 \(\Delta\) 转至垂直于
\(g\)。数值只需用 \[
 \|g\|<.315,\quad \|\eta\|<.30,\qquad
 (g\cdot\xi)/\|g\|>.69 .
\] 因整个角区间长 \(.040\)，两端均满足 \[
 |\det(\xi,R_{\theta_\pm}\Delta)|>.65\|\Delta\| .
\] 另一方面，对 (26) 两支用中值定理， \[
 |\theta_+-\theta_-|\le\frac{2\|\eta\|}{.90}\|\Delta\|.
\] 这控制了 (27) 末项的总收益。还需将前一项的损失算进去。若 \(T>0\)，由
\(1-\cos t\ge \sin^2t/2\) 及带符号的 Cauchy 不等式， \[
 T-\xi\cdot R_\theta w
 \ \ge\ \frac{\det(\xi,R_\theta\Delta)^2}{2T}.
\]
这里直接对两条尾的单位切向积分，第一条取正号，第二条取负号。这样即使一条尾长为零也成立。把两支相加，
\[
 d_++d_--2D_*\le
 \left(\frac{2\|g\|\|\eta\|}{.90}-\frac{.65^2 D_*}{T}\right)\|\Delta\|^2<0 ,
\] 与假设矛盾。故至少一支不超过 \(D_*\)，两支都不小于它只能有
\(\Delta=0\)。此时 (27) 的取等条件要求
\(L+T=1,\ \theta_\pm=\theta_*\)，且两尾单位切向在
\((\cos\beta,\sin\beta)\) 坐标中均恒等于
\(R_{-\theta_*}\xi\)。这迫使两尾都是同样长度的直段。中间曲线因长度等于弦长，也是直段。

\subsection{4 两尾都在同一侧时有严格余量}

把两尾都摆向下。记 \(b_L=(1,k)/(m+k)\)。这次用 \[
 J_L=b_L\cdot R_{-\theta}w_i,\qquad
 J_R=b\cdot R_\theta w_j,\qquad
 L\sin\theta=nJ_R-mJ_L .
\] 左接点改成 \((J_L,mJ_L)\)，右接点不变，仍取
\(d=L\cos\theta+J_L+J_R\)。在 \([-.028,.028]\)
两端取异号可得根。所有尾方向对两支撑线仍保持所需单调性，水平深度在左边至多
\(.027(1.09+.028)\)，右边至多
\(.027(.85+.028)\)，中点同样落在前述范围。这验证了摆法。

将交换两尾前后的 \(d\) 取平均。用
\(\|R_\theta z-z\|\le|\theta|\|z\|\)，得到 \[
 \min d\le L+\frac{\|b_L+b\|+.028(\|b_L\|+\|b\|)}2\,T
 \le L+.991T\le1<D_*.
\] 此处 \(\min\) 指两次构造中的较小值。角度不同带来的误差已经计入。

\subsection{5 构造取等路径并排除其他一切朝向}

由第 3 节的等号要求，写 \[
 (\cos\beta_*,\sin\beta_*)=R_{-\theta_*}\xi,\quad
 t_*=\frac{\sin\theta_*}{2\sin\theta_*+v\cdot\xi},\quad L_*=1-2t_* .
\] 代回 (26) 正好满足两式。数值约为
\(t_*=.02590712,\ \beta_*=.37217723\)。取接点间水平直段，左尾向上、右尾向下。为证不能再缩小，只需在外框
\(Q(d)\) 中排除 \(d<D_*\)。

Z
形中心对称，故旋转只需考察接点连线向右。翻面可改为将框上下互换，即在第二手性下将
\((m,k,n,l)\) 换成 \((k,m,l,n)\)。两手性下框高均为
\(d(mn/(m+n)+kl/(k+l))\)，因此 \(|\theta|<.56\)。下文两种斜率分别代入。

取 \[
 (q,p)=t_*R_\theta(\cos\beta_*,\sin\beta_*),\quad
 J_L=\frac{q+mp}{m+k},\qquad J_R=\frac{q+lp}{n+l},
 \quad E_\theta=kJ_L+nJ_R-L_*\sin\theta .
\] 任一成功摆法满足 \[
 d\ \ge\ L_*\cos\theta+J_L+J_R+
 \max\left(\frac{E_\theta}{\max(m,l)},\frac{-E_\theta}{\max(n,k)}\right). \tag{28}
\] 这是四条线的必要条件，不假定哪一点最先碰壁。事实上，相对理想接点
\(Y_A=-kJ_L,\ Y_B=nJ_R\)，设真实接点纵坐标分别多了 \(s_A,s_B\)。于是
\(s_A-s_B=E_\theta\)。左接点和左尾尖分别与下边、上边比较，要求左水平深度至少为
\(J_L+\max(s_A/m,-s_A/k)\)。右侧两点要求深度至少
\(J_R+\max(-s_B/n,s_B/l)\)。相加即得 (28)。

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{27}
\tightlist
\item
  右端除以 \(\cos\theta\) 以后，是 \(\tan\theta\)
  的两个仿射函数的较大值。在每个无切换区间上，原式是正弦、余弦的一次组合。只要两端的值均不小于一个正常数，内部也不小于该常数。故只需检验两端和唯一的切换点。两手性的两个端值都大于
  \(1.29\)，第一手性的切换点恰为 \(\theta_*\)，值恰为
  \(D_*\)。第二手性切换点的值大于 \(1.0048\)。因此所有朝向均已排除，(25)
  得证。算术检验可以把角区间放宽到
  \(|\tan\theta|\le.63\)，全部用平方根和有理数完成。
\end{enumerate}

\textbf{与原问题的关系。}
对固定的四个单位法向，允许四条线分别平移，左右交点未必仍在同一水平线上，故
(25) 不能直接照搬。下面给出一个允许两尖端相对错位的加强。

\subsection{6 四条能分别平移的支撑线}

把右端的两线一起竖移 \(h\)，变成
\(h-l(d-X)\le Y\le h+n(d-X)\)。记新外框为
\(Q(d,h)\)。对任一凸体，按上述四个法向紧支撑，左侧两线交点为原点，右侧两线交点即为
\((d,h)\)。两点都不必在凸体上。

\textbf{定理。} 对每一个整体朝向，若 \(K\) 能容纳所有三段折线，则 \[
 \boxed{-.010\le h\le\sin\theta_*
       \quad\Longrightarrow\quad d+\lambda h\ge D_*.} \tag{29}
\] 在 \(|h|\le .001\) 上，\(Q(d,h)\) 能容纳整个 \(\mathscr W\)
的充要条件恰为 \(d+\lambda h\ge D_*\)。

把四个未归一化法向 \((-m,1),(-k,-1),(n,1),(l,-1)\) 的支撑值依次记为
\(H_1,\ldots,H_4\)。直接解两对交点， \[
 d+\lambda h=
 \frac{(1-\lambda k)H_1+(1+\lambda m)H_2}{m+k}
 +\frac{(1+\lambda l)H_3+(1-\lambda n)H_4}{n+l}.
\]
四个系数为正，法向加权和为零。这个线性形式可以分为两组三面预算。要达到
(29) 的强度，需同一条路径对这两组采用同一个朝向。

\textbf{必要性。} 角度 \(\beta_*\) 不变，改尾长为 \[
 t=\frac{\sin\theta_*-h}{2\sin\theta_*+v\cdot\xi},\qquad L=1-2t .
\] 于是 \(0\le t<.034,\ L>.932\)。仍用三段 Z 形。假设
\(d<D_*-\lambda h<1.001\)。在 (28) 中把 \(E_\theta\) 分别改成
\(E_\theta+h,E_\theta-h\)。翻面时还需交换斜率，如第 5 节。

框高不超过 \(d(mn/(m+n)+kl/(k+l))+|h|\)，故 \(|\sin\theta|<.60\)，只须在
\(|\tan\theta|\le.75\) 上比较。角区间两端，切换量的绝对值超过
\(.47\)，符号相反。取占优支的下界，值均大于
\(1.18\)。切换量严格递减，因为
\(L\cos\theta>.745\)，其余三角项导数的绝对值至多
\(.034\cdot1.25\)。每段都是正弦、余弦一次组合加常数，常数绝对值小于
\(.06\)，仍只需另验切换位置。

第一手性在 \(\theta_*\) 切换，值为 \(D_*-\lambda h\)。第二手性的切换角
\(\phi\) 满足 \[
 L\sin\phi=-h+t\,v'\cdot r(\phi),\qquad
 v'=(u_2,v_2),\quad r(\phi)=(\cos(\beta_*+\phi),\sin(\beta_*+\phi)).
\] 下标为向量坐标，从 \(1\) 数起。因 \(\|v'\|<.862\)，先由
\(|\sin\phi|\le(.034+.034\cdot.862)/.932\) 得 \(|\phi|<.07\)，此范围内
\(v'\cdot r(\phi)>0\)。再用 \(-.034<-h\le.010\) 得 \(|\phi|<.045\)。代入
\(h\) 的定义， \[
 |\phi+\theta_*|
 \le\frac{v\cdot\xi+\|v'\|}{.932\cos(.045)}t < 2.4t .
\] 令第二手性切换处的下界为 \(d'\)，置 \(u'=(u_1,v_1)\)。则 \[
 d'+\lambda h=D_* L\cos(\phi+\theta_*)+
                  t\,(u'+\lambda v')\cdot r(\phi).
\] 因 \(.32<\beta_*+\phi<.43\)，最后一个内积在两端均超过
\(2.17\)，中间亦然。故 \[
 d'+\lambda h\ge D_*+t(2.17-2D_*-D_*\cdot2.4^2t/2)\ge D_*.
\] 两种手性都不能放入，得到 (29)。

\textbf{充分性。} 只讨论 \(|h|\le.001\) 和 \(\mathscr W\)。在 (26)
第一式右端加 \(h\)，解落在 \([-.002,.040]\)，两支之差估计不变。(27)
左端改成 \(d_\pm+\lambda h\)，右端完全相同。\(g\)
的投影论证中角区间长度改成 \(.042\)，可取横向分量下界
\(.64\)。因此有一支满足所需的上界。同侧时第 4 节的角范围仍成立，且
\(1<D_*-\lambda h\)。这些构造所需的左右水平深度仍各小于 \(.035\)。在
\(Q(d,h)\) 内，离一端如此近且满足本端约束的点也满足另一端的约束，因为
\(d>.945\)，本端纵向偏差至多 \(.038\)，另一端上下边余高均超过
\(.11\)。中间菱形的另两点也都在框内。增大 \(d\) 只扩大框，即得充分性。

\textbf{取等信息。} 若 \(d+\lambda h=D_*\) 且
\(-.010\le h<\sin\theta_*\)，相应三段见证只能在第一手性、切换角
\(\theta_*\) 取等。因水平代价没有余量，(28)
中两端各个接点与尾尖的指定支撑不等式必须同时取等。只要 \(K\)
真能容纳该路径，四条支撑线上就各有一个坐标由此确定的点属于
\(K\)。这里得到了四个接触点，不能由此单独断定四个接触面都有正长度，也没有证明某个全局最优体必定触发
(29) 的等号。

\section{第 12
篇 同时改变连续一族支撑线}

\subsection{1 一条蜿蜒的边怎样从三段折线中产生}

沿用上篇的 \(m,k,n,l,d_0\) 和路径族 \(\mathscr W\)。用面 \(3,0,8\)
固定三条线。第四条线从原面 \(4\) 开始转向面
\(3\)，允许它再向内平移。四条线的交记作 \[
 R(d,q,H)=\{(X,Y):(m+q)H-qX\le Y\le mX,\
               -l(d-X)\le Y\le n(d-X)\}.
\] 两尖端为 \((H,mH)\) 与
\((d,0)\)。对任意凸体任意指定的整体转角，把该朝向的三条紧支撑线写为
\(Y=mX,Y=n(d-X),Y=-l(d-X)\)，仅需选定坐标原点，尺度 \(d\)
由三支撑值确定。第四法向无需归一化。

定出下列一族随 \(q\) 改变的数。暂令 \(k\le q\le .328\)。将上一章的 \(k\)
换为 \(q\)，写 \[
 a=\frac{(1,m)}{m+q},\quad b=\frac{(1,l)}{n+l},\quad
 u=a+b,\quad v=qa+nb,\quad B=u\cdot v,\quad F=\|u\|^2-4,
\] \[
 \lambda=\frac{F}{B+\sqrt{B^2+(4-\|v\|^2)F}},
 \qquad D=\sqrt{1+\lambda^2},\quad
 \theta_*=\arctan\lambda,\quad \xi=\frac{u-\lambda v}{2D}.
\] 仍有 \(\|\xi\|=1\)。允许 \(\lambda\) 过零。定义 \[
 H_s(d)=\frac{d^2-1}{d+\sqrt{1+m^2-m^2d^2}},
 \qquad d_-(q)=\frac{1-\lambda/m}{D},
\] \[
 \boxed{H(q,d)=
 \begin{cases}
 H_s(d),&d\le d_-(q),\\
 (d-D)/(1+m\lambda),&d\ge d_-(q).
 \end{cases}} \tag{30}
\] 在分界点两个表达式相等，且关于 \(d\) 的一阶导数也相等。

\textbf{支撑不等式。} 对每个万能凸容器 \(K\)，每个上述朝向，只要
\(d\le1.002\)，就有 \[
 \boxed{h_K(-q,-1)\ \ge\ -(m+q)H(q,d).} \tag{31}
\] 若另知 \(d\ge.94\)，事实上只须能容纳 \(\mathscr W\)。在 \(d=d_0\)
时，(31) 对 \(.328<q\le.330\) 仍成立，取
\(H_s(d_0)\)。三条基准线也可取为非紧的外支撑预算。这里未假定 \(K\)
包含于原九边形。

\textbf{证明。} 首先 \(d>.94\)。三条基准线构成的三角形沿 \((l,-1)\)
方向的宽度为 \[
 d\,\frac{l+(m-l)n/(m+n)}{\sqrt{1+l^2}}<.457d .
\] 对于万能容器用本稿的最小宽度即可。若只要求容纳
\(\mathscr W\)，此处须另设 \(d\ge .94\)，后文在 \(d=d_0\)
应用时自动满足。

若 \(d\le d_-(q)\)，在 \(H=H_s(d)\)
时两尖端距离为一，且这是唯一最长弦。确实 \(-.060<H_s<.0021\)，上方交点为
\((x,mx),\ x=nd/(m+n)\in(.57,.62)\)，下方交点为 \((z,l(z-d))\)，其中
\(z=((m+q)H_s+ld)/(q+l)\in(.12,.32)\)。由这些范围逐对检查，除两尖端外的顶点距离都小于
\(.95\)。增大 \(H\) 即排除了该弦。\(d=d_0,\ .328<q\le.330\)
时直接用相同的弦论证。

设 \(d_-(q)\le d\le1.002\)，令
\(H=(d-D)/(1+m\lambda)\)，将左尖端平移到原点，得到上篇的四线框，斜率
\(k\) 改为 \(q\)，水平预算为 \(d-H\)，竖向差 \(h=-mH\)。恰有
\(d-H+\lambda h=D\)。取 \[
 (\cos\beta_*,\sin\beta_*)=R_{-\theta_*}\xi,
 \qquad t_*=\frac{\sin\theta_*+mH}{2\sin\theta_*+v\cdot\xi},
 \qquad L=1-2t_* .
\] \(t_*\) 非负等价于 \(d\ge d_-(q)\)，而 \(t_*<.027\)。取两尾同长
\(t_*\) 的对称 Z 形，它在 \(\mathscr W\) 内。

为防止 \(\lambda\)
过零使证明失效，给出统一检验。\(-.001<\lambda<.034\)，\(1.2<v\cdot\xi<1.28\)，\(\|v\|<1.28\)，\(\|v'\|<.89\)，其中
\(v'=(u_2,v_2)\) 为翻面后的向量。且
\(.368<\beta_*<.412,\ -.0014<h<.034\)。水平预算小于
\(1.001\)。两手性下框高均小于 \(.55\)，所以成功摆法有
\(|\sin\theta|<.60\)。用 (28) 的两手性形式，在 \(\tan\theta=\pm.75\)
处，切换量绝对值超过 \(.47\) 且异号。两端下界均超过
\(1.18\)，切换量严格递减。分支的常数项绝对值小于
\(.06\)，故仍只须检验切换点。

第一手性在 \(\theta_*\) 切换并且取等。第二手性在 \(\phi\) 切换，满足 \[
 L\sin\phi=-h+t_*v'\cdot r(\phi),\qquad
 r(\phi)=(\cos(\beta_*+\phi),\sin(\beta_*+\phi)).
\] 先得 \(|\phi|<.063\)，此时 \(v'\cdot r(\phi)>0\)，再得
\(-.037<\phi<.028\)。由两式相加消去 \(h\)，有
\(|\phi+\theta_*|\le 2.4t_*\)。写 \(u'=(u_1,v_1)\)。在
\(.33\le\beta_*+\phi\le.45\)
两端和内部，\((u'+\lambda v')\cdot r(\phi)>2.13\)。因此第二手性的水平需求加
\(\lambda h\) 至少为 \[
 D+t_*\{2.13-2D-2.4^2Dt_*/2\}.
\] 括号严格为正。故 \(t_*>0\)
时一切成功摆法的接点和尖端均被第一手性的四条线确定。\(t_*=0\)
时回到唯一最长弦。增大 \(H\) 必失去左侧的那个接点，由单调性即得
(31)。\(\square\)

这里有一个直接可用的推论。在 \(d\ge d_-(q)\) 的分支，(31)
是四个支撑值的\textbf{线性}约束，且在所有使该分支成立的整体转角上都须满足。另一分支由直径控制。二者在同一族曲线里连续切换。若三条基准线有小误差，可把实际
\(d\) 直接代入，无需先将容器按面积归一化。

\subsection{2 整段包络及它的强制点}

以下固定 \(d=d_0\)。简记
\(H(q)=H(q,d_0)\)，\(H_{\max}=H_s(d_0)\)。转折处 \(q_c\) 是
\(\lambda(q_c)=-mH_{\max}/(d_0-H_{\max})\) 的唯一根。写 \[
 f(q)=(m+q)H(q),\quad C(q)=(m+q)H'(q),\quad
 K_\infty=D_6\cap\bigcap_{k\le q\le q_c}\{Y\ge f(q)-qX\}. \tag{32}
\] 数值为
\(q_c\simeq.3276258734245131\)，\(H_{\max}\simeq.0006262070050854\)。在
\([k,q_c]\) 上 \(H\)
严格递增，\(H'(q_c)=0\)，\(f''<-.70\)，在右端取左导数。再加大 \(q\)
而保持 \(H=H_{\max}\) 只得到冗余约束，因为此时已经有 \(X\ge H_{\max}\)。

在每个 \(q\) 上，(31) 取等迫使一条具体的 Z 形贴着四条线。其中左接点为 \[
 \boxed{p(q)=(f'(q),f(q)-q f'(q)).} \tag{33}
\] 事实上，令 \(w=u-\lambda v\)，对 \(\|w\|^2=4D^2\) 求导， \[
 \lambda'=-\frac{(1+m\lambda)\, w\cdot a}
 {(m+q)(w\cdot v+4\lambda)},\qquad
 H'=-\frac{(\lambda/D+mH)\lambda'}{1+m\lambda}.
\] 所以 \(C=t_* a\cdot\xi\)。上篇构造的左接点横坐标就是 \(H+C=f'\)。在
\(q_c\)，两尾完全消失，所得点成为单位弦左端。

原始数据的面用不等式 \(N_i\cdot p\le h_i\)
记录，向量不另作单位化。第七刀在右端扣掉 \(c\)， \[
 [tN_3+(1-t)N_4]\cdot p\le th_3+(1-t)h_4-c,\qquad
 0\le t\le .04.
\] 在本篇坐标里令 \(B_3=N_{3,Y}>0,\ B_4=-N_{4,Y}>0\)，则 \[
 q=\frac{tB_3m+(1-t)B_4k}{(1-t)B_4-tB_3},
 \qquad \boxed{c_*(t)=(1-t)B_4(m+k)H(q).} \tag{34}
\] 分界参数
\(t_c\simeq.03856510939441\)。下表中的切深四舍五入，实际限值按公式取。

\begingroup\small\begin{longtable}[]{@{}rrrr@{}}
\toprule\noalign{}
\(t\) & \(c_*(t)\) & \(t\) & \(c_*(t)\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(0\) & \(.00005709857830\) & \(.020\) & \(.00044012143447\) \\
\(.005\) & \(.00017669863841\) & \(.025\) & \(.00049471001084\) \\
\(.010\) & \(.00028068049428\) & \(.030\) & \(.00053193812403\) \\
\(.015\) & \(.00036863068840\) & \(.035\) & \(.00055133124075\) \\
\end{longtable}\endgroup

\textbf{同时性定理。} 在 \(D_6\)
上取任意多把上述刀，包括不可数多把。所得交集能容纳 \(\mathscr W\)
的充要条件是 \[
                     c(t)\le c_*(t)\quad\text{对所取的每一把刀}. \tag{35}
\] 必要性由 (31) 给出。为证充分性，只需把全部刀同时切到极限，证明
\(K_\infty\) 容纳
\(\mathscr W\)。下两节的关键是允许同一条路径的两个备选摆法分别由不同的
\(q\) 卡住。

\subsection{3 把一次摆法对全部方向的要求压到一个最大值}

用上篇的 \(w_i,t_i,L,T,\Delta\)。设两尾向相反的侧边伸出。取顺序
\((i,j)\)，左尾向上，右尾向下。令 \[
 J(q,\theta)=a(q)\cdot R_\theta w_i,\qquad
 J_R=b\cdot R_\theta w_j,\quad
 X_A=\max_{k\le q\le q_c}\{H(q)+J(q,\theta)\},
\] \[
 Y_A=mX_A-(1,m)\cdot R_\theta w_i
     =\max_q\{mH(q)-qJ(q,\theta)\}.
\] 两式的最大点相同。在 \([-.002,.040]\) 中解 \[
 L\sin\theta=nJ_R-Y_A ,
 \qquad D_{ij}=X_A+L\cos\theta+J_R . \tag{36}
\] 左边减右边是若干严格递增函数的最大值，增速至少
\(.90\)，两端异号。确实 \(q\|a\|+n\|b\|<1.32\)，故各项导数的误差至多
\(.027\cdot1.32\)，而 \(mH<.00042\)。若 \(D_{ij}\le d_0\)，把左接点放在
\((X_A,Y_A)\)，右接点放在
\((X_A+L\cos\theta,nJ_R)\)。后者到右端的水平深度至少为
\(J_R\)。左尾尖贴上面，左接点满足整族下界；右尾与右侧两面相容。

两尾向同一侧时，把它们都摆向下。换成 \[
 J(q,\theta)=a_2(q)\cdot R_{-\theta}w_i,\qquad
 a_2(q)=\frac{(1,q)}{m+q},\qquad Y_A=mX_A.
\] 这时左接点贴上面，左尾尖满足整族下界。其余公式不变。(36) 的解在
\([-.028,.028]\) 内，因 \(nJ_R\le.027n\|b\|\) 且
\(mX_A\le m(.00063+.027\cdot1.10)\)。

两类摆法均确实放进了原多边形的其余各面。在尾上，\(\cos(.64)>1.07\sin(.64)\)
保证相关投影单调。左尾的横坐标不超过 \(.00063+.027(1.26+.002)\) 或
\(.00063+.027(1.10+.028)\)，都小于 \(.036d_0\)。右尾的横坐标不小于
\(.946\cos(.040)-.027\cdot.028>.90d_0\)。在这两个区域，本端两面形成的锥在原
\(D_6\) 内，右端的下边也高于新刀。中间菱形的中点横坐标在 \([.472,.535]\)
内，纵坐标在 \([-.006,.024]\) 内。其另外两顶点相对中点的横纵偏移分别至多
\(.001,.025\)，落在上篇的矩形内，亦满足全部新刀。由凸性即得完整包含。

\textbf{同侧两尾的估计。} 对 (36) 选中一个最大点 \(q\)，置
\(H=H(q)\)、\(J=J(q,\theta)\)、\(s=\sqrt{1-m^2H^2}\)。利用
\(\sqrt{x^2-y^2}\) 在 \(x>|y|\) 上凹，在 \((1,-mH)\) 取切平面， \[
 L\cos\theta
 =\sqrt{L^2-(nJ_R-mJ-mH)^2}
 \le s+\frac{L-1}{s}+\frac{mH}{s}(nJ_R-mJ).
\] 其中 \(H+s\le d_0\)，最后一项小于等于 \(.001T\)，中间一项不超过
\(-T\)。交换两尾后，两次 \(J+J_R\) 的平均值不超过
\(.991T\)。这是因为每个 \(w_i\) 分别在左端、右端出现一次，分别有 \[
 \|a_2(q)+b\|+.028(\|a_2(q)\|+\|b\|)<1.982.
\] 两次的最大点无需相同。故 \(T>0\) 时有一支严格小于 \(d_0\)。\(T=0\)
时直接用单位弦或同一估计。

\subsection{4 不同支撑方向之间的一次项怎样消去}

现在处理相反两尾。两次选择用 \(+,-\) 区分。各取一个最大点
\(q_\pm\)。下文 \(D,\xi,\theta_*,g,\eta\) 等均按该支的 \(q\) 计算。置 \[
 g=\frac{(1-q\lambda)a-(1-n\lambda)b}{2},\qquad
 \eta=\frac{qa-nb}{2},\qquad w=w_1+w_2.
\] 由于 \(D+(1+m\lambda)H=d_0\)，将 (36) 第一式乘 \(\lambda\)
并代入第二式， \[
 D_{ij}-d_0\le
 -D\{L(1-\cos(\theta-\theta_*))+T-\xi\cdot R_\theta w\}
 \ \pm g\cdot R_\theta\Delta. \tag{37}
\] 同方向时只有转角差，现在需要同时支付 \(q\) 的差。使用下列在
\([k,q_c]\) 上的界， \[
 \begin{gathered}
 |\theta_*'|>.94,\quad \theta_*'<0,\quad
 \|(qa)'\|<.89,\quad |H'|<.036,\quad \|\eta\|<.30,\\
 .29<\|g\|<.32,\quad \|g'\|<.94,\quad
                 g\cdot\xi>.63\|g\|.
 \end{gathered}
\] 设 \(r=|q_+-q_-|,\ z=\|\Delta\|\)。对两次实际选中的 \(q\)，用 (36)
的增速下界， \[
 |\theta_+-\theta_-|
 \le \frac{.60z+(.027\cdot.89+.036m)r}{.90}
 \le .67z+.06r .
\] 这里可以固定最大点后再比较，各个固定分支本身有相同的增速下界。

假如两次需求都至少是 \(d_0\)，(37) 中两个不带符号的 \(g\)
投影必一非负一非正。若 \(z>0\)，在 \((q,\theta)\)
的两组数之间作直线插值，必有一点处 \(g\) 垂直于转后的
\(\Delta\)。单位向量 \(g/\|g\|\) 的变化率至多 \(.94/.29\)。把两端各自的
\(\xi\) 固定，仅比较 \(g\) 的方向和旋转，得 \[
 |\det(\xi,R_\theta\Delta)|
 \ge (.63-.94\cdot.035/.29-.042)z>.47z.
\] 由上篇的积分估计，两支尾部损失合计至少 \(.47^2 z^2/.054\)，\(z=0\)
时直接取零。两支转角损失相加，因 \(1-\cos t\ge .49t^2\)
在此范围成立，至少为 \[
 .23(.88r-.67z)_+^2 .
\] 最后两项的合计收益至多 \((.94+.32\cdot.06)rz+.32\cdot.67z^2\)。所以
\[
 \boxed{.23(.88r-.67z)_+^2+\frac{.47^2}{.054}z^2
 \le (.94+.32\cdot.06)rz+.32\cdot.67z^2.} \tag{38}
\] 把 \((x-y)_+^2\) 替换为下界 \(x^2-2xy\)，左边减右边至少是
\(.1781r^2-1.231rz+3.87z^2\)，这是正定二次型。故 \(r=z=0\)。

这就证明了
(35)，还给出取等信息。两支都不优于阈值时，两尾都是同长同斜率的直段，中间也是直段，恰为
(33) 对应的 Z 形，或其极限单位线段。反过来，每一条这样的 Z
形都在自己的方向上被四条线卡住。任何成功摆法都经过同一个
\(p(q)\)。左右端的手性及平移已经在第 1
节全部检验，故这里得到的是对所有成功摆法的强制点。并未断言任意最优容器的每个暴露点都有相同性质。

\subsection{5 弯曲程度与近取等的支撑点}

在 \((k,q_c)\) 上，(33) 的切线斜率为 \(-q\)，曲率半径为 \[
 \mathcal R(q)=-(1+q^2)^{3/2}f''(q).
\]
它处处为正。这段曲边由一族三段折线共同决定。上一阶段研究的另一种曲边出现在极端路径本身，两个现象可以独立出现。

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{30}
\tightlist
\item
  还能给出偏离强制点的定量界。设 \(d=d_0\)，不要求 \(K\) 是按 (32)
  削出来的。在 \(q\in(k,q_c)\) 处令 \(v_0=(-q,-1)/\sqrt{1+q^2}\)，记 \[
   \varepsilon=h_K(v_0)-v_0\cdot p(q),\qquad
   \delta=\min(\arctan q-\arctan k,\arctan q_c-\arctan q).
  \] 则 \[
               \operatorname{dist}(p(q),K)\le\frac{\varepsilon}{\sin\delta}. \tag{39}
  \] 事实上，\(p(q)\) 满足整族支撑预算，由 (31) 知 \(h_{K-p(q)}\)
  在给定法向弧上非负。若其他方向 \(v\) 在弧外，在 \(v_0\) 与 \(v\)
  的短弧上取距离 \(v_0\) 为 \(\delta\) 的方向 \(u\)。写
  \(\gamma=\angle(v_0,v)<\pi\)，则 \[
   \sin\gamma\,u=\sin(\gamma-\delta)v_0+\sin\delta\,v .
  \] 支撑函数的次可加性给出
  \(h_{K-p(q)}(v)\ge-\varepsilon/\sin\delta\)，反向用连续性。取所有方向即得
  (39)。因此若在整个闭子区间上支撑值接近取等，则对应的整段曲边都贴近容器。这个推论需要支撑余量小，单靠相近的面积不能直接代入。
\end{enumerate}

\section{第 13
篇 一刀、多刀和连续边界的精确代价}

\subsection{1 连续极限的面积}

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{34}
\tightlist
\item
  给出一个序关系。原 \(D_6\) 与任意组容许的半平面相交，所得集合总包含
  \(K_\infty\)，而 \(K_\infty\) 本身通过了全部 \(\mathscr W\) 检验。故
  (32)
  是此族在该检验下唯一的最小面积体。严格包含的两个有内点凸体，面积严格不同。由
  \(f''<0\)，(33)
  给出一整段正曲率边界，所以有限多把刀不能取得这个最小值。
\end{enumerate}

记 \(X_{12}\) 为原面 \(4\) 与 \(12\) 交点的横坐标，\(-k_{12}\) 为面
\(12\) 的斜率，\(f_0=f(k)\)。第一步把原面 \(4\) 平移到
\(Y=f_0-kX\)，交点仍在面 \(12\) 内部，删去面积 \[
 B_0=f_0 X_{12}+\frac{f_0^2}2
        \left(\frac1{k-k_{12}}-\frac1{m+k}\right).
\] 这是两个三角形修正过的平行带面积。数值上
\(X_{12}>.036\)，\(f'(k)<X_{12}\)。余下的刀只改动 \(X<X_{12}\)
的部分，整个区间的上边都是 \(Y=mX\)。

当已施加 \([k,q]\) 上的连续刀，最左端为
\(H(q)\)。最后一刀的实际横向作用区间为 \([H(q),f'(q)]\)，这是 \(f\)
严格凹的直接结果。再增加 \(dq\) 时，删去面积的一阶系数为 \[
 \int_{H(q)}^{f'(q)} (f'(q)-X)\,dX=\frac12 C(q)^2.
\] 严格地说，可在每条竖线上取所有下界的最大值，再截于上边。随 \(q\)
增加，除两个断点外，导数在上述区间内为 \(f'-X\)，区间外为零。统一
Lipschitz 界允许积分求导。故 \[
 \boxed{A_\infty=|K_\infty|=|D_6|-B_0-\frac12\int_k^{q_c} C(q)^2\,dq,}
\] \[
 \boxed{.2436657581294<A_\infty<.2436657581297.} \tag{40}
\] 这同样是限定切法中所有万能容器的面积下界。对原蚯蚓问题，尚不能将 (40)
用作全局下界，也没有证明 \(K_\infty\) 是万能容器。

\subsection{2 只允许一刀}

给定 \(q\in[k,q_c]\) 时，由 (35) 尽量切到 \(H(q)\)。新刀的作用区间从
\(H\) 到 \[
 b(q)=\min\left(\frac{f(q)}{q-k},\
       \frac{f(q)+(k-k_{12})X_{12}}{q-k_{12}}\right),
\] \(q=k\) 时第一项视为无穷。因为
\(f'(q)\le f'(k)<X_{12}\)，新线不会影响面 \(12\)
之后的其他边。删去面积的导数为 \[
        (b-H)(2f'-H-b)/2.
\] 两项交替时导数仍连续。检验 \(S=2f'-H-b\)，其在 \([k,.313]\)
为正、\([.315,q_c]\) 为负，中间严格递减。对 \(q\ge q_c\) 的一刀，\(q_c\)
的一刀不劣，若 \(q>q_c\) 则严格更优。因此最佳单刀唯一。在根处
\(b=f/(q-k)\)，删去面积为 \(f(b-H)/2\)。

\begingroup\small\begin{longtable}[]{@{}ll@{}}
\toprule\noalign{}
最佳单刀的量 & 严格包围区间 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
混合权 \(t\) & \((.02406511448796,.02406511448798)\) \\
切深 \(c\) & \((.00048580873713,.00048580873715)\) \\
留下面积 & \((.24366727250093,.24366727250094)\) \\
\end{longtable}\endgroup

后文覆盖一切单位曲线的三刀结果严格小于这个单刀极限。因此即使只追求原问题的上界，这里的协同切割也有可证明的价值。

\subsection{3 有限刀的极限常数}

先固定 \(q_0=k<q_1<\cdots<q_N=q_c\)，在各处用临界刀。设留下的面积为
\(A(\mathbf q)\)。有一个精确方差恒等式， \[
 \boxed{A(\mathbf q)-A_\infty
 =\frac12\sum_{i=1}^N\int_{q_{i-1}}^{q_i}
       \left(f'(q)-\frac{f(q_i)-f(q_{i-1})}{q_i-q_{i-1}}\right)^2\,dq.} \tag{41}
\] 事实上按顺序从 \(a=q_{i-1}\) 走到
\(b=q_i\)，新添一刀删去一个三角形，面积为 \[
 \frac{(m+a)(m+b)(H(b)-H(a))^2}{2(b-a)} .
\] 凹性保证新交点落在上一刀仍有效的区间内。连续扫描则删去
\(\int_a^b C^2/2\)。利用 \((f')^2-C^2=((m+q)H^2)'\) 相减，得到
(41)。若未取最后的 \(q_c\)，还需在最后一把刀以后补计 \(\int C^2/2\)
的缺额。

令 \(A_j\) 是用至多 \(j\) 把刀通过 \(\mathscr W\)
检验的最小面积。既允许不取 \(k\)，也允许不取 \(q_c\)。紧性和 (35)
保证最小值存在。有 \[
 \boxed{\lim_{j\to\infty} j^2(A_j-A_\infty)
       =\frac1{24}\left(\int_k^{q_c}|f''(q)|^{2/3}\,dq\right)^3.} \tag{42}
\] 该常数在 \(1.41979\times10^{-6}\) 与 \(1.42011\times10^{-6}\)
之间。一种渐近最优的分布是按 \(|f''|^{2/3}\,dq\)
等质量取点。以弧长写就是仿射弧长测度 \(\kappa^{1/3}ds\)，其中 \(\kappa\)
为曲率。

\textbf{证明。} 先固定两端。任意长度 \(h\) 的小区间上，若 \(b_-,b_+\) 为
\(|f''|\) 的最小、最大值，则 (41) 对应项在 \(b_-^2 h^3/24\) 与
\(b_+^2 h^3/24\) 之间。将方差写成二重积分，再对 \(f'\)
用中值定理即可。等距分割给出 \(O(N^{-2})\)，而 \(b_->.70\)
迫使任一最优分割的最大步长趋于零。因此每项一致地等于该区间
\(|f''|^{2/3}\) 积分的三次方乘
\((1+o(1))/24\)。用三次方凸性得下界，等质量分割取得同样的上界。任意
\(j\) 把刀都能再补两个端点，反过来也可在 \(j\) 把中预留两端。用
\(N=j+1\) 与 \(N=j-1\) 的两项夹逼即得 (42)。\(\square\)

这里的 \(j\) 是新加的容器法向数。早期 \(\pi^3/8\)
极限的变量是路径分段数，两者不能相互代换。

\subsection{4 数值证据如何复查}

本章和上一章共用 (30) 至 (42) 的数据。程序 \texttt{Envelope.py}
从原有理数支撑重算所有量。区间网格为
\(2^{-132}\)，加减、乘除、平方根和立方根向外舍入。输出中的十进制近似仅供阅读，关键包围用严格比较。

\begin{itemize}
\tightlist
\item
  \(q_c\) 用单调性和 85 次二分。求导时置 \(w=u-\lambda v\)，有
  \(v'=ma/(m+q)\)。这里撇号表示导数，与翻面用的向量分开。两次隐微分给出
  \(\lambda',\lambda''\)，再对 \(D+(1+m\lambda)H=d_0\)
  求两次导数。各小区间上直接包围 \(f'',C'\) 及前述内积。\(H'>0\)
  的符号由 \(\lambda/D+mH\) 决定，该量化简为
  \((\lambda+m(d_0D-1))/(D(1+m\lambda))\)，在临界根左侧为正。
\item
  单刀最优性的区间步长取
  \(1/20000\)。验证正号时，若不能确定哪条线相交，用任一交点横坐标上界即可。负号时明确核对与
  \(4\) 相交。中间区间验证 \(S'<-.9\)，其中跨过 \(.313\) 或 \(.315\)
  的小盒也用导数和端点共同判定。最后将根再二分 81 次。
\item
  面积积分取 8192 个等长区间。若 \(C C'\) 在宽 \(w\)
  的区间上取值范围宽度为 \(D_1\)，则中点公式误差至多
  \(D_1w^2/8\)。减去导数范围中点对应的线性项后积分即得。最后未覆盖的二分尾段用长度上界补入。(42)
  的积分则对每个小区间直接求值域，按区间宽度加权。
\end{itemize}

\section{第 14
篇 大幅延长两尾以后，哪一族蚯蚓先挡住削切}

本篇从面 \(4\) 一直走到面
\(7\)。在法向跨度增加约八倍的同时，允许尾长上限增至原来的七倍以上。前面的粗二次估计在这一区间会失效。新的办法是先证明两次摆法的转角次序，利用有利的符号，再以不同的权重相加。

\subsection{1 一个较大的路径族和一整段精确答案}

恢复原九边形 \(P\)，面号仍为 \(0,\ldots,8\)，坐标同 (30)。原面 \(i\)
的下支撑线写作 \(Y=F_i-q_i X\)，\(4\le i\le7\)。特别地， \[
  q_4=k,\qquad q_6\simeq.16296726347935,\qquad q_7\simeq.04963576488958.
\] 把 (32) 的 \(f\) 往左延伸到 \(q_7\)，始终用
\(H=(d_0-D)/(1+m\lambda)\)。\(H\) 可以为负，\(f\) 仍严格凹，\(H\)
仍严格递增。对于 \(q_7\le a_0\le q_6\)，定义 \[
 \boxed{P_{a_0}=P\ \cap
       \bigcap_{a_0\le q\le q_c}\{Y\ge f(q)-qX\}.} \tag{43}
\] 这里 \(P_{a_0}\) 的下标是斜率参数。原面 \(4,5,6\) 和构造 \(D_6\)
的八条加线全部被这些条件蕴含，因为各自的斜率都在区间内，且原截距都严格小于对应
\(f\) 值。所以用 \(D_6\) 替换 \(P\)，答案相同。

以 (25) 的接点、两尾速度和长度约定，定义 \(\mathscr V\) 为原
\(\mathscr W\) 和下列三行的并。每行仍有
\(L+t_1+t_2\le1\)，两接点之间的路径留在 \(A,B,(L/2,\pm L/100)\)
的凸包内。各行内两尾仍可独立弯曲、朝向同侧或异侧。

\begingroup\small\begin{longtable}[]{@{}rrrr@{}}
\toprule\noalign{}
\(L\) 下限 & 每条尾的长度上限 & \(\beta\) 上限 & 异侧时构造角的上限 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(.60\) & \(.20\) & \(.34\) & \(.40\) \\
\(.70\) & \(.15\) & \(.48\) & \(.27\) \\
\(.84\) & \(.08\) & \(.60\) & \(.14\) \\
\end{longtable}\endgroup

\textbf{同时性定理的扩展。} 在 \(P\) 或 \(D_6\) 上，任取法向参数
\(q\in[q_7,q_c]\) 的半平面 \(Y\ge z(q)-qX\)
求交，不限制数量。所得容器可以放入所有 \(\mathscr V\) 的充要条件是 \[
                  \boxed{z(q)\le f(q)\quad\text{在每一所取方向上}.} \tag{44}
\] 因此在只允许 \([a_0,q_c]\) 这一段法向的族中，\(P_{a_0}\) 是对
\(\mathscr V\)
的唯一面积最优解。每个保留的临界方向都对应一条迫使所有摆法通过 \(p(q)\)
的三段折线，在右端退化成线段。整个光滑段可以由一族折线迫出。

\textbf{必要性还有更一般的含义。} 只要 \(K\) 落在
\(Y\le mX,\ Y\le n(d_0-X),\ Y\ge-l(d_0-X)\) 三条线之内，且容纳
\(\mathscr V\)，就有 \[
 h_K(-q,-1)\ge-f(q)\qquad(q_7\le q\le q_c).
\] 全局应用时三线和法向族一同刚体运动。切勿从这一段支撑下界直接推出任意
\(K\) 均包含 (43)。在 (44) 所限定的切法中才有这个包含关系。

\subsection{2 追踪翻面后的另一次切换}

对于 \(q\ge k\)，必要性沿用 (31)。只讨论 \(q_7\le q\le k\)。仍取 (31) 的
\(t_*,\beta_*,\theta_*,\xi,L\)，写 \(t=t_*\)。有
\(0<t<.191,\ L>.618\)。若 \(t\ge.15\)，则 \(\beta_*<.34\)，其余情形
\(\beta_*<.48\)，故路径属于 \(\mathscr V\)。

在四线框内，上下交点的横坐标依次为 \(nd_0/(m+n)\) 和
\(z=(f+ld_0)/(q+l)\)。高度 \(mnd_0/(m+n)+l(d_0-z)<.8L\)，因此只用考察
\(|\sin\theta|\le.8,\cos\theta\ge.6\)。沿用 (28) 和它的错位版本，令
\(h=-mH\)，水平预算为 \(d_0-H\)。两手性对应的数据 \((U,V,e_0)\) 依次为
\[
 (u,v,h),\qquad (u',v',-h),\qquad
 u'=(u_1,v_1),\quad v'=(u_2,v_2).
\] 设 \(r=R_\theta(c,s)\)，\((c,s)=R_{-\theta_*}\xi\)。切换量为
\(E=t V\cdot r+e_0-L\sin\theta\)， 水平需求下界为 \[
 L\cos\theta+tU\cdot r+\max\{E/a_1,-E/a_2\},
\] 其中第一手性用 \((a_1,a_2)=(m,n)\)，第二手性用 \((n,m)\)。逐区间检查
\(.6L>t\|V\|\)，故切换量严格递减。两端异号，两端需求都超过预算。各分支常数项绝对值小于
\(.06\)，仍只须另验切换点。

第一手性照旧在 \(\theta_*\) 取等。第二手性令 \[
 Z=L-t(v'_2c-v'_1s),\quad A=t(v'_1c+v'_2s),\quad B=mH,\quad W=\sqrt{Z^2+A^2-B^2}.
\] 切换方程 \(Z\sin\phi-A\cos\phi=B\) 的解为 \[
 (\cos\phi,\sin\phi)=\frac{(ZW-AB,AW+ZB)}{Z^2+A^2}.
\] 直接验证其在允许区间内，且
\(L\cos\phi+t u'\cdot R_\phi(c,s)>d_0-H+.003\)。这次余量沿整段都为正。故只有第一手性的四点同时贴线能够成功。再压低支撑值即失去该摆法。必要性得证。

\subsection{3 两个最大点的先后顺序}

充分性只需处理 \(P_{q_7}\)。先考虑新加入的三行及异侧两尾，沿用 (36)
的摆法，把最大值区间改成 \([q_7,q_c]\)。设 \[
 F_{ij}(\theta)=L\sin\theta-n b\cdot R_\theta w_j
  +\max_q\{mH(q)-q a(q)\cdot R_\theta w_i\}.
\] 在 \([-.002,\theta_{\max}]\) 上它严格递增，因为
\(L\cos\theta>.55\)，其余导数的绝对值至多
\(.20\cdot1.32\)。左端为负。右端只须拿 \(q_7\)
一项来估计，所需支付的量不超过 \(.902t_j+.084t_i+.0335\)，严格小于各行的
\(L\sin\theta_{\max}\)。

两个解记为 \(\theta_+,\theta_-\)，各取一个达到最大值的参数
\(p,q\)，交换标号使 \(p\le q\)。记 \[
  G=\|g\|,\quad \varphi=\arg g,\qquad
  e(\theta)=(\cos\theta,\sin\theta),\qquad \psi_i=\varphi(q_i')-\theta_i,
  \quad(q_+',q_-')=(p,q).
\] 本节使用的界为 \[
 \begin{gathered}
 .77<\varphi<1.28,\quad .398<\arg\xi<.50,\quad
 -.22<\arg(nb-qa)<.13,\quad \varphi'>0,\quad \theta_*'<0,\\
 \boxed{\sqrt{G(p)G(q)}\,(\varphi(q)-\varphi(p))
   \le .75(\theta_*(p)-\theta_*(q)).} \tag{45}
 \end{gathered}
\]
最后一式是一条两参数不等式。后面给出整数验证。单独取两个导数的全局最坏界会损失太多。

假设两次水平需求同时达到或超过 \(d_0\)。由 (37)，若
\(z=\|\Delta\|>0\)，则 \[
        e(\psi_+)\cdot\Delta\ge0\ge e(\psi_-)\cdot\Delta.
\] 比较同一 \(\theta\) 下的
\(F_{12}-F_{21}\)，它夹在以下各值的最小值和最大值之间， \[
                   (nb-r a(r))\cdot R_\theta\Delta,\qquad q_7\le r\le q_c.
\] 这是两项最大值之差的直接估计。

若 \(\psi_+<\psi_-\)，则有 \(\psi\in[\psi_+,\psi_-]\) 使得
\(\Delta=-zJe(\psi)\)，这里 \(J\) 是逆时针直角旋转。若
\(\psi_+>\psi_-\)，就取相反符号。角差小于
\(\pi\)，所以这两种判定也覆盖恰有一个投影为零的情况。在
\(\theta=\theta_+\) 或 \(\theta_-\) 时， \[
 .77-.402<\psi+\theta<1.28+.402.
\] 此角减去 \(\arg(nb-ra)\) 严格在 \((0,\pi)\) 内。因此第一种情形必有
\(F_{12}>F_{21}\)，即 \(\theta_+<\theta_-\)。第二种情形必有
\(\theta_+>\theta_-\)，与 \(\varphi(p)\le\varphi(q)\)、\(\psi_+>\psi_-\)
矛盾。两 \(\psi\) 相等时两个投影都为零，(37) 要求损失同时为零。此时
\(w_1,w_2\) 均沿 \(R_{-\theta_+}\xi(p)\) 非负共线，因
\(g(p)\cdot\xi(p)>0\) 得 \(\Delta=0\)。

这给出了真正有用的次序。\(z>0\) 时必有 \[
 \boxed{p<q,\quad\theta_+<\theta_-,\quad
 0<\psi_--\psi_+\le\varphi(q)-\varphi(p).} \tag{46}
\] 此外 \(\psi+\theta_\pm\) 均落在 \([\varphi(p),\varphi(q)]\)
中，故两支都有 \(|\det(\xi,R_\theta\Delta)|\ge \cos(.882)z>.63z\)。

令 \(r=\theta_*(p)-\theta_*(q)>0\)。把两式 (37) 分别除以 \(G(p),G(q)\)
再相加。右侧两项的总收益不超过
\((\psi_--\psi_+)z\)。转角偏差之差的绝对值至少为
\(r\)，因为实际转角和理想转角的次序恰相反。用
\(1-\cos x\ge.49x^2\)，以及带权 Cauchy 不等式和 (27) 后的积分估计，得到
\[
 \frac{.49Lr^2}{G(p)+G(q)}
 +\frac{.63^2 z^2}{2T}
       \left(\frac1{G(p)}+\frac1{G(q)}\right)
 \le \frac{.75rz}{\sqrt{G(p)G(q)}} .
\] 左边用算术几何平均不等式，系数至少为
\(\sqrt{.98\cdot .63^2\cdot .60/.40}>.75\)，矛盾。若 \(z=0\)，(37)
直接给出至少一支可行，且两支都卡紧只可能是早先的对称 Z
形或单位线段。这就解决了异侧情形。

\subsection{4 同侧两尾和剩余各面的核对}

两尾都摆向下。沿用 (36) 后的 \(a_2(q)\) 和
\(Y_A=mX_A\)，仍对整个区间取最大值。上表各行可分别取
\(|\theta|\le.33,.22,.12\)。左端和右端异号，因
\(nJ_R\le.902t_j\)，\(mX_A\le m(.00063+1.401t_i)\)。

对一支，取其最大点 \(q\)。忽略 \(L\cos\theta\) 相对于 \(L\)
的节省，交换两尾后相加，就可以把同一条尾在左、右的贡献归为一项。故 \[
 D_{12}+D_{21}\le 2+\sum_{i=1}^2\{H(q_i')+
               t_i(\|a_2(q_i')\|+\|b\|-2)\}.
\] 在 \(t=0\) 和 \(t=.20\) 处验证，便得到整段上的 \[
 H(q)+t(\|a_2(q)\|+\|b\|-2)\le d_0-1+10^{-7}-.001t .
\] 因此 \(T>.0002\) 时已严格成功。若 \(T\le.0002\) 且 \(L<.946\)，直接由
\(L+.00063+1.401T<d_0\)。余下的情形可用前篇对 \(\mathscr W\)
的同侧估计。这里以及对原 \(\mathscr W\) 的异侧情形，最大值只需取
\([.289,q_c]\)。确实 \(f'(.289)>.03575\)，当 \(X<.03575\) 时所有更小
\(q\) 的下界都弱于 \(.289\) 的下界，而旧构造用 \([.289,q_c]\)
计算后，左尾各点的横坐标均小于
\(.0348\)。在这段稍宽的区间，所需的同侧范数上界 \(1.982\)
仍成立，\(-.00009<H<.00063\)，\(H+\sqrt{1-m^2H^2}\le d_0\)。异侧可直接用本篇的次序证明。

\textbf{核对整条路径。}
以下细节防止把四线框中的可行摆法误作九边形中的摆法。取 \(D_{ij}\le d_0\)
的一支。所有尾巴的实际斜角绝对值至多
\(.75\)，\(\cos(.75)>1.07\sin(.75)\)，因此在本端各条约束上的投影单调。异侧左尾是接点受下线限制、尾尖受上线限制；同侧左尾二者反过来。右尾始终是接点受上线限制、尾尖受下线限制。由
\(X_A\) 的最大值定义和 \(d_0-X_B\ge J_R\)，每条线均已满足。

\begin{itemize}
\tightlist
\item
  左尾横坐标在 \([0,.35]\) 内。异侧时上界用
  \(.00063+.20(1.681+.002)\)，同侧时用 \(.00063+.20(1.401+.33)\)。下界由
  \(q_c\) 与面 \(3\) 直接给出。在这段内，上方最紧的是面 \(3\)。下界
  \(f(q_7)-q_7X>-.054\) 已高于面 \(8\)。
\item
  右尾有 \(X>.55\)。异侧用 \(.60\cos(.40)-.20\cdot.002\)。同侧若
  \(\theta<0\)，则
  \(mX_A=nJ_R-L\sin\theta\ge L|\sin\theta|\)，足以补偿尾巴向左的位移。两种情形
  \(Y\le nJ_R<.182\)，故上方其余三面也满足。因
  \(X>f'(q_7)\)，所有下刀中最紧的是 \(q_7\)，且其下界低于面 \(8\)。
\item
  由两端的严格余量，中间菱形也在内。具体说，面 \(8\)
  在左接点的垂直余量大于 \(.028\)，每条新刀在右接点大于 \(.06\)。面
  \(0\) 在左接点、面 \(1,2,3\) 在右接点的法向余量均大于
  \(.03\)。故各面在中点的法向余量均超过 \(.01\)。对较宽的原
  \(\mathscr W\) 菱形，仍用前篇的中间矩形，\(X\ge.45d_0\)
  时最紧的下刀也低于 \(-.04d_0\)。
\end{itemize}

由凸性得到了全部曲线的包含，(44) 得证。

\subsection{5 从面积极值反过来判断路径族的不足}

令 \(P^*(a_0)\) 只保留面 \(0,1,2,3,7,8\) 及首刀 \(Y=f(a_0)-a_0X\)。记
\(x_{78}\) 为原 \(7,8\) 两面交点的横坐标。若首刀在 \(x_{78}\)
已经不低于面 \(7\)，则其右端与面 \(8\) 相交，否则与面 \(7\)
相交。两种情况右端横坐标分别为 \[
 b(a_0)=\frac{f(a_0)+ld_0}{a_0+l}
 \quad\text{或}\quad
 b(a_0)=\frac{f(a_0)-F_7}{a_0-q_7}.
\] 在 \(X=.268\) 处，首刀总是高于面 \(7,8\)。这可用 \(f'(q_7)<.268\)
及端点直接核对，程序实际从 \(q_7\) 取值。因此
\(b(a_0)>.268>f'(a_0)\)。扫描公式 (40) 推广为 \[
 \boxed{|P_{a_0}|=|P^*(a_0)|-\frac12\int_{a_0}^{q_c}C(q)^2\,dq,\qquad
 \frac{d}{da_0}|P_{a_0}|=\frac12\big(b(a_0)-f'(a_0)\big)^2.} \tag{47}
\] 第二式也可以直接对 \([f'(a_0),b(a_0)]\)
上的下边界求导得到。由此看出面积严格递增。

\begingroup\small\begin{longtable}[]{@{}rrr@{}}
\toprule\noalign{}
首刀 \(a_0\) & 留下面积的严格下界 & 严格上界 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(q_6\) & \(.24365206127\) & \(.24365206134\) \\
\(.15\) & \(.243299037\) & \(.243299039\) \\
\(.13\) & \(.242728528\) & \(.242728530\) \\
\(.11\) & \(.242163231\) & \(.242163233\) \\
\(.10\) & \(.241880502\) & \(.241880504\) \\
\(.09\) & \(.241596396\) & \(.241596398\) \\
\(q_7\) & \(.24040782060\) & \(.24040782090\) \\
\end{longtable}\endgroup

这给出一个严格的分离。最后一行比本稿下界 \(.2417\) 还小，且差值大于
\(.00129217\)。尽管 \(\mathscr V\)
中包含真正弯曲的尾巴和中间段，它仍不能代替全部三段折线。还可以更早找出失败点。

\textbf{单条双圆弧检验。} 后文的双圆弧证明给出面 \(6,7\)
的平均法向上切深必须严格小于
\(.000453318272\)，法向取原有理数行的平均，不另归一化。令
\(B_i=-N_{i,Y}\)，\(q_m=(B_6q_6+B_7q_7)/(B_6+B_7)\)，\(F_m\) 同理。在
\(.159\le a_0\le.16\) 时 \(q_7<q_m<a_0\)，首刀与面 \(7\)
相交，故此方向的实际切深为 \[
 \frac{B_6+B_7}{2}\left[f(a_0)-F_m+(q_m-a_0)b(a_0)\right].
\] 它严格递减，因为 \(b'=(f'-b)/(a_0-q_7)<0\) 且该交点在固定面 \(7\)
上。令它等于上述有理数阈值，唯一根 \(a_U\) 满足 \[
 .1592099164540128<a_U<.1592099164540131,\qquad
 \boxed{.24355444453<|P_{a_U}|<.24355444460.} \tag{48}
\] 由嵌套性，\(a_0\le a_U\)
时全被同一条蚯蚓排除。该见证的长度上界严格小于一，因此也存在足够细的有限折线反例。这个端点属于特定检验，未称它是首次失去万能性的参数。后文将给出使用许多方向而更强的联合检验。

\subsection{6 验证细节}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  先运行 \texttt{Envelope.py}，再运行 \texttt{Whole.py}。新增部分把
  \([q_7,k]\) 等分 4096
  份，逐项检验两种手性、切换位置、曲率、临界臂长和各面位置。面积积分沿用
  (40) 的中点误差，在表中各分界间隔 \(I\) 分成
  \(1+\lfloor65536|I|\rfloor\) 等份。首刀临界值以 60 步二分包围。
\item
  \texttt{TwoSides.py} 将 \([q_7,.327626]\) 等分成 256 格，每格再取 32
  个小格。用角度的导数
  \(\varphi'=\det(g,g')/\|g\|^2,\ -\theta_*'=-\lambda'/D^2\)，为每一格
  \(i\) 求出 \(\varphi'\) 上界 \(b_i\)、\(-\theta_*'\) 下界 \(a_i\) 和
  \(G\) 上界 \(c_i\)。角度本身用有理三角函数上下界比较。
\item
  对 \(p,q\) 所在的格 \(i,j\)，把 \(40\sqrt{c_ic_j}\,b_k-29a_k\)
  在中间整格相加，两个端格只加正部。所得结果均非正，格内情形另行逐格验证。乘回格长并积分即得
  (45)，实测用的系数为 \(29/40=.725\)，比 (45) 还强。共需 32896
  组比较，涵盖相邻格和任意近的两个参数。验证不以采样值代替格内上界。
\end{enumerate}

\section{第 15
篇 两种不同的蚯蚓何时会迫使同一个支撑点}

这篇研究共同取等之后的形状。先让两种三段折线恰好卡住同一个点，再改变允许的臂长。最优边界随之产生两个有正长度的直边。在这个模型中可以严格算出出现直边的临界值和面积变化的首项。

\subsection{1 临界值及其几何含义}

沿用 (43) 的切法，允许从 \(P\) 在整个 \([q_7,q_c]\) 上加任意多把刀。令
\(\mathscr V(t)\) 是前篇 \(\mathscr V\) 和下列路径的并， \[
  L\ge .58,\quad t_1,t_2\le t,\quad
  \beta\le .30,\quad L+t_1+t_2\le1.
\] 中段仍留在半高 \(L/100\)
的菱形内。两尾形状、是否同侧均自由。记容纳这一族所需的最小面积为
\(A(t)\)。这是一个受限极值问题。

\textbf{定理。} 存在一个由代数方程刻画的 \(\tau\)，满足 \[
 \boxed{.208662391502539<\tau<.208662391502542.} \tag{49}
\] 当 \(0\le t\le\tau\) 时，唯一最优体仍是 \(P_{q_7}\)，面积在
\(.24040782060\) 与 \(.24040782090\) 之间。任何 \(t>\tau\)
都使这个容器失败。在 \(\tau\)
处，有两种不同的三段蚯蚓，所有成功摆法都必须经过同一暴露点， \[
 q_*\simeq.0885127886150972,\qquad
 p_*=(.2283273522541\ldots,-.0465045919928\ldots).
\]

\begingroup\small\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2143}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2857}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2857}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2143}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
路径
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
两臂各长
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
臂角 \(\beta\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
迫使接触该点的部位
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
对称 Z 形 & \(.1665220796324\ldots\) & \(.17783627\ldots\) &
左臂接中段的折点 \\
对称 U 形 & \(\tau\) & \(.11448482\ldots\) & 左臂的自由端 \\
\end{longtable}\endgroup

令 \(\varepsilon=t-\tau\downarrow0\)。有严格极限 \[
 \boxed{\lim_{\varepsilon\downarrow0}
 \frac{A(\tau+\varepsilon)-A(\tau)}{\varepsilon^{3/2}}
 =C_*,\quad .04832472645052<C_*<.04832472645055.} \tag{50}
\] 在充分小的正 \(\varepsilon\)
上，唯一最优体的这段边界由两段旧曲线、一段新曲线和连接处的两条直边组成。两条直边长度均为
\(\sqrt{\varepsilon}\)
阶。下面的证明同时解释为什么把尾巴弯起来或者改成不等长，并不会提早触发这个变化。

\subsection{2 同侧两尾共享一个转角平均值}

以下令 \(t\le.209\)。先处理异侧。上篇的次序证明可取
\(-.002\le\theta\le.43\)。确实 \[
 .58\sin(.43)>.209(.902+.084)+.0335,\qquad
 .58\cos(.43)>.209\cdot1.32 .
\] (46) 的符号判断中将 \(.402\) 改为 \(.432\)，结论不变。用 (45)
的实际验证值 \(.725\)，相应的算术几何平均系数为
\(\sqrt{.98\cdot.63^2\cdot.58/.418}>.725\)。 各异侧路径都能放进
\(P_{q_7}\)。

同侧的角度区间改为
\([-.35,.35]\)。\(m(.00063+.209\cdot1.401)<.58\sin(.35)\)，\(.902\cdot.209<.58\sin(.35)\)，故存在解。固定每一
\(q\) 的切换方程仍严格单调，因为
\(.58\cos(.35)>.209(m\cdot1.401+.902)\)。两类构造都可使用上篇剩余面检验，将左侧横坐标上限放宽到
\(.368\)，右侧下限改为 \(.526\)，右侧高度上限改为
\(.189\)，左下角纵坐标下限改为 \(-.055\)。左侧对面 \(8\) 的余量仍大于
\(.025\)，右侧对新刀的余量仍大于
\(.06\)。这些数值也适用于后文向外放松下刀的微小变动。

回到同侧的 (36)。可将各尾长度替换为 \(r_i=\|w_i\|\le t_i\)，写
\(w_i=r_i e(\beta_i)\)。\(L+r_1+r_2\le1\)。取任意实数 \(k'\)，引入 \[
 \begin{aligned}
 F(\sigma,k')&=\cos\sigma-k'\sin\sigma,\qquad
 a_2(q)=(1,q)/(m+q),\\
 M(q,\sigma,k')&=\|(1-mk')R_\sigma a_2(q)
                          +(1+nk')R_{-\sigma}b\|,\\
 \mathcal J(q,\sigma,k',r;H)&=(1-2r)F(\sigma,k')+
                (1-mk')H+rM(q,\sigma,k')-d_0 .
 \end{aligned} \tag{51}
\] 最后一个参数省略时 \(H=H(q)=f(q)/(m+q)\)，对 \(q\) 求导时也对
\(H(q)\) 求导。\(k'\) 是独立的乘子。

设两种尾序的解为 \(\theta_+,\theta_-\)，左端的最大点分别为
\(q_1',q_2'\)。取 \(\sigma=(\theta_++\theta_-)/2\)，只要
\(F(\sigma,k')>0\)，就有 \[
 \boxed{D_{12}+D_{21}-2d_0\le
   \mathcal J(q_1',\sigma,k',r_1)+
   \mathcal J(q_2',\sigma,k',r_2).} \tag{52}
\] 在每支水平需求上加
\(k'(nJ_R-mX_A-L\sin\theta)=0\)。同一条尾出现两次，两个系数向量的夹角只用到
\(\theta_++\theta_-\)，其和的模恰为 (51) 的 \(M\)。中段对应的和为
\(2LF(\sigma,k')\cos((\theta_+-\theta_-)/2)\)。放大到 \(2(1-r_1-r_2)F\)
即得 (52)。

\subsection{3 临界方程和全部同侧路径的估计}

取下面四式的一个局部唯一解， \[
 \mathcal J=\mathcal J_q=\mathcal J_\sigma=\mathcal J_{k'}=0,
 \quad(q,\sigma,k',r)=(q_*,\sigma_*,k_*,\tau). \tag{53}
\] 其中
\(\sigma_*\simeq.04509364689684,\ k_*\simeq-.06391598182559\)。下文第 8
节给出存在性、局部唯一性和区间界的验证。用 \(\tan\sigma\)
替换角度，所有式子只需四则运算和平方根。

固定 \(k'=k_*\)。\(F>0\)。在 \([q_7,q_c]\times[-.35,.35]\)
上，\(r=\tau\) 和 \(r=.18\) 时的 \(\mathcal J\) 对 \((q,\sigma)\) 的
Hessian 均负定。前者由 (53) 知最大值为零，且只在指定点达到。后者在
\((.129,.0407)\) 的值小于 \(-.0038\)，两个偏导数绝对值均小于
\(.001\)。用切平面给出严格负的全域上界。由 \(\mathcal J\) 对 \(r\)
仿射，在 \(.18\le r\le\tau\) 间已得到所需非正性。

若 \(r_1,r_2\le.20\)，前篇同侧证明仍适用。原先 \(T\) 很小时的分支可使用
\(r_1+r_2\) 及等效直尾，尖端与接点不变，单调投影的论证不变。若较大者超过
\(.20\) 而较小者不超过 \(.18\)，把较短的放左边。各 \(q\) 均有 \[
 H(q)+.18(\|a_2(q)\|-1)<.028,
\] 故总需求至多 \(1+.028-.20(1-.843)<d_0\)。于是 (52) 证明了
\(\mathscr V(\tau)\) 的整体容纳。

如果两个次序的需求都至少为 \(d_0\)，则除去 \(r_1=r_2=0,L=1\)
的单位线段，在本篇新加入的同侧族中，必须同时有
\(r_1=r_2=\tau,\ L=1-2\tau,\ q_1'=q_2'=q_*,\ \theta_+=\theta_-=\sigma_*\)。取等还要求
\[
 e(\beta_*)=\frac{(1-mk_*)R_{\sigma_*}a_2(q_*)+
                          (1+nk_*)R_{-\sigma_*}b}{M(q_*,\sigma_*,k_*)}.
\] 这里 \(\beta_*\) 是本篇 U 形的臂角。因
\(r_i=t_i\)，两臂都是直段。中段也只能是直段。此结论只谈同侧族，异侧 Z
形的等号仍然保留。

\subsection{4 U
形的必要性以及两条路径共点}

令 \(a_2=a_2(q)\)，对称 U 形的尾长为 \(r\)，中段为 \(L=1-2r\)。在姿态
\(\theta\) 下令 \[
 J_L=r\,a_2\cdot e(\beta-\theta),\qquad
 J_R=r\,b\cdot e(\beta+\theta),\qquad
 E=nJ_R-mJ_L-mH-L\sin\theta .
\] 由 (28) 同一平移消元，必要条件为 \[
 d_0-H\ge L\cos\theta+J_L+J_R+
 \max\{E/\max(m,l),-E/\max(n,q)\}.
\] 这次两个接点都要和各自上边比较，两个尾尖都和下边比较。第二手性把斜率
\((m,q,n,l)\) 换成 \((q,m,l,n)\)，同时把独立的高度差 \(-mH\) 换成
\(+mH\)，水平预算不变。因为 U 形左右对称，考察 \(\cos\theta\ge0\)
的两种情况即已完备。

在 (53) 的解处，框高小于 \(.48\)。对
\(|\sin\theta|\ge.6\)，路径的垂直跨度至少为 \[
 (L+r\sin\beta)|\sin\theta|+r\cos\beta\cos\theta>.50 .
\] 用第一象限正弦余弦线性组合的两个端值检验即可。其余部分两手性的 \(E\)
都严格递减，在两端异号，水平代价在两端均严格超过预算。每个无切换分支的水平代价减去绝对值小于
\(.06\) 的常数后，是正弦、余弦的一次组合。沿用 (28)
的端值论证，若两端严格超过预算，则内部也严格超过预算。第二手性的切换角的正弦在
\((-.05,-.04)\)，需求超过预算至少
\(.03\)。上述判断均有严格余量，在参数小邻域上继续有效。

对第一手性，用最大向量 \(e(\beta_*)\) 对 (51)
的范数求导，\(\mathcal J_{k'}=0\) 恰好表示 \(E=0\)。因此第一手性在
\(\theta=\sigma_*\) 切换，\(\mathcal J=0\)
表示水平需求也恰好取等。两尾尖与两个接点的四条支撑线都被迫贴紧。左尾尖的横坐标为
\[
 H+J_L-r\sin(\beta_*-\sigma_*)=H+(m+q)H'=f'(q),
\] 其中第二个等号正是 \(\mathcal J_q=0\)。所以它与对称 Z
形接点恰好相同。这是对每一种成功摆法的结论。

\subsection{5 临界点以后，支撑预算取两个函数中较小的那个}

把 (51) 中最后的 \(H\) 视为独立变量。对 \((q,t)\) 在 \((q_*,\tau)\)
的小邻域内，求解 \[
  \mathcal J=\mathcal J_\sigma=\mathcal J_{k'}=0,\qquad
   r=t,\quad H=H_U(q,t).
\] 这三个方程对 \((H,\sigma,k')\) 的行列式为 \(1-mk_*\) 乘以
\(\mathcal J\) 的 \((\sigma,k')\) 子 Hessian 的行列式，后者小于
\(-.30\)。故隐函数实解析。写
\(f_U(q,t)=(m+q)H_U(q,t)\)。每一个这样的参数对定义一条 U 形，把 (53)
后的单位向量换用相应的 \((q,\sigma,k')\) 即得臂角。

对于附近的 \(t\)，有 \(t<.209\) 且 \(1-2t>.58\)。第 4
节的严格比较仍成立。故 \(H_U\) 对应的四线框迫使这条具体 U
形四点贴线。若把下线再上移，单靠这条路径就能否决。于是这个邻域内的每条刀都须满足
\(z(q)\le f_U(q,t)\)。和 (44) 合起来，定义 \[
 f_t(q)=
 \begin{cases}
  \min(f(q),f_U(q,t)),&q\in I,\\
  f(q),&q\notin I ,
 \end{cases}\qquad
 K_t=P\cap\bigcap_{q_7\le q\le q_c}\{Y\ge f_t(q)-qX\}, \tag{54}
\] 其中 \(I\) 是以 \(q_*\) 为内点的一个充分小的固定闭区间。下面会看到
\(I\) 两端附近实际选取 \(f\)，因而定义与具体端点无关。

记 \(g(q,t)=f(q)-f_U(q,t)\)，并且所有下式导数都在 (53) 计算，以
\(v=(\sigma,k')\) 记两个变量。由隐微分， \[
 \begin{aligned}
 &g(q_*,\tau)=g_q(q_*,\tau)=0,\\
 A&=g_t=\frac{m+q_*}{1-mk_*}\mathcal J_r,\qquad
 B=-\frac12g_{qq}
   =-\frac{m+q_*}{2(1-mk_*)}
   \left(\mathcal J_{qq}-\mathcal J_{qv}\mathcal J_{vv}^{-1}\mathcal J_{vq}\right).
 \end{aligned} \tag{55}
\] 这里使用已经代入 \(H(q)\) 的导数。可验 \[
 A\simeq .1217208365390,\quad B\simeq .4332212947254,\quad
 C=-f''(q_*)\simeq .9949649463115,\qquad C-2B>.1285.
\] 所以 \(f_U\) 在邻域内严格凹，\(g\) 对 \(q\) 也严格凹。在 \(\tau\)
时只有 \(q_*\) 一点相切，在充分小的正增量后恰好出现两个交点。\(f_t\)
是凹函数，它的每一条新支撑线都真正生效。特别地，\(g(q_*,t)>0\)，故
\(P_{q_7}\) 失去上述 U 形，任意更大尾长上限也不再可行。

\subsection{6 证明 (54)
真的容纳全部允许路径}

这一步要排除一条不对称路径分别在两个不同方向上失败。只需考虑同侧新族。\(K_t\supset P_{q_7}\)，所以前面的严格估计允许只考虑
\(\max r_i>.20,\min r_i>.18\)。

作反证。假设沿 \(t\downarrow\tau\) 的某列，两次按 (36)
构造的水平需求都严格超过 \(d_0\)。取参数子列，包括达到两个最大值的
\(q\)。\(f_t\) 一致收敛到 \(f\)，由第 3 节的取等条件，极限一定是临界 U
形，两个 \(q\) 都趋于 \(q_*\)。以下只需在这个状态的邻域内论证。

对单个固定的 \(q,H\)，按同侧规则从 \[
 L\sin\theta=n b\cdot R_\theta w_2-m(H+a_2(q)\cdot R_{-\theta}w_1)
\] 解出切换角，记水平需求为 \[
 \mathcal D(q,H;r_1,r_2,\beta_1,\beta_2,L)
 =L\cos\theta+H+a_2(q)\cdot R_{-\theta}w_1+b\cdot R_\theta w_2 .
\] 这是光滑函数，方程对 \(\theta\)
的导数严格远离零。前述两个实际需求恰好是各自在相应最大点的
\(\mathcal D\)。不要求改变路径后最大点仍旧不变。

先比较对称输入 \(r_1=r_2=t,\ \beta_1=\beta_2=\bar\beta,\ L=1-2t\)。在
\(H=f_t(q)/(m+q)\) 下，它的 \(\mathcal D\) 不超过 \(d_0\)。用定义
\(H_U(q,t)\) 时的乘子 \(k'(q,t)\)，(51)
给出上界。对这个乘子，\(\mathcal J\) 在所考察的小角度邻域内关于
\(\sigma\) 严格凹，最大值在指定解处为零。\(H\le H_U\) 且
\(1-mk'>0\)，所以结论成立。

取
\(\bar\beta=(\beta_1+\beta_2)/2,\ z=(\beta_1-\beta_2)/2,\ x_i=t-r_i\ge0,\ u=1-r_1-r_2-L\ge0\)。把
\(L\) 替换为 \(1-r_1-r_2-u\) 后，在临界状态计算关于 \(r_1,r_2,z,-u\)
的四个偏导，依次记作 \(b_1,b_2,b_3,b_4\)。有 \[
 b_1+b_2>.16,\qquad b_3>.01,\qquad b_4>.99 .
\] 确实，在需求上加 \(k_*\) 倍的切换等式后，对 \(\theta\)
的导数恰为零，因为临界臂角的向量已经实现 (51) 中的范数，而
\(\mathcal J_\sigma=0\)。故求导时可以固定 \(\theta\)。令
\(U=(1-mk_*)R_{\sigma_*}a_2,\ V=(1+nk_*)R_{-\sigma_*}b,\ e=e(\beta_*)\)，便有
\[
 b_1=U\cdot e-F,\quad b_2=V\cdot e-F,\quad
 b_3=\tau\det(e,U-V),\quad b_4=F .
\]

两个次序分别和\textbf{各自同一个方向上}的对称输入比较。令
\(h=x_1+x_2+u+|z|\)，则必须有 \[
 \begin{aligned}
 0&<-b_1x_1-b_2x_2-b_4u+b_3z+o(h),\\
 0&<-b_1x_2-b_2x_1-b_4u-b_3z+o(h).
 \end{aligned}
\] 若 \(h=0\)，对称估计已矛盾。否则除以 \(h\) 取子列极限。两式相加迫使
\(x_i/h,u/h\) 都趋零，故
\(|z|/h\to1\)，又与其中一式矛盾。这就证明了同时充分性。比较中不含任何最大点随路径可微的假设。

所以 (54) 此时恰为唯一最优形状。更一般地，给定任意多把刀，逐把满足
\(z(q)\le f_t(q)\) 就同时充分。所有其余方向可直接留空。

\subsection{7 两条直边的长度和面积变化}

令 \(r_*=\sqrt{A/B}=.53006309278\ldots\)，\(x=q-q_*\)。由 (55)
的解析展开， \[
 g(q,\tau+\varepsilon)=A\varepsilon-Bx^2+
 O(\varepsilon^2+\varepsilon |x|+|x|^3).
\] 两个交点为
\(q_\pm=q_*\pm r_*\sqrt{\varepsilon}+O(\varepsilon)\)。在每个交点，\(f_t'\)
向下跳，跳幅为
\(2\sqrt{AB\varepsilon}+O(\varepsilon)\)。故产生两条长度分别为 \[
             2\sqrt{(1+q_*^2)AB\varepsilon}+O(\varepsilon)
\] 的直边。每条直边上，一端由 Z 形迫出，另一端由 U
形迫出。后者的接点横坐标为 \(\partial_q f_U\)，对
\(\mathcal J(q,\sigma,k',t;H_U)=0\) 求导即得，因为
\(\mathcal J_\sigma=\mathcal J_{k'}=0\)。

置 \(h=f-f_t\)。由于改变只在区间内部，由 (41)
的方差公式或直接对支撑曲线分部积分得 \[
 \begin{aligned}
 A(t)-A(\tau)
 &=\frac12\int_{q_7}^{q_c}(f'^2-f_t'^2)\,dq\\
 &=\int_{q_-}^{q_+}\{-f''h-\tfrac12 h'^2\}\,dq .
 \end{aligned} \tag{56}
\]
这里在两处折点都允许左右导数不同。也可同时用同一网格对两个凹函数作折线插值。各自逐刀删去的三角形面积等于相邻弦斜率平方积分的一半，减去端点的同一个边界项。细化后即得第一式。令
\(x=\sqrt{\varepsilon}\,y\)，除以 \(\varepsilon^{3/2}\)，极限为 \[
 \int_{-r_*}^{r_*}\{C(A-By^2)-2B^2y^2\}\,dy
 =\boxed{\frac43 A\sqrt{\frac AB}(C-B)=C_*}.
\] 新的指数来自支撑差的高度为 \(\varepsilon\) 阶、影响的角宽为
\(\sqrt{\varepsilon}\) 阶。只积分高度会漏掉 (56)
的梯度平方项，给出错误的常数。

\subsection{8 临界方程的严格解}

数值核对见 \texttt{Arms.py} 和 \texttt{TwoSides.py}。前者以 (53)
的四个左端为映射 \(\Phi\)，中心取 \[
 (.088512788615097,\ .045093646896839,\ -.063915981825589,\ .208662391502540).
\] 从各坐标半径 \(10^{-12}\) 的盒开始。令 \(B_0\)
为中心雅可比区间中点矩阵的精确有理逆。对中心 \(x\) 和盒 \(X\) 检验 \[
 \|I-B_0\Phi'(X)\|_\infty<.001,\qquad
 x-B_0\Phi(x)+(I-B_0\Phi'(X))(X-x)\subset\operatorname{int}X .
\] 压缩映射给出盒内唯一解。按所得内包围的中点再取半径
\(10^{-21},10^{-31}\) 的盒。三角函数在 \(|x|<.36\) 上用 30 次 Taylor
多项式和 \(4\cdot10^{-39}\) 余量，区间仍以 \(2^{-132}\) 为网格。对范数
\(M=\|w\|\)，记 \(e=w/M\)，用 \[
 M_i=e\cdot w_i,\qquad
 M_{ij}=e\cdot w_{ij}+\det(e,w_i)\det(e,w_j)/M
\] 计算导数。验证全域凹性时在 \([q_7,.327626]\times[-.351,.351]\)
上递归分盒，两个对角元均负且行列式严格为正才停止。两种臂长共用同一划分，365
个叶盒通过。第 4 节检验只涉及一个四线框，两手性在 \(|\sin\theta|=.6\)
及切换点用同一套上下界。正增量的邻域由连续性给出，未计算它的最大右端点。

\textbf{适用范围。} (49)--(56)
解决了一个允许无限多条支撑线、无限多条可求长路径且两族在同一位置取等的模型。这里的
U 形只有三段。后文中用作更强阻挡的双圆弧路径与本篇的 U
形不同。仅凭这里的临界机制，不能认定原问题的最优体必有这里的曲率或两条直边。

\section{第 16
篇 单一摆法的刚性与解析边界}

第 26
稿第二篇在一阶刚性下证明过有限摆法的段数界，另有一条专用于多边形的论证。本篇补足两种情形。首先，只要临界路径的摆法实质上只有一个，就无需预设一阶刚性。其次，对实解析边界的竞争容器，单一摆法路径只有有限多种，承担不了任何正比例的最优压力。

\subsection{1 把完全相同的拉回容器只算一次}

设 \(K\) 万能，\(\gamma:[0,1]\to\mathbb R^2\) 是不能放进
\(\operatorname{int}K\) 的单位速临界路径。对成功摆法 \(g(x)=Qx+z\)，写
\(C_g=g^{-1}K\)。本篇所说的一个摆法类型，指一个不同的
\(C_g\)。这相当于只除掉容器自身的全等对称，不除掉只属于路径的对称。若
\(\operatorname{conv}\gamma\)
包含于更短路径的凸包，就与临界性矛盾。确实，长小于一的路径先放大到长一，放入后相对容器内点缩回，即可严格放入。

在路径坐标中，接触对是 \((s,u)\)，\(u\) 为 \(C_g\) 在 \(\gamma(s)\)
的单位外法向。称此类型刚性，若 \[
 u\cdot(b+\omega J\gamma(s))\le0\quad\text{对全部接触对}
\] 只允许
\(b=0,\omega=0\)。这里的刚性专指一阶刚性。其余类型称为非刚性。基本平衡组是一份至多四对接触的概率，满足
\[
 \int u\,d\mu=0,\qquad \int u\cdot J\gamma(s)\,d\mu=0.
\] 写
\(F_\mu=\int u\,\delta_s\,d\mu\)，\(c_\mu=\int u\cdot\gamma(s)\,d\mu>0\)。平移原点到
\(C_g\) 内点即可验证正号。

\textbf{定理。} 如果只有一个摆法类型，则 \(\gamma\)
至多三段。若该类型非刚性，至多两段。结论不需要边界光滑。

\subsection{2 刚性和非刚性摆法可以一起处理}

设摆法类型有限。对每一刚性类型任选一个基本平衡组，对每一非刚性类型暂保留全部基本组。则对
\(T=\gamma'\) 在区间外补零所得 \(\widetilde T\)，有 \[
 \boxed{-D\widetilde T\ \in\
  \overline{\operatorname{conv}}\{F_\mu/c_\mu:\mu\text{ 属于所保留的组}\}.} \tag{57}
\] 基本组存在。否则接触的三维向量 \((u,u\cdot J\gamma(s))\)
的凸包不含零，可以严格分离，沿对应刚体速度小动便能进入内部，矛盾。取凸组合时至多四项。

\textbf{证明。} 取任意 \(C^1\) 向量场 \(V(s)\)，对
\(\gamma_e=\gamma+eV,\ e\downarrow0\) 记 \[
 L_e=1+e\ell+o(e),\qquad \ell=\int_0^1 T\cdot V'\,ds .
\] 这是其长度，逐点求导后用控制收敛即可。把 \(\gamma_e\) 放入
\(L_e K\)，取摆法子列极限。把极限摆法拉回，并调整平移量，使得在相应
\(C=C_g\) 中有 \[
 R_{\theta_e}\gamma_e+b_e\subset L_e C,\qquad (\theta_e,b_e)\longrightarrow(0,0).
\] \(C\) 的坐标原点可预先移到内点，平移变化并入
\(b_e\)。若极限类型刚性，则
\(|\theta_e|+|b_e|=O(e)\)。否则取超过此阶的子列，对原接触条件除以运动量取极限，就得到非零的允许速度。

若
\(|\theta_e|=O(e)\)，对选定的任一平衡组代入上述包含，平移和角度一次项均消失，故
\(\langle F_\mu,V\rangle\le c_\mu\ell\)。
这同样覆盖平移速度不有界的情况。

其余情形可取子列使 \(|\theta_e|/e\to\infty\)
且符号固定。此时是非刚性类型。先只旋转原路径 \(\gamma\)，在角度
\(\theta_e\) 下允许平移所需的最小倍率记为
\(p_e\ge1\)。取一份达到该倍率的零合力接触组
\(\mu_e\)，至多三项。它来自平移消元或最小倍率处的紧法向凸包。令
\(a_e=\int h_C(u)\,d\mu_e\)，则 \[
 a_e\le p_e a_e=\int u\cdot R_{\theta_e}\gamma(s)\,d\mu_e
 \le L_e a_e-e\int u\cdot R_{\theta_e}V(s)\,d\mu_e.
\] 极限 \(\mu\) 因此支撑在 \(C\) 的原接触上，仍有
\(\langle F_\mu,V\rangle\le c_\mu\ell\)。关键是它也平衡力矩。

令 \(m(\nu)=\int u\cdot J\gamma(s)\,d\nu\)。由 \(\gamma\subset C\)
和左边不等式， \(\sin\theta_e\,m(\mu_e)\ge(1-\cos\theta_e)a_e\)。
反过来，将极限组 \(\mu\) 用于 \(\gamma_e\) 的包含条件，得
\(\sin\theta_e\,m(\mu)\le (L_e-\cos\theta_e)c_\mu+O(e)\)。 同时除以
\(|\theta_e|\) 取极限便得到 \(m(\mu)=0\)。

所以对任意 \(V\)，右侧保留组中总有一项在 \(V\) 上的值不大于 \(\ell\)。用
\(-V\) 又有另一方向的比较。分离定理即得 (57)，先在 \(C^1\)
的对偶上取弱星拓扑即可。事实上所有 \(c_\mu\)
均至少是一个固定内圆半径，保留组紧，故右端只需这些组上的概率混合。特别地
\(T\)
有界变差，内侧的各个单侧迹都为单位向量，起点和终点在分布导数中都必有非零原子。

\subsection{3 只有一个类型时，非刚性反而更严格}

若刚性，(57) 只剩四个以内的时刻，两个端点均在内，故至多三段。

若非刚性，固定一个非零允许速度。因每个基本组对该速度的功为零，而每一接触上的功非正，所以
\[
             u\cdot(b+\omega J\gamma(s))=0
\] 在每个正权接触上都成立。由 (57)，用乘积法则得到 \[
     D\big((b+\omega J\gamma)\cdot\widetilde T\big)=0 .
\] 在区间外可将 \(\gamma\) 常值延拓。乘积法则中的另一项为
\(\omega JT\cdot T=0\)，由于区间外的值为零，整个标量函数几乎处处为零。

若 \(\omega=0\)，路径在一条直线上。若 \(\omega\ne0\)，把速度写为
\(\omega J(\gamma-O)\)。于是 \[
                     \det(\gamma-O,T)=0 \quad\text{几乎处处}. \tag{58}
\] 在避开 \(O\) 的每个参数区间上，单位向量 \((\gamma-O)/|\gamma-O|\)
的导数几乎处处为零，故路径在同一射线上。访问 \(O\)
的次数有限。否则有访问时刻的单侧聚点，但该点的相应单侧切向迹为单位向量，使靠近该点的短弦不能为零。

若从不经过 \(O\)，由最短性只可能走一条直段。经过 \(O\)
时，各段射线上的最大距离点必须被走到，可把每段缩为必要的直达或折返。若
\(O\) 是全程起点或终点且还被重复访问，首个或最后一个折返可删去一半。若
\(O\)
只在内部被访问，则在第一次和最后一次访问以外，起段和末段各只需从或到最远点。相邻两射线的最远点若不在相反方向，只要还保留另一次对
\(O\) 的访问，就可把这两点间经过 \(O\)
的两段改为直连，凸包不变而长度严格减少。若每对相邻射线都相反，整条路径共线。故非共线时只剩一次访问，路径为两段。证毕。

这个结论还适用于更宽的一种情形。若某份路径平衡分布只使用同一个非刚性类型，无论该路径另有多少其他摆法，(58)
或直线的论证照样成立。

\subsection{4 解析边界下任意有限摆法的段数}

假设 \(\partial K\) 是正则、闭合、实解析曲线，且 \(K\)
不是圆盘。由解析性它不能含有直边。定义 \(B_K\)
为过一个固定点的法线所能对应的最大边界点数，也允许无穷远点代表平行法线。则
\[
                 B_K<\infty .
\] 事实上，取解析周期参数 \(p(s)\)，上述接触点满足 \[
       (b+\omega Jp(s))\cdot Jp'(s)=0 .
\] 把 \((b,\omega)\)
归一为单位向量。这些函数没有一个恒为零，否则曲线在直线上或圆上。若零点数无统一界，取系数收敛子列。极限函数只有有限个零点，每一零点附近某阶导数不变号且远离零。子列在这些小区间上由反复使用
Rolle 定理得到统一的零点数上界，在其余紧集上没有零点，矛盾。

若临界路径有 \(R\) 个刚性类型和 \(F\) 个非刚性类型，且
\(R+F<\infty\)，则 \[
              \boxed{\text{段数}\le 4R+B_K F-1.} \tag{59}
\] 每个刚性类型只需一份四点组。每个非刚性类型的一切基本组均落在至多
\(B_K\) 个拉回位置上，故 (57)
中的时刻力只能支撑在经过这个有限点集时。其他时刻在一条直段的内部，不可能给出凸包极点。按首次访问顺序用弦连接这些极点，若有任何多余绕行，长度就会严格减少而凸包不变。故
(59) 成立。证明说明了为何即使把一个接触点反复经过，也无法逃过段数界。

当 \(K\) 为严格凸的实代数卵形，若它是次数 \(d\) 的不可约多项式 \(P\)
的非奇异实分支，且不是圆，可取 \(B_K\le d^2\)。第二个方程是
\((b+\omega Jx)\cdot\nabla P(x)=0\)，次数至多
\(d\)。它不在原曲线上恒零，故可用平面代数曲线的 Bézout
定理。若担心复不可约性，有实非奇异点的实不可约多项式必复不可约，否则两个共轭因子在实零点同时为零，该点就奇异。

\subsection{5 单一类型在解析最优体上承担零压力}

设 \(K\) 还满足 \(|K|\le.243674\)。其最小宽度 \(w\) 满足 \[
             .438925<w\le 2|K|/\operatorname{diam}K\le.487348 .
\] 这里上界用直径方向的正交宽度和两个三角形。这样的 \(K\) 不可能是圆盘。

\textbf{定理。}
若边界正则实解析，则在所有成功摆法下只有一个拉回容器的临界路径，除刚体运动和参数化外合计只有有限种。在
\(K\) 的位置上，这些路径的可能接触点也只有有限多个。

\textbf{证明。} 由前述结果，路径为一、二或三段。已有的单一类型意味着
(57)
的每一份贡献都取自同一个拉回边界。两端段垂直于边界，每次内部非零转折都满足镜面反射律。确实，速度差为该点唯一外法向的正倍数，且入射和出射速度等长。在严格凸体中，每条直段只有两端可能接触边界。

从任意边界点沿内法线发射，碰壁后继续镜面反射。对每个固定正整数 \(k\)，第
\(k\) 次碰壁前的总路程 \(L_k(p)\) 是起点 \(p\)
的实解析函数。直线与下一碰点的交会总是横截的，因为严格凸体的支撑切线不能再经过另一边界点。故由隐函数定理和反射公式逐次得到解析性，无需处处正曲率。

在最小宽度方向上，两支撑点的连线必垂直于支撑线。这可由宽度关于角度的导数为零得到，严格凸性保证两个支撑点均唯一。由此发射时沿这根弦往返，\(L_k=kw\)。对每一个正整数
\(k\) 都有 \(kw\ne1\)，因为 \(2w<1<3w\)。所以 \(L_k-1\)
不能恒为零，在紧解析边界上只有有限个零点。取 \(k=1,2,3\)
的并即得结论。\(\square\)

若 \(K\) 还是面积局部最优体，由第 26
稿的同时平衡表示，每份单一类型临界记录在聚合压力中所占的总质量必为零。事实上这些记录只能给有限多个位置施压，而光滑严格凸体上压力的位置边缘等于弧长。因此几乎每份贡献都来自至少两个不同拉回容器的路径。沿用第
26 稿的端点结论，至少 \(4|K|\)
的压力必须由\textbf{有多个类型的路径端点}承担。这个强化依赖实解析性。没有由此排除非解析容器或具有无限多个摆法的临界路径。

更一般地，任意固定有限整数
\(k\)，即使路径另有其他摆法，只要这份路径平衡记录实际使用的基本组几乎处处对应同一个拉回容器，并且该路径本身为至多
\(k\)
段的折线，同一论证仍然适用。取可数并可知，若这类解析最优体存在，几乎每一份来自有限摆法类型的路径平衡，都要实际使用至少两种类型。单纯拥有额外摆法而完全不用，不能产生这些压力。

\subsection{6 其他摆法数目任意时，单一类型的力仍不够}

可以删去上一段的有限段数条件。只要同时平衡记录实际使用的基本组几乎处处对应同一个拉回容器，路径便由法向出发、反射、法向终止。唯一还需处理的是有限时间内反射次数会不会无穷。

事实上 \(T\)
有界变差，端点内侧迹存在，起点速度沿内法向。因此有一段时间在内部，速度恒定，直到下一次撞壁。每次撞壁均为横截，速度不能原样通过，否则立即到达外部。速度跳跃和唯一外法向共线，故每次按镜面定律继续，且紧接着有一段内点时间。假设撞壁时刻递增到某个有限极限。撞点收敛，而入射方向也由有界变差收敛。相邻短弦的单位方向必沿极限切线，故在充分靠后的尾段上撞点沿边界弧长严格单向趋近极限点。

沿此行进方向取局部弧长，令 \(\kappa\ge0\)
为曲率。由解析性，在极限点的一侧足够近处，\(\kappa\)
单调或恒定。限制到这段切线转角小于 \(\pi/4\)
的弧。对上一个和下一个弧长间隔 \(a,b\)，公共撞点取参数
\(0\)。上一弦与切线的锐角是下列向量的辐角， \[
 \int_0^a e\left(\int_{-r}^0\kappa(u)\,du\right)\,dr ,
\] 下一弦的相应角度将 \(a\) 换成 \(b\)、内积分换为
\(\int_0^r\kappa(u)\,du\)。二者相等。

若曲率沿行进方向非增，对相同的
\(r\)，后一累积角不大于前一累积角。在同长度上，余弦增大、正弦减小，故下一弦达到相同锐角所需的弧长
\(b\ge a\)。当 \(b<a\) 时只需在共同长度 \(b\)
上比较，再用前一辐角对长度严格递增，即得矛盾。若曲率非减，对同一弦从首尾分别反向计算这两个角度，终点的锐角不小于起点。由反射定律，连续各次的入射锐角不减，不能趋于零。两种情形都不允许有限时间聚集。

因此这类路径仍然是有限反射折线。对所有有限 \(k\) 作可数并就得到 \[
 \boxed{\text{实解析竞争面积的局部最优体上，几乎每份路径平衡必须混合不同摆法类型。}} \tag{60}
\]
这里的``几乎每份''按整体压力分解的外层测度理解。单个基本组仍然来自一个摆法，合力与力矩都在组内为零。必须混合的是长度变分所需的时刻力。实解析性通过弦长函数的零点和局部曲率单调性两次进入证明。

\section{第 17
篇 法向可以分裂，三组接触仍须同时发生}

第 27 稿发现一条被迫取等的三面行，原编号为
\(0,3,8\)。那时法向表有限，且有一条固定基边。本篇用三个方向区间代替三个指定法向。我们得到三种结论。其一，对任意最优容器，从自身确定三个区间，每种成功选择都要在正质量的同一摆法中同时接触这三区间。其二，在第
27 稿十七边形附近，三区间可以直接以 \(0,3,8\)
为中心，而且只需混合面积接近。其三，三组不同宽度之间有一条逐记录的锐不等式。固定模板而不假设混合面积接近的检验放在共同接触权的几何对偶中。所有结论都允许任意曲边、直段与角点。

\subsection{1 一个三角形决定的法向区间}

取任意非退化参考三角形 \(T\)，顶点为
\(v_1,v_2,v_3\)，重心置零，重心坐标函数写成 \[
 \lambda_i(x)=1/3-n_i\cdot x,\quad
 \sum_i n_i=0,\quad
 |\det(n_i,n_j)|=1/(2|T|)\quad (i\ne j).
\] 所以 \(n_i\) 是对应顶点的对边外法向，长度为该高的倒数。记
\(e_i=n_i/|n_i|\)，对边长 \(\ell_i=2|T||n_i|\)。三条开方向区间取为 \[
 P_i=\{u:u\cdot v_i<\min_{j\ne i} u\cdot v_j\}.
\] 它们的分界方向是 \(-e_i\)。记 \[
 A_i(u)=[\min_{k\ne i}u\cdot v_k-u\cdot v_i]_+,\qquad B_i(u)=A_i(-u).
\] 对任意 \(u\ne0\)，按三个投影由小到大记顶点为 \(i,k,j\)，并列任选。有
\(a=A_i(u)\)、\(b=B_j(u)\)、\(u=a n_i-b n_j\)。三个投影的中位数为 \[
 m_T(u)=h_{-T}(u)-h_T(u)=(a-b)/3.
\]

为每一对 \(i\ne j\) 选 \(\theta_{ij}\ge0\)。在上述排序的方向内，定义 \[
 R_i(u)=(a-\theta_{ij} b)_+,\qquad R_l(u)=0\quad(l\ne i).
\] 这给出连续齐次函数，在投影并列时也无歧义。记
\(C_i=\{R_i>0\}\subseteq P_i\)。它是含 \(e_i\)
的开方向区间，两端射线分别为 \(\theta_{ij}n_i-n_j\) 和
\(\theta_{ik}n_i-n_k\)。\(\theta=0\) 时即原来的三个区间。

\textbf{中位数引理。} 设 \(\mu\) 是任意非零正平衡测度，即
\(\int u\,d\mu=0\)。简写 \(\mu(g)=\int g\,d\mu\)，置
\(c_\mu=\mu(h_T)>0\)。则 \[
 \mu(A_i)-\mu(B_i)=\mu(m_T)\quad(1\le i\le3),\qquad
 c_\mu=\mu(m_T)+\sum_i\mu(B_i).
\] 取 \[
 G=\sum_iR_i-h_{-T}.
\] 我们有 \[
 \boxed{\mu(G)=\mu(m_T)-\sum_i\mu(A_i-R_i)\le \min_i\mu(R_i),\qquad
 \mu(G)\le c_\mu .} \tag{1}
\] 确实，平衡与 \(u=a n_i-b n_j\) 说明三项差相同，加总确定共同值。又
\(h_T=(a+2b)/3\)，并且 \(\sum_i A_i=h_{-T}+m_T\)。代入即得。特别地，若
\(\mu(G)>0\)，该测度必同时给三个区间正质量。

\subsection{2 如何算出这条检验的强度}

对任意有内点的凸体 \(K\)，记 \[
 J_T(K)=\sum_i h_K(n_i)=\frac{V(K,T)}{|T|},\quad
 I_i=\frac1{2|T|}\int R_i\,dS_K,\quad
 \Gamma_T(K)=\frac1{2|T|}\int G\,dS_K=\sum_i I_i-\sum_i h_K(-n_i).
\] \(V\) 是混合面积，\(S_K\) 是法向弧长测度，三项不依赖 \(K\)
的平移。即使 \(K\) 的边界不可微，从有限个支撑值也能精确计算 \[
 \boxed{I_i=
 \sum_{j\ne i} h_K(\theta_{ij}n_i-n_j)
 -\left(1+\sum_{j\ne i}\theta_{ij}\right) h_K(n_i).} \tag{2}
\] 证明时把 \(R_i\) 限制在单位圆。由于它在各段都是一阶正弦式，分布
\(R_i''+R_i\) 只含三个原子，质量是角导数的跳跃。在端射线
\(w=\theta_{ij}n_i-n_j\) 处，线性式在 \(w\) 上为零、在 \(n_i\)
上为一，故正的导数跳跃为 \(|w|/|\det(w,n_i)|=2|T||w|\)。中间 \(e_i\)
上的质量由整个有符号测度平衡唯一确定。与 \(h_K\) 配对即得 (2)，这里用
\(\int R_i\,dS_K=\int h_K\,d(R_i''+R_i)\)，可以对两个支撑函数在圆上卷积逼近后分部积分。

若 \(T\) 的三面均与 \(K\) 相切且 \(K\subseteq T\)，写 \[
 m_i=\max_{x\in K}\lambda_i(x),\qquad
 s_T=\sum_i m_i-1=\sum_i h_K(-n_i),\qquad J_T(K)=1 .
\] 此时 \(d_i=1-m_i\) 是第 \(i\) 个顶角的重心坐标亏损。式 (2) 在
\(\theta=0\) 时给出 \(\int A_i\,dS_K/(2|T|)=s_T-m_i\)，另有
\(\int B_i\,dS_K/(2|T|)=d_i\)。代入一般的 (2) 得 \[
 \boxed{\Gamma_T(K)=s_T-1-
 \sum_{i\ne j}\min_{x\in K}
 \{\theta_{ij}\lambda_i(x)+m_j-\lambda_j(x)\}.} \tag{3}
\] 固定 \(j\) 时用使 \(\lambda_j=m_j\) 的同一个点估计两个最小值，便有 \[
 \Gamma_T(K)\ge s_T-1-\sum_j d_j\max_{i\ne j}\theta_{ij}.
\] 这个界只需知道三个顶角的亏损。式 (3)
还分别保留了每个顶角两侧不同的形状。

\subsection{3 任意形状都有自己的三条方向区间}

对任意非中心对称的 \(K\)，记 \(s(K)\) 为将 \(-K\) 平移放入 \(sK\)
所需的最小倍率。存在切三角形 \(T\) 使 \(s_T=s(K)\)。事实上平移消元给出
\[
 s(K)=\max_{\mu}\frac{\mu(h_{-K})}{\mu(h_K)},
\] 其中 \(\mu\)
只需取至多三点支撑的平衡概率。将内点移至原点后分母有一致正下界，故最大值达到。两点平衡的比值为一，\(s(K)>1\)
时必有三个正张成的法向。取相应的支撑半平面围成 \(T\)，三正权按 \(n_i\)
的长度取值即得。特别地 \(s(K)\le2\)，且 \(\sum_i d_i=2-s(K)\)。

\textbf{定理 1。} 设 \(K\) 是原问题的局部极小万能凸体，任取第 27
稿第二篇允许的成功摆法选择。用其闭包作强压力表示。在该表示的每个基本记录中，\(\mu\)
表示同一条路径在同一摆法下、至多四次接触的法向概率测度。以 \(c_\mu\)
给基本记录加权，即将原混合测度乘 \(c_\mu\) 再除以总量 \(2|T|J_T(K)\)。若
\[
 \beta=\frac{\Gamma_T(K)}{J_T(K)}>0 ,
\] 则新概率中至少 \(\beta\)
的比例来自\textbf{单个摆法同时有正压力落在三个 \(C_i\)
内}的基本记录。并且对任意 \(0\le\xi<\beta\)，至少
\((\beta-\xi)/(1-\xi)\) 的比例满足 \[
 \mu(R_i)>\xi c_\mu\qquad (i=1,2,3).
\] 证明是将 \(\mu(G)/c_\mu\) 取平均。由法向边缘恰为 \(S_K\)，平均为
\(\beta\)，由 (1)
各项至多一。上述比例以三角形的支撑积分加权，和沿边界直接量取弧长的比例有区别。

特别地，取极大反射切三角形和统一 \(\theta_{ij}=\theta\)，有 \[
 \boxed{\beta\ge s(K)-1-\theta(2-s(K)).} \tag{4}
\] 不收窄时右端为 \(s(K)-1\)。由本稿的反射倍率下界，面积不超过
\(.243674\) 的万能容器满足
\(s(K)>1.535\)。因此对任何全局最优体，原区间的共同接触权严格超过
\(.535\)。即使取 \(\theta=1/2\)，共同接触权仍严格超过
\(.3025\)。两项都是对每一种成功选择闭包成立的结论。这里可用任何独立的反射比下界替换数值输入。

\subsection{4 直接得到对每一个合法朝向的检验}

上一节对成功选择的闭包取平均。本节给出一个无需取该闭包、允许给定有限松弛的形式。设
\(K\) 万能，\(T\) 任意，\(\Gamma_T(K)>\xi J_T(K)\)，其中 \(0<\xi<1\)。令
\[
 K_\tau=\{x:u\cdot x\le h_K(u)-\tau(G(u)-\xi h_T(u))
 \ \text{对所有单位 }u\}.
\] 只考虑 \(\tau>0\) 且 \(K_\tau\) 有内点的情形，小正数总满足此条件。若
\(K\) 局部最优，则充分小的 \(\tau\) 均使 \(K_\tau\)
失去万能性。对于任意万能 \(K\)，已知全局面积下界 \(L\le\alpha\) 时，只要
\[
 \tau |T|\big(\Gamma_T(K)-\xi J_T(K)\big)> |K|-\sqrt{L|K|}
\] 也能断言它失去万能性。确实， \[
 \sqrt{|K||K_\tau|}\le V(K,K_\tau)
 \le |K|-\tau|T|\big(\Gamma_T(K)-\xi J_T(K)\big).
\]

\textbf{定理 2。} 每当 \(K_\tau\) 失去万能性，就有一条单位路径
\(\gamma_\tau\)，对它在 \(K\) 内的每个合法朝向
\(Q\)，可以找到三条单位法向 \(u_i\in C_i\) 以及正平衡概率 \(p_i\)，写
\(\mu=\sum_i p_i\delta_{u_i}\)，使 \[
 \mu(R_i)>\xi c_\mu,\qquad
 0\le\sum_i p_i\big(h_K(u_i)-h_{Q\gamma_\tau}(u_i)\big)
 <\tau(1-\xi)c_\mu. \tag{5}
\] 三个方向允许随 \(Q\) 改变，路径不变。

\textbf{证明。} 取在 \(K_\tau\)
失败的路径，必要时先放大到长度一。对固定的 \(Q\)，在 \(K_\tau\)
的定义预算下平移不可行，故可从至多三条法向的正平衡组合得到严格违反。无限个半平面先用坐标四方向把平移限制在有界盒内，再用紧性和平面
Helly 定理。由于 \(Q\) 在 \(K\)
内可行，同一组合的原预算余量非负，且严格小于
\(\tau(\mu(G)-\xi c_\mu)\)。由 (1)
三个开区间各至少占一个法向，故必为三点，且每个区间各占一个。这证明了
(5)。

若固定任一实际平移，各面缺口均非负，由 \(p_iR_i(u_i)>\xi c_\mu\)
得各面缺口严格小于 \(\tau(1-\xi)\operatorname{diam}(T)/\xi\)。当
\(\tau\downarrow0\)，所得路径的极限临界。极限路径还可能出现新的合法摆法，(5)
只保证从这些近接触摆法取得的极限。

\subsection{5 从混合面积控制角度，允许法向自由分裂}

下面不要求 \(K\subseteq T\)，也不要求 \(K\) 的法向与参考体相同。选
\(t>0\)，使 \[
 \theta_{ij}=\frac{n_i\cdot n_j+t|\det(n_i,n_j)|}{|n_i|^2}\ge0
 \qquad(i\ne j).
\] 则 \(C_i\) 是以 \(e_i\) 为中心、半角 \(\arctan(1/t)\) 的区间。写
\(u\in\mathbb S^1\)， \[
 \psi_i(u)=(e_i\cdot u-t|\det(e_i,u)|)_+,\qquad
 W=\sum_i \frac{\psi_i}{\ell_i}-\frac{h_{-T}}{2|T|}.
\] 对 \(u=a n_i-b n_j\)，由 \(|\det(n_i,n_j)|=1/(2|T|)\) 得
\(R_i=\psi_i/|n_i|\)，从而 \(W=G/(2|T|)\)。以下记
\(\Gamma_t(K)=\Gamma_T(K)\)，它等于 \(\int W\,dS_K\)。直接计算时可用 \[
 I_i=
 \frac{h_K(t e_i+Je_i)+h_K(t e_i-Je_i)-2t h_K(e_i)}{\ell_i}.
\]

\textbf{定理 3。} 设 \(P\) 为参考凸体，面积
\(A_P>0\)，\(g=\Gamma_t(P)>0\)，并令 \[
 B=t\sum_i\ell_i^{-2}-\frac1{4|T|},\qquad
 z=\frac{V(K,P)}{A_P}.
\] 则对任意有内点凸体 \(K\)， \[
 \boxed{\frac{\Gamma_t(K)}{z}\ge
 g-\sqrt{\left(1-\frac{|K|}{A_P z^2}\right)(g^2+4A_P B)}.} \tag{6}
\] 因此当 \(B>0\) 时，只需 \[
 \frac{V(K,P)}{\sqrt{|K|A_P}}<
 \sqrt{1+\frac{g^2}{4 A_P B}}
\] 就有 \(\Gamma_t(K)>0\)。这是一项可用有限方向测试的稳定性条件。若
\(P\) 是多边形，\(V(K,P)\) 只需对 \(P\) 的面法向求 \(K\) 的支撑值。

\textbf{证明。} 对圆上的 \(H^1\) 函数使用双线性型 \[
 \mathcal M(f,g)=\tfrac12\int_0^{2\pi}(fg-f'g')\,d\theta .
\] 在支撑函数上它就是混合面积。对 \(H^1\)
函数的零次谐波，二次型为正，一次谐波为零，其他谐波为负。故在与 \(h_P\)
关于 \(\mathcal M\) 正交的空间上，\(-\mathcal M\)
为半正定型。否则存在二维正定子空间，其中有一个非零向量的零次谐波消失，矛盾。

各 \(\psi_i\) 的正集互不相交，且在三个 \(-e_j\) 上为零。由
\(\psi_i''+\psi_i\) 在中央法向处的质量 \(-2t\)，以及在两端
\(\psi_i=0\)，可知 \(\mathcal M(\psi_i,\psi_i)=-t\)。它们彼此正交，也与
\(h_{-T}\) 正交。故 \[
 \mathcal M(W,W)=-B,\qquad 2\mathcal M(h_K,W)=\Gamma_t(K).
\] 对 \(h_K-z h_P\) 和 \(W-g h_P/(2A_P)\)
使用上述半正定型的柯西不等式，得到 (6)。这一步在 \(H^1\)
内完成，完全保留多边形和奇异的边界测度。

\subsection{6 第 27
稿的十七边形}

令 \(P=D_6\)。最大反射切三角形求自第 27
稿第五篇的精确表。只须用本身的面法向作平移消元，39
组三面中唯一最大的一组为原编号 \(0,3,8\)。取其围成的
\(T\)，按此三面次序有 \[
 \begin{aligned}
 |T|&=0.2838754451220\ldots,\qquad s(P)=1.6940931238653\ldots,\\
 (m_i)&=(.7236090092561\ldots,\ 1,\ .9704841146092\ldots).
 \end{aligned}
\] 这里``唯一''指在这份面法向表的正平衡极点中。次高的 \(0,2,8\) 组小于
\(1.678\)。

若 \(P\) 本身为局部最优体，按定理 1，至少 \(69.4093\%\)
的三角形加权质量要在同一基本摆法中共同触及这三个原区间。在中心三方向上，\(P\)
三条边长度除以 \(T\) 的对应边长，分别为 \[
 .9704841146092\ldots,\quad .4726603399430\ldots,\quad
 .4807111227155\ldots.
\] 因而 \(t\to\infty\) 时 \(\Gamma_t(P)\) 的极限为上述三项之和减去
\(s(P)\)，即 \(.2297624534024\ldots\)。在 \(t=40\)
已达到此极限，三个区间仅含表中的三条中心法向。这一计算没有认定 \(P\)
已经最优。

更一般地，让 \(K\)
可以改变全部法向和全部支撑高度。下表前三列是条件，最后一列为 (6)
给出的严格下界，第三列中 \(z=V(K,P)/|P|\)。允许先对 \(K\)
作同一全等变换。

\begingroup\small\begin{longtable}[]{@{}rrrr@{}}
\toprule\noalign{}
\(t\) & \(|K|\) 下界 & \(z\) 上界 & \(\Gamma_t(K)/z\) 下界 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(2.1\) & \(.24108\) & \(1.011\) & \(.010\) \\
\(2.5\) & \(.24108\) & \(1.006\) & \(.013\) \\
\(3\) & \(.24108\) & \(1.002\) & \(.025\) \\
\(3.8\) & \(.24108\) & \(1\) & \(.004\) \\
\(9\) & \(.24310603\) & \(1.00018\) & \(.007\) \\
\(10\) & \(.24321354\) & \(1\) & \(.029\) \\
\(8\) & \(.24321354\) & \(1\) & \(.093\) \\
\(5\) & \(.24321354\) & \(1\) & \(.199\) \\
\end{longtable}\endgroup

例如，若某个全局最优体满足
\(V(K,P)\le 1.002|P|\)，则前述共同接触条件已经在半角 \(\arctan(1/3)\)
内生效。若更强地有 \(K\subseteq P\)，第 21 稿第二篇定理 2 给出
\(|K|>.24321354\)，此处用到 \(D_6\)
包含于该稿所用十五边形。由混合面积单调性 \(z\le1\)，故在半角
\(\arctan(1/10)\) 内仍有效。若
\(K\subseteq 1.00018P\)，则同一旧定理可用下界 \(.24310603\)，所以可取
\(t=9\)。后一组结论允许在外框内增加任意方向的支撑线。表中最后一列除以
\(J_T(K)/z\) 才是定理 1 的共同接触权下界。

\textbf{范围与复核。}
尚未证明所有最优体都满足某一行的混合面积上限。除了由容器自身的反射切三角形给出的
(4)，后面还会用几何对偶直接处理较宽的固定区间。程序
structure28/Sectors.py 使用 Python
标准库和有理数，验证面序、对旧十五边形的包含、反射排序、三个投影宽度、扇区公式与表中每个严格比较。第
21 稿的受限下界和第 27 稿所用一般下界仍作为旧输入。

\subsection{7 同一记录内，三组接触可以收窄多少}

前面的 (4)
逐个宽度取下界。还可以直接对每一份记录的三个最小偏离量写出一个联合限制。仍按第
1 节的投影次序，在 \(P_i\) 内定义 \[
 \tau_i=\inf\left\{\frac ba:u=a n_i-b n_j\in P_i\cap\operatorname{supp}\mu\right\}.
\] 若没有该组，取 \(\tau_i=+\infty\)。按从小到大重排三个数为
\(t_1\le t_2\le t_3\)。\(\tau_i<1/\theta\) 恰表示对应的收窄区间
\(a>\theta b\) 有正压力。

\textbf{定理 4。} 逐记录有锐不等式 \[
 \boxed{\frac{\mu(m_T)}{c_\mu}\le
 \Phi(t_1,t_2,t_3)=\frac{(1-t_1t_2)_+}{(1+t_1)(1+t_2+t_3)}.} \tag{7}
\] 任一项无穷时右端定义为零。任意三个有限的 \(0\le t_1\le t_2\le t_3\)
且 \(t_1t_2<1\)，都可由一份三法向、零合力记录在 (7)
取等。锐性只对不加力矩和路径条件的逐记录问题而言。

\textbf{证明。} 设 \(M=\mu(m_T)>0\)，否则已证。由中位数引理，三个
\(\tau_i\) 均有限，按其排序重编顶点。把各方向的 \(a\) 分给最小投影所在行
\(i\)，把 \(b\) 分给最大投影所在列
\(j\)。并列任选，行号与列号不同。行总量 \(U_i=\mu(A_i)\)、列总量
\(V_i=\mu(B_i)\) 满足 \[
 U_i=M+V_i,\qquad c_\mu=M+\sum_i V_i.
\] 任意非负数 \(q_i\) 只要满足 \(q_i\le t_i(1+q_j)\) 对所有 \(j\ne i\)
成立，逐项就有 \(q_i a\le(1+q_j)b\)。积分即得 \[
 \sum_i V_i\ge M\sum_i q_i. \tag{8}
\] 若 \(t_1t_2\ge1\)，取 \(q_1=t_1 L\)、\(q_2=q_3=L\)，\(L\)
任意大。这里 \(t_2,t_3\ge1\)。这与 (8) 矛盾。故 \(t_1t_2<1\)，可取 \[
 q_1=\frac{t_1(1+t_2)}{1-t_1t_2},\qquad
 q_2=\frac{t_2(1+t_1)}{1-t_1t_2},\qquad
 q_3=\frac{t_3(1+t_1)}{1-t_1t_2}.
\] 三者不减，且 \(q_1=t_1(1+q_2)\)、\(q_i=t_i(1+q_1)\) 对 \(i=2,3\)
成立。因此 \(M/c_\mu\le1/(1+\sum q_i)\)，化简即 (7)。

要取等，只用 \(n_1-t_1 n_2,\ n_2-t_2n_1,\ n_3-t_3n_1\)
三条射线。先取非单位向量，系数分别为 \(U_1,U_2,U_3\)，解 \[
 U_3=1,\quad U_2=1+t_1U_1,\quad U_1=1+t_2U_2+t_3 .
\] 解为正，合力为 \(\sum n_i=0\)，且 (8)
取等。换成单位方向并归一化即得。

\textbf{不同时改变摆法。} 对极大反射切三角形，把 (7)
按三角形权重平均，得 \(\mathbb E_T\Phi\ge s(K)-1\)。给定 \(0<r<1\)，至少
\[
 \frac{s(K)-1-r}{1-r}
\] 的权重满足 \(\mu(m_T)>r c_\mu\)。在同一份这样的记录中，同时有 \[
 \boxed{t_1<\frac{1-r}{1+2r},\qquad
 t_2<\frac{1-r}{2r},\qquad
 t_3<\frac{1-r}{r}.} \tag{9}
\] 确实，\(\Phi\) 分别不超过
\((1-t_1)/(1+2t_1)\)、\(1/(1+2t_2)\)、\(1/(1+t_3)\)，第一项在 \(\Phi>0\)
时使用。更完整的限制仍为 (7)。

取 \(s(K)>1.535\)、\(r=1/2\)，三角形加权下超过 \(7\%\)
的基本记录同时满足以下三条要求。

\begin{itemize}
\tightlist
\item
  三组都在 \(\theta=1\) 的收窄区间有正压力。
\item
  其中至少两组在 \(\theta=2\) 的收窄区间有正压力。
\item
  至少一组在 \(\theta=4\) 的收窄区间有正压力。
\end{itemize}

若将最强的一条改为 \(\theta=3\)、另两条依次改为
\(\theta=4/3,\,2/3\)，可取 \(r=2/5\)，共同权超过 \(22.5\%\)。以上
\(\theta\) 是三角形投影的系数，实际端射线为
\(\theta n_i-n_j\)，均非预设的欧氏角度。

还可把 \(\theta\) 的三个系数作连续变化。比如令
\(p(\theta)=\mathbb P_T\{\max_i\tau_i<1/\theta\}\)，则 \[
 \int_0^\infty\frac{p(\theta)}{(1+\theta)^2}\,d\theta
 =\mathbb E_T\frac1{1+t_3}\ \ge\ s(K)-1 .
\] 因此 (4) 的逐宽度线性下界不能在整条分布曲线上同时取等。若
\(q=s(K)-1\in(0,1)\)，将 \(\max(0,q-(1-q)\theta)\) 代入左边只得
\(q+(1-q)\log(1-q)<q\)。

\subsubsection{\texorpdfstring{多个 \(\Phi\)
何时能在同一份记录上取等}{多个 \textbackslash Phi 何时能在同一份记录上取等}}

给定有限个参考三角形 \(T_l\)。对每一个，规定三个带标签的偏离下限
\(t_i^{(l)}\)，各自按从小到大重排，下限均有限且
\(t_1t_2<1\)。暂去掉上标。用 (8) 证明中的三个系数
\(q_i\)。允许的射线集为 \[
 D=\bigcup_{i\ne j}\{a n_i-b n_j:\ a,b\ge0,\ b\ge t_i a\}.
\] 在其上定义 \[
 E(u)=(1+q_j)b-q_i a,\qquad u=a n_i-b n_j .
\] 投影有并列时取哪种标签都一样。它非负，且由行列和恒等式， \[
 \mu(E)=c_\mu-\frac{\mu(m_T)}{\Phi(t_1,t_2,t_3)} .
\] 式 (7) 的损失被写成了非负的逐方向损失。它的零射线恰是 \[
 Z=\{n_i-t_i n_j:\ j\ne i,\ q_i=t_i(1+q_j)\},
\] 这里向量只代表射线。特别地，若 \(0<t_1<t_2<t_3\)，只有 (8)
后构造中用到的三条射线。

\textbf{共同取等判据。}
存在同一非零正平衡测度，使所有规定的偏离量恰好实现、每个 (7)
都取等，当且仅当 \(\bigcap_l Z_l\)
含有正平衡组合。实际上只要三条公共射线。必要性逐项取零即可。反之，任一这样的非零正平衡组合都给每个
\(T_l\)
正的中位数积分，故三个区间都到达，在零射线上各偏离量恰好等于所规定的数。再按平衡极点分解即可。若还需要零力矩，在每条公共射线上保留所给
\(K\)
的支撑面的两端点，将合力和力矩一起作非负线性可行性检验，至多需要四项。同一条已摆好的路径也能这样检验，只要把支撑面的端点换成这条路径在该面实际接触集的两端。

\textbf{同时接近取等也可以精算。} 以下在支撑于 \(\bigcap_l D_l\)
的非零正平衡测度中求下确界，只要求偏离量达到规定下限。若可行集非空，对正系数
\(w_l\)，计算 \[
 \inf_{\mu}\frac{\sum_l w_l\mu(E_l)}{\sum_l w_l\mu(h_{T_l})}
\] 只需有限线性规划。把各三角形的六条正反中心法向及 \(n_i-t_i n_j\)
都作为分割射线，线性规划只在属于全部 \(D_l\)
的分割射线上放非负质量。把分母归一，要求合力为零，最小化分子。理由是所有函数在相邻射线之间线性，用两端射线非负表示中间方向，所有积分及合力都保持不变。被允许的开角区间两端也必被允许。若
\(K\)
是多边形，要加力矩只需在分割时再加入它的全部面法向，开角区间内支撑点不变，力矩也线性。所得最小值为零就有上述共同取等记录，否则给出严格正的联合损失。

\subsubsection{直径、宽度与三条高给出更强的面积权}

记 \(W=.438925\)，\(A_0=.243674\)，\(S=1.535\)。下面只用 \(K\)
的直径至少一、各方向宽度至少 \(W\)、\(|K|\le A_0\) 和 \(s>S\)。令
\(F=2|T|\)。则 \[
 \boxed{\beta_K:=\frac{(s-1)|T|}{|K|}>.61383.}
\]

把 \(T\) 的各顶点按直径方向上的投影从小到大排列为
\(A,C,B\)。必要时反转这根轴，使 \(m_A\ge m_B\)。写
\(b=m_B,\ \delta=m_A-m_B,\ c=m_C\)。由重心坐标上限，\(K\)
在该方向的宽度至多为向量 \[
 Z=b(B-A)+\delta(C-A)
\] 在该轴上的投影。因此 \(L=|Z|\ge1\)。对应的高乘 \(m_i\) 就是 \(K\)
在第 \(i\) 个面法向的宽度，故 \[
 |B-A|\le cF/W,\qquad |C-A|\le bF/W.
\] 两向量在 \(Z\) 的垂向上投影的绝对值分别为
\(\delta F/L\)、\(bF/L\)。再沿 \(Z\) 投影，得 \[
 L\le \frac{bF}{W}
 \left(\sqrt{c^2-\delta^2 W^2/L^2}
       +\delta\sqrt{1-W^2/L^2}\right).
\] 因 \(\delta\le 2-s<c\) 且 \(W^2<1/2\)，右端除以 \(L\) 后在 \(L\ge1\)
上递减。故可取 \(L=1\) 作上界。

固定 \(b\)，有 \(c+\delta=s+1-2b\)。右端随 \(c\) 增加而增加，故将 \(c\)
放到 \(\min(1,s+1-2b)\)。若 \(b\ge s/2\)，所得 \(b(s+1-2b)\le s/2\)。若
\(b\le s/2\)，令 \(t=s-2b\)。两种情况合计给出 \[
 \frac{2W}{F}\le
 \max_{0\le t\le 2-s}(s-t)
 \left(\sqrt{1-W^2t^2}+t\sqrt{1-W^2}\right).
\] 对固定 \(t\)，比值 \((s-1)/(s-t)\) 随 \(s\) 递增。根式和用 \(a+dt\)
控制，取 \[
 a=1.00335,\qquad d=.86257 .
\] 确实，\(\sqrt{1-W^2}<.898524\)，且
\(1+((.898524-d)/W)^2<a^2\)，用柯西不等式即得。由
\((S-t)(a+dt)\le(a+Sd)^2/(4d)\)， \[
 \beta_K\ge\frac{4d(S-1)W}{A_0(a+Sd)^2}>.61383 .
\] 最后只有有理数运算。下界中的 \(S\) 可以直接替换为更强的反射倍率下界。

\subsubsection{五条短折线把共同面积权提高到六成三}

上面的解析证明不依赖任何转角排除。现在再用五条短折线，得到更强的结论。令
\(F_0=.573886430\)。对极大反射切三角形 \(T\) 有 \[
 \boxed{2s^2|T|>S^2 F_0>1.35220555,\qquad \beta_K>.63 .}
\] 第一式只要求三角形含有一个万能凸容器，三坐标上限 \(m_i\le1\) 之和为
\(1+s\)，\(S\le s\le2\)。甚至只需容器通过本节的五条折线、单位线段和最小宽度
\(W\) 的检验。

\textbf{把所有倍率压到同一个值。} 记 \[
 P_m(T)=\{x\in T:\lambda_i(x)\le m_i,\ i=1,2,3\}.
\] 若第一式失败，令
\(\alpha=S/s\)，\(\lambda=(1+S)/(1+s)\)，\(m_i'=\lambda m_i\)。把
\(P_m(T)\) 中每点的三个重心坐标 \(z_i\) 同时替换成 \[
 \alpha z_i+(\lambda-\alpha)m_i.
\] 这三个数非负，和为一，分别不超过 \(m_i'\)。这个映射是一次比为
\(\alpha\) 的位似，\(\alpha=1\)
时为恒等映射。再把整个三角形放大到二倍面积
\(F_0\)，总倍率至少为一。于是新的 \(P_{m'}\) 仍能通过全部检验，且
\(\sum m_i'=1+S\)。这里缩放放大后的凸体到原尺寸时，可取其中任意一点作中心，故放得下放大形状也放得下原形状。第二式随即由
\((s-1)/s^2\) 在 \([S,2]\) 上递增及 \((S-1)F_0>2A_0\cdot.63\) 得到。

\textbf{排除归一化的六边形。}
以下量全部表示归一化后的数据，省略撇号。取最长边
\(AB\)，允许整体翻面和互换 \(A,B\)，令 \[
 A=(0,0),\quad B=(\sqrt t,0),\quad C=\left(\frac{t+d}{2\sqrt t},\frac{F_0}{\sqrt t}\right),\qquad d\ge0.
\] 将重心坐标的负梯度同时乘 \(2 F_0\sqrt t\)，得到 \[
 N_A=(2F_0,t-d),\quad N_B=(-2F_0,t+d),\quad N_C=(0,-2t).
\] 单位线段、最长边和宽度要求给出 \[
 \begin{gathered}
 1\le t\le F_0^2/W^2,\qquad
 0\le d\le\sqrt{4t^2-4F_0^2}-t,\qquad
 W|N_i|\le 2F_0\sqrt t\,m_i,\\
 S-1\le m_i\le1,\qquad \sum m_i=1+S.
 \end{gathered}
\] 再按前节的直径投影论证，以下三个向量中至少一个的长度不小于
\(2\sqrt t\)。它们分别对应单位线段投影方向两端的三角形顶点为
\(AB,AC,BC\)。 \[
 \begin{aligned}
 &((m_A+m_B)t+(m_A-m_B)d,\ 2F_0(m_A-m_B)),\\
 &((2m_A-m_C)t+m_C d,\ 2F_0m_C),\\
 &((m_C-2m_B)t+m_C d,\ 2F_0m_C).
 \end{aligned}
\] 在每个参数盒内，第一行中 \(m_A+m_B\) 用 \(1+S-m_C\)
取上界。前两行横分量为正，第三行正负都检验。分别用系数界将绝对值控制为一个或几个关于
\(t\) 的仿射上界的最大值，再平方、加上纵分量平方上界并减
\(4t\)。这是凸函数，只需检验两端。第三行中负号一侧的上界用
\((2m_B-m_C)t-m_C d\)，正号一侧用其相反数。

\textbf{五条见证。} 四条折线的边长为
\(r,1-2r,r\)，中间一边水平向右，左右两端向外打开的角度为
\(2\arctan z\)，从垂线量起。取 \[
 (z,r)\in\{(.055,.3495),\ (.268,.483),\ (.055,.348),\ (.055,.351)\}.
\] 另取三点 \((-.25,0),(0,.433012701),(.25,0)\)
依次连接。所有顶点坐标均可取有理数，路径均有镜面对称，最后一条略短，可以补足。令
\(H\) 是其中一条的顶点集。固定共同转角 \(Q\)，平移到 \(P_m\)
内的充要条件为 \[
 \sum_i h_{QH}(N_i)\le B,\qquad
 \sum_i h_{QH}(-N_i)\le SB,\qquad
 h_{QH}(N_i)+h_{QH}(-N_i)\le m_i B,\quad B=2F_0\sqrt t .
\] 这是因为平移基点的三个重心坐标须各自落在
\([h_{QH}(N_i)/B,\ m_i-h_{QH}(-N_i)/B]\) 内，且总和为一。

把支撑值展开成顶点选择，以上每一行都形如 \[
 (v_0+t v_1+d v_2)\cdot(\cos\theta,\sin\theta)\le b.
\] 盒内把左边系数向量固定在中间值 \((t_*,d_*)\)，右边用其上界再加
\(|v_1|\sup|t-t_*|+|v_2|\sup|d-d_*|\)。将左边向量除以放宽后的右端，得到点列。若能选出一个循环序列，使每对相邻点
\(x,y\) 都有 \[
 \det(x,y)>0,\qquad \det(x,y)^2>|x-y|^2,
\]
则这个盒内无任何可行转角。确实，折线每段到原点距离大于一，极角逐段严格增加且闭合，故每条从原点出发的射线都遇到这条折线。该方向上的某个端点投影严格大于一。这也解释了为何提议循环次序的算法不必承担正确性证明。

复算文件 Trim.py 对 \(t,d,m_A,m_B,m_C\)
的闭区间作二分，保留总和等式，网格单位
\(10^{-9}\)。所有上下取整都朝放松条件的方向，若有未能排除的末端盒即报错，未用离散姿态抽样。
最终共访问 \(57159\) 个节点，\(42\) 个叶盒由区间限制排除，\(16947\)
个由直径排除，余下依次由五条折线排除 \(6067,3570,1167,54,733\) 个。

\subsubsection{距离取等有多远，可以反推出三条边}

以下 \(T\) 是极大反射切三角形，\(s=s(K)>1\)，\(q=s-1\)，\(K\) 和 \(T\)
用同一坐标，\(T\) 的重心为原点。记
\(M_\mu=\mu(m_T)\)、\(a_\mu=\mu(h_K)\)。在反射倍率一篇的六点中，\(Y_i\)
落在 \(T\) 的第 \(i\) 条边。对 \(u=a n_i-b n_j\in P_i\)， \[
 \lambda_j(Y_i)=\frac{m_j-\lambda_j(X_i)}{s}
 \ \ge\ \frac{m_j-d_i}{s}\ \ge\ \frac qs .
\] 因此整个圆上都有 \[
 h_K-m_T\ge(q/s)\sum_j B_j,\qquad
 s\,a_\mu\ge q c_\mu+M_\mu .
\] 对 \(K\) 的任一相应接触点 \(x\)，用 \(Y_i\) 比较支撑值还给出 \[
 \lambda_i(x)\le\frac ba\big(m_j-\lambda_j(Y_i)\big)
 \le\frac b{sa}.
\] 最后一步用了 \(q m_j+d_i\le1\)。这样，(9)
同时给出三个接触点到相应直线的距离上界。以相应三角形高为单位，在每组取偏离最小的一次接触，距离分别至多为
\(t_1/s,t_2/s,t_3/s\)。

把压力按 \(d\mathbb P_K=a_\mu\,d\Lambda/(2|K|)\) 称重。由于
\(M_\mu\le a_\mu\le c_\mu\)，有 \[
 \mathbb P_K\{M_\mu>r c_\mu\}
 \ \ge\ \frac{|T|}{|K|}\frac{q-r}{1-r}
 \qquad(0\le r<q).
\] 这是直接对 \(M_\mu-r c_\mu\le(1-r)a_\mu\) 积分。因此前述三重收窄取
\(r=1/2\) 时，按面积权的下界超过 \(8.24\%\)。这里用了 \(\beta_K>.63\) 及
\((q-r)/(q(1-r))\) 随 \(q\) 递增。

再记 \(p_0\) 为给定分解中三个原区间 \(P_i\) 的共同接触面积权。对每个
\(i\) 单独选 \(\theta_i>0\)，在 (2) 中取 \(\theta_{ij}=\theta_i\)，写成
\(I_i(\theta_i)\)。则 \[
 \boxed{p_0\ge\frac{|T|}{|K|}
 \left(q+\frac qs\sum_i\frac{(q-I_i(\theta_i))_+}{\theta_i}\right).}
\] 事实上只看三区全到的记录，其 \(M_\mu\) 的积分仍至少为 \(2|T|q\)，每个
\(\mu(A_i)\) 的积分也至少如此。减去相应 \(\mu(R_i)\)，总损失至少为
\(2|T|(q-I_i)_+\)。而 \(\sum_i(A_i-R_i)/\theta_i\le\sum_jB_j\)，代入
\(h_K-m_T\) 下界即可。

若 \(p_0\) 恰为 \(q|T|/|K|\)，全到记录中几乎每一份都只用三条中心法向。令
\(\theta_i\to\infty\)，还得到 \(K\) 在每一条中心法向上的直边长度都至少为
\(q\ell_i\)。特别地，没有直边时这个面积权下界不能精确取等。有限
\(\theta_i\) 的式子保留了接近取等时三个区间内的定量信息。

\subsubsection{两个极大反射切三角形不能同时取等}

这里有一个与压力无关的刚性事实。设两个不同的三角形 \(T,U\)
都外切于同一个凸体 \(K\)，用 \(l_K(e)\) 表示法向 \(e\)
的直边长度，无直边时为零。记 \[
 r_T(K)=\min_i\frac{l_K(e_i^T)}{\ell_i^T}.
\] 则 \[
 \boxed{r_T(K)+r_U(K)\le1.}
\] 若至多有一条公共面法向，取该方向 \(n\)，没有公共法向时任选。由于
\(|\det(n,u)|\)
在公共方向为零，把两组三条边分别对这个函数积分、相加，不超过 \(S_K\)
上的积分。由投影公式， \[
 r_T(K)\,w_T(n)+r_U(K)\,w_U(n)\le w_K(n),
\] 其中 \(w\) 是相应方向上的宽度。立即得证。

若两面公共，作仿射变换，以两个公共支撑线为坐标轴，令 \(T\) 两截距为
\(1,1\)，\(U\) 两截距为 \(a,b\)。第三条支撑线都要与 \(K\) 相交，故可取
\(a\le1\le b\)、\(a<b\)。令两条斜边交点横坐标为
\(x\)。两条斜边各自保留在 \(T\cap U\) 上的长度比例分别为 \(x\) 和
\(1-x/a\)，和不超过一。边上的长度比例在仿射变换下不变，故结论成立。

现在令 \(T,U\) 都为极大反射切三角形，\(q=s(K)-1\)。记 \(p_T,p_U\)
为各自三个原区间的共同面积权。先允许\textbf{分别选取两份压力分解}。置
\(P=T\cap U\)。取 \(\theta\ge1\)，使 \(T\) 的每个收窄区间中，\(P\)
的边法向至多只有该区间自己的中心法向，对 \(U\) 也一样。这样的 \(\theta\)
只要检查至多六条射线。由 (2)，\(K\subseteq P\)
且二者在所有中心法向上支撑值相同，所以 \[
 I_i^T(K,\theta)\le I_i^T(P,\theta)=
 \frac{l_P(e_i^T)}{\ell_i^T}.
\] 对 \(U\) 同理。应用上一节的面积权余项以及 \(r_T(P)+r_U(P)\le1\)，得到
\[
 \boxed{(p_T-\beta_{K,T})+(p_U-\beta_{K,U})\ge
 \frac{\min(\beta_{K,T},\beta_{K,U})}{s(K)\theta}\,(2q-1)_+,}
 \qquad \beta_{K,T}=q|T|/|K|.
\] 对本稿竞争面积，右端严格超过
\(.02872/\theta\)。特别地，即使允许两次分解不同，也至多有一个极大反射切三角形能达到这个面积权下界。

\textbf{若固定同一份压力}，还可直接让两组不等式相互限制。下面涉及
\(T,U\)
的逐点支撑式各自以相应三角形的重心为原点，按平衡测度积分后平移项消去，\(a_\mu\)
相同。记 \(B_T=\sum B_i^T\)，对 \(U\)
也作同样记号。解一个六变量线性规划，取 \[
 d=\frac qs\max\left\{\sum_i(c_i+c'_i):
  c_i,c'_i\ge0,\quad
  \sum_i(c_i A_i^T+c'_i A_i^U)\le B_T+B_U\right\}.
\]
函数不等式只需检查两组三角形各自的六条正反射线，因为相邻射线间所有函数都线性。必有
\(d>0\)，只需在 \(T\) 中取一条 \(U\) 没有的面法向，相应区间中 \(B_T\)
仅在中心射线上为零，那里 \(B_U>0\)，所以该项可放正系数。

则有另一条不含 \(\theta\) 的估计 \[
 \boxed{(p_T-\beta_{K,T})+(p_U-\beta_{K,U})\ge
 d(\beta_{K,T}+\beta_{K,U}-1)_+.}
\] 对同一记录令 \(l_T=1-\mu(m_T)/a_\mu\ge0\)，\(l_U\)
同理，\(z=l_T+l_U\)。由 \(h_K-m_T\ge(q/s)B_T\) 及
\(\mu(A_i^T)\ge\mu(m_T)\)，对另一三角形也用相同估计，得到
\(z\ge d(1-z)\)。故在两组三个区间都全到的记录上，合计损失至少为
\(d/(1+d)\)。而 \(p_T-\beta_{K,T}\) 至少为 \(l_T\) 在 \(T\)
三区全到记录上的面积权积分，因为未全到时
\(\mu(m_T)\le0\)。两个损失相加遂至少为
\(d(p_T+p_U-1)/(1+d)\)，整理即得结论。

这里排除的是共同权同时取等。它没有排除同一容器存在多个极大反射切三角形。

\subsection{8 把每个极大反射切三角形与十七边形的三个方向对齐}

\textbf{定理 5。} 设 \(K\) 是面积不超过 \(A_0=.243674\)
的万能凸体，\(T\) 是它的任一极大反射切三角形。可以把 \(D_6\)
作一次转动，允许翻面，使面 \(0,3,8\) 的法向与 \(T\)
的三个面法向配对后，三个夹角都严格小于
\(15^\circ\)。这是两个三角形的方向比较，尚不能要求用这个朝向同时通过其他四个弧长检验。

取 \(s=s(K)>S=1.535\)，\(W=.438925\) 为宽度下界。写
\(F=2|T|\)，由反射倍率一篇的面积比， \[
 F\le \frac{s A_0}{s-1}<U=.69914 .
\] 记三角形内角为 \(\alpha\le\beta\le\gamma\)，最长边为
\(c_*\)，相应高为 \(h_*\)。由 \(c_*\ge1\) 和 \(h_*\ge W\)， \[
 \sin\alpha\ge W^2/U,\qquad
 \tan\alpha\le 2U,\qquad
 \gamma\le2\arctan\frac{U}{2W^2}.
\] 第二式用最长边上较长的一段水平投影至少为
\(c_*/2\)，第三式用固定底和高时顶点在中垂线上给出最大顶角。故 \[
 15^\circ<\alpha<55^\circ,\quad
 28^\circ<\beta<82.5^\circ,\quad \gamma<124^\circ.
\] 此外，\(\gamma\) 不超过 \(67^\circ\) 时有
\(F\ge c_*^2\sin(2\gamma)\ge\sin(134^\circ)>U\)。这里用
\(F/c_*^2=\sin\alpha\sin\beta/\sin\gamma\)，在固定 \(\gamma\)
且其余两角都不超过它时，分子最小于
\(\beta=\gamma\)。这已足以把最后的方向误差压在 \(17^\circ\) 内。为得到
\(15^\circ\)，下面用一个倾斜方向的宽度把下界提高到 \[
 \gamma>69.45^\circ. \tag{10}
\]

\subsubsection{8.1 由截去三个角后的直径选择一条边}

假设 \(\gamma\le69.45^\circ\)。于是 \[
 F\ge k c_*^2,\qquad k=.6573,\qquad c_*^2<R=1.064 .
\] 每条边与最长边之比至少 \(2\cos(69.45^\circ)>.7\)。三个顶角亏损之和
\(2-s<.465\)。按重心坐标截去三个角，保留
\(\lambda_i\le m_i\)，所得六边形仍含
\(K\)。允许一些截边退化为点。它的顶点是从某一原顶点向另一顶点移动相应亏损比例后的点。有两个这样的点相距至少一，出发的原顶点必不同，因为从同一顶点出发的两点间距至多
\(.465c_*<1\)。

把两个出发顶点记为 \(A,B\)，另一顶点为 \(C\)。对应亏损依次为
\(a\le b,\ell\)，记
\(t=a+b\)、\(c=|AB|\)。移动后两点之差，是两种只移动一个端点、移动比例均为
\(t\) 的差向量的凸组合。\(t=0\) 时直接取原边即可。若
\(c<1\)，单独移动一端后长度平方至多 \[
 (1-t)c^2+t R-.49t(1-t)<1,
\] 矛盾。故 \(c\ge1\)，且 \(F\ge kc^2\)。

记单端移动所在边与 \(c\) 的长度比为 \(\rho\)，则
\(.7\le\rho\le1.032\)。因每个底角的余弦大于
\(.35\)，单端移动后的长度平方与 \(c^2\) 之比至多 \[
 1-.7t\rho+t^2\rho^2 .
\] \(t\in[.15,.465]\) 时在 \(t,\rho\) 各自范围的四角检验，上式乘 \(R\)
都小于一。故 \(t<.15\)。此时上式在 \(\rho=.7\) 最大，得到 \[
 c^2\ge\frac1{1-.49t(1-t)}. \tag{11}
\]

取坐标
\(A=(0,0), B=(c,0), C=(cx,F/c)\)。两端同时移动时，水平方向接近的距离至少为
\(c[ax+b(1-x)]\)，移动向量之差的长度至多为 \(c_*t\)。由平方展开得 \[
 2[ax+b(1-x)]\le1-k/F+Rt^2 . \tag{12}
\] 因 \(a\le b\)，若右端小于 \(t\)，必有 \(x>1/2\)，继而 \(2(1-x)t\)
不超过右端。

\subsubsection{8.2 用反射六点控制倾斜方向的宽度}

取反射倍率一篇的六点 \(X_i,Y_i\) 和矩阵 \(X\)。记 \[
 z=\lambda_C(X_B),\qquad v=\lambda_B(X_C),\qquad
 E=\frac{S A_0}{F}-(S-1).
\] 六点凸包记为 \(H\)，其面积为 \(F\det X/s\)，所以 \[
 \begin{aligned}
 E&\ge \det X-(s-1)\ge b\ell-(z-a)v,\\
 \delta:=\frac{|K|-|H|}{|T|}&\le 2E/S.
 \end{aligned} \tag{13}
\] 第一行的前一步用了 \(s A_0/F-(s-1)\) 随 \(s\)
递减。后一步按列展开行列式，下界取 \[
 (1-a)(1-b)(1-\ell)-zv-a(\ell-v)-(1-\ell)ab.
\] 当 \(E<t\ell/2\)，(13) 迫使 \(z>a\)、\(v>\ell/2\)，进而 \[
 z\ge t-E/\ell,\qquad v\ge\ell-E/t .
\] 第一式用 \(v\le\ell\)，第二式用 \(z\le b\) 和 \(2v>\ell\)。

在 \((\lambda_B,\lambda_C)\) 坐标中，置 \[
 Y_B=(0,r),\quad Y_C=(p,0),\qquad
 r=(m_C-z)/s,\quad p=(m_B-v)/s .
\] 对于每个 \(K\) 中的点，相对六点凸包的边 \(X_CY_B\) 和
\(Y_CX_B\)，它各自增加的三角形面积至多为 \(|K|-|H|\)。故 \[
 v(\lambda_C-r)-(m_C-r)\lambda_B\le\delta,\qquad
 z(\lambda_B-p)-(m_B-p)\lambda_C\le\delta .
\] 选 \(0<d\le\min(z,m_C-r)\)。结合 \(\lambda_C\le m_C\) 和
\(\lambda_C\ge0\)，分别得到 \[
 \lambda_C-d\lambda_B\le m_C-d\left(v-\frac{\delta}{m_C-r}\right),\qquad
 d\lambda_B-\lambda_C\le d\left(p+\frac{\delta}{z}\right).
\] 而 \(\lambda_C-d\lambda_B\) 的梯度长度至少为 \((1+dx)c/F\)。用宽度
\(W\)，便得到必要条件 \[
 \boxed{m_C-\frac{Wc}{F}\ge d\left(
 v-p+\frac{Wc}{F}x-\delta\left(\frac1z+\frac1{m_C-r}\right)\right).} \tag{14}
\] 这条检验把六点构造中两个非对角坐标和外接三角形的形状联系起来。

\subsubsection{8.3 两变量有理数复核}

程序 structure28/Angles.py 只在 \(F\in[.657,.69914]\)、\(t\in[0,.15]\)
上按 \(.001\) 的网格取盒，右端最后一格截短。设盒为
\([f_0,f_1]\times[t_0,t_1]\)。由 (11) 先要求
\(f_1(1-u)\ge k\)，\(u=.49t_0(1-t_0)\)，然后用下界 \[
 c_0=1+u/2+3u^2/8,\quad B_0=Wc_0/f_1,\quad
 L=\frac{f_0-2A_0}{f_0-A_0}-t_1 .
\] 分别有 \(c\ge c_0\)、\(Wc/F\ge B_0\)、\(\ell\ge L\)。最后一式用
\(F\le s A_0/(s-1)\) 和 \(\ell=2-s-t\)。若 \(L+B_0>1\)，则
\(m_C\ge Wc/F\) 已不可能。

余下 \(246\) 盒均有 \(t_0,L>0\) 及
\(0\le E_0=S A_0/f_0-(S-1)<t_0 L/2\)。置 \[
 z_0=t_0-E_0/L,\quad v_0=L-E_0/t_0,\quad
 p_0=(1-z_0-v_0)/S,\quad g_0=(1-1/S)B_0 ,
\] \[
 x_0=1-\tfrac12((1-k/f_1)/t_0+Rt_1),\qquad d=\min(z_0,g_0).
\] 则 \(z\ge z_0>0,v\ge v_0>0,p\le p_0,m_C-r\ge g_0\)。各盒均有
\(x_0>1/2\)，所以 (12) 给出 \(x\ge x_0\)。程序逐盒检验 \[
 1-L-B_0<
 d\left(v_0-p_0+B_0x_0-\frac{2E_0}{S}
 \left(\frac1{z_0}+\frac1{g_0}\right)\right),
\] 与 (14) 矛盾。这就证得 (10)。

最后，\(D_6\) 的 \(0,3,8\) 面围成的三角形内角按从小到大分别在 \[
 (26.42^\circ,26.43^\circ),\quad(54.14^\circ,54.15^\circ),
 \quad(99.42^\circ,99.44^\circ)
\] 内，角度数值均由有理交错级数包围。三个内角与 \(T\)
的对应角之差的绝对值都小于
\(30^\circ\)。按内角大小匹配顶点并选取手性，使对应的面法向顺序一致。三对法向的角度偏差适当展开到实轴后，两两之差就是相应内角之差，至多差一个符号。因此三个偏差的极差小于
\(30^\circ\)。用最大与最小偏差的中点作统一校正，即得定理。

\section{第 18
篇 共同反射方向决定的精确谱界}

本篇把不同极大反射切三角形的方向放进同一个矩阵。只知道一组三角形时得到上界二。知道几组不同的方向，就可以问这些方向同时活跃时最大的反射倍率，并且直接确定取等的容器。

\subsection{1 从方向表到非负矩阵}

取有限个不同的单位方向
\(N\)，要求它们正张成平面，且不含一对反向。把凸体的反射中心移到原点，记
\(s=s(K)>1\)。所谓 \(N\) 同时活跃，就是 \[
 -K\subseteq sK,\qquad h_K(-u)=s h_K(u)\quad(u\in N).
\]
任何若干个极大反射切三角形的面法向之并都满足这两项要求。因为对每个三角形，三条支撑不等式以正平衡权相加必须取等。反向的一对不可能同时活跃，否则
\(s=1\)。

先把 \(N\) 和 \(-N\) 在圆上按角度排列，分别着两色。对 \(N\)
的每一段同色连续方向，只保留首尾，单个方向就保留它自己。记余下的方向为
\(u_1,\ldots,u_m\)，仍按圆周次序，称为
\(N_0\)。删除的方向都在保留方向间小于 \(\pi\)
的角内，不改变正张成性。对每个 \(i\)，取夹住 \(-u_i\)
的两条相邻保留射线，定义矩阵 \(L\) 的第 \(i\) 行， \[
 -u_i=L_{ij}u_j+L_{i,j+1}u_{j+1},\qquad
 L_{ij},L_{i,j+1}>0,
\] 其余项为零。系数可用两个行列式相除求得。

\textbf{定理 1。} 在满足上述同时活跃条件的全部凸体中， \[
 \boxed{\max s(K)=\rho(L).} \tag{1}
\] \(\rho(L)\) 是谱半径。最大值取到，容器除平移和正比例缩放外唯一。取
\(L\) 的任一正右特征向量 \(v\)，取等形状恰是 \[
 P(v)=\{x:u_i\cdot x\le v_i,\ 1\le i\le m\}.
\]
因此只需解方向表给出的一个线性特征值问题，就确定这项反射倍率极值和取等多边形。这里没有先把候选容器限制成多边形。

\subsubsection{1.1 不可约性}

设两色在圆上各有 \(k\) 段。对径映射保序，交换颜色，且平方为恒等，故在这
\(2k\) 段上恰好移动 \(k\) 段。于是 \(k\) 必为奇数。\(k=1\) 会使全部
\(N\) 位于开半圆内，所以 \(k\ge3\)。每个同色段的角跨度严格小于
\(\pi\)，因为超过半圈会遇到该段首个方向的反向。

按 \(N\) 所在的 \(k\) 段循环编号，写 \(k=2r+1\)。第 \(i\)
段任一保留方向的反向落在第 \(i+r\) 段末尾和第 \(i+r+1\)
段开头之间。故矩阵的有向图从该段任一点都能走到这两个指定端点。由于 \(r\)
与 \(k\)
互素，只走第一种步长也能到达每一段。最后一步可以任选一个目标端点，所以图强连通。由
Perron--Frobenius 定理，\(L\)
有唯一到缩放的正右特征向量和正左特征向量。每行和严格大于一，故
\(\rho(L)>1\)。

\subsubsection{1.2 上界与存在性}

记 \(h=(h_K(u_i))\)。原点在内部，故 \(h>0\)。由支撑函数的次可加性， \[
 s h_i=h_K(-u_i)\le (Lh)_i.
\] 乘正左特征向量求和得到 \(s\le\rho(L)\)。等号迫使每行都等号，\(h\)
是正右特征向量。

还要验证正特征向量确实是支撑值。若 \(z\) 是某凸体在 \(N_0\)
上的支撑值向量，则 \(P(z)\)
在这些方向上仍取原支撑值。其余方向的值由相邻两射线线性插出，因为其间没有其他面法向。因此
\(Lz\) 恰是 \(-P(z)\) 在 \(N_0\) 上的支撑值向量。写
\(\rho=\rho(L)\)，从单位圆盘的向量 \(\mathbf1\) 出发，作平均 \[
 z_n=\frac1n\sum_{j=0}^{n-1}\rho^{-j}L^j\mathbf1 .
\] 各项都是支撑值向量，平均也一样。将 \(\mathbf1\)
夹在正特征向量的两个正倍数之间，可知所有项一致有界且远离零。取子列极限，仍是支撑值向量，因为对应外包多边形一致有界，选各方向支撑点取子列即可。又
\(\rho^{-1}Lz_n-z_n\to0\)，故此极限就是某个正特征向量。于是
\(h_{P(v)}(-u_i)=\rho v_i\)，并且
\(-P(v)\subseteq\rho P(v)\)。任何平移都无法再减小倍率，沿 \(N_0\)
的正平衡组合求和即可。被删除的方向仍活跃，因为同色段的两端之间及其反向区间都没有保留的面法向，两个支撑函数在两端取等便在中间恒等。

\subsubsection{1.3 为什么没有别的取等形状}

若等号成立，置 \(P=P(h)\supseteq K\)。对从 \(u_j\) 到 \(u_{j+1}\)
的开角区间，记其对应的多边形顶点为 \(x_j\)。

\begin{itemize}
\tightlist
\item
  若区间内有某个 \(-u_i\)，则 \(h_K(-u_i)=h_P(-u_i)\)，且 \(P\)
  在此方向只支撑在 \(x_j\)，从而 \(x_j\in K\)。
\item
  若区间内没有这样的方向，则反向的两个端点 \(-u_j,-u_{j+1}\)
  位于同一个开角区间内。由前一项，该区间的顶点 \(y\) 已属于
  \(K\)。反射包含给出 \(-y/s\in K\)。它在 \(u_j,u_{j+1}\)
  上同时取到相应的支撑值，所以正是 \(x_j\)。
\end{itemize}

于是全部顶点都被迫属于 \(K\)。取等时 \(N_0\)
中每个方向都真有一条直边。否则该方向在两个实际面法向间的开角内，\(h_P\)
在其中线性，非负凹函数 \(\rho h_P(u)-h_P(-u)\)
在内点为零，只能处处为零。这与某一侧紧邻的间隙中含有一个反向的活跃方向矛盾，因为同一对相反方向不能同时活跃。

\subsection{2 谱差给出形状距离}

固定 \(N\)，取左特征向量 \(\pi>0\)，归一化
\(\pi^{\mathsf T}\mathbf1=1\)，再使
\(\pi^{\mathsf T}h=\pi^{\mathsf T}v=1\)。置 \[
 \delta=Lh-sh,\qquad
 \pi^{\mathsf T}\delta=\rho-s,\qquad
 0\le\delta_i\le(\rho-s)/\pi_{\min}.
\] 在 \(\pi^\perp\) 上令 \(G\) 为 \(L-\rho I\)
的逆。由于正特征值单重，此逆存在。直接相减得 \[
 \|h-v\|_\infty\le
 \frac{2\|G\|_\infty}{\pi_{\min}}(\rho-s).
\] 写 \(a=\min_j|\det(u_j,u_{j+1})|\)，\(b\) 为 \(L\)
所有正元的最小值。则 \[
 \boxed{
 d_H(K,P(v))\le
 \frac{\rho-s}{\pi_{\min}}
 \left(\frac1{a^2 b}+\frac{4\|G\|_\infty}{a}\right).} \tag{2}
\] 确实，由两条相邻支撑线的交点直接解出
\(d_H(P(h),P(v))\le2\|h-v\|_\infty/a\)。对含 \(-u_i\) 的间隙，在 \(K\)
上取 \(y\in F_K(-u_i)\)。它在两条相邻支撑线上的非负缺口以该行系数相加为
\(\delta_i\)，所以
\(|x_j-y|\le\delta_i/(ab)\)。对空的间隙，照上节在反向间隙取顶点
\(y_0\)，再取 \(y\in F_K(-u_j)\)。这时 \(-y/s\) 已在第 \(j\)
条支撑线上，它到第 \(j+1\) 条支撑线的缺口至多为 \(|y-y_0|/s\)。因此它离
\(x_j\) 至多为 \(\delta_j/(a^2 b)\)。各顶点到 \(K\) 的距离都有此界，故
(2) 成立。这个估计不要求边界光滑，常数依赖所选方向表。

\subsection{3 两组三角形给出的显式例子}

在同一套仿射坐标中，若两组极大反射切三角形都是等边的，忽略位似和平移后，方向相差
\(\omega\in[0,\pi/3]\)，则 \[
 \boxed{q=s(K)-1\le
 \frac{1-\sqrt3\tan(\omega/2)}{1+\sqrt3\tan(\omega/2)}.} \tag{3}
\] 在 \(0<\omega<\pi/3\)，等号多边形是两个同尺度等边三角形的 Minkowski
和，再取回原仿射坐标。式中的角度在把三角形变成等边的公共仿射坐标中计算。原问题的欧氏宽度和长度不随意在该坐标中使用。若
\(q>.535\)，得到 \(\omega<2\arctan(.465/(1.535\sqrt3))\)，约为
\(19.84^\circ\)。

这里还有一个逐记录证明。将两个等边三角形 \(T,U\)
的重心置零，内切半径均取 \(1/3\)。任取非负测度 \(\mu\)，则 \[
 \frac{\mu(m_T)+\mu(m_U)}{\mu(h_T)+\mu(h_U)}
 \le\frac{1+\cos\omega-\sqrt3\sin\omega}
         {1+\cos\omega+\sqrt3\sin\omega}\quad(\mu\ne0).
\]
只需在两组三角形的正反面法向上检验。正向的分子、分母分别为右边分子、分母的三分之一，反向的分子非正。其余方向由相邻射线线性插值得到。对变换后的
\(S_K\) 积分，两个中位数积分各是相应支撑积分的 \(q\)
倍，因为正平衡比值对平移和正缩放不变，故得到 (3)。另一方面，\(T+U\)
在六个面法向上都满足反射倍率取等，验证上界确实达到，唯一性由定理 1
得到。\(\omega=0\) 时为原三角形上界，\(\omega=\pi/3\)
时两组正反相对，不能同时以 \(s>1\) 活跃。

\subsection{4 全体活跃法向究竟分成几组}

下面用 (1) 得到一个不必指定任何方向的上界。令 \(\mathcal A\)
是\textbf{全部}反射活跃法向组成的闭集，\(s(K)>1\)。在圆上把
\(\mathcal A,-\mathcal A\)
涂成两色。两者紧且不交，故换色只会发生有限次。同一色的一段允许有任意空隙，只要空隙中没有另一色的点。设
\(\mathcal A\) 有 \(k\) 段。

\textbf{定理 2。} \(k\ge3\) 是奇数，并且有锐界 \[
 \boxed{s(K)\le\sec(\pi/k).} \tag{4}
\] 等号成立当且仅当 \(K\) 是正 \(k\) 边形的非奇异仿射像。

因此本稿竞争面积内的\textbf{每个万能凸体}都恰有三组反射活跃方向。因为
\(k\ge5\) 时上界不超过 \(\sec(\pi/5)<1.237\)，而这里
\(s(K)>1.535\)。把三组记为
\(\mathcal A_1,\mathcal A_2,\mathcal A_3\)，则全部极大反射切三角形的面法向组恰好是
\[
 \boxed{\mathcal A_1\times\mathcal A_2\times\mathcal A_3.} \tag{5}
\]
每一组中可以独立选方向。三组各取一条后，三条射线与它们的反向严格交错，因而正张成平面，且三条都活跃。反之若一份三角形在同一组内用了两条，其第三条法向的反向必须落在前两条之间，违反同色段的定义。这里的三组是由反射等号划出的集合，与三组法向一篇从一个给定三角形产生的三个开区间意义不同。

\subsubsection{4.1 一个奇环的最小特征值}

由反射切三角形的存在，\(\mathcal A\) 正张成平面。第 1.1
节的段数论证仍成立。从每一段各取一个
\(u_i\)，按圆周正序编号。它们与反向逐个交错，每个间隙恰有一个反向，特别地这些方向仍正张成平面。令
\(k=2r+1\)，用它们构造 (1) 的矩阵 \(L\)，谱半径记
\(\rho\)，取正右特征向量 \(v\)。现在将编号改为每步沿原圆周序前进 \(r\)
位，因 \(r,k\) 互素，这是一个循环。新编号下 \(L\)
每行只有两项，恰在前一位和后一位。

定义 \[
 P_{ij}=\frac{L_{ij}v_j}{\rho v_i},\qquad y_i=\frac{u_i}{v_i},
 \qquad Py=-\rho^{-1}y .
\] 最后一个等式对两个坐标分别成立。\(P\) 每行和为一。从 \(y_i\) 到
\(y_{i+1}\) 沿正向的夹角 \(\alpha_i\) 严格在 \((0,\pi)\)，因为
\(u_{i+1}\) 是原圆周序中 \(-u_i\) 之前紧邻的射线。绕一轮共转
\(2\pi r\)，故 \(\sum_i(\pi-\alpha_i)=\pi\)。

记 \(D_i=\det(y_i,y_{i+1})>0\)，则 \[
 P_{i,i+1}D_i=P_{i,i-1}D_{i-1},\qquad
 w_i=\frac1{P_{i,i+1}D_i}.
\] 所以 \(w_iP_{i,i+1}=w_{i+1}P_{i+1,i}\)，\(P\) 对带权内积
\(\sum w_i f_i g_i\) 自伴。

\textbf{断言。} \(P+\rho^{-1}I\)
在此内积下半正定。先限于第零个坐标为零的超平面。向量
\(z_i=\det(y_0,y_i)\) 在核内，且 \(z_1,\ldots,z_{k-1}\)
非零、严格交替变号，因为前 \(j\) 步转角落在 \(((j-1)\pi,j\pi)\) 内。故对
\(f_0=0\)，展开平方即有 \[
 \left\langle f,(P+\rho^{-1}I)f\right\rangle_w
 =\sum_{i=1}^{k-2}(-w_iP_{i,i+1}z_i z_{i+1})
 \left(\frac{f_i}{z_i}-\frac{f_{i+1}}{z_{i+1}}\right)^2\ge0 .
\] 对一般 \(f\)，先减去核中向量 \(i\mapsto y_0\cdot y_i\)
的适当倍数，使第零项为零，不改变二次型。断言得证。

\subsubsection{4.2 代入匀速转动的向量}

取
\(b_i=(\cos(2\pi ri/k),\sin(2\pi ri/k))\)，分别把两列坐标代入上式并相加。相邻向量内积都是
\(-\cos(\pi/k)\)，故 \[
 0\le\big(\rho^{-1}-\cos(\pi/k)\big)\sum_iw_i .
\] 结合 (1) 得
(4)。取等时两列坐标均在核内。该核维数至多二，因为相邻两项经三项递推唯一确定其余项。因此
\(y_i\) 是 \(b_i\) 的同一个非奇异线性像。由 (1) 的取等形状，\(K\)
平移缩放后由 \(y_i\cdot x\le1\) 围成，恰是仿射正 \(k\)
边形。反之正奇边形在每条面法向的正反支撑比均为
\(\sec(\pi/k)\)，面法向之间的开区间中含一条反向，故没有其他活跃方向。非奇异仿射变换保持反射倍率和两色交错次序。

\subsection{5 同一组中的两条法向能相差多远}

在 (5) 的情形，任选三组各一条，正缩放成
\(n_1+n_2+n_3=0\)。再从第一组另取一条，必要时对调后两组下标，将新增射线写成
\(n_4=n_1-t n_3\)，\(t>0\)。这时 \[
 \boxed{1+t\le q^{-2}.} \tag{6}
\] 直接按这四个非单位向量建矩阵即可。射线正缩放只使 (1)
的矩阵作对角相似变换。其正特征向量 \(v\) 满足 \[
 \rho v_1=v_2+v_3,\quad
 \rho v_2=v_1+v_3,\quad
 \rho v_3=\frac{v_4+v_2}{1+t},\quad
 \rho v_4=v_2+(1+t)v_3.
\] 于是 \(v_1=v_2,\ v_3=(\rho-1)v_1\)，消去 \(v_4\) 得
\((1+t)(\rho-1)^2=1\)。由 \(s(K)\le\rho\) 即得。等号时由定理 1
容器必是四边形。

若第一组在 \(n_1\) 的两侧最远分别达到 \(n_1-t n_3\) 和
\(n_1-v n_2\)，则把后一条作为基准，与 \((1+v)n_2,n_3\)
合成零和，得到更强的 \[
 (1+t)(1+v)\le q^{-2}.
\]
因此一侧的偏离越大，另一侧可保留的偏离越小。选定另外两组的射线以后，这是不依赖欧氏坐标的限制。若容器还满足本稿面积上限及四边形下界，则非平凡的四方向检验都不能取等。

\subsection{6 三组偏离的联合锐界}

在三组情形，整个谱方程还可以化成一个标量不等式。沿逆时针方向取每组的第一条射线，按正比例归一为
\[
 n_1+n_2+n_3=0.
\] 每组最后一条射线按下式取代表，其中下标按三循环取值。 \[
 m_i=n_i-t_i n_{i+2},\qquad t_i\ge0 .
\] 这是可行的，因为从 \(n_i\) 到 \(-n_{i+2}\)
之间先经过该组余下方向，才会遇到反向的一组。单点组取 \(t_i=0\)。本节的
\(m_i\) 是向量，与前文的重心坐标上限无关。

\textbf{定理 3。} 对 \(q=s(K)-1\) 有等价的两种写法 \[
 \boxed{
 \sum_{i=1}^3\frac{q t_i}{1+q+q t_i}\ \le\ 1-q
 \quad\Longleftrightarrow\quad
 q^2\left(\prod_i(1+t_i)-\frac{\prod_i t_i}{(1+q)^2}\right)\le1.} \tag{7}
\] 固定六条首尾射线，允许同组首尾重合，(7) 的等号唯一确定最大
\(q\)。定理 1
同时给出唯一到平移和位似的取等形状，它至多有六条边。若等号成立，每个同色段的\textbf{整段}都活跃。相邻同色段之间的空隙内必有一条活跃方向的反向，故该空隙中的反射不等式在内部严格。事实上在该空隙上，非负的反射余量沿直线截面为凹函数，在所述反向上严格为正。

\textbf{证明。} 在 \(N_0\) 上取正特征向量，\(n_i,m_i\)
对应的支撑值分别记 \(h_i,k_i\)，若两射线相同则共用同一项。对 \(-n_i\) 与
\(-m_i\) 分解得 \[
 \rho h_i=\frac{k_{i+1}+h_{i+2}}{1+t_{i+1}},\qquad
 \rho k_i=\rho h_i+t_i h_{i+2}.
\] 写 \(Q=\rho-1\)，消去 \(k_i\)，得到 \[
 h_1+h_2+h_3=(2+Q)\left(1+\frac{Q t_{i+1}}{1+Q}\right)h_i .
\] 解出三个 \(h_i\) 后相加，恰得 (7) 第一式在 \(Q\) 处取等。左端随 \(Q\)
不减，右端严格递减，\(q\le Q\)
即得不等式。通分整理得到第二式。取等形状由定理 1
给出，活跃整段的结论来自第 1.2 节的线性插值。

\textbf{控制同一套坐标里的总张角。} 对法向平面作同一个保向线性变换，将
\(n_i\) 变成相差 \(120^\circ\)
的三个等长向量。记在这套坐标中每组首尾间的夹角为 \(\omega_i\)。则 \[
 \boxed{
 \sum_i\omega_i\le 6\arctan\frac{1-q}{\sqrt3(1+q)}.} \tag{8}
\] 在本稿竞争面积下，三组总张角小于 \(59.524^\circ\)。这个小数用
\(\sqrt3>1.73205\)、\(\pi>3.1415926\)
及反正切级数截到九次项的上界就足够。这是对所有活跃射线的覆盖，不要求组内连通。坐标变换只做一次，不允许分别为三组调节。

为证 (8)，写 \(z=(\prod_i(1+t_i))^{1/3}\)。因 \(x\mapsto\log(e^x-1)\) 在
\(x>0\) 上严格凹，\(\prod_i t_i\le(z-1)^3\)，零项时亦成立。故 (7) 给出
\[
 q^2\left(z^3-\frac{(z-1)^3}{(1+q)^2}\right)\le1,\qquad
 z\le\frac{1+2q}{q(2+q)} .
\] 后一步用左端严格递增并代入等号值。另一方面 \[
 \omega_i=\arctan\frac{\sqrt3 t_i}{2+t_i}
 =\arctan\left(\sqrt3\tanh\left(\tfrac12\log(1+t_i)\right)\right).
\] 这是 \(\log(1+t_i)\) 的递增凹函数。取平均后代入 \(z\)
的上界，再用正切二倍角公式即得 (8)。除三角形情形外，取等要求三个 \(t_i\)
相同且 (7)
取等。于是法向平面变换所对应的原平面逆转置坐标中，取等形状正是第 3
节两等边三角形的 Minkowski 和。

\subsection{7 从精确活跃到有正质量的近活跃方向}

取反射中心为原点，写 \[
 R(u)=h_K(-u)/h_K(u),\qquad
 \mathcal A_\sigma=\{u:R(u)\ge\sigma\},\qquad
 \nu_K(du)=\frac{h_K(u)}{2|K|}\,dS_K(u).
\] \(\nu_K\)
是概率测度。下面的放宽很重要，因为精确活跃方向可以只有三条，在光滑凸体上甚至没有弧长质量。

\textbf{对每个 \(\sec(\pi/5)<\sigma\le s(K)\)，\(\mathcal A_\sigma\)
仍恰分成三个同色段。}
因为它和反向不交且包含全体活跃方向。由每段选代表后，虽然不再得到活跃等式，仍有
\(\sigma h\le Lh\)。前面关于上界的全部论证只用这个不等式，所以段数若为五或更多，必有
\(\sigma\le\sec(\pi/5)\)，矛盾。(7)、(8) 也适用，只要在这两式中把 \(q\)
换成 \(\sigma-1\)。

固定一个极大反射切三角形，其面法向在所有这些层次中始终一段一条。每一段都位于对应的原区间
\(P_i\) 内，因为不可能跨过另一活跃方向的反向。随 \(\sigma\)
增大，各组逐一缩小，无须重选三角形。从放宽的三段分别任选一条，所成切三角形的反射比也至少为
\(\sigma\)，沿三条法向以正平衡权相加即可。

\textbf{竞争面积下的质量。} 注意 \[
 \int R\,d\nu_K=\frac{V(K,-K)}{|K|}
 \ge 1+q\beta_{K,T}.
\] 最后一步见共同接触权几何对偶一篇的奇部投影恒等式。于是对
\(1<\sigma<s\)， \[
 \nu_K(\mathcal A_\sigma)
 \ge\frac{1+q\beta_{K,T}-\sigma}{s-\sigma}.
\] 取 \(\sigma=1.237>\sec(\pi/5)\)，用
\(\beta_{K,T}>.63\)、\(q>.535\)，右端严格大于 \[
 \frac{.63\cdot .535-.237}{.535-.237}>.3357 .
\] 所以对每个面积不超过 \(.243674\)
的万能凸体，在同一反射中心、同一组三个区间里，反射支撑比达到 \(1.237\)
的方向承担超过三分之一的面积权。这是按法向统计的合计值，不主张同一次摆法同时命中三个放宽段。

\textbf{谱等号还有一个不含矩阵的判据。} 当
\(s(K)>1\)，对精确活跃集取首尾射线，记相应矩阵为 \(L\)。则 \[
 \boxed{s(K)=\rho(L)\quad\Longleftrightarrow\quad
 V(K,-K)=s(K)|K|.} \tag{9}
\] 正向由定理 1
的取等多边形每条面法向都活跃得到。反向由上面的积分恒等式，\(S_K\)
必集中在精确活跃集上。在某同色段首尾之间的角锥内，\(h_K(-u)\)
是线性的，因为对面没有活跃方向，也就没有法向弧长质量。因此
\(s h_K(u)-h_K(-u)\) 凸、非负，在首尾均为零。它只能恒零，\(h_K\)
在这里也线性。这样每段内部没有法向弧长质量，整个 \(S_K\)
只能集中在保留射线上，故 \(K=P(h)\)。于是 \(Lh=sh\)，得证。

这给出一个形状限制。如果竞争面积内的万能容器达到
(9)，它必是五边形或六边形。三段的端射线至多六条，四边及以下又由本稿四边形证书排除。是否能排除余下两种，需要进一步使用完整的共同朝向条件。

\section{第 19
篇 共同接触权与放宽外框的面积变化率}

\subsection{1 先只平衡合力}

设 \(K\) 有内点，面积 \(A\)。取有限个开法向集 \(C_1,\ldots,C_m\)，记 \[
 K_i=\bigcap_{u\notin C_i}\{x:u\cdot x\le h_K(u)\},\qquad
 Y(t,b)=(1+t)K\cap\bigcap_i(K_i+b_i).
\] \(K_i\) 允许无界。问题是在每份分解 \(S_K=\int\mu\,d\Lambda\)
中，多少权重必须来自同一份 \(\mu\) 同时给所有 \(C_i\) 正质量。这里
\(\mu\) 为平衡概率，暂时只要求零合力。用 \(a_\mu=\mu(h_K)\) 加权，除以
\(2A\) 后为概率。记上述权重的下确界为 \(p\)。

\textbf{定理 1。} 在下列上确界中，只取 \(t>0\) 且交集有内点的平移组
\(b=(b_i)\)。有 \[
\boxed{
 p=\sup_{t,b}\frac{\sqrt{|Y(t,b)|/A}-1}{t}
 =\sup_{t,b}\frac{V(K,Y(t,b))/A-1}{t}.
} \tag{1}
\] 即使限制每个基本平衡概率至多用三条法向，\(p\)
也不变。真正的路径压力还要满足力矩、同一路径与路径变分条件，所以 (1)
是对它的下界。

\textbf{证明。} 先给每个可能缺席的 \(C_i\) 一类标签 \(i\)，另用标签
\(0\) 表示未分配的部分。令非负测度 \(\sigma_0,\ldots,\sigma_m\) 满足 \[
 \sum_{i=0}^m\sigma_i=S_K,\qquad
 \sigma_i(C_i)=0\quad(i\ge1),\qquad
 \int u\,d\sigma_i=0\quad(i\ge1).
\] 余项 \(\sigma_0\) 自动平衡。则 \[
 2Ap=\min\int h_K\,d\sigma_0 .
\]
从任意原分解出发，把每份基本记录送给它缺席的首个标签，全到的送给零，便得一个可行组。反过来，将每一非零
\(\sigma_i\)
归一化成一份基本概率，即得到代价不超过右端的分解。若想限制到三点，只需对每项使用紧支撑集上的平衡概率极点表示。极点至多三点，因为若支撑上有四块互不相交的正质量集合，便可在这四块上作保持总量与两项一阶矩的非零正反扰动。用紧可度量凸集上的重心表示即可保持整份测度。

暂时去掉各标签的平衡条件，考虑它们的向量矩和最后一项代价组成的有限维紧凸集。紧性来自
\(S_K\)
的支配和各补集闭。把所有矩为零、代价严格低于最小值的任一指定点分离。代价系数必为正，因为存在矩为零的可行点。归一化后，对其余线性系数
\(v_i\in\mathbb R^2\)，逐方向选择代价最低的允许标签，得到 \[
 \begin{aligned}
 g_v(u)&=\min\big(\{h_K(u)\}\cup\{v_i\cdot u:u\notin C_i\}\big),\\
 2Ap&=\sup_v\int g_v\,dS_K . \qquad\text{(2)}
 \end{aligned}
\] 取最小下标打破并列使选择可测。反向界可直接由任一平衡标签组积分验证。

现在 \(Y(t,tv)\) 是预算 \(h_K+t g_v\) 的 Wulff 体。故 \[
 \sqrt{A\,|Y(t,tv)|}\le V(K,Y(t,tv))
 \le A+\tfrac t2\int g_v\,dS_K .
\] 另一方面，\(g_v\)
有界且下半连续。可从下方用递增的连续函数逼近。对每个连续函数
\(f\le g_v\)，相应 Wulff 体包含于 \(Y(t,tv)\)，面积右导数为
\(\int f\,dS_K\)。先取 \(t\downarrow0\)，再让 \(f\) 上升到 \(g_v\)，即得
(1)。证毕。

\subsection{2 有内接多边形就能检验的下界}

实际使用时不必知道 \(K\) 的其余支撑值。取 \(P\subseteq K\)，将 \(P\)
代替 \(K\) 定义放宽外框 \(P_i\)。给定 \(\lambda>0\) 与
\(v_i\in\lambda P\)，选凸集 \[
 Y\subseteq\bigcap_i(P_i+v_i).
\] 假定没有一个方向同时属于全部
\(C_i\)，本节的三个区间两两分离，满足此条件。令 \(g=h_Y-h_P\)。对每个
\(u\notin C_i\)，有 \(g(u)\le v_i\cdot u\)。在每个方向还都有
\(g\le\lambda h_P\le\lambda h_K\)。所以 \[
 \boxed{p\ge \frac{V(K,Y)-V(K,P)}{\lambda A}
 \ge\frac{V(P,Y)-A}{\lambda A}.} \tag{3}
\] 只用了混合面积对每一个变量的单调性。若 \(P\)
的逆时针各边向量顺时针转四分之一圈得 \(m_l\)，选
\(Y=\operatorname{conv}\{y_l\}\)，则 \[
 \sum_l m_l\cdot y_l>2A_0(1+\lambda\xi),\quad
 v_i\in\lambda P,\quad y_l-v_i\in P_i\quad(\text{所有 }l,i) \tag{4}
\] 就能对面积不超过 \(A_0\) 的所有 \(K\supseteq P\) 证明
\(p>\xi\)。这是一组线性不等式。第一项不需要预先知道 \(Y\) 的顶点顺序。

还有接触力度版本。记 \(d\mathbb P_K=a_\mu\,d\Lambda/(2A)\)。若
\(0<\rho<\xi\)，按 \(\mathbb P_K\) 至少 \((\xi-\rho)/(1-\rho)\)
的记录满足 \(\mu(g)>\rho\lambda a_\mu\)。对同一份这样的记录，每个
\(C_i\) 都满足 \[
 \mu(C_i)\operatorname{diam}P>\rho\,a_\mu .
\] 因为在 \(C_i\) 外 \(g-v_i\cdot u\le0\)，在内则至多为
\(\lambda\operatorname{diam}P\)。对最优体作预算
\(h_K-\tau(g-\rho\lambda h_K)\) 的变分，也能像前篇定理 2
一样，在同一条失败路径的每个合法朝向都得到三面近接触。这里三条法向的总加权支撑缺口小于
\(\tau\lambda(1-\rho)a_\mu\)。具体地，由平移消元得一份至多用三个法向的平衡概率
\(\mu\)，原朝向的支撑缺口非负且小于
\(\tau(\mu(g)-\rho\lambda a_\mu)\)。所以上式仍逐组成立。若各 \(C_i\)
两两不交且共有三组，就恰有三个正权。

\subsection{3 力矩也有几何对偶，且适用于任意凸体}

记 \(\eta_{\rm arc}\)
为弧长连同相应外法向组成的测度。再把每条非退化直边上的弧长平均分到两个端点，仍保留该边法向，得到
\(\eta_{\rm end}\)。同一个顶点在两条边上的贡献用不同法向，仍是两项。两份测度的法向边缘相同，都等于
\(S_K\)。

要求每份记录仍是概率，增加零力矩条件 \[
 \int u\cdot Jx\,d\mu(u,x)=0,\qquad
 x\in K,\quad u\cdot x=h_K(u).
\] 用 \(p_{\rm rot}\)
表示总压力在每条直边上按凸序支配弧长时共同接触面积权的最小值，法向边缘仍为
\(S_K\)。记 \(p_{\rm arc}\) 为总压力位置和法向的联合测度指定为
\(\eta_{\rm arc}\) 时的最小值。这里仍先放开同一路径可访问的接触组限制。

\textbf{力矩对偶。} 定义 \[
 g_{v,\omega}(u,x)=
 \min\big(\{h_K(u)\}\cup
 \{v_i\cdot u+\omega_i\,u\cdot Jx:u\notin C_i\}\big).
\] 则 \[
 \boxed{2A p_{\rm rot}=\sup_{v,\omega}\int g_{v,\omega}\,d\eta_{\rm end},
 \qquad 2A p_{\rm arc}=\sup_{v,\omega}\int g_{v,\omega}\,d\eta_{\rm arc}.} \tag{5}
\] 两项都可以把基本记录限制到四点。

事实上，沿边凸序保证每条边的压力总量为边长，一阶矩为边长乘中点。把边上每个接触点按线性内插分配到两个端点。合力、力矩和每个法向的压力都不变，因而共同接触事件也不变。新的总压力恰为
\(\eta_{\rm end}\)，因为没有直边的方向，其支撑点已由法向唯一确定。反过来，端点各半的压力本身在凸序上支配弧长。故第一项恰等价于总压力联合测度指定为
\(\eta_{\rm end}\)。现在对两项分别重复 (2)
的紧凸分离，将每个标签的两项合力分量扩成合力与力矩三项即可。极点至多四点的论证相同。

\subsubsection{3.1 几何形式}

只保留 \(\mathcal N=\operatorname{supp} S_K\) 中的方向，置 \[
 K_i^*=\bigcap_{u\in\mathcal N\setminus C_i}
 \{x:u\cdot x\le h_K(u)\}.
\] 对多边形这就是按整面删除的外框。对一般凸体，\(\mathcal N\)
本身也足以定义 \(K\)。确实，在 \(\mathcal N\) 的补区间内
\(h_K''+h_K=0\)，故 \(h_K\) 由同一个点的线性函数给出。补区间长小于
\(\pi\)，否则由连续性会有一对反向的支撑宽度为零。因此每个省去的约束由区间两端推出。固定一个边界点，与之关联的
\(\mathcal N\) 中的法向至多两个。因为角点法锥内部的方向弧长测度为零。

对连续速度场 \(W:\partial K\to\mathbb R^2\)，令 \[
 Y_t=\operatorname{conv}\{x+tW(x):x\in\partial K\}.
\] 要求对充分小的 \(t\ge0\) 有 \(Y_t\subseteq(1+t)K\)，并且 \(Y_t\)
对每个 \(i\) 都包含于将 \(K_i^*\)
作一个从恒等出发的可微刚体运动后的像。各外框的运动独立。记 \(\dot A(W)\)
为 \(|Y_t|\) 在 \(0\) 的右导数。则 \[
 \boxed{\begin{aligned}
 p_{\rm rot}&=\sup_{W\ {\rm 在每条直边上仿射}}\frac{\dot A(W)}{2A},\\
 p_{\rm arc}&=\sup_{W\ {\rm 连续}}\frac{\dot A(W)}{2A}.
 \end{aligned}} \tag{6}
\]
两个上确界均只取满足上述包含的连续场。对多边形，第一项只需移动原有顶点。若对每条直边允许鼓起，则得到第二项。

\textbf{面积导数。} 把原点放在内部。对正则边界点 \(x\)，令 \(u\)
为其唯一法向，写 \[
 H_W(u,x)=\max\left\{\sum_j q_j u\cdot W(x_j):
 q_j\ge0,\ \sum_j q_j=1,\ x_j\in K,\ u\cdot x_j=h_K(u),\
 \sum_j q_jx_j=x\right\}.
\] 这是同一支撑面上法向速度的最小凹上界。则 \[
 \dot A(W)=\int H_W(u,x)\,d\eta_{\rm arc}(u,x). \tag{7}
\]

为证 (7)，写 \(x=r_0 e\)，其中 \(e\) 为径向单位向量，\(r_t\) 为 \(Y_t\)
在方向 \(e\) 的径长。因 \(Y_t\) 与 \(K\) 的 Hausdorff 距离为
\(O(t)\)，有 \(r_t-r_0=O(t)\)，常数对 \(e\)
一致，这也可由内切球给出两个相似夹逼。取 \(r_te\) 处的任一支撑法向
\(u_t\)，则 \(u_t\to u\)。对任一上式可行组合， \[
 (r_t-r_0)u_t\cdot e\ge t\sum_j q_j u_t\cdot W(x_j).
\] 反过来，把 \(r_te\) 写成至多三个运动点的凸组合，以 \(u\) 投影，得到
\[
 (r_t-r_0)u\cdot e\le t\sum_j q_{j,t}u\cdot W(x_{j,t}).
\] 取子列极限，正极限权重的原边界点都在对应支撑面上，平均为
\(x\)，故两侧界给出径长右导数 \(H_W(u,x)/(u\cdot e)\)。径向角
\(\varphi\) 与弧长的换元关系是
\(d\ell=r_0\,d\varphi/(u\cdot e)\)。对极坐标面积式用支配收敛即得
(7)。整个论证只需要几乎处处有唯一法向。

\textbf{上界。} 若第 \(i\) 份刚体速度为 \(v_i+\omega_i Jx\)，对每个满足
\(u\in\mathcal N\) 且 \(u\cdot x=h_K(u)\) 的接触对，都有 \[
 u\cdot W(x)\le g_{v,\omega}(u,x).
\] 右端在同一面上关于位置凹。因此
\(H_W\le g_{v,\omega}\)，得到第二项的上界。若 \(W\) 在每条直边上仿射，则
\(H_W=u\cdot W(x)\)，其弧长积分等于端点积分，得第一项的上界。

\textbf{下界。} 固定 \(v,\omega\)。在紧接触集 \[
 \mathcal D=\{(u,x):u\in\mathcal N,\ x\in K,\ u\cdot x=h_K(u)\}
\] 上，\(g=g_{v,\omega}\) 有界且下半连续，故有连续函数
\(g_r\uparrow g\)。要验证第一项，先在删去各直边相对内部后的紧点集 \(B\)
上构造速度。验证第二项时直接取 \(B=\partial K\)。

给定 \(\varepsilon>0\)。每个 \(x\in B\)
只有至多两条待考虑的法向，有两条时线性无关。因此有常向量 \(w_x\)
解出全部方程 \[
 u\cdot w_x=g_r(u,x)-2\varepsilon\qquad ((u,x)\in\mathcal D).
\] 由紧性及连续性，在 \(x\) 的某个相对邻域内，对所有接触对都能用同一个
\(w_x\) 将上式的误差控制在 \(\varepsilon\) 以内。否则取一串反例点收敛到
\(x\)，法向子列的极限仍在
\(\mathcal D\)，矛盾。取有限子覆盖并用连续单位分解合并这些常向量，得连续速度
\(W\)。于是在 \(B\) 上 \[
 g_r-3\varepsilon\le u\cdot W\le g_r-\varepsilon.
\]
第一项再在每条直边上线性内插。这样得到的速度在整条边界仍连续，因为无穷多条不同直边的长度必趋零。由
\(g\) 的凹性，所有接触对都保有 \(u\cdot W\le g-\varepsilon\)。

取由 \(v_i,\omega_i\)
给出的平移和旋转。严格的一阶余量保证充分小的正时间内全部包含成立。这里对每组原支撑约束及运动点取紧积，若有违例趋于零时刻，其极限必是接触对，便与严格的一阶余量矛盾。用
(7)，第一项的面积导数至少为
\(\int(g_r-3\varepsilon)\,d\eta_{\rm end}\)，第二项至少为
\(\int(g_r-3\varepsilon)\,d\eta_{\rm arc}\)。令
\(\varepsilon\downarrow0\)、\(r\to\infty\)，再取速度上确界，即得 (6)。

\subsubsection{3.2 两种速度限制确实有区别}

考虑四边形 \[
 K=\operatorname{conv}\{(0,0),(1,0),(1.1,1),(.6,1)\}.
\] 三组开区间分别只取底、顶、右斜边的法向。则 \[
 p_{\rm rot}=0,\qquad p_{\rm arc}\ge1/15 .
\]

先用端点各半的压力。把全部顶边压力 \(.5\) 配给底边两端的
\(.075,.425\)，两边的合力和合力矩都刚好相消，因为顶边中点横坐标为
\(.85\)。其余压力也自动平衡。第一组缺右斜边，第二组缺顶边，故
\(p_{\rm rot}=0\)。

再要求总位置压力为均匀弧长。四边按底、右、顶、左顺序，带长度的外法向为
\[
 (0,-1),\quad(1,-.1),\quad(0,.5),\quad(-1,.6).
\] 任一平衡记录的右、左两项系数相等，均为 \(r\)。若顶边系数为
\(s\)，底边系数就是
\((r+s)/2\)。所以用到顶边却没有三组全到的记录只能用顶、底两边。这些记录在顶、底各取相同的压力质量
\(w\)，由力矩两处的横坐标均值也相同。顶边均匀压力中选质量
\(w\)，均值至少 \(.6+w/2\)。底边中选质量 \(w\)，均值至多 \(1-w/2\)。故
\(w\le .4\)。剩下至少 \(.1\)
的顶边压力属于三组全到的记录。以原点为左下角时其余支撑值都非负，顶边支撑值为一，故共同权至少
\(.1/(2|K|)=1/15\)。

这个四边形说明为何不能直接在每条直边上指定均匀弧长后，再把转动加入平移外框。这样求出的数可能严格偏大。

\subsection{\texorpdfstring{4 对固定 \(0,3,8\)
的同一朝向作几项检验}{4 对固定 0,3,8 的同一朝向作几项检验}}

取 \(A_0=.243674\)。本节只假设 \(|K|\le A_0\)，且 \(K\)
能分别容纳单位线段和由两条边长 \(1/2\) 的等边三角形边组成的路径。令
\(N_i\) 依次为第 27 稿 \(D_6\) 的 \(0,3,8\)
三条面法向，允许同时作一次正交变换。记 \[
 C_i(z)=\{u:|\det(N_i,u)|<z N_i\cdot u\}.
\] 这是半角 \(\arctan z\) 的开区间。以下范围三个区间两两不交。

\textbf{定理 2。} 存在同一组变换后的
\(N_0,N_3,N_8\)，使《固定模板的无条件角度控制》的四行弧长下界成立，同时以下共同接触权也全都成立。

\begingroup\small\begin{longtable}[]{@{}rrrr@{}}
\toprule\noalign{}
\(z\) & 半角约值 & 仅用两条路径 & 再用 \(s(K)>1.535\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(9/20\) & \(24.23^\circ\) & \(.025\) & \(.025\) \\
\(1/2\) & \(26.57^\circ\) & \(.10\) & \(.10\) \\
\(5/8\) & \(32.01^\circ\) & \(.15\) & \(.17\) \\
\(4/5\) & \(38.66^\circ\) & \(.16\) & \(.20\) \\
\end{longtable}\endgroup

最后两列均为 \(p\) 的严格下界 \(\xi\)。这里的 \(p\) 是第 1
节只要求零合力的最小权重。特别地，若 \(K\)
还是任一局部最优万能体，则对每一种成功选择，任何强压力表示都满足同样的下界。表中共同接触权按
\(\mathbb P_K\)
计算。每一行都要求在一条路径的同一个摆法中，三个区间都有正压力。各行的事件从上到下嵌套。不同于弧长检验，单看各个法向区间分别获得多少压力，不足以得出本表。

\textbf{复核办法。} 用《固定模板的无条件角度控制》同样的 \((x,y,u)\)
盒、分母 \(G=2^{20}\) 和五点内接多边形 \(P\)。模板方向的变换仍为 \[
 (N_x,N_y)\mapsto(24\sigma N_x-kN_y,\ k\sigma N_x+24N_y),
 \qquad \sigma=\pm1,\quad |k|\le12.
\] 每个未被面积或投影排除的接受叶先选同一组
\((\sigma,k)\)，按原来的整数检验通过四行弧长，并分别为本表四行独立构造
(4) 的有理数解。四行可以取不同的 \(v_i,\lambda,y_l\)。

具体地，若 \(P\) 有 \(n\)
个顶点，把它们的算术平均移到原点，坐标分母统一为
\(nG\)。由浮点线性规划寻找候选解，之后 \(v_i,y_l\) 用分母
\(10^8 nG\)，\(\lambda\) 用分母 \(10^8\)，全部条件用整数重新验证。除了
\(P\) 各面验证 \(v_i\in\lambda P\)，还须验证
\(y_l-v_i\in P_i\)。在后者中逐一检查 \(P\) 所有不在 \(C_i(z)\)
内的面法向及两端射线 \(N_i\pm z JN_i\)
即可。因为在不跨过面法向的相邻两条测试射线间，\(h_P\)
由同一个顶点给出，且夹角小于
\(\pi\)，中间方向的不等式由两端推出。最后重新算 (4)
首式，严格通过才接受。

所有闭盒都作二分覆盖。浮点搜索可以漏掉可行方案，此时只会多做细分，不用容差判定证明成功。整数比较的高次乘积用大整数，五点行列式及初始面积仍在
\(2^{53}\) 以内。

\textbf{为什么能在同一轮检验中使用反射倍率。} 若能证明 \(-K\) 平移后含于
\(1.535P\)，则
\(s(K)\le1.535\)，只须检验第三列。否则要求更强的第四列。下面给出足够的排除方法，仍只利用
\(P\subseteq K\) 及面积上限。

写 \(m_i\) 为 \(P\)
的边长乘外法向，\(h_i=h_P(m_i)\)，取任一组连续的面编号 \(I\)。对每个
\(x\in K\)，从 \(P\) 各边向 \(x\) 所张的外部三角形内部不交，其面积和恰为
\(|\operatorname{conv}(P,x)|-|P|\)。所以 \[
 x\cdot\sum_{i\in I}m_i
 \ \le\ \sum_{i\in I} h_i+\sum_i(x\cdot m_i-h_i)_+
 \ \le\ \sum_{i\in I}h_i+2(A_0-|P|).
\] 将 \(-m_j\) 写成两个这种向量和的非负线性组合，便得到 \(h_K(-m_j)\)
的上界
\(b_j\)。程序用浮点数选择组合，再用行列式算出精确系数并对上界向上取整。若对面法向的全部两点或三点正平衡权
\(c_j\) 都有 \[
 \sum_j c_j(b_j-1.535 h_j)\le0 ,
\]
平移消元即给所需的包含关系。两点情形可在三点的余子式中保留一个零系数。即使未能排除反射倍率，也可以直接用更强的第四列接受该叶。

程序 structure28/JointDual.cjs 由 Node.js
直接执行，只用标准运行时。复核共 \(2012625\) 个节点，面积或投影排除
\(445652\) 叶，弧长与共同权检验通过 \(560661\) 叶，其中 \(125356\)
叶证明了 \(s(K)\le1.535\) 而使用第三列，其余全部使用第四列。最大深度
\(43\)。四行弧长共作 \(6192163\) 次正长度的整数比较。

\subsection{5 什么时候真的可以压到三扇区下界}

现在用三组法向一篇\textbf{不收窄}的区间 \(P_i\)。取任一极大反射切三角形
\(T\)，重心为原点，\(s=s(K)>1\)，\(q=s-1\)。写 \[
 E_i=F_T(e_i)=[v_j,v_k],\qquad F_B(u)=\{x\in B:u\cdot x=h_B(u)\}.
\] 设 \(g\) 给出反射包含 \(g-K\subseteq sK\)。对
\(X_i\in F_K(-e_i)\)，有 \(Y_i=(g-X_i)/s\in F_K(e_i)\)。记 \(p\) 为第 1
节仅要求零合力时，同一记录触及三个原区间的最小面积权。

\textbf{定理 3。} 以下三件事等价。

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(p=q|T|/|K|\)。
\item
  每个 \(i\) 都能选 \(X_i\in F_K(-e_i)\)，使 \[
   \boxed{s Y_i-q E_i\subseteq F_K(e_i).} \tag{8}
  \]
\item
  有凸集 \(C\) 使 \(K=qT+C\)。并且对每个 \(i\)，可在 \(C\)
  的两条反向支撑线上选点 \(a_i\in F_C(e_i)\)、\(b_i\in F_C(-e_i)\)，使
  \(a_i+b_i=g\)。
\end{enumerate}

条件 (8) 把取等变成位置检验。沿 \(T\) 的每条边，以 \(Y_i\)
为中心，把整条边反向缩到 \(q\) 倍，所得线段必须留在 \(K\)
的对应直边上。只有长度足够还不够，还要检查端点。

\textbf{证明。} 记 \(m_T\) 为三个顶点投影的中位数。由上一部分知 \[
 M_\mu=\mu(m_T),\quad
 a_\mu-M_\mu\ge\frac qs\sum_i\mu(B_i),\qquad
 \int M_\mu\,d\Lambda=2q|T|.
\] 取第 1 节中达到最小值的分解。若条件 1
成立，每一份三区全到的记录几乎必有
\(a_\mu=M_\mu\)，因此它们只用三个中心法向
\(e_i\)。三正权唯一，按总量计恰好用掉 \(qS_T\)。其他记录都满足
\(M_\mu=0\)。若一份记录没到 \(P_i\)，则 \(\mu(A_i)=0\)，从而
\(\mu(B_i)=0\)，只能使用闭集 \[
 B_i^0=\{u:\ u\cdot v_i\text{ 是三个投影的中位数}\}.
\] 所以第一条恰好等价于 \[
 S_K=q S_T+\sigma_1+\sigma_2+\sigma_3,
 \qquad \sigma_i\ge0,\quad
 \int u\,d\sigma_i=0,\quad \operatorname{supp}\sigma_i\subseteq B_i^0. \tag{9}
\] 反向直接把每个非零项归一化成一份记录即可。

由 \(S_K\ge q S_T\)，函数 \(h_K-qh_T\)
加上其二阶导数是正测度，因此是某个凸集 \(C\)
的支撑函数。可先在圆上作光滑卷积，用光滑支撑函数的判别式，再取一致极限。于是
\(K=qT+C\)。六条射线 \(\pm e_i\)
按顺序把圆分成六段，每对相反的闭段恰好组成一个 \(B_i^0\)。将 \(S_C\)
划分成 (9)
的三项，段内的质量归属已经确定，只剩每条端射线的原子要在相邻两段间分配。

在 \(C\) 的边界上，分配这个原子等于在相应的支撑面选一个分割点
\(a(u)\)，把前后两段边长分别划给相邻法向区间。无原子时支撑点唯一。若
\(u,u'\) 为相邻的端射线，则配给这一段的 \(Ju\)
对弧长的积分，即沿相应边界段的位移，为
\(a(u')-a(u)\)。对面那一段同理。故每对相反段合力为零，等价于 \[
 a(u')+a(-u')=a(u)+a(-u).
\] 公共向量在 \(e_i\) 上的投影为 \(h_C(e_i)-h_C(-e_i)\)，这恰为
\(g\cdot e_i\)。最后一式用
\(g\cdot e_i+h_K(-e_i)=s h_K(e_i)\)、\(h_K(e_i)=h_T(e_i)\) 和
\(h_T(-e_i)=2h_T(e_i)\)。所以 (9) 等价于条件 3。若 \(C\)
退化为点或线段，则所有面都可按其对称中心配对，剩余法向测度也可直接按反向法向分配。

再证条件 2 和 3 等价。条件 2 给出每条直边的长度至少为
\(q|E_i|\)，因此仍有 \(K=qT+C\)。写 \(X_i=q v_i+b_i\)，则
\(b_i\in F_C(-e_i)\)。由于 \(-E_i=v_i+E_i\)， \[
 sY_i-qE_i=g-b_i+q E_i,\qquad F_K(e_i)=F_C(e_i)+q E_i .
\] 在包含式两侧同时消去 \(qE_i\)，即得
\(g-b_i\in F_C(e_i)\)。反向每步都能倒过来，证毕。

\subsection{6 同时取等与差体面积}

\textbf{一个不依赖压力选择的恒等式。} 写 \[
 \Delta(B)=|B-B|-4|B|,\qquad
 o_B=\tfrac12(h_B-h_{-B}).
\] 在对径奇函数模去一次谐波的空间中，取前述混合面积型 \(\mathcal M\) 的
\(-4\) 倍为内积。傅里叶展开表明这是正定的，且 \[
 [o_B,o_C]=2(V(B,-C)-V(B,C)),\qquad
 [o_B,o_B]=\Delta(B).
\] 特别地 \([o_T,o_T]=2|T|\)，\([o_K,o_T]=2q|T|\)。投影到 \(o_T\)
方向得到精确余项 \[
 \boxed{\Delta(K)=2q^2|T|+\Delta(K+q(-T)).} \tag{10}
\] 因此对本稿的竞争面积，有 \[
 \frac{V(K,-K)}{|K|}\ge 1+\frac{q^2|T|}{|K|}
 =1+q\beta_K>1.33705.
\]

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{9}
\tightlist
\item
  中末项为零，当且仅当 \(K=qT+C\)，其中 \(C\)
  中心对称。事实上，奇部取等给出 \[
   S_K-S_{-K}=q(S_T-S_{-T}).
  \] 三条 \(e_i\) 与三条 \(-e_i\) 互异，故 \(S_K\ge qS_T\)。消去 \(qT\)
  后余下偶测度，相应凸集经平移后中心对称。反向直接代入。于是差体不等式取等一定推出定理
  3 的三扇区共同接触权取等。
\end{enumerate}

若余项为 \(\varepsilon\)，它还控制位置。令
\(f=o_K-qo_T\)，减去一次谐波后，\(f\) 的非零频率为奇数
\(n\ge3\)。记相应正余弦系数为 \(a_n,b_n\)，则 \[
 \varepsilon=2\pi\sum_{n\ge3,\ n\ {\rm 奇}}(n^2-1)(a_n^2+b_n^2),\qquad
 \|f\|_\infty\le\sqrt{\varepsilon/(8\pi)} .
\] 第二式是柯西不等式和
\(\sum_{n\ge3,\ n\ {\rm 奇}}(n^2-1)^{-1}=1/4\)。所以 \(K+q(-T)\)
与它的反射像平移后 Hausdorff 距离至多为 \(\sqrt{\varepsilon/(2\pi)}\)。

\textbf{一起使用多个三角形。} 对任意多组参考三角形
\(T_i\)，不要求相切，令 \[
 G_{ij}=2(V(T_i,-T_j)-V(T_i,T_j)),\qquad
 b_i=2(V(K,-T_i)-V(K,T_i)).
\] 任意实系数列 \(c\) 都有 \[
 \boxed{\Delta(K)\ge 2c^{\mathsf T}b-c^{\mathsf T}Gc.} \tag{11}
\] 余项是 \(o_K-\sum c_i o_{T_i}\) 的范数平方。若 \(G\) 可逆，取
\(c=G^{-1}b\) 得
\(b^{\mathsf T}G^{-1}b\)，奇异时删去线性相关的奇部即可。取等只要求奇部属于所选的张成空间。若要求多个单三角形的
(10) 分别取等，情形则很刚性。正系数 \(q_i\) 对应的有符号测度
\(q_i(S_{T_i}-S_{-T_i})\)
都必须相同，取正部可知这些三角形在缩放和平移后完全重合。若它们都是 \(K\)
的切三角形，则面法向确定三条支撑线，它们就是同一个三角形。

\subsubsection{6.1 加入力矩以后，哪一种圆角三角形还能取等}

取任意三角形 \(T\)，记内切圆盘为 \(B\)，令 \[
 K=qT+(1-q)B,\qquad 0<q<1 .
\] 则 \(s(K)=1+q\) 且 \(T\) 为极大反射切三角形。(10) 的余项为零，定理 3
的共同权取等。加上力矩与直边凸序后，却有更严格的判别式 \[
 \boxed{p_{\rm rot}=q|T|/|K|\quad\Longleftrightarrow\quad T\text{ 是等边三角形}.} \tag{12}
\]

先说明反射倍率。更一般地，只要 \(K=qT+C\)，\(C\) 关于 \(g/2\)
中心对称，且 \(T\) 的三边都切于 \(K\)，就有 \(V(K,-T)-V(K,T)=q|T|\)。又
\[
 (1+q)h_K-h_{g-K}=q(h_K-m_T)\ge0.
\] 末步用三角形相切时的中位数界，故反射倍率恰为 \(1+q\)。

现在令 \(C=(1-q)B\)，半径为
\(r\)。若共同权取等，前面的证明已把三条直边的全部压力分给全到记录，余下压力来自圆弧，法向边缘为
\(r\,d\theta\)。因为端射线上已没有原子，每对相反区间上的圆弧压力必须单独构成一个缺席标签，整体力矩须为零。

考察投影次序为 \(j,i,k\) 的开区间及其对面。对区间内的
\(u\)，两接触点之差是 \(q(v_k-v_j)+2ru\)。这对弧上的总力矩为 \[
 rq\int\det(v_k-v_j,u)\,d\theta .
\] 积分在端射线 \(e_j,-e_k\) 之间，故绝对值为 \[
 rq\,|(v_k-v_j)\cdot(e_j+e_k)|=rq\,|h_j-h_k|,
\] 其中 \(h_j,h_k\) 是 \(T\)
的相应两条高。三对力矩都为零恰好要求三高相等。当三高相等时，每对弧的合力和力矩都为零。剩余三边的端点各半压力也自动平衡，分别归一化并作至多四点的分解就达到下界。若三高不全相等，(5)
的原问题在紧集上取到最小值，所以存在严格差距。

\subsubsection{6.2 共同权取等仍允许剩余形状不对称}

取内切半径为一的等边三角形，外法向角为
\(0^\circ,120^\circ,240^\circ\)。令 \(C\) 是单位圆盘在法向角
\(30^\circ\) 处用支撑预算 \(\cos15^\circ\) 截掉一个小帽后的图形，取
\(K=.6T+.4C\)。在三对正反面法向上，圆盘的原接点全保留。于是三个面都相切，且
\(s_T=1.6\)。受削帽影响的方向在 \(15^\circ\) 到 \(45^\circ\) 之间，那里
\(h_T\ge\sqrt2\)，\(h_C\ge\cos15^\circ\)，其余方向 \(h_C=1\)。所以 \(K\)
含单位圆盘又包含于 \(1.6\) 倍单位圆盘，故
\(s(K)=1.6\)。用原接点配对，定理 3 的共同权取等。但 \(C\)
只有一条直边，不中心对称，故 (10) 余项严格为正。

这两个例子把三种等号分开了。支撑奇部、同一记录的三组零合力、同一记录还要有零力矩，分别保留不同的信息。所有圆角三角形的检验只针对压力松弛，没有假设这些例子是原问题的最优容器。

\subsection{7 什么时候三组接触和力矩可以同时压到下界}

下面给出一个尖锐的形状判据。仍将 \(s=1+q\)、\(0<q<1\) 与三角形 \(T\)
固定。把 \(T\) 的最长边记成 \(AB\)，第三个顶点记成 \(D\)，在刚体运动后写
\[
 A=(0,0),\quad B=(c,0),\quad D=(x,H),\quad 0<x<c.
\] 两个底角记为 \(\alpha,\beta\)。对 \(T\) 三面的法向 \(e_i\)，要求
\(K\) 满足 \[
 S_K(\{e_i\})=q\ell_i,\qquad S_K(\{-e_i\})=0,\qquad m_i<1\quad (i=1,2,3). \tag{13}
\]
第一项是共同权取等允许的最短边长，第二项排除正对面的直段，第三项只排除
\(K\) 含有 \(T\) 的原顶点。其他方向仍可以有直边。

\textbf{定理 4。} 在 \(T\) 为极大反射切三角形、\(s(K)=1+q\)
的凸体中，存在满足 (13) 且 \[
 p_{\rm rot}=(s-1)|T|/|K|
\] 的凸体，当且仅当 \[
 \boxed{\tan\alpha\,\tan\beta>q\quad\Longleftrightarrow\quad H^2>q\,x(c-x).} \tag{14}
\] 这里的 \(p_{\rm rot}\)
仍只保留合力、力矩及直边凸序。必要性也适用于任何更强的压力表示。充分性构造的凸体没有被断言为万能容器。特别地，在
\(q>.535\) 时，若三项 (13) 都成立且压力取等，则最大角严格小于
\(\pi-2\arctan\sqrt{.535}\)，约为
\(107.634^\circ\)。确实，若最大角为钝角，则
\(\tan\alpha\tan\beta<1\)，在固定乘积时 \(\tan(\alpha+\beta)\)
在两底角相等时最小。

\subsubsection{7.1 把三份力矩分开}

先假定共同权取等。由定理 3 可写 \[
 K=b+qT+C,\qquad F_C(e_i)=\{a_i\},\qquad F_C(-e_i)=\{-a_i\}
\] 其中 \(b=g/2\)。两边的单点性正是 (13) 的前两项。\(C\)
未必中心对称。其余压力全部来自
\(S_C\)，三个缺席标签只能各自使用六条射线隔出的对应一对反向开区间，因为端射线上没有剩余质量。每一对的合力已为零，力矩也必须单独为零。

看从 \(e_j\) 到 \(-e_k\) 的相邻区间及其反向区间。前者由 \(v_k\) 取得
\(T\) 的最大投影，后者由 \(v_j\) 取得。除去平移
\(b\)，两条边界弧的起终点分别为 \[
 qv_k+a_j,\quad qv_k-a_k,\qquad qv_j-a_j,\quad qv_j+a_k.
\]
按同一周向取向即可。沿弧积分力矩等于两端模平方差的一半，正负由取向决定，因为切向为
\(\pm Ju\)。弧内即使有直边，凸序也保持其一阶矩，且该面全部压力只用在这一个标签里。故力矩恰给出
\[
 \boxed{\big(q(v_k-v_j)-(a_k-a_j)\big)\cdot(a_j+a_k)=0
       \qquad(j\ne k).} \tag{15}
\]

反之，若有上述分解、成对支撑点及 (15)，就可达到 \(p_{\rm rot}\)
的下界。各对弧取原有弧长压力，三条直边也取原有弧长压力。各对弧各自合力、力矩为零，剩余三条直边作为一组也自动满足两项平衡。对各组作极点分解，仍保留其法向位置和全部接触位置的合成分布，直边凸序满足等号。

\subsubsection{7.2 两个内积中的非钝角}

把三个 \(a_i\) 唯一写成 \(a_i=t-Rv_i\)，\(R\) 为一个实矩阵。由 \(K\) 与
\(T\) 三面相切， \[
 \operatorname{tr}R=\sum_i n_i\cdot a_i=1-q.
\] 令 \(Q=qI+R\)。将 (15)
沿三对下标循环求和，展开并消去仅含单个顶点及平移的项，得 \[
 \sum_{\rm cyc}(v_k^{\mathsf T}R v_j-v_j^{\mathsf T}R v_k)=0.
\] 这里用了 \(q>0\)。左边是 \(R\)
的反对称部分系数乘非零三角形面积的常数倍。因此 \(R\) 对称。\(a_i\)
是三条外法向的支撑点，沿边界的次序与 \(v_i\) 一致，故
\(\det R\ge0\)。即使 \(C\) 退化为线段也成立。于是 \(R\) 半正定，\(Q\)
正定。记 \[
 B_0=QR=R-(\det R)I,\qquad Q=B_0+(q+\det R)I.
\] 这是二阶矩阵的特征方程。

由 (15)，对每个互异的 \(i,j,k\)，存在 \(\lambda_i\) 使 \[
 a_j+a_k=-\lambda_i Q^{-1}n_i .
\] 因 \(n_j\cdot(a_j+a_k)\ge0\)，\(n_k\cdot(a_j+a_k)\ge0\)，故
\(\lambda_i\ge0\)。两两相减得到 \[
 B_0(v_j-v_i)=\lambda_i n_i-\lambda_j n_j,\qquad
 \lambda_i=(v_k-v_i)^{\mathsf T}B_0(v_j-v_i). \tag{16}
\] 若 \(R\) 秩一，三个数 \(\lambda_i\)
分别为三顶点在某轴上的两段有向投影差的乘积再乘同一个正数。全非负迫使两个投影重合，进而两项
\(\lambda_i\) 同时为零。这会使相应两个 \(a_i\) 相同，\(K\) 含有 \(T\)
的一个原顶点，违反 (13)。故 \(R\) 正定，且至多一项 \(\lambda_i\) 为零。

这样 \(T\) 在 \(B_0\) 内积下三角都非钝。它在 \(Q\)
内积下也是如此。确实，对任意 \(i\ne j\)，至少一个相应的 \(\lambda\)
为正，利用 \(a_j+a_k\) 的表示及前面的非负投影，得
\(n_j^{\mathsf T}Q^{-1}n_i\le0\)。这是将三角形经 \(Q^{1/2}\)
变换后两条相应外法向内积非正。

写 \(B_0\) 的矩阵元为 \(r,z,z,l\)。在两个底角用 (16) 得 \[
 -rx\le zH\le r(c-x).
\] 因此顶点 \(D\) 处的 \(B_0\) 内积满足 \[
 \begin{aligned}
 (A-D)^{\mathsf T}B_0(B-D)
 &=lH^2-rx(c-x)+zH(2x-c)\\
 &\le lH^2-r\min\{x^2,(c-x)^2\}<(1-q)H^2 .
 \end{aligned}
\] 若 \(x(c-x)>H^2\)，在 \(D\) 处再用 \(Q\) 内积非负，得 \[
 q(x(c-x)-H^2)<(1-q)H^2.
\] 另一种情况 (14) 自动成立。必要性证毕。

\subsubsection{7.3 反向构造}

设 (14) 成立。取充分小的 \(\varepsilon>0\)，令 \[
 R=\operatorname{diag}(\varepsilon,1-q-\varepsilon),\qquad
 Q=qI+R,\qquad B_0=QR .
\] 底角在两种内积下都是锐角。在 \(D\) 处，取
\(\varepsilon\downarrow0\)，两内积分别趋于 \(H^2-qx(c-x)>0\) 及
\((1-q)H^2>0\)。故 \(\varepsilon\)
充分小时，两种内积都使三角形变为锐角三角形。

按 (16) 第二式给出
\(\lambda_i>0\)，第一式由分别对两条边求内积得到。再用三组和
\(a_j+a_k=-\lambda_i Q^{-1} n_i\) 唯一解出三个 \(a_i\)。它们满足
\(a_i=t-Rv_i\) 和 (15)。因为 \(n_j^{\mathsf T}Q^{-1} n_i<0\)，有 \[
 n_i\cdot(a_i+a_j)>0,\qquad n_i\cdot(a_i-a_j)>0\quad (i\ne j).
\] 第二项可把 \(a_i+a_k\) 与 \(a_j+a_k\) 相减。于是
\(C=\operatorname{conv}\{\pm a_1,\pm a_2,\pm a_3\}\)
在指定的六条射线上各有唯一支撑点。三个 \(a_i\) 不同，所以 \(K=b+qT+C\)
不含 \(T\) 的顶点。由 \(\sum n_i\cdot a_i=1-q\)，可选唯一平移 \(b\)
使三个面全切。第 6.1 节及 (15) 给出所需的反射倍率和共同权取等。

这个构造说明，加入力矩后仍有一整片不等边三角形可以达到下界，圆盘作剩余项给出的等边结论依赖其具体形状。反过来，若角度违反
(14)，要再寻求取等，只能让三条直边中某一条更长，或者增加正对面的直段，或者保留一个原顶点。

\section{第 20
篇 一次摆法的矩阵能重构什么}

\subsection{1 从力矩到半正定矩阵}

本篇记 \(u_i\) 为单位接触法向，\(x_i\) 为同一摆法中的接触点，\(p_i>0\)
且和为一。只要求 \[
 x_i\in K,\quad u_i\cdot x_i=h_K(u_i),\quad
 \sum_i p_i u_i=0,\qquad \sum_i p_i u_i\cdot Jx_i=0 .
\] \(J\) 表示正向四分之一转，\(\mu\) 为记录，\(u\) 上的边缘也记为
\(\mu\)。写 \[
 A_\mu=\sum_i p_i x_i u_i^{\mathsf T},\qquad
 a_\mu=\mu(h_K),\qquad L_\mu=A_\mu/a_\mu .
\]
平衡保证它们与平移无关。\(a_\mu=\operatorname{tr}A_\mu>0\)，最后一步可把一个内点移到原点验证。

\textbf{引理 1。} \(A_\mu\) 为实对称半正定矩阵。因而
\(0\preceq L_\mu\preceq I\) 且 \(\operatorname{tr}L_\mu=1\)。

\textbf{证明。} 对称性正好是力矩平衡。另有逐项非负的行列式公式 \[
 \det A_\mu=
 \sum_{i<j<k}p_ip_jp_k
 \det(x_j-x_i,x_k-x_i)\det(u_j-u_i,u_k-u_i). \tag{1}
\] 在 \(x_i,u_i\) 后各添一个坐标
\(1\)。将两组增广列向量的外积加权求和，左下角为零，最后一个对角元为一，左上角为
\(A_\mu\)。展开三阶行列式便是 (1)。

不同法向按逆时针排列时，所选支撑点也沿边界按同一循环序出现，允许点重合或三点共线。可以先取包含所需接触点及几个内点的内接多边形，每个指定法向仍在对应顶点的法锥内，落在直边内部的点也保留在边界次序中。沿凸多边形走一圈外法向只会依次向前转。故
(1) 每项非负。正迹与对称性给出所述结论。证毕。

仅有迹正和力矩平衡无法推出此引理。关键的符号来自支撑接触的循环序。等号也很清楚，秩为一当且仅当每组三个不同法向的对应接触点共线，允许重合。

\subsection{2 同一摆法内的反向仿射像}

令 \(H_\mu=\operatorname{conv}\{x_i\}\)。对任意紧凸体 \(C\)，写 \[
 c_\mu(C)=\mu(h_C),\qquad b_\mu(C)=\sum_i p_i h_C(u_i)x_i.
\]

\textbf{定理 1。} 有逐记录包含 \[
 \boxed{b_\mu(C)-A_\mu C\ \subseteq\ c_\mu(C)H_\mu .} \tag{2}
\] 特别地，\(H_\mu\) 包含 \(-L_\mu K\)
的一个平移像。若所用法向张成二维，令 \[
 P_\mu=\{z:u_i\cdot z\le h_K(u_i)\quad\forall i\}.
\] 正平衡使 \(P_\mu\) 有界。(2) 还给出同一个平移下 \[
 -L_\mu P_\mu+ b_\mu(K)/a_\mu\subseteq H_\mu,\qquad
 |H_\mu|\ge \det L_\mu\, |P_\mu|.
\]

\textbf{证明。} 任取 \(z\in C\)。点 \(x_i\) 的系数
\(p_i(h_C(u_i)-u_i\cdot z)\) 全部非负，合计为
\(c_\mu(C)\)，它们与各点乘积的和正好是
\(b_\mu(C)-A_\mu z\)。这也解释了为什么换成 \(P_\mu\) 后平移项不会改变。

如果 \(L_\mu=ee^{\mathsf T}\) 秩一，那么 \(H_\mu\) 必须包含一条平行于
\(e\)、长度等于 \(K\) 在 \(e\) 方向宽度的弦。该弦两端分别接触外法向
\(e,-e\) 的支撑线。这给秩一记录提供了不涉及路径其余部分的排除条件。

现在取三组法向一篇的反射切三角形 \(T\)，令
\(c_\mu=c_\mu(T)\)，\(F_\mu=A_\mu/c_\mu\)。在 (2) 依次代入 \(T\)
的三个顶点 \(v_i\)。若 \(u=a n_j-b n_k\) 的投影次序是 \(j,l,k\)，则三项
\(h_T(u)-u\cdot v_i\) 按此顺序为 \(a+b,b,0\)。所以三个点 \[
 y_i=b_\mu(T)/c_\mu-F_\mu v_i\in H_\mu
\] 恰由三组法向一篇的系数 \(A_i+\sum_{j\ne i} B_j\)
在同一个摆法上取均值得到。这里 \(A_i\) 是投影间隙，不带下标 \(i\) 的矩阵
\(A_\mu\) 是另一对象。每个点都保留了相应一组接触的空间位置。

\textbf{迹界。} \(T\) 三面切于 \(K\) 即有 \[
 \boxed{s_T-1\le \operatorname{tr}F_\mu
       =\frac{a_\mu}{c_\mu}\le1.} \tag{3}
\] 上界用 \(K\subseteq T\)。为得下界，取 \(X_i\in K\) 满足
\(\lambda_i(X_i)=m_i\)，写 \[
 X_i=v_i+\sum_{j\ne i}r_{ji}(v_j-v_i),\qquad
 r_{ji}\ge0,\quad \sum_{j\ne i}r_{ji}=1-m_i .
\] 对每个 \(u\)，在取得 \(h_T(u)\) 的顶点上用 \(X_i\) 估计
\(h_K(u)\)，得 \[
 0\le h_T(u)-h_K(u)\le
 \sum_i\sum_{j\ne i}r_{ji}\,[u\cdot(v_i-v_j)]_+ .
\] 各个正部至多为 \(h_T(u)-u\cdot v_j\)，积分都至多
\(c_\mu\)。全部系数合计 \(2-s_T\)，便有
(3)。对极大反射切三角形，当前数值输入给出每一份记录的迹都大于 \(1/2\)。

\textbf{和扇区的联系。}
若在三个互不相交的开区间内都有正压力，而对应的三条法向中没有任意两条在
\(K\) 上的支撑面相交，则 \(F_\mu\) 必正定。否则由 (1)
所选三点须共线。三点互异时，它们必在同一条边上，中点的支撑线包含其余两点，仍产生两支撑面相交。这样，对没有角点的
\(K\)，上述扇区的共同接触权也是在同一摆法中重构出非退化三角形的权重下界。不能省略相交检验。例如在底为
\([-1,1]\times\{0\}\)、顶点为 \((0,1)\)
的三角形上，两斜边分别取相应底角为接触点，底边取中点，力按边长分配。这组接触有合力与力矩平衡，三个方向齐全，矩阵却只有秩一。

\subsection{3 同一批矩阵的两个平均}

从这里开始，\(K\) 是全问题的局部面积极小万能体。固定任意成功选择，使用第
27
稿第二篇的强压力分布。把每份路径记录上的概率分布展开，得到基本记录上的总测度
\(d\Lambda\)，质量 \(P(K)\)。保留路径记录的标签，记路径为
\(\gamma\)，摆法的正交部分为 \(Q\)，用弧长参数化。

对法向和位置的压力积分，沿边凸序在对位置仿射的函数上是等式。于是散度公式给出
\[
 \int A_\mu\,d\Lambda=\int_{\partial K} x N(x)^{\mathsf T}\,d\ell(x)=|K|I.
\] 取迹有 \(\int a_\mu\,d\Lambda=2|K|\)。用三组法向一篇的 \(c_\mu\)
加权，反射切三角形满足 \(\int c_\mu\,d\Lambda=2|T|\)，于是 \[
 \boxed{\mathbb E_T F_\mu=\frac{|K|}{2|T|}I,\qquad
 \mathbb E_K L_\mu=\tfrac12 I,} \tag{4}
\] 其中
\(d\mathbb P_T=c_\mu\,d\Lambda/(2|T|)\)、\(d\mathbb P_K=a_\mu\,d\Lambda/(2|K|)\)。一般而言，两种权重不同。

更关键的是把同一条路径的各摆法拉回去。对一份固定的路径记录，设其基本记录的分布为
\(d\nu\)。用 \(\mathbb P_K\) 在这份记录上的条件权重，即按
\(a_\mu\,d\nu\) 归一化。记条件平均为
\(\mathbb E_{K|\gamma}\)，这里仍固定整个路径记录。则 \[
 \boxed{\mathbb E_{K|\gamma}\,Q^{\mathsf T}L_\mu Q
       = B_\gamma:=\int_0^1\gamma'(t)\gamma'(t)^{\mathsf T}\,dt.} \tag{5}
\] 确实，在路径变分恒等式取 \(V(t)=M\gamma(t)\)，其中 \(M\)
为任意实矩阵。若只允许 \(C^1\) 变分，将 \(\gamma'\) 在 \(L^2\)
中用连续函数逼近再积分，路径同时一致逼近。平衡消去平移项。比较 \(M\)
各项系数即得 (5)。式 (4) 的坐标系固定在容器上，式 (5)
的坐标系固定在路径上，二者由同一摆法的 \(Q\) 联系。

\subsection{4 不用猜边界就能迫使短直径的临界路径}

以下概率一律取 \(\mathbb P_K\)。设 \(|K|\le A\)，取 \(0<d\le1\)，使
\(2A/d^2<\sqrt3/2\)。定义 \[
 \theta=\arcsin(2A/d^2),\quad s=\sin(\theta/2),\qquad
 f_s(r)=
 \begin{cases}
 1,&0\le r\le s^2,\\
 (s\sqrt r+\sqrt{1-s^2}\sqrt{1-r})^2,&s^2<r\le1.
 \end{cases}
\]

\textbf{定理 2。} 若 \(f_s(d^2)<1/2\)，强压力分布中有 \[
 \boxed{\mathbb P_K\{\operatorname{diam}\gamma<d\}
 \ge 1-\frac{1}{2(1-f_s(d^2))}.} \tag{6}
\] 结论适用于每一种成功选择的闭包。在条件 \(\theta<\pi/3\)
下，\(f_s(d^2)<1/2\) 等价于 \(2A<d^2(2d^2-1)\)。

\textbf{证明。} 任意两条长度至少 \(d\)
的弦，方向作为无向直线计算，夹角至多
\(\theta\)。因为两弦端点的凸包面积至少为向量行列式绝对值的一半。后者可沿第一条弦所在直线分两侧，用第二条弦的端点分别作三角形估计。在周长为
\(\pi\) 的方向圆上，两两距离不超过 \(\theta<\pi/3\) 的方向集包含在长
\(\theta\) 的一个区间里。固定其中一方向，将其余方向写入
\([-\theta,\theta]\)，因
\(\pi-2\theta>\theta\)，左右极端也只能沿此区间内侧相距至多
\(\theta\)。取区间中线的单位垂向 \(y\)，则任意上述弦方向 \(w\) 都有
\(|y\cdot w|\le s\)。

对一份直径至少 \(d\) 的路径记录，在路径坐标中取一条直径的单位方向
\(e\)。柯西不等式给 \[
 e^{\mathsf T}B_\gamma e=\int_0^1(e\cdot\gamma')^2
 \ge \operatorname{diam}(\gamma)^2\ge d^2 .
\] 在每个基本记录中，\(w=Qe\)，令 \(r=w^{\mathsf T}L_\mu w\)。由引理
1，\(L_\mu\) 在 \(w,w^\perp\) 基中的两个对角元为
\(r,1-r\)，非对角元的绝对值至多 \(\sqrt{r(1-r)}\)。令
\(c=|y\cdot w|\le s\)，有 \[
 y^{\mathsf T}L_\mu y\le
 (c\sqrt r+\sqrt{1-c^2}\sqrt{1-r})^2\le f_s(r).
\] 函数 \(f_s\) 单调不增且凹。在右段展开，非线性项是正系数乘
\(\sqrt{r(1-r)}\)，与左段常数函数相接处导数为零。于是由 (5) 和 Jensen
不等式， \[
 \mathbb E_{K|\gamma}\, y^{\mathsf T}L_\mu y
 \le f_s(e^{\mathsf T}B_\gamma e)\le f_s(d^2).
\] 对其余路径用上界一。再由 (4)，全部平均恰为 \(1/2\)，整理即为
(6)。最后，右段可写成 \(\sin^2(\theta/2+\arccos d)\)，比较 \(\pi/4\)
便得等价条件。

取 \(A=.243674\)，得到以下严格下界。

\begingroup\small\begin{longtable}[]{@{}rr@{}}
\toprule\noalign{}
直径阈值 \(d\) & 直径小于 \(d\) 的压力权重 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(1\) & \(>.466\) \\
\(.99\) & \(>.409\) \\
\(.97\) & \(>.337\) \\
\(.95\) & \(>.263\) \\
\(.93\) & \(>.178\) \\
\(.91\) & \(>.079\) \\
\(.90\) & \(>.022\) \\
\end{longtable}\endgroup

让 \(d\) 趋向临界值，用临界路径的紧性得 \[
 \boxed{\text{至少一条临界路径的直径}\ \le
 \sqrt{\frac{1+\sqrt{1+16|K|}}4}\quad (|K|\le .243674).} \tag{7}
\] 数值上右端小于 \(.896287\)，且 \(\theta<\pi/3\)
在阈值处有严格余量。式 (7)
约束整条路径上的任意两点。表中首行还说明，单靠直线段不能提供至少
\(46.6\%\)
的这类压力。以上没有证明这些短直径路径是折线，也没有证明取临界极限后所有新摆法都带有压力。

\subsubsection{让短直径与三个扇区发生在同一份记录中}

需要先对齐两种权重。任意重心在原点、三面与 \(K\) 相切的 \(T\) 都有 \[
 -T\subseteq K+T .
\] 事实上 \(-v_i=v_j+v_k\)，在边 \([v_j,v_k]\) 上任取一个 \(K\)
的接触点，另一个关于边中点对称的点属于 \(T\)，两点之和正好是
\(-v_i\)。取凸包即得。因此逐方向有 \(G\le m_T\le h_K\)，同时逐记录有
\(\mu(G)\le a_\mu\)。用 \(\mathbb P_K\) 加权，得 \[
 \mathbb P_K\{\mu(G)>0\}
 \ \ge\ \mathbb E_K \frac{\mu(G)}{a_\mu}
 \ =\ \frac{|T|}{|K|}\Gamma_T(K).
\] 这里 \(G\le m_T\) 用 \(\sum R_i\le\sum A_i\)。对极大反射切三角形，令
\(s_*=s(K)\)。三角形三个顶角至少各去掉相对面积 \(d_i^2\)，其中
\(d_i=1-m_i\)，三处因 \(\sum d_i=2-s_*<1\) 互不重叠。故 \[
 \frac{|K|}{|T|}\le 1-\sum_i d_i^2\le1-(2-s_*)^2/3 .
\] 取三组法向一篇不收窄的三个区间，则
\(\Gamma_T(K)=s_*-1\)。上文的五条短折线估计给出 \[
 \mathbb P_K\{\mu(G)>0\}\ge\frac{(s_*-1)|T|}{|K|}>.63.
\] 结合 (6) 的 \(d=1\)
一行，得到\textbf{同一份基本记录}同时具有三组正压力、同一条路径非直的概率严格超过
\(.096\)。取 \(d=.99\) 时，直径小于 \(.99\)
且同一份记录有三组正压力的权重严格超过 \(.039\)。

一般地，任意 \(d\) 和任何收窄的区间都能按 \[
 \mathbb P_K\{\operatorname{diam}\gamma<d,\ \mu(G)>0\}
 \ge\frac{|T|}{|K|}\Gamma_T(K)
      -\frac{1}{2(1-f_s(d^2))}
\] 直接检验两件事的交集。这一式中 \(s\)
仍是长弦夹角的一半的正弦，\(s_*\) 才是反射倍率。

\subsubsection{4.1 只查三个角点也能排除秩一}

令 \(M_\mu=\mu(m_T)\)，\(T\) 为极大反射切三角形，\(q=s(K)-1>0\)。对
\(i=1,2,3\)，仅在下列情形标记一点 \(X_i\)。

\begin{itemize}
\tightlist
\item
  \(F_K(-e_i)=\{X_i\}\)，且 \(-e_i\) 在该角点法锥内部。
\item
  \(X_i\) 同时是两条非退化直边的端点。
\end{itemize}

记 \(\mathcal B\) 为被标记的下标集合。它的点两两不同，因为
\(m_i+m_j\ge1+q>1\)。对 \(X_i\) 处两条直边的外法向 \(u\)，记 \(l(u)\)
为边长，\(a(u)=\sum_j A_j(u)\)。有 \[
 \boxed{
 \begin{aligned}
 \mathbb P_K\{M_\mu>0,\ \det L_\mu>0\}
 &\ge\beta_K-\frac1{8|K|}\sum_{i\in\mathcal B}\ 
                 \sum_{u\text{ 邻接 }X_i}l(u)a(u)\\
 &\ge \frac{|T|}{|K|}\left(q-\tfrac12\sum_{i\in\mathcal B}m_i\right).
 \end{aligned}}
\] 特别地，若没有这样的角点，则面积权超过 \(.63\)
的记录同时触及三个原区间，且三个承压位置不共线。若仅有一处，仍超过
\(.0412\)。两项数值都在 \(|K|\le .243674\)
下使用。无标记角点允许边界不光滑，也允许直边。

角点至多可数。法锥内部的法向没有弧长质量，法锥的端射线也只有在相邻面为直边时才有原子。故去掉压力零集后，角点处的压力只能沿相邻的直边法向。每条直边的总压力等于边长，重心为中点，因此每个端点的该法向压力至多为边长一半。

若 \(M_\mu>0\) 而 \(L_\mu\) 秩一，从三个原区间中各任取一个正压力接触。式
(1)
使三个接触点共线。若有两点重合，则两条不同区间的法向在同一角点相会，此角点的法锥内部必跨过至少一条分界射线
\(-e_i\)，所以这两项都来自标记点。若三点不同，则中间点位于一条直边内部，另两点是该边的两个端点。两端的接触法向分别与这条边的法向属于不同区间，两个端点也都是标记点。由选择的任意性，三个区间中至少两个区间的\textbf{全部}正压力接触都在标记点上。这里不需要断言四次接触必然整体共线。

每个区间的 \(\mu(A_j)\) 至少为 \(M_\mu\)。所以这类秩一记录中，\(2M_\mu\)
至多为标记点上的 \(a(u)\) 压力积分。再用端点的半边长上界并除以
\(2|K|\)，即得第一式。若 \(u\) 邻接 \(X_i\) 且 \(a(u)>0\)，则
\(u\in P_j\) 且 \(j\ne i\)。这是因为从 \(-e_i\) 到 \(u\)
不可能再经过另一条分界射线 \(-e_k\)，否则同一点会同时取得
\(m_i,m_k\)。按投影间隙的表达式， \[
 a(u)\le 2|T|\,|\det(u,n_i)|.
\] 乘以边长，右边就是 \(2|T|\) 乘 \(\lambda_i\) 沿该边的变化量，至多为
\(2|T|m_i\)。每个标记点有两条相邻边，得第二式。

\subsubsection{4.2 内切圆盘怎样控制矩阵的最小特征值}

对同一份基本记录，选任意非负的 \(r_i\) 满足 \[
 r_i-r_j(u_i\cdot u_j)\le u_i\cdot(x_i-x_j)\qquad\text{所有 }i,j.
\] 则有逐记录矩阵不等式 \[
 \boxed{A_\mu\succeq\sum_i p_i r_i u_i u_i^{\mathsf T}.}
\] 事实上 \(y_i=x_i-r_i u_i\) 在 \(\operatorname{conv}\{y_i\}\) 上仍以
\(u_i\) 为支撑法向，力矩也不变。用引理 1 即可，凸包若退化，可将每个
\(y_i\) 加上 \(\varepsilon u_i\)
再取极限。选择这些半径只用当前摆法的位置和法向。

若 \(K=C+r\mathbb B\)，其中 \(\mathbb B\) 为单位圆盘，所有 \(r_i\)
都可取为 \(r>0\)。设 \(w\) 为最小宽度，\(D_T\) 为 \(T\) 最长边。则 \[
 \lambda_{\min}(L_\mu)\ge
 \frac{4r w}{3 D_T^2}\left(\frac{(M_\mu)_+}{a_\mu}\right)^2 .
\] 取任意单位向量 \(e\)，在 \(T\) 中选沿 \(e\) 投影居中的顶点
\(v_i\)，在其对边上取有同一投影的点 \(y\)。另两个顶点在 \(u\)
上的投影最小值至多为 \(u\cdot y\)，故
\(m_T(u)-u\cdot v_i\le[u\cdot(y-v_i)]_+\)。平衡给出 \[
 M_\mu\le \tfrac12 D_T\sum_i p_i|\det(e,u_i)|.
\] 用柯西不等式、矩阵下界和 \(a_\mu\ge w/3\)
即得。这里最后一步可将原点取在反射中心，使用 \(s(K)\le2\)。

令 \(b=4rw/(3D_T^2)\)。在面积权下取平均，得 \[
 \mathbb E_K[\mathbf1_{\{M_\mu>0\}}\lambda_{\min}(L_\mu)]
 \ \ge b\beta_K^2.
\] 由 (5) 及 \(\lambda_{\min}\) 的凹性，对每一份路径记录， \[
 \mathbb E_{K|\gamma}\lambda_{\min}(L_\mu)
 \le \lambda_{\min}(B_\gamma)\le1-\operatorname{diam}(\gamma)^2 .
\] 所以若 \(0<d\le1\) 且 \(\eta=\sqrt{(1-d^2)/b}<\beta_K\)，则 \[
 \mathbb P_K\{M_\mu>0,\ \operatorname{diam}(\gamma)<d\}
 \ge \frac{\beta_K-\eta}{1-\eta}.
\] 确实，在路径直径至少为 \(d\) 的每一份记录中，\((M_\mu)_+/a_\mu\)
的条件平均至多为 \(\eta\)，其余记录中该比值不超过
\(\mathbf1_{\{M_\mu>0\}}\)。此处半径 \(r\)
控制了三个方向共同接触和路径接近直线这两件事能有多大重叠。

\subsubsection{反过来，只有短接触弦也不行}

式 (6) 约束的是路径直径。现在换成同一份记录中真正承受压力的点集直径
\(d_\mu=\operatorname{diam}H_\mu\)。设
\(D=\operatorname{diam}K\)，最小宽度为 \(w\)。下面只要求
\(|K|<3w^2/2\)，本题由 \(w\ge W=.438925\) 和面积上限得到。

\textbf{引理。} 取所有 \(d_\mu\le d\)
的零合力基本记录，它们的接触点并集直径至多
\(2d\)。即使允许随意选取直边上的接触位置，该结论也成立。

先比较两份记录。若两接触凸包相交，跨记录距离显然至多
\(2d\)。否则用一条直线严格分开它们，微调使直线穿过边界的两个点都是光滑点，且不在任一指定接触点上。从一个交点到另一个交点的两段边界上，外法向各自扫过一段闭角区间，角长度之和为
\(2\pi\)。每组法向都要正平衡，故两个区间的角长度都至少为
\(\pi\)，从而恰为
\(\pi\)。在一个闭半圆中，平衡要求全部法向落在两个端点。因此两组都只用同一对反向法向。这个论证允许平面凸体有角点，法向扫过的区间包括角点的法锥。

两份记录都要触及同一对平行支撑面。设面间距离为 \(b\)，则
\(w\le b\le d\)，置
\(r=\sqrt{d^2-b^2}\)。同一份记录中分处两面的任意两点，沿面坐标差至多为
\(r\)。从两份记录各取一点，沿面坐标差记为
\(L\)。若两点异面，则两支撑面的长度都至少为
\(L-r\)。若在同一面，则该面长度至少为 \(L\)，另一面长度至少为
\(L-2r\)。两面所张梯形给出 \[
 |K|\ge b(L-r).
\] 所以 \(L<r+3b/2\)，两点间距平方至多为 \(L^2+b^2<4d^2\)，最后一步用 \[
 4d^2-b^2-(r+3b/2)^2=3(r-b/2)^2 .
\]
这证明了引理。若去掉面积条件，两组平行的短对径弦可以在长矩形中相距很远。

\textbf{推论。} 若 \(0<d<D/2\)，则 \[
 \boxed{\Lambda\{d_\mu>d\}\ge D-2d,\qquad
 \mathbb P_K\{d_\mu>d\}\ge \frac{w(D-2d)}{6|K|}.}
\] 在直径方向取坐标区间
\([0,D]\)。由引理，所有短接触记录的位置投影都落在某个 \([a,D-b']\)
内，其中 \(a+b'\ge D-2d\)。分别对凸函数 \((a-x)_+\)、\((x-D+b')_+\)
使用直边上的凸序。每个函数在全部压力上的积分至少为它在边界弧长上的积分。由直径两端之间的两条边界弧，两个积分分别至少为
\(a^2,(b')^2\)。而两函数分别至多为
\(a,b'\)，正集不交，所以全由长接触记录承担的这部分压力总量至少为
\(a+b'\)。面积权下界再用 \(a_\mu\ge w/3\)，这是把原点放在反射中心后，由
\(h_K(-u)\le2h_K(u)\)
得到的。若没有直边，位置边缘等于弧长，两项下界均可乘二。

例如任一竞争面积内的局部最优万能体，至少有 \(.1\) 总压力来自
\(d_\mu>.45\) 的记录。这里的阈值是实际接触点之间的距离。

\subsection{5 同一不等式反过来给出有限的变形}

引理 1
还可用在不假定最优性的上界问题中。下面覆盖的是按直径划分的整族路径。该构造也给出了一条检验新上界的路线。先用解析方法覆盖长直径路径，再单独检验剩余部分。

\textbf{定理 3。} 设 \(K\) 是万能凸体，选定水平与竖直方向。设长度至少
\(d_0>0\) 的弦的单位方向 \(w\) 均满足 \(|w_y|\le s<1\)。取 \[
 q>1,\qquad 0<X<B,\qquad -X<C<0<D,\qquad d_0\le d\le1,
\] 满足三条数值约束 \[
 \begin{aligned}
 &(X+B)\left(\frac{s^2}{X+C}+\frac{1-s^2}{X+D}\right)<1,\\
 &d q^{-X}\ge d_0,\qquad d^2 q^{2C}+(1-d^2)q^{2D}\le1 .
 \end{aligned} \tag{8}
\] 则 \[
 \boxed{\operatorname{diag}(q^X,q^{-B})K
 \quad\text{覆盖每一条长度至多一且直径至少 }d\text{ 的路径。}} \tag{9}
\]

\textbf{证明。} 在待放路径 \(\gamma\)
自身的坐标中取一条直径为第一轴。可先延长到长度一，或将长度至多一的路径按单位速度参数化后在末端停住。后者保持所选直径。令
\(1\le z\le q\)， \[
 K_z=\operatorname{diag}(z^X,z^{-B})K,\qquad
 \gamma_z=\operatorname{diag}\big((q/z)^C,(q/z)^D\big)\gamma.
\] 写原路径为 \((\gamma^x,\gamma^y)\)。因为
\(\int_0^1((\gamma^x)')^2\ge d^2\)，柯西不等式及 (8)
的最后一式保证初始路径 \(\gamma_{z=1}\) 的长度不超过一。因此在 \(K_1=K\)
中已有合法摆法。

假设当前 \(\gamma_z\) 放入 \(K_z\)，正交部分为 \(Q\)。所选弦的像方向
\(w=Q(1,0)^{\mathsf T}\)。拉回 \(K\) 中后，这条弦的长度至少为 \[
 d(q/z)^C z^{-X}\ge d q^{-X}\ge d_0.
\] 拉回使其方向离水平只会更远，故 \(|w_y|\le s\)。写
\(y=(0,1)^{\mathsf T}\)，则 \[
 M=Q\operatorname{diag}(C,D)Q^{\mathsf T}
      -\operatorname{diag}(-X,B)
  =Q\operatorname{diag}(X+C,X+D)Q^{\mathsf T}-(X+B)yy^{\mathsf T}
  \succ0 .
\] 这是正定矩阵减去秩一矩阵的判别式。代入 \(|w_y|\le s\) 与 (8)
的首式即可验证。

用 \(\log z\)
为时间，将下一瞬间的容器反拉回当前容器，允许平移和小转动。接触点 \(x\)
的相对速度是 \[
 b+\omega Jx-Mx ,
\] 与转动中心及平移原点有关的常向量并入 \(b\)。存在 \(b,\omega\)
使所有接触上
\(u\cdot(b+\omega Jx-Mx)<0\)。否则由紧接触集的凸分离，存在零合力、零力矩的接触概率使
\(\sum_i p_i u_i\cdot Mx_i\le0\)。引理 1 对当前 \(K_z\) 给出 \[
 \sum_i p_i u_i\cdot Mx_i=\operatorname{tr}(M A_\mu)>0,
\]
矛盾。因此严格一阶余量能向右延伸一小段时间。这里对路径所有时刻和单位法向用紧性，非接触部分由原余量处理。可行参数集也是闭集，因为正交群紧而平移一致有界。从初始时刻出发便到达
\(z=q\)，此时 \(\gamma_q=\gamma\)。证毕。

\textbf{为什么和 (6) 出现同一函数。} 置 \(r=d^2\)，当 \(s^2<r<1\) 时，让
\(U=(X+C)/(X+B)\)、\(V=(X+D)/(X+B)\)。在 \(s^2/U+(1-s^2)/V\le1\)
下，\(rU+(1-r)V\) 的下确界正是
\(f_s(r)\)。柯西不等式给出下界，\(U:V=s/\sqrt r:\sqrt{1-s^2}/\sqrt{1-r}\)
时达到，\(s=0\) 时取 \(U\downarrow0\) 的极限。于是只要
\(f_s(r)<1/2\)，可选 \(X/B\) 略小于一，并把 \(U,V\)
略增，使得首条严格不等式成立，同时 \(rC+(1-r)D<0\)，此时
\(C<0<D\)。当弦长阈值还有余量 \(d_0<d\) 时，\(q\)
略大于一便能满足全部条件。(6) 限制最优体的临界路径，(8)
则把相同计算用于任意已知的万能体。

\subsection{6 用第 27
稿的外框做一次定量检验}

对 \(D_6\) 直接计算长弦方向。下表取 \(B=100\)、\(q=1+k/10^6\)，在第 27
稿原坐标中以 \((1,p)\) 为水平正方向。若相对该轴的夹角为
\(\varphi\)，则长弦满足 \(|\tan\varphi|\le t\)，故 \(s^2=t^2/(1+t^2)\)。

\begingroup\small\begin{longtable}[]{@{}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.1111}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.1111}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.1111}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.1111}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.1111}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.1111}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.1111}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.1111}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.1111}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedleft
\(d\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(d_0\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(p\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(t\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(X\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(C\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(D\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(k\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
变形后面积上界
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(.84\) & \(.835\) & \(-.0722\) & \(.1955\) & 94 & \(-63\) & 149 & 62 &
\(.243584\) \\
\(.85\) & \(.838\) & \(-.0739\) & \(.1906\) & 87 & \(-57\) & 144 & 149 &
\(.243203\) \\
\(.87\) & \(.840\) & \(-.0750\) & \(.1873\) & 77 & \(-52\) & 148 & 445 &
\(.241194\) \\
\(.90\) & \(.851\) & \(-.0805\) & \(.1699\) & 59 & \(-40\) & 143 & 947 &
\(.234399\) \\
\(.92\) & \(.862\) & \(-.0856\) & \(.1535\) & 47 & \(-32\) & 139 & 1359
& \(.226752\) \\
\(.95\) & \(.874\) & \(-.0907\) & \(.1366\) & 33 & \(-22\) & 135 & 2504
& \(.206082\) \\
\(.97\) & \(.888\) & \(-.0961\) & \(.1181\) & 23 & \(-15\) & 131 & 3838
& \(.181431\) \\
\end{longtable}\endgroup

在不指定外框、只知某个万能体面积不超过 \(.243674\) 时，由第 4
节的弦方向引理选轴，也可直接用下表。这里的 \(s^2\) 取向上舍入的界。

\begingroup\small\begin{longtable}[]{@{}rrrrrrrr@{}}
\toprule\noalign{}
\(d\) & \(d_0\) & \(s^2\) & \(X\) & \(C\) & \(D\) & \(k\) &
变形后面积上界 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(.90\) & \(.8956\) & \(.10288\) & 98 & \(-48\) & 202 & 50 &
\(.243650\) \\
\(.92\) & \(.8930\) & \(.10424\) & 86 & \(-41\) & 207 & 346 &
\(.242497\) \\
\(.95\) & \(.8900\) & \(.10584\) & 67 & \(-28\) & 207 & 931 &
\(.236305\) \\
\end{longtable}\endgroup

两表最后一栏均为 \(|K|q^{X-B}\) 的严格上界。每一行仅承诺直径至少为该行
\(d\)
的路径，行与行之间改变了容器。每个变形都要再检查较短直径路径才能用于原问题。

\textbf{短直径障碍可以写出同一个例子。} 在上面七个 \(D_6\)
变形中，一条固定的三段折线都放不下。按次序取 \[
 \frac{1}{1542}(-321,255),\quad
 \frac{1}{1542}(-257,-255),\quad
 \frac{1}{1542}(257,-255),\quad
 \frac{1}{1542}(321,255).
\] 三边长均为 \(1/3\)，直径小于
\(.84\)。它的凸包关于纵轴对称，所以只需检查旋转。令 \(M\)
为表中各行的正定变形，在原坐标中沿 \((1,p)\) 伸缩 \(q^X\)，垂向伸缩
\(q^{-100}\)。原外框的半平面记为
\(u_i\cdot x\le b_i\)。对三条面取正平衡权
\(\omega_i\)，在每条面选一个折线顶点
\(z_i\)。平移消去后，容纳的必要条件为 \[
 (\cos\phi,\sin\phi)\cdot
 \frac{\sum_i\omega_i\left(z_i\cdot M^{-1}u_i,\ \det(z_i,M^{-1}u_i)\right)}
      {\sum_i\omega_i b_i}\ \le1 .
\]
程序对同样八组面与顶点形成的八点凸包逐边检验。七种变形下它均严格包含以原点为心、半径
\(1.0008\)
的圆盘，故任何旋转角都违反其中至少一条。这个例子指出了单独横向拉长、纵向压缩的具体阻力。

\textbf{复核。} 程序 structure28/Matrix.py 导入
Sectors.py，全部用有理数验证。先对 \(D_6-D_6\)
的凸包和被排除方向的闭锥作交。交集顶点只能来自原顶点、锥边与多边形边的交点或原点，逐个计算长度平方，均严格小于
\(d_0^2\)。随后验证 (8) 和面积界。对 (6)
的压力表，平方根由整数平方根向两侧包围。程序不重新证明第 27 稿对 \(D_6\)
的万能性。

\subsection{7 十七边形上，力矩究竟增加了多少信息}

这里仍以 \(D_6\)
为例。以下断言是每一份满足条件的压力分解必须通过的检验，不假设 \(D_6\)
已经最优。记 \(A=|D_6|\)。仅要求法向总压力为
\(S_{D_6}\)，每条直边的压力一阶位置矩等于边长乘中点，每份基本记录有零合力、零力矩。最后讨论秩时才加上同一路径的接触点距离不超过一。

记 \(E(J,H)\) 为同一份记录同时在面 \(0\)、面组 \(J\) 中至少一面、面组
\(H\)
中至少一面有正压力，\(E=E(\{3\},\{8\})\)，\(m=\lambda_{\min}(L_\mu)\)。概率和期望均用
\(\mathbb P_K\)。计算结果如下，表中均为严格下界。

\begingroup\small\begin{longtable}[]{@{}lr@{}}
\toprule\noalign{}
检验量 & 下界 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\mathbb E\det L_\mu\) & \(.08284\) \\
\(\mathbb E m\) & \(.09891\) \\
\(\mathbb E\min(1,m/.15)\) & \(.56719\) \\
\(\mathbb P(E)\) & \(.26766\) \\
\(\mathbb E\,\mathbf1_E m\) & \(.03820\) \\
\(\mathbb E\,\mathbf1_E\min(1,m/.1)\) & \(.23016\) \\
\(\mathbb P(E(\{1,2,3\},\{8\}))\) & \(.55254\) \\
\(\mathbb P(E(\{1,2,3\},\{6,7,8\}))\) & \(.86669\) \\
\end{longtable}\endgroup

例如至少 \(.35078\) 的权重有 \(m>.05\)。同时落在 \(E\) 并且 \(m>.01\)
的权重超过 \(.14462\)。由
(2)，\(\mathbb E|H_\mu|>.08284A\)，这里取的仍是实际接触点的凸包。最后两行分别对应以
\(0,3,8\) 为中心、半角 \(\arctan(.1)\) 和 \(\arctan(.3)\) 的三组开区间。

\subsubsection{7.1 端点分配和一个有限检验}

按原编号 \[
 (0,1,2,3,4,12,9,13,5,14,10,11,15,16,6,7,8)
\] 沿边界逆时针排列各面。每面依次取起点与终点，给这些带面标记的点从
\(0\) 到 \(33\) 编号。第 \(j\) 个点为 \(x_j\)，所在面长度乘单位外法向为
\(n_j\)。两个端点上的法向相同。每条面的两端点分别承接任意内部接触点的线性内插质量。总压力在这两个端点各为边长的一半。单个记录的
\(A_\mu\)
不变，每一面有无压力也不变，但新端点不一定由一条短路径访问。此处只作放宽。

在单个记录中，把第 \(j\) 项的端点压力除以 \(|n_j|a_\mu\)，记为
\(\alpha_j\)。则 \[
 \begin{aligned}
 \sum_j \alpha_j\,(n_{jx},n_{jy},\det(x_j,n_j),n_j\cdot x_j)
   &=(0,0,0,1),\quad \alpha_j\ge0,\\
 L_\mu&=\sum_j\alpha_j x_j n_j^{\mathsf T},\qquad
 \mathbb E\alpha_j=\frac1{4A}. \qquad\text{(10)}
 \end{aligned}
\]
前三行矩阵的秩为三。两个端点的力矩之差非零，且面法向张成平面。把原点移到内点，可知
(10)
的可行多面体有界。极点支撑上前三行的核恰为一维，所以支撑至多为四。对不足四项的支撑，可以把列扩充到四项、前三行秩为三，而新系数为零。逐个四列组合取带交错符号的三阶余子式，保留同号的非零核向量，按末行归一化。共
\(551\) 个不同的极点。

表中各行都有形式 \(\mathbb E\,\mathbf1_F\phi(L_\mu)\)，其中 \(F\)
是全部记录或指定三组共同接触，\(\phi\)
是单位迹半正定矩阵上的非负凹函数。行列式在此集合上等于
\((1-\operatorname{tr}L^2)/2\)，最小特征值是线性函数族的下确界，取常数截断也保持凹性。对
(10)
的任意凸分解，原记录缺席某组则全部子项也缺席。原记录全到时，用凹性和非负性可得
\[
 \mathbf1_F\phi(L_\mu)\ \ge\ \sum_r w_r\,\mathbf1_{F_r}\phi(L_r).
\] 因此只需给出有理数价格 \(c_j\)，在每个极点上检验 \[
 \sum_j c_j\alpha_j\le\mathbf1_F\phi(L_\mu).
\] 取期望即得表中每项都至少为相应的 \(\sum_j c_j/(4A)\)。程序
structure28/Moments.py 给出八组以 \(10^{10}\) 为分母的价格。要检验
\(y\le m\)，只需检验 \(y\le1/2\) 和
\(y(1-y)\le\det L_\mu\)。所有比较都用整数或分数。

\subsubsection{7.2 只有两种秩一极点}

直接枚举得到奇异极点的支撑只有 \[
 (0,7,8,33),\qquad (1,2,32,33).
\]
二者所给投影不同。第一种的压力只在两个顶点，连线方向就是投影像方向。第二种的压力在面
\(0,1\)
共顶点和水平底边，投影像方向为竖直。由于单位迹半正定矩阵中的秩一矩阵是极点，每个秩一记录的所有极点分量必须给出同一个投影，故只能属于其中一种。两种都不能同时触到
\(0,3,8\)，所以 \(E\) 内的记录全部正定。

第一种的两个顶点分别是面 \(8,0\) 与面 \(3,4\)
的交点，距离严格大于一。每个有关面只用了一个端点，故在原记录中压力也只能落在这些点上。若接触点来自同一条单位路径，就排除了这一种。

第二种用到面 \(1\)
起点的端点压力，其他秩一记录也得共用这一有限总量。把面 \(1\)
的系数取为一，则面 \(0,8\) 的系数分别为 \[
 r_0=\frac{\det(n_2,n_{32})}{\det(n_{32},n_0)},\qquad
 r_8=\frac{\det(n_0,n_2)}{\det(n_{32},n_0)}.
\] 以 \(h=h_{D_6}\) 计，归一化的 \(\alpha_2=1/C\)，其中
\(C=h(n_2)+r_0h(n_0)+r_8h(n_{32})\)。由 (10)， \[
 \boxed{\mathbb P_K\{\operatorname{rank}L_\mu=1\}\le C/(4A)<.10728.} \tag{11}
\]
所以单靠接触共线或退化的记录无法承担超过一成一的面积权。本节没有要求能将新端点记录实现成路径。

\subsubsection{7.3 用一组严格分开的数比较有无力矩}

每份平衡记录必须有面 \(0\)，也必须有面 \(1,2,3\)
中的至少一面。分别删除面 \(0\) 或删除 \(1,2,3\)
三面后，其余法向均落在开半圆内。加入力矩平衡还可看出，面组 \[
 H_*=\{5,14,10,11,15,16,6,7,8\}
\] 也不能缺席。以第 27 稿坐标取 \(p=(.313,.003)\)，其余所有面在两端都有
\(\det(x_j-p,n_j)>0\)，所以只用它们无法抵消绕 \(p\) 的力矩。这给出半角
\(\arctan(.365)\) 的三组开区间共同接触权恰为一。

现在缩到 \(\arctan(.3)\)，表中末行给出共同接触权大于
\(.86669\)。如果单要合力为零，下面有一份共同权小于 \(.81921\)
的实际分解。位置边缘仍可在每条面上取均匀分布。

记 \(N_i\) 为原编号 \(i\) 的面长乘外法向。对行号 \(j\in(1,2,3)\) 和列号
\(k\in(8,7,6,4,12,9,13,5,14,10,11,15,16)\)，置 \[
 a_j=\det(N_0,N_j)>0,\qquad b_k=\det(N_k,N_0)>0 .
\] 行和列的总量相同。按给定次序，每到 \((j,k)\) 取两边剩余量的较小值
\(\pi_{jk}\)，同时扣除。每份非零的 \(\pi_{jk}\) 生成面 \(0,j,k\)
的三项压力，按相应的 \(N_i\) 而言，系数是 \[
 \pi_{jk}\left(\frac{\det(N_j,N_k)}{a_j b_k},\ \frac1{a_j},\ \frac1{b_k}\right).
\] 三系数正且合力为零。除面 \(0\) 外每面总系数为一，故由平衡知面 \(0\)
也是一。将每份面压力按面长换回单位法向上的质量，再归一化成基本记录即可。只有
\(k\in\{8,7,6\}\) 时三组同时出现。逐份将系数乘相应 \(h(N_i)\) 相加，除以
\(2A\)，结果小于
\(.81921\)。因此就这个具体模板和角度，力矩至少把必要共同权提高了
\(.04748\)。

\section{第 21
篇 边界曲率能否连续变化}

本篇把同一路径在不同摆法中的接触点按刚体运动归在一起。前五节研究局部圆弧和个别路径所能提供的压力。第六节起允许摆法形成连续族。若边界处处正则实解析，任给可数种折线凸包，表外压力必超过
\(.0506\)。该结论还适用于法向弧长测度只含奇异部分的凸包。

\subsection{1 结论与适用条件}

\textbf{定理。} 设局部面积极小万能体 \(K\) 有一份第 27
稿第二篇的强压力表示，具有如下性质。

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  承载压力的路径在全等和参数反向意义下只有有限种。
\item
  每种路径的摆法分布集中在一个至多可数的集合上。
\end{enumerate}

则 \(\partial K\) 上每一段连通的正则 \(C^3\)
弧都是直段或圆弧。弧外的边界可以不光滑。第二条只限制所取表示中的摆法分布，允许一条路径另有很多合法摆法。若只知所有临界路径至多有限种且各自合法摆法至多可数，也足以应用本定理。

若 \(K\) 整条边界是正则 \(C^3\)，这两项有限性会迫使它是圆盘。当面积至多
\(.243674\)
时，圆盘连单位线段也容纳不了。因此光滑的全局最优解在每一份强压力表示里，或需无穷多种临界路径，或至少有一种路径的摆法分布不能由可数集承载。

还有一项较弱而条件更宽的结论。若路径种类放宽为至多可数，摆法仍逐种至多可数，则有正曲率的
\(C^3\)
弧会迫使至少一条临界路径的切向变差具有非零的绝对连续部分。特别地，不能只靠可数多条折线的可数多个摆法支撑这条弧。

\subsection{2 把同一路径上的时刻压力合并}

预先为每种路径固定一个始点归零的单位速代表
\(\gamma_j\)，相应地改写摆法与时刻。参数反向时取
\(t\mapsto1-t\)，不影响任意路径变分的等式。记 \(\mathcal H_j\) 为第
\(j\) 条路径在表示中用到的正质量摆法，取
\(h_j\in\mathcal H_j\)。在上一章总测度 \(d\Lambda\)
中把同一种路径的全部记录合并，定义 \[
 a_j=\int_{\{\gamma_j\}}a_\mu\,d\Lambda,\qquad
 M_j=\int_{\{\gamma_j\}}\sum_i p_i\delta_{t_i}\,d\Lambda,\qquad
 F_j=\int_{\{\gamma_j\}}\sum_i p_i Q^{\mathsf T}u_i\,\delta_{t_i}\,d\Lambda.
\] 每个 \(a_j>0\)。由第 26 稿第二篇， \[
 F_j=-a_j D\widetilde{\tau}_j,\qquad |F_j|\le M_j,
 \qquad \tau_j=\gamma_j',
\] 其中 \(\widetilde{\tau}_j\) 在区间外补零。\(\tau_j\)
有界变差。在路径可微、速度为一的内部时刻，每个拉回的接触法向都垂直于速度。只要路径不共线，路径凸包有内点，这些法向只能取同一侧的单位向量。因此在这样的时刻上无抵消，\(|F_j|=M_j\)。

还需要位置边缘的一条简单性质。删去 \(\partial K\)
上全部非退化闭直边及全部不光滑点后，余下集合上的压力位置边缘就是弧长。确实，对应法向的支撑面只有一个点，法向边缘为
\(S_K\)，所以位置也已确定。被删去的直边与角点分别至多可数。这一步允许直边上的原子压力存在。

\subsection{3 直边和非原子曲线合计承担多少压力}

先放开上面的两项有限性条件。把每个基本记录投到实际放入的单位速曲线 \[
 \psi(t)=Q\gamma(t)+a\in K,
\] 参数反向视为同一条。使用总质量 \(P(K)\) 的
\(d\Lambda\)。在这份分布中单条曲线有正质量的，称为原子曲线。这样的曲线至多可数。把
\(\partial K\) 上非退化直边的总长度记为 \(L\)。令 \(D_{\rm rem}\)
为落在直边以外、且不来自原子曲线的压力总量。这里说的是压力，允许一条曲线在不同位置贡献不同部分。置
\[
 R=L+D_{\rm rem}.
\] \textbf{定量结论。} 若 \(|K|\le .243674\)，则 \[
 \boxed{R>.814,\qquad R>\tfrac5{14}P(K).} \tag{1}
\] 因此，没有直边时，任取可数多条摆好的路径，其余路径仍要贡献超过
\(5/14\)
的压力。反过来，如果一份表示只用可数多条摆好的路径，那么直边总长必须超过
\(.814\)，并占周长的 \(5/14\)
以上。这里按摆进容器后的曲线区分，连续改变摆法也可能产生不可数多条曲线。

\subsubsection{3.1 原子曲线与边界曲率}

删去闭直边和角点后的边界记为 \(B\)。原子曲线在 \(B\) 上的位置边缘为
\(f\,d\ell\)，其中
\(0\le f\le1\)，\(\int_B f\,d\ell=P(K)-R\)。按弧长参数化边界，在切向量可微处记曲率绝对值为
\(\kappa\)。切向量有界变差，故此值几乎处处存在。我们有 \[
 \boxed{f=0\ \text{几乎处处于 }\{\kappa=0\}\cap B,\qquad
 \int_{B\cap\{\kappa>0\}}\frac{f}{\kappa}\,d\ell
 \le\sum_j a_j |\{s:|\tau_j'(s)|>0\}|\le 2|K| .} \tag{2}
\] 此处只对出现原子曲线的路径种类求和，但 \(a_j\) 及 \(M_j,F_j\)
使用该种路径的\textbf{全部}摆法，包括没有原子的部分。求和的种类仍至多可数。对每种的记录可按第
2
节重写。严格说，固定一种单位速曲线后，其归零全等像及参数反向形成紧类。可按一个固定非零弦的方向对齐，余下的镜像与反向在有限个选项中依次检验，因此可以可测地选择重写。

\textbf{证明。} 对第 \(j\) 种路径及其中一个原子摆法 \(g\)，只看落在
\(B\) 上的时刻压力
\(M_{jg}^B\)。它对时间的勒贝格测度绝对连续。事实上零测时刻集被 Lipschitz
路径送到弧长零集，而 \(B\) 上的位置压力就是弧长。共线路径在 \(B\)
上只能接触至多两个点，对此没有贡献。对于其余路径，按第 2
节的无抵消性质，\(M_j\) 的绝对连续部分为 \(a_j|\tau'_j|\,ds\)。

在 \(g\gamma_j(s)\in B\) 的时刻集合上，几乎处处有 \[
 |\tau'_j(s)|=\kappa(g\gamma_j(s)).
\]
可按可数个局部图像分片证明。凸边界在光滑点附近，向一个切向坐标的投影有局部
Lipschitz 的弧长逆映射，故接触时的弧长参数可作 Lipschitz
延拓。在接触集的密度点对位置相等求导，参数导数绝对值为一，切线相同。按方向正反再分片，在密度点对切向相等求导，得所需等式。沿弧长的例外零测集，由一维带重数换元和单位速度知其逆像也是零测集。

把各原子摆法的 \(M_{jg}^B\) 相加，仍为 \(M_j\)
的绝对连续子测度。故曲率为零时没有贡献。将其余各项除以对应的
\(\kappa\)，在时间坐标里就是除以 \(|\tau_j'|\)。每种路径的积分至多为
\(a_j|\{s:|\tau'_j(s)|>0\}|\)。对种类求和得到 (2)，因为
\(\sum a_j\le2|K|\)。证毕。

对任意连续非负函数 \(U\)，柯西不等式给出 \[
 \int_B U(N)f\,d\ell\le
 \sqrt{2|K|\int_0^{2\pi} U(n(\theta))^2\,d\theta},
 \qquad n(\theta)=(\cos\theta,\sin\theta).
 \tag{3}
\] 这里用了 \(f\le1\) 以及凸边界的法向角单调转过一圈。积分
\(\kappa\,d\ell\)
只取角度变差的绝对连续部分，角点和奇异变差无需并入。仅取水平直径
\(D\)、\(U(n)=|n_y|\)，由水平总变差为 \(2D\) 即得简式 \[
 R\ge 2D-\sqrt{2\pi |K|}>.7626 .
\]

\subsubsection{3.2 把面积用进同一估计}

记 \(W=.438925\)。第 23 稿第四篇给出 \(K-K\) 包含半径 \(W\)
的中心圆盘。因此 \(K\) 内有长度 \(W\) 的竖直弦，取其中点为原点。置 \[
 g(n)=h_K(n)-\tfrac W2|n_y|,\qquad z=|n_y|,\qquad
 b(n)=\max(|n_x|,W)-Wz.
\] 有 \(g\ge0\)，\(g(n)+g(-n)\ge b(n)\)，且 \[
 \int g\,dS_K=2|K|-WD .
\] 第二个不等式还用了 \(K\) 有长度 \(D\ge1\) 的水平弦。取非负常数
\(a,c,\lambda\)，\(V=a+cz\)，把 (3) 用于 \(U=(V-\lambda g)_+\)。得到 \[
 a(P(K)-R)+c(2D-R)\le
 \lambda(2|K|-WD)+\sqrt{2|K|\,I},
\] 其中可取 \[
 I=2\int_0^{\pi/2}\left[
 V^2+(V-\lambda b)_+^2
 \right]\,d\theta .
\] 确实，对一对相反法向，两个非负 \(g\) 的和至少为 \(b\)。函数
\(t\mapsto(V-\lambda t)_+^2\) 递减而凸，故这一对的和至多为在 \(0,b\)
处的两项之和。对半圆积分即得。

取 \((a,c,\lambda)=(0,1,1)\)，有 \(I<2.652\)，推出 \(R>.814\)。取
\((1,9/5,17/5)\)，有 \(I<24.174\)，右端小于 \(18/5\)，推出
\(P(K)<(14/5)R\)，即 (1)。两个积分只需代入 \(t=\tan(\theta/2)\)，在
\([0,1]\) 等分成 4096 段。括号内函数递增，用右端点，换元因子
\(2/(1+t^2)\) 递减，用左端点。程序 structure28/Capacity.py
全程以整数上取整并进行最终比较。

若整份表示只用可数多条摆好的路径，(2) 中 \(f=1\)。这时 \(B\)
上曲率几乎处处为正，且所有 \(C^2\) 正曲率弧都要共享同一笔
\(\int 1/\kappa\,d\ell\le2|K|\) 的总量。例如一段半径 \(r\)、长度 \(l\)
的圆弧消耗 \(rl\)。若所有所用路径的切向导数都几乎处处为零，(2) 则迫使
\(B\) 的弧长为零。

\subsection{4 把一条短弧的所有副本放到同一参数上}

若正则 \(C^3\) 弧的曲率不恒定，可取其中一条更短的弧
\(r:I\to\partial K\)，用弧长参数化，使曲率 \(\kappa(t)>0\)
且严格单调。取 \(I\)
为小闭区间，使弧为严格凸图像，在一个坐标轴上的投影导数不为零。

令 \(\mathcal G\) 是所有 \(g h_j^{-1}\)
及其逆变换生成的可数等距变换群，其中 \(j\)
遍历路径，\(g\in\mathcal H_j\)。考虑所有副本
\(b r(I)\)，\(b\in\mathcal G\)。

\textbf{副本的交集。} 若 \(b\ne c\)，则 \(b r(I)\) 和 \(c r(I)\)
的交集弧长为零。否则在交集的弧长密度点，两曲线有相同的切线与相同的曲率绝对值。这个局部结论可把两者写成同一坐标下的图像，它们在有聚点的相等集上，一阶及二阶导数必相等。由于
\(\kappa\) 严格单调，两副本的参数必须相同。于是 \(c^{-1}b\)
固定原弧上正长度的点集，而非恒等等距变换的固定点至多构成一条直线，矛盾。

从 \(I\)
中去掉各副本相交的参数，以及某个副本碰到闭直边或角点的参数。可数性和严格凸性保证只删去零测集，余集记作
\(I_0\)。令 \[
 E=\bigcup_{b\in\mathcal G} b r(I_0).
\] 每个 \(x\in E\) 有唯一的表示 \(x=b r(t)\)，记 \(\ell(x)=t\)。\(E\)
及其参数标记 \(\ell\) 在 \(\mathcal G\)
作用下不变。这只说明副本间的关系，并没有假设 \(K\) 具有这些对称性。

对路径 \(\gamma_j\)，令 \(S_j=\{s:h_j\gamma_j(s)\in E\}\)。则
\(s\in S_j\) 时每个承载压力的摆法都把这个时刻送到 \(E\)，标记同为
\(t_j(s)=\ell(h_j\gamma_j(s))\)。反向亦然。所以从全部摆法收集一份时刻压力时，它会完整地落到同一个参数上。

\subsection{5 参数守恒使曲率只能取可数多个值}

\(M_j\) 在 \(S_j\)
上对时间勒贝格测度绝对连续。事实上零测的时刻集经可数多个摆法的 Lipschitz
路径映射，其像仍为弧长零集。若时刻属于 \(S_j\)，位置都落在 \(E\)，按第 2
节，\(E\cap\partial K\) 上的压力边缘正好是弧长，故这些时刻不能有正压力。

在 \(S_j\) 上几乎处处， \[
 |t'_j(s)|=1,\qquad |\tau'_j(s)|=\kappa(t_j(s)).
\] 这里按各个副本分片取导数。具体地，在 \(h_j\gamma_j(s)\in b r(I_0)\)
的可测集上，参数是沿某一坐标投影再用 \(r\) 的局部逆函数取回，故在该片有
Lipschitz
延拓。于密度点对两曲线相遇的等式求导得到第一式。再将方向正反分开，在各自的密度点对切向相遇的等式求导，得到第二式。所需的导数几乎处处存在，因为切向有界变差。共线路径与这些严格凸图像的交集仅有可数个点，单位速性使相应时刻为零测集。

结合时刻压力绝对连续及无抵消，在 \(S_j\) 上得到 \[
 dM_j(s)=a_j\kappa(t_j(s))\,ds. \tag{4}
\] 注意式 (4) 已使用全部摆法的总和，不要求原来各个摆法的压力密度恒定。

对 \(t\in I_0\) 令 \[
 N_K(t)=\#\{b\in\mathcal G:b r(t)\in\partial K\},\qquad
 N_j(t)=\#\{s\in S_j:t_j(s)=t\}.
\] 副本弧长互不重叠，故 \(\int_{I_0}N_K\le P(K)\)，且原来的弧保证
\(N_K\ge1\)。一维带重数换元及 \(|t_j'|=1\) 给出
\(\int_{I_0}N_j\le1\)。所以各项几乎处处是有限整数。把 \(E\)
上的位置压力按 \(\ell\) 推到 \(I_0\)，分别用边界弧长和 (4)
计算同一测度，得到 \[
 \boxed{\quad N_K(t)=\kappa(t)\sum_j a_j N_j(t)
 \qquad\text{几乎处处成立。}\quad} \tag{5}
\] 若路径种类有限，右端加权整数和的可能取值至多可数，左端为正整数。于是
\(\kappa\) 在满测集上只能取可数多个值，与它在 \(I\) 上严格单调矛盾。正则
\(C^3\) 弧必为常曲率弧，定理得证。

对于只要求某条路径有非零连续转向的结论，无需曲率严格单调。直接在一段正曲率短弧上删去直边及角点，再对每个摆法单独取落在此弧上的时刻集。正弧长必须由某个摆法贡献正压力，该摆法的时刻压力在这个集合上绝对连续，所以该集合有正时间长度。仍在密度点按切向相遇求导，便得
\(|\tau'_j|>0\) 的集合有正测度。

\textbf{量词。}
这里只在一份压力表示有上述集中性时推出圆弧。每条基本记录至多四次接触，无法单凭这一点把不同路径或摆法的总数限制成可数。

\subsection{6 若临界凸包只有可数种多边形，需要多少转动自由度}

每份基本记录只有至多四次接触，这允许出现连续变化的摆法。下面单独考察这种连续性。这里可以按路径的\textbf{凸包}合并，路径本身允许不同。

仍用 \(K\) 的极大反射切三角形 \(T\)，记其最长边为 \(D_T\)，最小高为
\(h_*=2|T|/D_T\)，\(s=s(K)\)。在单位路径的凸包中任取有限或可数个多边形形状，组成表
\(\mathcal P\)。可允许线段。记 \(L\) 为全部直边总长，\(D_{\rm out}\)
为落在直边外、且凸包形状不在表中的压力总量。

对每个 \(H\in\mathcal P\)，令 \(\Omega_H\) 为下列正交部分 \(Q\)
的集合。存在平移 \(b\) 使
\(QH+b\subseteq K\)，并且这份摆法中存在正张成平面的接触法向。平移自动唯一。角度用弧度，在转动和翻面两个分支上分别计算。可以对
\(H\) 的有限对称群取商，只计一次相同的摆放。令 \[
 V_H(Q)=\{v:\ v\text{ 是 }H\text{ 的顶点},\
 Qv+b\in\partial K\text{ 且不在闭直边上}\},
 \qquad
 B_H(Q)=\min_{z\in\mathbb R^2}\sum_{v\in V_H(Q)}|v-z|.
\] 空集的值取零。也可在右侧用全部顶点，得到较弱但更易计算的界。

\textbf{定理。} 每一份强压力表示都满足 \[
 \boxed{L+D_{\rm out}+
 \sum_{H\in\mathcal P}\int_{\Omega_H} B_H(Q)\,d\theta
 \ \ge\ 2h_*(s-1).} \tag{6}
\] 对本稿的竞争面积，\(h_*\ge W=.438925\)，\(s>1.535\)，故右端大于
\(.46964\)。有 \(n\) 个顶点接触时
\(B_H(Q)\le\lfloor n/2\rfloor\)。事实上在一条单位路径上依次选出访问这些顶点的时刻，取其中位时刻对应的位置作
\(z\)，各距离不超过相应的时刻差，其和至多为 \(\lfloor n/2\rfloor\)。

特别地，若没有直边，全部压力由可数种多边形凸包提供，则至少一种凸包有正勒贝格测度的合法朝向。只有不可数多个朝向但角度测度为零，仍不足以解释这种压力。若几乎处处每个摆法至多有三个顶点接触，合法朝向的总角度至少要超过
\(.46964\) 弧度。后一句的角度按不同凸包分别相加。

\subsubsection{6.1 一个运动着的接触点能承担多少压力}

只保留 \(\mu(m_T)>0\)
的基本记录。丢掉其他记录后，\(\int\mu(m_T)\,d\Lambda\) 仍至少为
\(2|T|(s-1)\)。这些记录的法向必正张成平面，因为零合力若只由一对反向法向给出，中位数的积分为零。若
\(Q\)
的接触法向正张成平面，任何另一个可行平移之差与这些法向内积都非正，只能为零。

进一步，把 \(\Omega_H\) 按接触法向凸包包含半径 \(1/j\)
的原点圆盘分成可数层。令
\(R_H=\max_{v\in H}|v|\)。对同一层的两个成功朝向有 \[
 |b(Q')-b(Q)|\le jR_H\|Q'-Q\|.
\]
将第二个摆法放进第一个摆法的接触支撑线逐一验证即可。各层可先取紧的嵌套集合，再作差得到不重叠分片。紧性可由接触对闭性及平移有界得到。相同凸包的不同路径可按归零后的顶点列选取全等变换，有限多种对称按固定次序处理，因此可作可测归类。

写 \(Q=Q(\theta)\)，保持同一手性，约定 \(Q'=JQ\)。每个顶点的轨迹 \[
 x_v(\theta)=Q(\theta)v+b(\theta)
\] 在相应层上均为
Lipschitz。只看落在直边以外的接触，接触点一定是多边形顶点，否则支撑线已经含一条非退化线段。对于任一角度子集
\(E\)，顶点 \(v\) 在其中贡献的这部分压力，至多为 \(x_v(E)\)
的弧长，从而至多为
\(\int_E|x'_v|\,d\theta\)。第一步用直边外的位置边缘为弧长，第二步是一维带重数换元。因此顶点的这份角度压力有密度，且密度不超过
\(|x'_v|\)。各层取 Lipschitz 延拓后在密度点求导即可。

在该密度为正的几乎每个角度，\(x_v\) 的外法向 \(u_v\) 唯一，而且
\(u_v\cdot x'_v=0\)。角点总压力为零，垂直性可把邻近角度的运动点代入这一支撑线，从两侧求导。所有顶点使用同一个平移导数
\(b'\)。

\subsubsection{6.2 用中位数消去未知的平移速度}

对任意单位向量 \(e\)，令 \(r_e\) 是 \(T\) 在 \(Je\)
方向投影的中点坐标。逐方向有 \[
 m_T(u)-(u\cdot e)m_T(e)-(u\cdot Je)r_e
 \le\frac{D_T}{2}|\det(e,u)|. \tag{7}
\] 确实，把三个顶点在 \((u\cdot e)e\) 上的投影改成在 \(u\)
上的投影，减去公共增量 \((u\cdot Je)r_e\)
后，每个数的变化绝对值不超过右侧。中位数也满足同一估计。中位数对负倍数仍齐次。

在每一个摆法中，(7)
左边扣去的是线性函数，按零合力积分不变。直边上的压力和表外压力均可用右侧的
\(D_T/2\) 估计。对表内的每个朝向，任取点 \(z\)，选 \(e\) 垂直于
\(JQz+b'\)，该速度为零时任取
\(e\)。由上一节，直边以外的每个顶点在右侧角度积分中，扣掉系数 \(D_T/2\)
后，贡献密度至多为 \[
 |x'_v|\,|\det(e,u_v)|=|e\cdot x'_v|
 =|e\cdot JQ(v-z)|\le|v-z|.
\] 这里 \(z\) 不必是实际接触点，甚至不必在凸包中。对相应顶点求和并取
\(z\)
的下确界即可。若需避免可测选择，可在有理点表中逐次取第一个使距离和离下确界不到
\(\varepsilon\) 的点。对于角度零测集上的直边压力，直接任取
\(e\)，不会损失非直边项。以上可先在有限凸包表上完成，再作单调极限。比较
\(2|T|(s-1)\) 并除以 \(D_T/2\)，即得 (6)。

\subsubsection{6.3 没有直边时，同一个三角形必须沿边界运动}

假设没有直边，压力由可数种多边形凸包提供。则有一种凸包、三个固定顶点和正测度的成功朝向，使这三个顶点同时落在正则边界点，三条外法线共点。三外法向分别在
\(T\) 的三个原区间内。

事实上，按第 6.1
节正中位数记录的角度压力绝对连续。在几乎每个这样的朝向，对全部接触顶点都有
\[
 x'_v=J(x_v-p),\qquad p=b+Jb',
 \qquad u_v\cdot J(x_v-p)=0 .
\] 若某个速度为零，则 \(p=x_v\)，法线也经过
\(p\)。所以这些接触中只要合力为零，力矩也自动平衡。把正中位数记录按合力分成至多三点的极点，至少一份仍具有正中位数积分。由三组法向一篇的中位数引理，它恰在三个区间各用一个顶点。总共有可数多个顶点三元组，故有固定一组在正测度角度集上发生。这里仅使用几乎处处正则，不要求预先假设整条边界光滑。

\subsection{7 实解析边界排除由可数种多边形凸包承担全部压力}

现在要求整条边界正则实解析。记 \(D=\operatorname{diam}K\)，\(w\)
为最小宽度，即两条平行支撑线的最小距离。由于 \(K\)
不能有非退化直边，其压力位置边缘就是弧长。这里若解析边界含有直段，局部的直线方程将沿整条连通边界延拓，显然不可能。

\textbf{定理。} 设 \(K\) 是面积不超过 \(.243674\) 的局部极小万能凸体，且
\(\partial K\)
正则实解析。在任一强压力表示中，任给可数个多边形凸包形状，允许线段，则
\[
 \boxed{\begin{aligned}
 \text{该表以外的压力总量}
 &\ge2(D-2w)\ge .050608,\\
 \mathbb P_K\{\text{路径凸包形状在该表以外}\}
 &\ge\frac{w(D-2w)}{3|K|}>.01686 .
 \end{aligned}} \tag{8}
\]
即使同一凸包允许不可数多种摆法及不可数多条路径，这个限制仍成立。尤其，若一份表示中的全部临界路径都是折线，就需要不可数多个两两不全等的折线凸包。反之，若临界路径只有可数种凸包，则必须有非多边形凸包参与。结论还可在接触构型本身上表述，见证明末尾。

\subsubsection{7.1 固定三点的全部内接摆法}

先不要求任何平衡。取任意三个不共线的固定点
\(z_1,z_2,z_3\)。对任一手性，考察使三个 \(Qz_i+b\) 都在 \(\partial K\)
上的摆法。若同一手性的摆法无穷多，则三点可以在该手性下以\textbf{每一个转角}同时落在边界上。因此三条边长都不超过
\(w\)。

证明如下。全部摆法组成紧集，考察其中的聚点集。任一摆法中三个像点互异，因严格凸性，三条法向中必有两条线性无关。用对应的两个局部解析边界方程解平移，导数的两行是相应法向的非零倍数，故聚点附近的平移唯一且是转角的解析函数。余下一条方程于是成了单变量解析方程。聚点附近有无穷个不同转角使它成立，故它在一个开区间上恒成立。该区间上的每一份摆法也都是聚点。

因此聚点集向转角圆的投影既开又闭。若非空，就等于整个圆。把三条边分别转到最小宽度方向即可得到边长限制。这里延拓的是三点落在边界上的等式，\textbf{没有延拓整个凸包的可容纳性，也不需要延拓平衡条件}。特别地，只要一条边长大于
\(w\)，这组三点的内接摆法总数就有限。

\subsubsection{7.2 两点记录和四点记录}

若一份记录只有两个不同接触点，零合力使两力等大反向，零力矩使点差平行于法向。固定点距
\(c>0\)，这样的点对只有有限个。否则取第一点的聚点，利用解析外法向
\(N\)，映射 \[
 x\longmapsto y=x-cN(x)
\] 在一串趋于聚点的点上满足 \(y\in\partial K\) 且
\(N(y)=-N(x)\)。用聚点附近第二点的局部解析边界方程及解析法向，得到在整段开弧成立。继续沿边界延拓，等式在全部边界成立。具体地，满足上述关系的点集闭，其任一聚点均有一整个邻域满足关系，故聚点集既开又闭。这将令
\(K\) 是宽度 \(c\) 的常宽体。但本题有 \[
 w\le 2|K|/D\le .487348<D.
\] 第一步由直径两侧的极点和直径张成的两个三角形得到，故不可能常宽。

给定一张可数的多边形凸包表。因为 \(K\)
严格凸，表内的任一接触点都是相应凸包顶点。两点记录的点距只有可数种，所以上述例外位置总共至多可数。位置压力是弧长，它们不能承载正质量的记录。

若有三个或更多不同接触点，任取其中两个，再添任意第三个。三个不同的边界点必不共线。若前两点的距离大于
\(w\)，则第 7.1
节说明这组三顶点只有有限个内接摆法。全部凸包表的顶点三元组仍至多可数，相关位置也只是弧长零集。一份记录只要给这个集合任一正压力，就属于总测度零的例外。因此，对几乎所有表内记录，实际接触点凸包
\(H_\mu\) 都有 \[
 \operatorname{diam}H_\mu\le w .
\]
这个论证允许四点记录中的任意两个点，不要求二者还能同时放进一个正平衡三元组。

\subsubsection{7.3 任意两份正平衡记录的接触凸包都相交}

这个事实只用凸性和合力平衡。若两凸包不交，取严格分离直线。该直线把
\(\partial K\)
分成两条开弧和两个端点，第一组接触全部落在一条开弧，第二组落在另一条。由于边界光滑且严格凸，法向映射是到单位圆的同胚。两条开弧的法向角长度和为
\(2\pi\)，至少一条不超过
\(\pi\)。该弧的全部接触法向就落在一个开半圆内，不能有正平衡，矛盾。

取上节去掉零测例外后的全部表内接触凸包。每一个的直径至多
\(w\)，并且两两相交，故它们的并集乃至闭包的直径至多
\(2w\)。在直径方向上，这部分位置只能占据长度至多 \(2w\)
的一个投影区间。沿 \(\partial K\)
从直径一端走到另一端，有两条边界弧。在该投影区间以外，每一条的弧长都至少为
\(D-2w\)。它们全部由表外压力承担。这证明了 (8) 第一行。

再把原点置于实现反射倍率的中心，\(h_K(-u)\le s(K)h_K(u)\) 且
\(s(K)\le2\)，故 \(a_\mu\ge w/3\)。乘权并除以 \(2|K|\) 得第二行。因
\(W\le w\le 2|K|/D\) 且 \(W>D/4\)，有 \[
 \frac{w(D-2w)}{3|K|}
 \ge\frac23\left(1-\frac{4|K|}{D^2}\right)>.01686.
\]

\textbf{还可以直接对接触构型计数。} (8)
的证明中，表内记录只用到两点距离和三点全等类型皆至多可数。因此任取可数种接触点集的全等类型，同样至少有
(8)
的压力和面积权在该表之外。这个加强不依赖一条路径总共有多少折点。它也没有排除非解析边界，尤其没有排除多边形成为最优容器。

\subsection{8 再放宽到只有奇异转向的凸包}

本节沿用上节的实解析假设。对一个有内点的凸包形状 \(H\)，考虑条件 \[
 S_H\perp d\varphi, \tag{9}
\]
即法向弧长测度集中在角度零测集上。任意多边形满足此条件。它也容许无穷多条边、转角的奇异连续部分以及角点的聚积。

\textbf{定理。} (8) 对任给的可数种满足 (9)
的路径凸包仍成立。特别地，若只有可数种临界凸包，则必须有某一种凸包的法向弧长测度具有非零的绝对连续部分。访问这种凸包的承压路径必须在正长度的时间集合上有
\(|\tau'|>0\)。这里不再要求每种路径只有可数多个摆法。

\subsubsection{8.1 接触位置在路径自身的坐标中怎样变化}

以 \(n(\varphi)=(\cos\varphi,\sin\varphi)\) 为法向，记 \(p_H(\varphi)\)
为 \(H\)
的支撑点，遇到直边取沿逆时针方向的终点。这是有界变差函数。事实上
\(p_H=h_H n+h'_{H,+}Jn\)，所以作为向量测度有 \[
 Dp_H=Jn\,dS_H.
\] 于是 (9) 等价于 \(p_H'=0\) 几乎处处。实际接触时 \(H\)
在拉回法向上的支撑点唯一，因为 \(K\) 严格凸。

在任一条承压路径的记录中，仍用第 2
节的时刻压力恒等式，这里只对该记录的摆法分布取平均。写成 \[
 F=-aD\widetilde\tau,\qquad a>0,
\] 总时刻压力记作
\(M\)，每个拉回法向都是路径凸包在该时刻点的支撑法向。我们证明，对满足
(9) 的形状，几乎每份基本记录的每个正压力接触，至少属于下面一类。

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  接触点是 \(H\) 自己的角点。这些位置固定且至多可数。
\item
  拉回法向角为 \(\varphi\)，在这里 \(p_H'(\varphi)\) 存在并为零。
\end{enumerate}

\textbf{端点和切向跳跃。} 设接触点 \(x\) 的外法向唯一，记为
\(n\)。在压力为正的端点，时刻恒等式使路径从 \(x\) 向内出发，或从内部抵达
\(x\)。在有跳跃的内部时刻，\(\tau^--\tau^+\) 是 \(n\)
的正倍数，因两侧速度都是单位向量，有
\(n\cdot\tau^->0\)、\(n\cdot\tau^+<0\)。因此在该时刻足够短的穿孔邻域中，各点都在
\(H\) 内部。若有一列边界点趋近该时刻，取它们的支撑法向子列，极限只能是
\(n\)，与严格向内的单侧速度矛盾。

若路径还在别处访问
\(x\)，就能去掉端点附近的一小段，或把跳跃处的小段换成弦。弦严格缩短长度，且所有原来访问的凸包边界点仍能访问，所以凸包不变。这与临界性矛盾。确实，长度小于一的路径若有同一凸包，将它放大到长度一并用万能性，就能把原路径以严格小于一的容纳倍率放进
\(K\)。

若路径只在该时刻访问 \(x\)，因 \(n\)
的支撑点唯一，离开这个时刻的小邻域后有统一正支撑余量。邻域内则由两侧严格向内，所有充分接近
\(n\) 的法向仍都支撑在 \(x\)。这又会使 \(x\)
成为角点。因此端点和切向跳跃上的正压力只能落在第一类。

\textbf{切向连续的内部时刻。}
在这些时刻，路径可微且速度为单位向量。拉回的接触法向等于 \(\pm J\tau\)
中的一种，不能同时取两种，因为路径凸包有内点。所以在全部这些时刻上有
\(M=|F|=a|D\tau|\)，包括切向变差的奇异连续部分。

这里需要一条关于有界变差函数的事实。按 \(|D\tau|\)
去掉跳跃原子后的测度取样，\(\tau\)
的值在单位圆上对角度测度绝对连续。可把 \(\tau\)
取右连续代表，用累计变差作新参数，在跳跃的参数空隙上补直线段。所得曲线在长为总变差的区间上为
\(1\)-Lipschitz，变差仍等于区间长度，故几乎处处速率为一。原来的非原子变差被累计变差映射推到不超过参数勒贝格测度的测度，这是直接对参数区间检验得到的。由一维带重数换元，单位圆上的零弧长集在新参数上的逆像为零测集。取
\(\pm J\) 也保持这一性质。故拉回法向角几乎必在 \(p_H'=0\)
的集合内，证得第二类。

上面逐条使用路径记录的恒等式，再对记录积分即可。若同一形状要取统一坐标，可将凸包的面积重心对齐，再对齐支撑函数的一个非零非常数傅里叶系数，余下有限个转动与翻面逐一检验。满足
(9) 的有内点凸包不可能是圆盘，所以这种处理可测可行。

\subsubsection{8.2 位置一阶静止已足以排除长边}

实解析 \(K\)
上所有两点平衡且力矩为零的接触对总共至多可数，哪怕不先固定点距。为见此，曲率为零的点只有有限个，否则实解析性会使曲率恒零。去掉这些点的法向及其反向，其余开区间上的支撑点随法向角实解析。在两点记录中，宽度对法向角的导数为零，因为点差沿法向。若某段上导数恒为零，便得到固定点距的无穷多对，与第
7.2 节矛盾。故只剩至多可数的角度。位置压力为弧长，允许忽略这些记录。

其余记录的接触法向正张成平面，故对固定的 \(H\)，成功平移 \(b(\theta)\)
在每个这样的朝向相对于所有其余成功朝向有第 6.1 节的局部 Lipschitz
估计。现在选一份记录的三个不同接触点，记它们在 \(H\) 上的位置为
\(z_1,z_2,z_3\)，在容器上的位置为 \(x_i=Q(\theta)z_i+b\)。每个 \(z_i\)
若属第一类就固定该角点编号，否则要求它属第二类。只需考虑可数种这种分类。

在同一分类中，当另一组数据 \((\widehat\theta,\widehat b,\widehat z_i)\)
逼近当前数据时，有 \[
 |\widehat z_i-z_i|=o(|\widehat\theta-\theta|) . \tag{10}
\] 第一类显然。第二类中，因 \(K\) 的法向局部
Lipschitz，拉回法向角之差至多为常数乘
\(|\widehat\theta-\theta|+|\widehat z_i-z_i|\)，这里用了平移估计。再由
\(p_H'(\varphi_i)=0\)，把右端中含 \(|\widehat z_i-z_i|\)
的小量吸收到左边即可。若两转角相同，则近邻中三点也必须相同。

考虑有一条边严格长于 \(w\) 的三点数据。照第 7.1
节对两个独立法向的接触方程解平移，\textbf{这次保留三个原位置为变量}。得到第三个接触的局部实解析方程
\[
 G(\theta,z_1,z_2,z_3)=0.
\] 固定 \(z=(z_1,z_2,z_3)\)
后，此方程不可能对转角局部恒为零，否则该三角形将能以每个转角内接，违反长边假设。因此存在有限的根重数
\(k\ge1\)，使 \[
 \partial_\theta^{k-1}G(\theta,z)=0,\qquad
 \partial_\theta^kG(\theta,z)\ne0 .
\] 按重数 \(k\) 再分层。在同一层中，对 \(\partial_\theta^{k-1}G=0\)
用隐函数定理，得到 \(|\widehat\theta-\theta|\le C|\widehat z-z|\)。这与
(10) 一起说明每个点在该层内都孤立。

用可数个局部坐标邻域覆盖这些数据，每层的离散子集至多可数。于是所有含长边的例外位置总共仍至多可数。由第
7.3 节，(8) 原样成立。

\subsubsection{8.3 怎样从凸包读回路径}

如果一条单位速路径的切向 \(\tau\) 有界变差且 \(\tau'=0\)
几乎处处，那么它的凸包 \(H\) 一定满足
(9)。确实，除直边外的凸包边界点都是极点，必由原路径访问。删去不可微和切向导数非零的时刻，路径像只损失弧长零集。其余时刻对应的支撑法向都在
\(\pm J\tau\) 的取值中。导数为零的时刻集在 \(\tau\)
下的像为零弧长集。可按任意
\(\varepsilon>0\)，把该集合分成可数块，使每块上相应的差商均至多
\(\varepsilon\)，再用 Lipschitz 映射对长度的估计并令
\(\varepsilon\downarrow0\)。直边法向只有可数个，故得 (9)。

这样，上节关于可数多边形凸包的限制可以覆盖只带跳跃或奇异连续转向的路径。若要避开这项限制，可以有不可数种凸包，也可以让某种承压路径在一段正测度的时间集合上发生真正的绝对连续转向。这里得到的是正测度集合，是否含有开区间仍待研究。

\subsection{9 只假设正曲率时的二阶等式}

本节改用正则 \(C^2\) 边界，曲率 \(\kappa\)
处处正，\textbf{不要求实解析}。上一节关于端点、连续切向和式 (10)
的论证都仍成立。记 \(\rho=1/\kappa\)，将法向角记为
\(\theta\)。任取一张满足 (9) 的可数凸包表，记表外面积权为 \(t\)。

\textbf{逐记录等式。} 对几乎每份表内记录，存在点 \(p\) 和实数
\(r_i\)，使 \[
 \boxed{x_i=p+r_i u_i,\qquad
 \sum_i p_i \kappa(x_i) r_i^2
 =\sum_i p_i r_i=a_\mu .} \tag{11}
\] 这里 \(p_i\) 是接触权，\(p\) 是同一摆法中的一个点。\(r_i\) 允许为负。

先设有至少三个不同接触点。沿用第 8.2
节的分类，对一份记录中的全部接触一起记录转角、平移和原位置，忽略压力系数。每一类数据中的孤立点至多可数，相应的位置压力为零。因此几乎每份记录都有同类数据收敛到它，且转角变化
\(\varepsilon\ne0\)，各原位置变化
\(\Delta z_i=o(|\varepsilon|)\)。平移差商有界，取子列使它收敛到
\(B\)。运动点的一阶速度 \(JQz_i+B\) 均切于边界，故取 \(p=b+JB\) 即有
\(x_i-p=r_i u_i\)。

原位置虽在变化，但它在法向上的二阶贡献仍为零。确实，新旧的拉回法向分别支撑在对应的
\(z_i\) 上，二者相差 \(O(|\varepsilon|)\)，所以 \[
 |u_i\cdot Q\Delta z_i|\le O(|\varepsilon|)\,|\Delta z_i|=o(\varepsilon^2).
\] 对运动点的增量在原法向投影，分别展开刚体运动与 \(C^2\) 边界图像，得
\[
 u_i\cdot\left(\Delta b+\varepsilon JQz_i-\tfrac12\varepsilon^2 Qz_i\right)
 =-\tfrac12\varepsilon^2\kappa(x_i) r_i^2+o(\varepsilon^2).
\] 按原权 \(p_i\) 求和，合力与力矩分别消去前两项，即得 (11)。

若只有两个不同接触点，力矩平衡令宽度函数 \(w(\theta)\) 在相应方向满足
\(w'=0\)。除去至多可数的孤立零点，必还有 \(w''=0\)。于是
\(\rho(\theta)+\rho(\theta+\pi)=w(\theta)\)，两支撑点的曲率中心重合，取此点为
\(p\)，同样得到 (11)。

\textbf{积分检验。} 对任意实对称矩阵 \(M\)，\(\operatorname{tr}M=2\)，记
\[
 I(M)=\int_0^{2\pi}\rho(\theta)^2
 \big(n(\theta)^{\mathsf T}M n(\theta)\big)^2\,d\theta .
\] 则 \[
 \boxed{1\le\sqrt{(1-t)I(M)/(2|K|)}+\lambda_{\max}(M)t.} \tag{12}
\] 由矩阵一篇的散度公式，\(\operatorname{tr}(M A_\mu)\) 的总积分为
\(2|K|\)。表外记录贡献至多为 \(2|K|\lambda_{\max}(M)t\)。在表内，(11)
将被积项写成
\(\sum_i p_i r_i u_i^{\mathsf T}M u_i\)。柯西不等式的第一项平方积分为
\(2|K|(1-t)\)，第二项至多为全部弧长上的
\(\int \rho(n^{\mathsf T}Mn)^2\,d\ell=I(M)\)。这就得到 (12)。

尤其，若表内记录承担全部压力，则所有 \(M\) 都须满足
\(I(M)\ge2|K|\)。并且将 (11) 配方得到 \[
 \int\sum_i p_i\kappa(x_i)
       |x_i-\rho(x_i)u_i-p|^2\,d\Lambda
 =\int_0^{2\pi}\rho^2\,d\theta-2|K|
 =\int_0^{2\pi}(h_K''{}^2-h_K'{}^2)\,d\theta .
\]
左边量度转动中心和各接触点曲率中心之间的距离，右边只由容器决定。二阶等式解释了为什么单纯检查力矩还不够。

为看 (12) 确实限制形状，可在半轴 \(a,b\) 的椭圆上直接计算。代入
\(\rho=a^2b^2/(a^2\cos^2\theta+b^2\sin^2\theta)^{3/2}\)，在对角矩阵中最小化，得
\[
 \min_{M\ {\rm 对角},\ \operatorname{tr}M=2}\frac{I(M)}{2|K|}
 =\frac{4a^2b^2}{3a^4+3b^4-2a^2b^2}.
\] 用 \(\tan\theta\) 换元，二次型的两个对角系数与交叉矩阵元分别是
\(3\pi b^3/(4a),3\pi a^3/(4b),\pi ab/4\)。故任何非圆椭圆都违反 \(t=0\)
的检验，这个算例只检验形状条件。

\subsection{10 不预设边界光滑也有曲率限制}

最后只保留局部最优性和面积上界 \(A_0=.243674\)。给定可数个满足 (9)
的凸包形状，仍允许各自有任意多个摆法。记 \(D_{\rm out}\)
为落在直边外且形状不在表中的压力，\(L\)
为全部直边总长度。按弧长取几乎处处存在的边界曲率 \(\kappa\)。记
\(D_T,h_*\) 为第 6 节的最长边及相应高，\(w\) 是 \(K\)
的最小宽度，\(q=s(K)-1\)。

\textbf{定理。} 对任意 \(0\le r<q\)，置
\(\delta_r=4r^2 w^3/(27D_T^2)\)。则 \[
 \boxed{L+D_{\rm out}+
 \operatorname{length}\{x\in\partial K:\kappa(x)>\delta_r\}
 \ \ge\ h_*\,\frac{q-r}{1-r}.} \tag{13}
\] 取 \(r=0\)，右端严格大于 \(.23482\)。取 \(r=1/4\)，得到 \[
 L+D_{\rm out}+\operatorname{length}\{\kappa>.000308\}>.16679 .
\] 数值只用了 \(w,h_*\ge W\)、\(D_T\le .69914/W\) 及
\(q>.535\)。这里的直段可以由同一凸包在极少几个位置承担压力，故在 (13)
中按全部长度计入。

\subsubsection{10.1 为何在非光滑情形下仍可用二阶等式}

把每份基本记录只按合力条件分成至多三点的极点。具体地，接触位置和法向都沿用原来的至多四项，只拆分权向量，某些权可变为零。有限个极点可按下标顺序逐一尝试，或者直接在每份记录上验证线性不等式。我们只需考虑三法向正张成平面的子组。

若这三点来自表内凸包，且均落在闭直边以外，在忽略压力零集后，(11)
对这个子组仍成立。这里有三处需要解释。

\begin{itemize}
\tightlist
\item
  直边外的压力位置边缘就是弧长。因此可删去角点及按弧长参数化后切向没有有限导数的位置。凸曲线的切向有界变差，这只删去零弧长。对剩下的点
  \(x\)，任一趋于它的边界点 \(\widehat x\) 及其法向都有 \[
   |\widehat u-u|=O(|\widehat x-x|),\qquad
   u\cdot(\widehat x-x)=-\tfrac12\kappa(x)|\widehat x-x|^2+o(|\widehat x-x|^2).
  \]
  第一式可先对切向的右连续代表求导，左极限和中间法向有同一估计。第二式由切向的一阶展开沿弧长积分得到。
\item
  在这些点，容器支撑面只有一个点。第 8.1
  节对相应接触的两个分类仍适用，三条法向正张成又给出平移的局部 Lipschitz
  界。对固定凸包、固定分类的三点数据，孤立点只有可数个，删去相应位置后即可按第
  9 节取收敛序列。平移估计只用到这三条接触法向。
\item
  取极限首先得到三条法线共点。因此，子组只要合力为零就有零力矩。然后对三点分别作二阶展开，按子组自己的平衡权求和，得到
  (11)。这一步避免了直接假定原记录的力矩在合力拆分后仍然逐份为零。
\end{itemize}

\subsubsection{10.2 从二阶等式返回中位数检验}

把直边上的接触、表外的接触以及 \(\kappa>\delta_r\)
的接触标记起来，标记函数为 \(\chi\)。其总压力至多为 (13)
左边。对合力拆分得到的任一概率 \(\nu\)，置
\(M=\nu(m_T)\)、\(c=\nu(h_T)\)。我们将证 \[
 M-rc\le(1-r)D_T\,\nu(\chi).
\] 只需讨论 \(M>rc\)。此时必须恰有三点，在三个原区间 \(P_i\)
各有一条法向。若三点都未标记，按上节有 (11)。令 \(u_j\)
为任一条法向。在第 6 节的 (7) 中取 \(e=u_j\)，平衡消去线性项。又因为
\(x_i=p+r_i u_i\) 且各接触点来自同一单位路径， \[
 |r_j|\,|\det(u_i,u_j)|=|\det(u_i,x_j-x_i)|\le1 .
\] 故 \(|r_j|M\le D_T/2\)。另一方面 \(a_\nu,c\ge w/3\)，且 \(M>r c\)。由
(11)， \[
 \max_i\kappa(x_i)\ge \frac{4a_\nu M^2}{D_T^2}>\delta_r ,
\] 与三点都未标记矛盾。

所以必有一条标记法向，设它在 \(P_i\) 内。由中位数引理
\(M\le\nu(A_i)\)，且只有这条法向贡献 \(A_i\)。因此
\(M\le D_T\nu(\chi)\)，再用 \(M\le c\)
即得所需的不等式。回到原记录并积分，左边恰为 \(2|T|(q-r)\)，得证。

\subsubsection{10.3 形状极限中的限制}

考虑一列符合本节条件的容器，每个都可用一张可数表承担全部压力，且直边总长趋零。若它们收敛到凸体
\(K_\infty\)，则 \(S_{K_\infty}\) 对角度测度的绝对连续部分的总量至少为
\(.234824875\)。特别地，极限不可能是多边形，也不可能满足 (9)。

事实上固定 \(0<r<.535\)，可把 \(\delta_r\) 一律换成更小的正常数
\(\delta=4r^2W^5/(27\cdot.69914^2)\)。将 \(\kappa>\delta\)
的弧长推到法向圆，其像测度受 \(\delta^{-1}d\theta\)
支配，因为凸边界法向角单调，曲率只计入转角变差的绝对连续部分。任取弱收敛子列，极限仍受同一上界支配，又受
\(S_{K_\infty}\) 支配。这里的法向弧长测度弱收敛也可直接由 \(h+h''\)
及支撑函数一致收敛得到。由 (13) 这份极限测度的总量至少为
\(W(.535-r)/(1-r)\)。令 \(r\downarrow0\) 即得结论。

\section{第 22
篇 只摆正一次就能分开三组全部极大反射法向}

对一个极大反射三角形，已有 \(15^\circ\)
的匹配。现在让三角形任意变化，模板不再随之转动。

\textbf{定理。} 设 \(K\) 万能且 \(|K|\le .243674\)。记 \(E_1,E_2,E_3\)
为谱界一篇的三组极大反射法向，包含全部精确活跃方向。存在一个正交变换
\(Q\) 和对面 \(0,3,8\) 的一种编号 \(j_1,j_2,j_3\)，使 \[
 \boxed{\max_{i=1,2,3}\;\max_{u\in E_i}
     \angle(u,Qn_{j_i})<40^\circ.} \tag{61}
\] 这里 \(n_j\) 是原九边形的外法向。中心的最小夹角大于
\(80.56^\circ\)，三个闭区间都不相交。这是欧氏角度，不含剪切或不同轴的拉伸。结论只针对反射不等式取等的法向，未断言全部边界法向集中于此，也不保证这次运动同时实现
(23a)。

\subsection{1 固定两个方向，把第三组的张角转成四边形检验}

从另外两组各取一条射线。两条支撑直线交于 \(O\)，围成顶角
\(t\)。在这个角内以两条边射线的单位向量为基，点写成非负坐标
\((\xi,\eta)\)。第三组的任一方向与前两条一起给出极大反射三角形。其余一条边写作
\[
 r\xi+s'\eta=1,\qquad r,s'>0 .
\] 二倍面积为 \(\sin t/(rs')\)。由 (10)、(17)，对这些三角形均有 \[
 2|T|\le .243674\cdot1.535/.535 < U=.69914 .
\] 本章 \(s'\) 只表示截距的倒数。

第三组的首尾若相隔至少 \(w=80^\circ\)，就可以只取相隔恰为 \(w\)
的两条线。的确，对两端的 \((r,s')\) 做线性插值，所得半平面仍包含
\(K\)，且 \(\log r+\log s'\) 凹，二倍面积仍小于
\(U\)。法向扫过整段，两个底角分别单调增减。插值后只需包含性，不再要求每条线接触
\(K\)。

两个三角形的底角在相应的两条射线上分别为 \[
 (c+w,a),\qquad(c,a+w),\qquad t=180^\circ-a-c-w .
\] 必要时作镜像使 \(a\le c\)。由三组接触一篇的定理 5
证明中得到的内角范围， \[
 15^\circ<a\le c<44^\circ,\qquad t>15^\circ .
\] 在普通直角坐标中取第一条边为横轴正向，另一条在其上方。设 \[
 X=\xi\sin t=x\sin t-y\cos t,\qquad Y=\eta\sin t=y .
\] 由正弦定理，将两个三角形均扩大到二倍面积 \(U\) 后，其交为 \[
 X,Y\ge0,\quad X/p+Y/q\le1,\qquad X/p'+Y/q'\le1, \tag{62}
\] \[
 \begin{aligned}
 p^2&=U\sin t\,\sin a/\sin(c+w),&
 q^2&=U\sin t\,\sin(c+w)/\sin a,\\
 (p')^2&=U\sin t\,\sin(a+w)/\sin c,&
 (q')^2&=U\sin t\,\sin c/\sin(a+w).
 \end{aligned}
\] 这次只需做两个角度参数的全局排除。条件 \(p,q'\ge W=.438925\)
是必要的，因为 \(X,Y\) 都是单位向量上的投影。

\subsection{2 两个角度参数的整数排除}

程序 \textbf{Aperture.cjs} 只需在宽度条件之外增加一条三段 U 形。将 \[
 (-6,2),\quad(-3,-2),\quad(3,-2),\quad(6,2)
\] 的坐标全部除以十六，依次相连。三段长度为
\(5/16,6/16,5/16\)，和恰为一。

参数以度为单位，以 \(2^{-20}\) 度为网格。初始闭方块是
\([15,44]^2\)，每次把长边对半分。仅跳过整盒都违反 \(a\le c\) 或
\(t>15^\circ\) 的情形。对每盒将 (62)
中四个分母都提高到区间上界，相应放松是合法的，因为 \(X,Y\) 非负。所有
\(\sin a,\sin c,\sin t\) 在使用范围递增，\(\sin(a+w),\sin(c+w)\)
递减。计算用 Machin 公式的反正切交错级数先夹住 \(\pi\)，正弦在第一象限用
14 项和下一项控制余量。各步向外舍入，最终三角函数和截距按 \(2^{-40}\)
格点包围。

对放入后的见证可同时将 \(\min X,\min Y\) 平移至零。因此给定朝向若有指标
\(i,j,k\) 满足 \[
 \frac{X_i-X_j}{p}+\frac{Y_i-Y_k}{q}>1 \tag{63}
\]
或第二对分母下的同样不等式，就不可能装入。此处四个分母已固定为整盒上界，差坐标可带符号。对一个转角区间，在两端使用同一对分母和同一组三个指标。固定几何参数，左侧为转角正余弦的线性组合，故两端严格违反可排除整段。两端分别对
\(\sin t,\cos t\) 取最不利的区间端点。

为复核整数尺度，令 \(F_*=2^{40},D_*=16\)，用向量 \((u,v)=(2^{20}-l,l)\)
表示转角，按象限预转点。将整数点乘这个未归一化的旋转。记 \(A,M\) 为点
\(i,j\) 的横纵坐标差，\(Y\) 为点 \(i,k\) 的纵坐标差。取最不利的 \(S,C\)
包围 \(F_*\sin t,F_*\cos t\)，取 \(P,Q\) 为 \(F_*p,F_*q\)
向上取整后的上界。检查的恰是 \[
 Z=(AS-MC)Q+Y F_*P>0,\qquad Z^2>(D_*PQ)^2(u^2+v^2).
\] 由于该 U
形关于纵轴对称，转动整周已覆盖翻面。每个成功排除的参数盒都检查四组转角区间首尾完整衔接。

总共 \(5227\) 个节点，最大深度 \(21\)。有 \(874\)
个叶由宽度直接排除，另有 \(1711\) 个叶使用见证，覆盖 \(28130\)
段转角。其余叶由参数范围排除。故每组从第一条到最后一条的角度 \(w_i\)
均严格小于 \(80^\circ\)。

\subsection{3 让三组共享同一手性和转角}

按逆时针取各组的第一条法向 \(n_i'\)，记相邻两条的夹角为
\(180^\circ-A_i\)。若各组分别向前走 \(v_i\in[0,w_i]\)，对应的三个内角为
\(A_i+v_i-v_{i+1}\)。循环记号下设 \[
 d_i=A_i-w_{i+1},\qquad D_i=A_i+w_i .
\] 每一个这样的上端、下端都由真活跃法向取到，所以
\(15^\circ<d_i\le D_i<124^\circ\)。再有
\(\sum_i(d_i+D_i)=360^\circ\)。由谱界一篇 (7)、(8) 的证明，取
\(q_0=.535\)， \[
 \boxed{\prod_i\frac{\sin D_i}{\sin d_i}=\prod_i(1+t_i)
 \le\left(\frac{1+2q_0}{q_0(2+q_0)}\right)^3<3.56.} \tag{64}
\] 恒等式只要对 \(m_i=n_i'-t_i n_{i+2}'\)
与另外两条法向分别取行列式，再相除和循环相乘即可。这里首射线已经正缩放为和零。由正弦在
\(90^\circ\) 前递增和 \(\sin124^\circ>.82\)，左侧每一因子都大于
\(.82\)。

三个模板角按从小到大在 \((26.42,26.43),(54.14,54.15),(99.42,99.44)\)
度内。中角可与任意一个区间匹配。把小角给一个 \(D_i\le106^\circ\)
的区间，大角给另一个 \(d_j\ge20^\circ\)
的区间，就使任一实际角与指定模板角的差都小于 \(80^\circ\)。

这种分配总是存在。由 \(\sum D_i<315^\circ\)，小角至少有一个选择。若所有
\(d_j<20^\circ\)，则 \(\sum D_i>300^\circ\)，每个
\(D_i>52^\circ\)，三个正弦比都大于 \(2.2\)，违反
(64)。若小角和大角只能选同一个编号，则另外两处均有
\(d_i<20^\circ,D_i>106^\circ\)，两处正弦比各大于 \(2.2\)，再乘 \(.82\)
仍违反 (64)。

固定这个配对，并取对应的手性。将各组首法向相对于各自模板方向的角度差展开到实轴，使相邻差由对应内角之差给出。三个内角总和相同，故第三处也相容。全部偏差落在三个实区间内。一个区间内的任意差小于
\(80^\circ\)，两个不同区间取出的任意差的绝对值正是某个实际角与模板角之差的绝对值，也小于
\(80^\circ\)。以全体偏差最大值与最小值的中点校正一次转角，就得到 (61)。

这一步的误差来自两处。单组跨度主要受两角参数的四边形排除限制，组间对齐还用了谱界。只知道每个三角形可以单独摆正，不能在这些三角形之间任意交换手性和转角。

\section{第 23
篇 按参数盒自适应选择蚯蚓得到的全局下界}

这次重新生成整棵证明树。每个分支都根据当前的候选容器调整见证的形状参数。同一条试探折线可以变得更宽、弯折得更多，或换成另一种对称性。选定后立即把它改成一条由整数坐标严格定义的折线，并核验长度。旧树只剩下少量面积余量的限制因而消失。

\textbf{定理。} 记 \(a_{\rm sym}\) 为只要求容纳单位线段、边长 \(1/2\)
的等边三角形的两条相邻边，以及下文所有长度至多一的 \(U,Z\)
型折线时的最小凸面积。允许每条折线独立平移、旋转并翻面。令

\[
 A=0.2417,\qquad Q=2^{48},\qquad
 B=\frac{\lceil 2QA\rceil}{2Q}=\frac{34016250935483}{140737488355328}.
\]

则

\[
 \boxed{ 0.2417 < B < a_{\rm sym} \le \alpha_3 \le \alpha. }
\]

这是一个使用有限计算的下界。其适用范围包括所有凸容器，不限制容器是多边形，也不要求边界光滑、极值容器唯一或最坏蚯蚓一定为折线。见证的有限并集由本次计算给出，不能由此推出旧稿那一组固定见证也达到了同样的下界。

\subsection{共同朝向怎样指导选取见证}

设当前若干摆法形成的试探凸包为 \(H\)，用 \(n_i\)
表示它的各边外单位法向，\(b_i=h_H(n_i)\)。对于一条待选折线
\(W\)，一次摆放必须在同一朝向下通过所有平移检验。相应的容纳倍率为

\[
 \rho_H(W)=\min_{R\in O(2)}
 \max_{\substack{\lambda_i\ge0,\ \sum_i\lambda_i=1\\
                  \sum_i\lambda_i n_i=0}}
 \frac{\sum_i\lambda_i h_{RW}(n_i)}{\sum_i\lambda_i b_i}.
\]

把 \(H\)
平移到原点在其内部即可看出分母为正，平衡条件使比值不受这一平移影响。公式由对
\(t\cdot n_i+h_{RW}(n_i)\le r b_i\)
消去平移得到。定向后取最大值时，只需枚举二点和三点平衡组，因为平衡概率多面体的极点至多有三个正坐标，而比值在一条线段上不会超过两个端点的较大值。

这里有两层需要分清。计算机先在当前线性松弛给出的近似摆法上构造
\(H\)，估计一组备选折线的
\(\rho_H\)，再沿臂长与角度作逐步缩小步长的搜索。这样能发现大致相同的折线里，哪一条最难在当前容器中找到共同朝向。这部分允许近似和启发式加权。即使估错了最坏折线，也只会影响搜索效率。最后用来排除参数盒的是下文对全部摆法的整数证据，绝不把某个试探凸包的放置困难直接当成整盒排除。

具体采用以下两族，顶点按书写顺序连接。

\[
\begin{aligned}
 U(a,b,c)&=\big((-a,c),(-b,-c),(b,-c),(a,c)\big),\\
 Z(a,b,c)&=\big((-a,0),(-b,-c),(b,c),(a,0)\big).
\end{aligned}
\]

\(U\) 为轴对称，\(Z\) 为中心对称。搜索器给 \(U\) 的两个等长外臂取长
\(r\)，取 \(b=1/2-r,\ a=b+r\sin h,\ c=r\cos h/2\)。对 \(Z\) 取复数
\(v=1/2-r+r e^{-ih}\)，令
\(a=|v|,\ b+ic=(1/2-r)\overline v/|v|\)。这两种写法在精确算术下都给出总长一的折线。实际验算只使用舍入后的数，所有
\(a,b,c\) 采用分母
\(2^{44}\)。搜索器将坐标略缩后取整，检查器直接把三段长度分别向上估计并相加，验证总长至多一。

初始四条见证为线段 \(L\)、两边折线 \(T\)
和如下两个固定输入。表中列出三个分子。

\begingroup\small\begin{longtable}[]{@{}lrrr@{}}
\toprule\noalign{}
折线 & \(2^{44}a\) & \(2^{44}b\) & \(2^{44}c\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(U_0\) & 3636070985601 & 2867526324953 & 2939270410236 \\
\(Z_0\) & 7696581393662 & 6734508719455 & 1606570393813 \\
\end{longtable}\endgroup

其中 \(U_0\) 的搜索参数换成了
\((r,h)=(0.337,0.13)\)。新增见证由各分支独立选取。这样做的量词依据很简单。假如真有一个面积至多
\(B\) 的万能容器 \(K\)，在树中抵达某盒时，已有见证各有一个同时落在 \(K\)
中的摆法。此时无论再选哪一条合格折线，\(K\)
都必须另有一个摆法容纳它。摆法间允许重叠，新增的折线无需改变此前的任何摆法。因此一旦每一个子盒都被排除，该母盒也被排除。这一递推允许下一条折线依赖前面的参数盒。

\subsection{初始域与全部朝向}

反设 \(|K|\le B\)，令 \(L\) 的两端为 \((\pm1/2,0)\)。一条长 \(d\)
的弦及其两侧最远点构成两个内部不交的三角形，故 \(d\)
乘以垂直方向全宽不超过 \(2B\)。由于 \(T\) 的凸包使每个方向的宽度至少为
\(\sqrt3/4\)，得到

\[
  W_y(K)\le2B<0.484001,\qquad
  \operatorname{diam}K\le 8B/\sqrt3<1.119,\qquad
  |x|<0.619.
\]

记 \(T\) 的中心为 \((x_T,Y)\)，转动前相对顶点为
\((-1/4,-h_T),(1/4,-h_T),(0,2h_T)\)，其中
\(h_T=\sqrt3/12\)。利用整体反射和等边三角形的对称性可取转角
\(\theta_T\in[0,\pi/6]\)。此时竖向全宽为
\(\sin(\pi/3+\theta_T)/2\)，在所用区间上递增。下表中的小数端点实际均为就近取到
\(2^{-44}\) 网格的数。对 \(0.268\)
取整后的端点，前述正弦值的一半严格大于本次的 \(2B\)。

在这个角区间内，三角形相对中心左右伸出均大于 \(0.20\)，上伸大于
\(0.278\)，下伸大于 \(0.1443\)。所以 \(K\) 中一切点都有
\(-0.207<y-Y<0.340\)。每条采用的 \(U\)
均逐边验算其凸包含以局部原点为中心、半径 \(0.11\) 的圆盘，因而 \(U\)
的中心范围可以在上述粗界内再向内收缩 \(0.11\)。每条采用的 \(Z\) 均验算
\(2a\ge0.76\)。由半转对称可把其端点弦转向右半平面。因
\(0.76\sin(0.71-10^{-12})>2B\) 且
\(\sqrt{0.76^2-(2B)^2}/2>0.292\)，其角度和中心横坐标也受限。于是以下初始盒覆盖全部可能性。

\begingroup\small\begin{longtable}[]{@{}llll@{}}
\toprule\noalign{}
对象 & 中心横坐标 & 中心纵坐标 & 转角（弧度） \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(T\) & \([-0.42,0.42]\) & \(Y\in[-0.35,0.22]\) & \([0,0.268]\) \\
\(U\) & \([-0.52,0.52]\) & 相对 \(Y\) 为 \([-0.11,0.24]\) &
\([-3.15,3.15]\) \\
\(Z\) & \([-0.33,0.33]\) & 相对 \(Y\) 为 \([-0.21,0.34]\) &
\([-0.71,0.71]\) \\
\end{longtable}\endgroup

对 \(U\) 无需另开镜像分支。\(Z_0\) 的一个手性构成根
\(-1\)。另一个手性再按 \(x_T\) 的正负以及 \(U_0\) 的转角分成
\(2\times14\) 个根，分隔点依次为

\[
 -3.15,-3.12,-3.09,-3.06,-3.03,-3.00,-2.97,-2.94,
 -2.90,-2.20,-0.90,0.20,1.50,2.70,3.15 .
\]

每次新增 \(Z\)
也逐一覆盖两个手性。端点采用相同的网格规则，左右相接没有缝隙。

\subsection{排除参数盒的整数证据}

分别标记所有已放置的顶点。对于有向循环点列 \(p_1,\ldots,p_k\) 记
\(S=\sum_i\det(p_i,p_{i+1})\)，下标按循环读取。下面两种情形均有
\(S\le 2|K|\)。

\begin{itemize}
\tightlist
\item
  \textbf{至多五点。} 记点列凸包为
  \(P\)。若有一个点是非极点，可以把该位置换成 \(P\)
  的某个已有极点而不降低 \(S\)，因为 \(S\)
  对这一处坐标是仿射的。出现重复点后可拆成两个圈，其中一个长度至多二，贡献为零，另一个按长度归纳。若四点或五点均为互异极点，把其中一个沿平行于其两凸包邻点连线的方向移动。在保持凸包循环次序的区间中，\(|P|\)
  不变，\(S\)
  为仿射函数。这个区间有界，因为其余点含一个固定的非退化三角形，面积固定时直径有界。取
  \(S\)
  不减的一个端点，就得到非极点或重复点情形。三点情形直接成立。这证明了更强的
  \(S\le2|P|\)。
\item
  \textbf{某方向的有向边投影循环至多两次变号。}
  取该方向作横轴，循环分成两条横坐标单调的链。几乎每条竖线与两链的交点高度差不超过
  \(K\) 在该竖线上截出的弦长，故 \(S=-2\oint y\,dx\le2|K|\)。全零投影时
  \(S=0\)。检查器对所有不定号投影同时允许正负两种选择，用首尾符号的四状态递推验证最大循环变号次数。
\end{itemize}

在一个参数盒内把平移坐标写为 \(m+r z\)，其中 \(m,r\)
为中点和半宽，\(|z|\le1\)。对转角 \(m+\delta\)，令 \(v=R_m p\)，写成

\[
  R_{m+\delta}p=v+s zJv-c w v,
  \qquad s z=\sin\delta,\qquad c w=1-\cos\delta.
\]

半宽小于 \(442138078667331/Q\) 时取 \(s=\sin r\)，否则取
\(s=1\)。半宽小于 \(884278972084429/Q\) 时取 \(c=1-\cos r\)，否则取
\(c=2\)。故
\(|z|\le1,\ 0\le w\le1\)。同一折线的全部顶点共用同一对角变量。

展开每个合格点列的 \(S-2B\)，把它对 \(z\) 的仿射下界记作
\(c_p+g_p\cdot z\)。本次用了三种改进，前两种可直接说明为什么要在同一刚体上保留共同朝向。

\textbf{同一刚体的转动项精确合并。}
若一条有向边的两个端点属于同一条折线，二者的纯转动增量共用矩阵
\(D=\sin\delta\,J-(1-\cos\delta)I\)。于是

\[
 \det(Dv_i,Dv_j)=2(1-\cos\delta)\det(v_i,v_j)
               =2cw\det(p_i,p_j).
\]

这里 \(p_i,p_j\)
表示转动前的局部坐标。检查器跳过这两个增量之间的所有系数乘积，直接把上式按区间向下估计后计入一次
\(w\) 项。这消除了把同一旋转的正弦平方、余弦差平方分别放宽产生的损失。

\textbf{有符号变量与余弦差的混合项。} 对一项 \(qz_iw_j\)，任选 \(r\)
均有

\[
 qz_iw_j\ge r z_i-\max(|r|,|q-r|).
\]

因为 \(0\le w_j\le1\)，右端损失只需控制 \(q w_j-r\) 的两个端点。本次取
\(r\) 为 \(q/2\) 在定点网格上向零截断的值。

\textbf{有符号双线性项的支撑平面。} 对 \(qz_i z_j\)，\(i\ne j\)，取
\(\sigma\in\{-1,0,1\}\)，有

\[
 qz_i z_j\ge -|q|+\sigma(|q|z_i+qz_j).
\]

当 \(\sigma=\pm1\) 时，这是展开
\((1-\sigma z_i)(1-\sigma\operatorname{sgn}(q)z_j)\ge0\)
的结果。搜索器按线性规划试探点给出一组整数提示，检查器据此决定在三张下界平面中使用哪一张。提示的好坏不影响正确性。剩余一次
\(w\) 项、平方项以及 \(w_iw_j\) 项的系数若为 \(q\)，各贡献下界
\(\min(0,q)\)。

把这些规则作用于合并同类项后的多项式，并扣除下文的舍入余量。任取非负权组合所得的仿射下界，得
\(c+g\cdot z\)。若 \(c-\sum_j|g_j|>0\)，便与所有圈的 \(S\le2B\)
矛盾，整个盒子排除。若只删除第 \(j\)
个坐标的一侧，则将其余坐标取最不利值，验证该侧所删区间的两个端点均严格为正。对角变量只在半宽小于
\(1.56\)
时这样做，此时正弦单调。一次多坐标收缩中，所有删去的部分都基于同一原盒分别证明。最后一步把端点余量乘以正的半宽或其正弦，用大整数直接比较两项乘积之和，避免在极窄盒上提前截断后丢失严格性。

这些权和力矩讨论有一个可直接计算的联系。按 \(J(x,y)=(-y,x)\)，一个圈对第
\(i\) 个顶点的导数为

\[
   F_i=\nabla_{p_i} S=J(p_{i-1}-p_{i+1}).
\]

属于同一折线的点共同平移，导数便是这些 \(F_i\) 的和。绕该折线中心 \(o\)
共同旋转，导数为
\(\sum_i F_i\cdot J(p_i-o)\)。于是不同圈的非负组合若能使这些和与力矩尽量抵消，仿射下界的损失
\(\sum_j|g_j|\)
就会变小。参数盒归一化后，各项还要乘相应的半宽或正弦尺度，并按共享平移变量合并。这里的圈可以是非凸的，\(F_i\)
一般无需是 \(K\)
的外法向。它给出的是摆法变量上的有限不等式证明，不能据此把所有 \(F_i\)
解释成最优容器的真实接触压力。

复核器的定点单位为 \(1/Q\)，编译开启整数溢出检查。两个定点数相乘以
\(24\)
位为一块拆开，向下取整。区间除以正整数在截断商两端各放宽一单位。正余弦使用三十二阶泰勒式，因
\((16/5)^{33}/33!<1/Q\)，余项均向两侧放宽一单位。三角形的 \(h_T\)
用平方比较核实。每个点以仿射系数区间中点为近似值，逐点检查全部系数的区间宽度无穷范数之和至多
\(E=8192/Q\)，每个坐标的系数绝对值之和加误差至多
\(8\)。对保留的系数对逐项展开误差后取绝对值之和，即使用上界时补回被跳过的系数对，四个误差乘积和也至多各为
\(8E\)。因此每个行列式扣除
\(32E\)，另对每一对系数的叉积扣一个定点单位。投影符号检验扣除 \(4E\)
及每列两个定点单位。非负权是 \(2^{-40}\)
的整数倍。乘截距向下取整，乘每个斜率后分别再从截距扣一个定点单位。搜索器只负责生成点列、权和分支指令，复核器独立重建所有点、所有盒以及这些严格不等式。

\subsection{本次复核结果}

\begingroup\small\begin{longtable}[]{@{}lr@{}}
\toprule\noalign{}
项目 & 通过整数检查的计数 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
完整根数 & 29 \\
节点总数 & 9,508,176 \\
排除叶 & 2,754,694 \\
区间二分 & 2,689,041 \\
收缩节点 & 3,907,619 \\
新增 \(U\) 的节点 & 91,198 \\
新增 \(Z\) 的节点 & 65,624 \\
验算的循环点列 & 57,383,153 \\
验算的被删单侧区间 & 22,461,908 \\
最大深度 & 144 \\
同时出现的可动折线数上限（另有固定 \(L\)） & 8 \\
最长验算圈 & 23 \\
\end{longtable}\endgroup

新增见证按节点计数，同一条折线可能在不同盒中重复出现。逐根都有``叶数等于二分数加新增
\(Z\)
节点数再加一''，因为其余内部节点只有一个子节点。两个程序通过内存管道逐字节传递二进制证据，不需要保存整棵大树。复现时应同时检查两程序都正常退出，复核器须到达完整树末尾并读到精确的文件结束。单独的统计表不能代替重新验算。

最后，所有通过检查的树只有有限多个节点，合并其中采用的折线得到有限族。固定
\(L\) 后，面积有统一上界的摆法由 \(T\)
保证直径一致有界。有限族的摆法参数在取极限时可同时收敛，有限点凸包的面积连续，故这一族的最小面积可达。所有根均排除了面积至多
\(B\) 的摆法，因而最小面积严格大于
\(B\)。这一步给出定理中的严格不等号，也说明了为什么局部按需挑选见证最后能产生一个全局下界。

\subsection{有限见证的力矩为何要能向两侧改变}

数值证明之外，还能从同一个有向面积式读出一个严格的必要条件。这里讨论任意有限组折线分别摆放时，其顶点凸包面积的局部极小位置。设凸包
\(P\) 有内点，共有 \(v\)
个角点。标号按``哪条折线的第几个顶点''区别，即使位置相同也保留标号。设一共有
\(k\) 条折线的某个顶点落在 \(\partial P\)，这样的顶点标号共有 \(N\)
个。则

\[
 \boxed{N\ge v+k-1.}
\]

例如每条折线各有 \(m_j\) 段，则
\(v\le 1+\sum_{j\ \mathrm{接触}}m_j\)。只有处在边界上的那些标号才能用来满足更强的第一个不等式。

\textbf{证明。} 取
\(o\in\operatorname{int}P\)。若不同折线的顶点在同一个边界点重合，就把它们归为一类，再取传递闭包。给每类一个角速度
\(\omega_a\)，让该类所有折线绕 \(o\) 刚性转动
\(t\omega_a\)。暂取任意这样的速度。

当 \(t\)
很小时，实际凸包的逆时针顶点序列只可能来自有限多个循环标号表。对每一张可以在
\(t\to0\)
中反复出现的表，其极限位置都在原边界上，且至少包括每一个原角点。这是因为原来的内部点在小扰动后仍在内部，而这一张表的极限凸包必须等于
\(P\)。按绕 \(o\)
的极角读出顺序可知，合并同位置标号后，极限表沿原边界逆时针行进。每条边都可跳过一些内部分点。

把任一这样的表记为 \(C\)。记 \(p_i\) 为其各项相对 \(o\)
的初始位置，\(\omega_i\) 为该项所属类的角速度，\(A_C(t)\)
为转动后这张表的有向面积。每条边的项只涉及两端角度之差，因此

\[
 A_C''(0)=-\frac12\sum_{i\in C}\det(p_i,p_{i+1})(\omega_{i+1}-\omega_i)^2.
 \tag{*}
\]

同点相邻项贡献零。其余每一项的行列式均严格为正，因 \(o\)
严格在每条边的内侧。若原角点所属各类的角速度并非全相同，整个和式便严格为负。这里利用了同点标号已具有同一角速度。因而只要对所有可能的表都有
\(A_C'(0)\le0\)，则有限张表同时在充分小的正 \(t\)
处给出严格较小的面积，与局部极小矛盾。

现在选择 \(o\)
避开过边内分点的有限条法线。对每条接触折线先给一个独立的角速度，施加下列齐次线性方程。

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  同一个边界位置若有 \(b\) 个标号，就用 \(b-1\) 个等式令其角速度相同。
\item
  在一条边上，若边内分点 \(x\) 的两端角点为 \(a,b\)，且
  \(x=(1-\tau)a+\tau b\)，就要求它的法向速度等于两端法向速度的线性插值。即令
  \(u\) 为这条边的外法向，\(f(y)=\omega(y)u\cdot J(y-o)\)，要求
  \(f(x)=(1-\tau)f(a)+\tau f(b)\)。
\end{enumerate}

若有 \(m\) 个互异的边内分点，第一组共 \(N-v-m\) 行，第二组共 \(m\)
行，总共 \(N-v\)
行。常数角速度显然是解。若还有非常数解，则各角点的角速度不全相同，否则第二组等式及
\(u\cdot J(x-o)\ne0\) 会令所有边内分点也具有相同角速度。

沿一条边把 \(C\) 中出现的互异位置依次记为
\(s_0=0<s_1<\cdots<s_r=L\)，用边上的弧长作坐标。由面积式求导，该边对
\(A_C'(0)\) 的贡献为

\[
 \sum_{j=0}^{r-1}
 \frac{s_{j+1}-s_j}{2}\big(f(s_j)+f(s_{j+1})\big).
\]

第二组等式使 \(f\)
沿边仿射，故这一梯形求积值与跳过哪些分点无关。所有表的一阶项相同，把角速度整体换号即可令它们均非正，再由
\((*)\) 得到矛盾。因此上述方程组的核恰是常数方向，秩为 \(k-1\)，从而
\(N-v\ge k-1\)。证毕。

\textbf{更强的力矩结论。} 固定任意内点
\(o\)，这次无需避开法线。先将同点标号所属的折线合并成类。在每条边上任选包含两端的分点子列，按上式的梯形权给各点分配外法向力。对每一类分别求绕
\(o\) 的合力矩。将所有这样得到的力矩向量取凸包，记为
\(\mathcal T_o\)。若 \(a,b\) 是两个不同的角点所属类，记 \(e_a,e_b\)
为这两个类的坐标单位向量，则存在 \(\epsilon>0\) 使

\[
 [-\epsilon,\epsilon](e_a-e_b)\subset\mathcal T_o .
\]

换句话说，可让这两类承受方向相反的一对小力矩，保持其余各类力矩为零。这里没有额外要求各类的合力在改变力矩时也一直为零。

事实上，若 \(\omega\cdot T\le0\) 对一切 \(T\in\mathcal T_o\)
成立，所有可能的 \(A_C'(0)\) 就都非正，故由 \((*)\)，\(\omega\)
在角点所属各类上必为常数。由于 \(\mathcal T_o\)
是有限生成的多面体，其正锥闭。极锥分离说明 \(\pm(e_a-e_b)\)
都在该正锥内，归一化并取凸组合即可得到所述线段。

这也把沿边凸序条件化成了有限的线性检验。对一条长 \(L\)
的边，设所有互异标号位置为
\(s_i\)。所有上述梯形权向量的凸包恰由下列条件定义。

\[
 w_i\ge0,\quad\sum_iw_i=L,\quad \sum_iw_i s_i=L^2/2,\quad
 \sum_i w_i(s_i-b)_+\ge (L-b)^2/2\quad (b\in\{s_i\}).
\]

必要性来自凸函数在弦线之下。反过来，令 \(z_i\) 为任意实数，\(F\)
为这些离散数据的最小凹上界，即点 \((s_i,z_i)\) 的凸包上边界。\(F\)
是仿射函数减去若干具有非负系数的折线函数 \((s-b)_+\)
之和，折点均在所列位置，所以
\(\sum_i w_i z_i\le\sum_i w_iF(s_i)\le\int_0^L F(s)\,ds\)。取上边界实际经过的标号作子列，相应梯形权恰达到最后一个值。任意线性目标的最大值都相同，两个多面体因而相等。

这些严格性结论依赖可选标号表的有限性。对于无限蚯蚓族，即使极限容器为多边形，也需另行控制并未接触而无限逼近一条边的摆法。此处不把有限结论直接传给无限族。

\subsection{从``存在某个朝向''到``同一条蚯蚓在多个朝向都能放入''}

还有一种把多个不等式合并的办法。这里允许容器任意，只要求带内点。先在参数单纯形
\(\Delta=\{t_i\ge0,\ \sum_{i=1}^r t_i=1\}\) 上取一族连续变化的蚯蚓
\(W(t)\)，要求它们的凸包按 Hausdorff 距离连续。构造这种族很容易。给定
\(r\)
条顶点数相同的单位以下折线，就对每个对应顶点作重心插值。长度由三角不等式仍至多为一。

把 \(O(2)\) 覆盖为 \(r\) 个非空紧集
\(C_i\)，称为朝向区。它们允许重叠。对固定容器 \(K\)，记

\[
 f_i(t)=\min_{R\in C_i,\ x}\inf\{s\ge0:x+RW(t)\subset sK\},
 \qquad m(t)=\min_i f_i(t),\quad M(t)=\max_i f_i(t).
\]

移原点使 \(K\) 含半径 \(\rho>0\) 的原点圆盘。两个凸包若相距至多
\(\epsilon\)，则任一固定朝向的容纳倍率相差至多 \(\epsilon/\rho\)。所以各
\(f_i\) 连续，且紧性保证最小值能取到。

\textbf{朝向分区不等式。} 对 \(r\ge2\) 总有

\[
 \boxed{\displaystyle
 \max_{t\in\Delta}m(t)\ \ge\
 \min\left\{\min_i\min_{t_i=0} f_i(t),\ 
                    \min_{t\in\Delta}M(t)\right\}.}
 \tag{A}
\]

更具体地，要么存在 \(i\) 和 \(t_i=0\) 的参数使
\(f_i(t)=m(t)\)，要么有一个内点 \(t_*\) 使

\[
 f_1(t_*)=\dots=f_r(t_*)=m(t_*).
 \tag{B}
\]

\textbf{证明。} 令
\(D_i=\{t:f_i(t)=m(t)\}\)。若第一种情形不发生，则对每个面，其上任一点至少属于一个对应于该面顶点的
\(D_i\)。由 KKM 引理，所有 \(D_i\)
有公共点。也可直接对单纯形逐次作网格直径趋零的重心剖分。每个小顶点标一个获胜朝向区的编号，面上只能标该面顶点的编号。Sperner
引理给出每次剖分中含全体编号的小单纯形，取收敛子列得到公共点。该点若在边界便又有第一种情形，故在内部。这说明了
(B)，两种情形分开代入即得 (A)。

对万能容器，若已证明所有 \(t_i=0\) 的参数都不能在第 \(i\)
区摆放，那么一定存在\textbf{同一个参数}，相应蚯蚓在每个区都能放入。各区摆法可各自平移。若想保证它们是不同摆法，还应排除落在分区交叠部分的摆法，以及形状自身对称性造成的重复。

\textbf{直接用于下界的形式。} 假设另有若干固定见证，其当前摆法的凸包记为
\(H\)。定义 \(b_i(H)\) 为将 \(t_i=0\) 的一条 \(W(t)\) 在第 \(i\)
区摆放并加入 \(H\) 后，所得凸包面积的下确界。定义 \(b_{\cap}(H)\)
时，选择一个 \(t\)，并把同一条 \(W(t)\) 在全部 \(r\)
个区各放一个副本，连同 \(H\)
一起取凸包，再对所有选择取面积下确界。则任何包含 \(H\)
且能装下整族蚯蚓的 \(K\) 都必须满足

\[
 |K|\ge\min\{b_1(H),\ldots,b_r(H),b_{\cap}(H)\}.
 \tag{C}
\]

这从前述二择一直接得出。对固定见证的所有摆法再取下确界，就有无条件下界。\(b_{\cap}\)
要计\textbf{多个副本合在一起}的凸包面积，单独优化每个副本再取最大值会丢失信息。只有两个朝向区时，若左端参数不能在第二区放入，右端参数又不能在第一区放入，就有某个中间参数可以在两区同时放入。当各分支只有少量形状参数时，这个判据能与上面的有限参数盒复核合用。本次表中的全局数值尚未使用
(C)。

\textbf{何时两边真的合并。} 假定每个面 \(t_i=0\) 上都有
\(f_i(t)>m(t)\)。在单纯形的平行向量空间中取向量
\(g_i\)，设其凸包包含半径 \(\eta\) 的原点球，各 \(f_i(t)-g_i\cdot t\) 的
Lipschitz 常数至多为 \(\beta<\eta\)。这时 (B) 中的参数唯一，且

\[
 \boxed{\displaystyle
 \max_{t\in\Delta}\min_i f_i(t)=
 f_1(t_*)=\dots=f_r(t_*)=
 \min_{t\in\Delta}\max_i f_i(t).}
 \tag{D}
\]

事实上令 \(c=f_1(t_*)\)，由球的包含关系，对每个 \(d=t-t_*\) 都有某个
\(g_i\cdot d\le-\eta\|d\|\)，另有某个 \(g_j\cdot d\ge\eta\|d\|\)。故

\[
 m(t)\le c-(\eta-\beta)\|d\|,\qquad
 M(t)\ge c+(\eta-\beta)\|d\|.
\]

因此 (D)
还有线性的严格余量。对两个区间分支，只要一个严格上升、另一个严格下降且端点胜负相反，也由介值定理和单调性直接得到同样的等值结论。

\textbf{一个没有自身对称性的三段例子。} 取
\(c_0=\sqrt3/2\)，\(s=2/5\)，\(|t|\le1/200\)，容器和折线分别为

\[
\begin{aligned}
 K&=[0,1]\times[0,c_0s],\\
 (A,B,C,D)&=s\big((0,0),(1+t,0),(.7(1+t),c_0(1-t)),(.4,.8c_0)\big).
\end{aligned}
\]

按 \(A,B,C,D\) 依次连接。全长小于
\(s(1.005+.922+.352)<.912\)。在折线自身坐标中，用容器水平轴的无向角
\(\psi\bmod\pi\) 标记摆法，两个区取 \([-\pi/3,\pi/6]\) 与
\([\pi/6,2\pi/3]\)，都包括翻面。则两区精确容纳倍率为

\[
    f_1(t)=1-t,\qquad f_2(t)=1+t.
\]

证明只需考察垂直于水平轴的宽度。在每个支撑顶点对不变的小区间上，宽度为正的一阶正弦式，严格凹，最小值在区间端点。因此只需检验各边平行于水平轴的位置及两区交界。以下宽度先除以
\(s\)。平行 \(AB\) 与 \(AD\) 时宽度分别为 \(c_0(1-t)\) 和
\(c_0(1+t)\)。平行 \(BC\) 时由三角形 \(ABC\) 得到宽度下界
\(c_0(1-t^2)/.922\)，平行 \(CD\) 时由 \(BCD\) 得到下界
\(c_0(.36+.16t-t^2)/.352\)，都大于 \(1.005c_0\)。交界 \(\pi/6\) 和
\(2\pi/3\) 处分别由 \(BD,AC\) 的投影给出下界 \(.9+.5t\) 和
\(c_0(1.2+.2t)\)，也都大于 \(1.005c_0\)。水平方向的跨度至多为全长，小于
\(.995\)，不限制上述两个最优摆法。

于是最难参数恰为
\(t=0\)，容纳倍率为一，且必须在两个分开的角区都能达到该值。此时四条边长两两不同，凸包没有非平凡对称性。这个例子展示了不同角区的精确合并，容器只针对这族折线，不能把它的面积当成万能问题的答案。

\subsection{把一条宽折线变成任意指定方向的弦}

下面给出与三段计算分开复核的第二个结论。设 \(w_{\min}(K)\)
为最小宽度，定义

\[
 b(w)=\inf\{ |K|: K\text{ 能容纳前述 }L,T,U,Z\text{ 族，且 }w_{\min}(K)\ge w\}.
\]

引入这个函数可以量化多给一条宽度信息的收益。本节用到的宽度来自固定的一条四段折线。取
\(w_4=0.4382076\)，得到

\[
 \boxed{0.24185<
 \frac{136149446234945}{562949953421312}< b(w_4)\le\alpha_4\le\alpha.}
\]

\textbf{宽度见证。} 取五个点，坐标的共同分母为
\(2^{44}\)，按以下次序连接。

\[
 (-a,d),\quad(-b,c),\quad(0,0),\quad (b,c),\quad(a,d),
\]

\[
 (a,b,c,d)=(4091669396128,2841938283857,4199960543175,7709031464928).
\]

这条折线的形状来自最宽折线构造。这里只需要它的可行性，两条有理数检验即可。先逐段向上估计长度并验证四段之和不超过一。再将五点按同一顺序闭合，检验每条边
\(e\) 的其余各点均严格位于左侧。若 \(p\)
是该边起点，用还原共同分母后的坐标检验

\[
  \max_j \det(e,p_j-p)^2\ge w_4^2\, |e|^2 .
\]

这给出每条边的法向宽度下界。相邻换点角之间的正宽度函数是一阶正弦式，严格凹，故全方向的最小宽度也至少为
\(w_4\)。于是能容纳所有单位四段折线的凸体必满足这个条件。证明不依赖该具体形状是否真是最宽者。

\textbf{任意指定方向。} 对任何紧凸体 \(K\)，

\[
 w_{\min}(K)\ge w
 \quad\Longleftrightarrow\quad w\mathbb B^2\subseteq K-K
 \quad\Longleftrightarrow\quad
 \text{对每个单位向量 }e,\ K\text{ 含平行于 }e\text{ 的长 }w\text{ 线段}.
\]

这是因为差体的支撑函数恰好就是宽度函数。设
\(D_e=[-we/2,we/2]\)，试探凸包为 \(H\)，固定方向、只许平移时有

\[
 \max_{|e|=1}\inf\{s:\exists x,\ x+D_e\subseteq sH\}
 =\max_{|e|=1}\inf\{s:we\in s(H-H)\}
 =\frac{w}{w_{\min}(H)}.
\]

若 \(e\) 是取得最小宽度的法向，则 \(w_{\min}(H)e\) 是 \(H-H\)
内切圆的切点，正好取得上式最大值。这样就能选到最难安放的一条\textbf{指定方向}的弦。它可以在看过当前摆法参数盒之后再指定，一条宽度见证由此提供了整族必要条件。

在整数证明树中，此类节点输出一对二进制有理坐标 \(\pm z\)，复核器严格检查
\(4|z|^2\le w_4^2\)。由上面的等价性，未知容器一定有某个平移能放入这条指定方向的弦。按全局坐标粗界，中心横坐标属于
\([-.62,.62]\)，相对 \(Y\) 的高度属于
\([-.21,.341]\)。为复用普通折线的数据结构，还把方向容许到
\([-2^{-32},2^{-32}]\)
的微小附加转角，覆盖了所需的精确零转角。这种弦的出现不强迫其他见证和它有任何共同中心。

本次另取 \(A=0.24185\)，\(B=\lceil 2^{49}A\rceil/2^{49}\)，\(T\)
的角度上界为
\(0.272\)，其余初始见证、参数域和有向面积检验与上节相同。所有初始数值粗界均以此处目标重新检验。

\begingroup\small\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2000}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2667}}
  >{\centering\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
分组
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
该组目标面积
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
是否使用弦
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
根编号
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Tree28h & 0.242 & 否 & -1, 0, 1, 2, 19 \\
Tree28x & 0.2419 & 是 & 3, 4, 5, 6, 7, 8, 10, 11, 12, 13, 14, 15, 16,
17, 18, 20, 21, 22, 23, 24, 25, 26, 27 \\
Tree28y & 0.24185 & 是 & 9 \\
\end{longtable}\endgroup

只在表中标出的树中使用了宽度见证。各组的初始见证与分区相同。统一结论取各组目标的最小值。复核目录为
certificateX。

\begingroup\small\begin{longtable}[]{@{}lr@{}}
\toprule\noalign{}
项目 & 独立复核的计数 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
初始根 & 29 \\
节点 & 20,953,416 \\
排除叶 & 6,038,096 \\
二分 & 5,826,017 \\
收缩 & 8,655,017 \\
新增 \(U\) & 204,081 \\
新增指定方向的弦 & 18,155 \\
新增 \(Z\) & 212,050 \\
验算的循环点列 & 116,025,017 \\
验算的被删单侧区间 & 44,963,100 \\
最大深度 & 144 \\
可动对象数最大值 & 7 \\
最长验算圈 & 22 \\
\end{longtable}\endgroup

这里的严格不等号仍可用有限族紧性得到。只要将整棵树选出的所有固定方向弦与普通见证列在一起，对弦仅允许平移。这一更弱的有限要求已经排除面积至多
\(B\) 的全部摆法。宽度条件蕴含这整族弦条件，因而
\(b(w_4)>B\)。此节本身使用了额外的四段见证，不能单独用它推算三段常数。

\textbf{对三段候选的反推。} 同一结论也能作条件排除。给
\(0<w_1\le w_2\)，把满足前一宽度条件的容器关于内点按 \(w_2/w_1\)
放大，仍能承接所有原有摆法。于是

\[
 b(w_1)\le b(w_2)\le (w_2/w_1)^2 b(w_1).
\]

因此，对容纳前述三段族而没有附加宽度假设的任意 \(K\)，仍有

\[
 |K|>B\,\min\{1,(w_{\min}(K)/w_4)^2\}.
\]

例如面积至多 \(0.2418\) 的三段候选若存在，必有
\(w_{\min}(K)<0.438163\)，因为
\(0.2418w_4^2<0.24185(0.438163)^2\)。这指出了要继续提升纯三段下界必须处理的窄宽度分支。

\subsection{让同一个有限优化同时给出上下界}

前面用少量指定形状得到新的数值下界。下面给出另一种全局递推，它在原理上能逼近到任意精度。每一层的下界来自内接多边形，上界则直接读同一组变量生成的外接多边形。这里的有限性并不意味着计算便宜。

\textbf{起点。} 固定单位线段 \(L=[-1/2,1/2]\times\{0\}\)，令 \(H_0\) 是
\(L\) 与一份独立摆放的边长 \(1/2\) 的正三角形 \(T\) 的凸包。记
\(r=\sqrt3/12\)，这是 \(T\) 的内切圆半径。以 \(L\)
作底，分别连接凸包的最高点和最低点，结合 \(T\) 的最小宽度，可得

\[
 q_0:=\inf |H_0|=\sqrt3/8 .
\]

将 \(T\) 的一边置于 \(L\) 上就取等。

\textbf{每次只问上一层的边法向。} 第 \(j\) 层取一族有限的单位折线
\(\mathcal W_j\)，使每条单位路径从起点归零后的凸包都能在 Hausdorff 距离
\(\varepsilon_j\) 内找到该族的一份代表。这里和下文都容许长度小于一。取
\(m_j=5\cdot 2^j\)，优化变量是多边形链

\[
 H_0\subseteq H_1\subseteq\cdots\subseteq H_n,\qquad
 \#\operatorname{vert}(H_j)\le m_j .
\]

对每个 \(j\ge1\)，记 \(D_{j-1}\) 为 \(H_{j-1}\) 的边外法向集，要求

\[
 C_j:=\bigcap_{u\in D_{j-1}}\{x:x\cdot u\le h_{H_j}(u)\}
 \quad\text{能容纳 }\mathcal W_j\text{ 中的每一条折线}.
\]

允许每次各自平移、旋转和翻面。\(H_j\) 自己可以装不下这些折线。令 \(q_n\)
为所有可行链末项 \(|H_n|\) 的下确界，\(c_j=1+\varepsilon_j/r\)。则

\[
 \boxed{\qquad q_{j-1}\le q_j\le\alpha
 \le c_j^2\,\frac{q_j^2}{q_{j-1}}\,,\qquad j\ge1 .\qquad} \tag{链}
\]

\textbf{证明。} 截短链给出单调性。给定任一万能 \(K\)，先调整坐标并取
\(H_0\subseteq K\)。从每个 \(u\in D_{j-1}\) 选一点 \(p_u\in K\) 满足
\(p_u\cdot u=h_K(u)\)，以这些点和 \(H_{j-1}\) 一起作凸包作为
\(H_j\)。顶点数至多翻倍，且 \(H_j\subseteq K\subseteq C_j\)，于是
\(q_j\le\alpha\)。

反过来任取可行链。由 \(C_j\) 的定义，\(h_{C_j}=h_{H_j}\) 在 \(H_{j-1}\)
所有边法向上成立。记 \(V\) 为混合面积，有

\[
 \sqrt{|H_{j-1}|\,|C_j|}
 \le V(H_{j-1},C_j)
 =V(H_{j-1},H_j)
 \le |H_j|.
\]

第一步是平面混合面积不等式，末步是关于第一变量的单调性。设 \(z\) 为
\(T\) 的内心。由于 \(z+r\mathbb B^2\subseteq C_j\)，有

\[
 C_j+\varepsilon_j\mathbb B^2
 \subseteq z+c_j(C_j-z)=:F_j.
\]

左侧按网的定义已经万能。因此同一份解给出了万能多边形 \(F_j\)，并满足

\[
 \alpha\le |F_j|\le c_j^2\,\frac{|H_j|^2}{|H_{j-1}|}
 \le c_j^2\,\frac{|H_j|^2}{q_{j-1}}.
\]

取下确界即证。全过程不需要边数保持不变或者下确界取到。

\textbf{误差可由相邻两项直接判断。} 若只算出 \(a_j\le q_j\le b_j\) 和
\(a_{j-1}\le q_{j-1}\)，且均为正数，则有

\[
 a_j\le\alpha\le c_j^2 b_j^2/a_{j-1}.
\]

令 \(x_j=\log(\alpha/q_j)\)。由（链），

\[
 x_j\le \tfrac12 x_{j-1}+\log c_j.
\]

例如取 \(\varepsilon_j=r\,4^{-j}\)，由 \(\log(1+t)\le t\) 及求和有
\(x_j\le 2^{-j}(x_0+1)\)。\(x_0\) 也可直接用半径 \(1/2\) 的万能圆盘替换
\(\alpha\) 得到显式上界。若只要求覆盖不超过 \(k\)
段的折线，\(k\ge2\)，则可将所有这些折线直接写成有限维全称量词，取
\(c_j=1\)。对应的 \(q_j^{(k)}\) 满足

\[
 \big(\alpha_k\big)^{1-2^{-j}}\,q_0^{2^{-j}}
 \le q_j^{(k)}\le\alpha_k\le
 \frac{(q_j^{(k)})^2}{q_{j-1}^{(k)}} .
\]

起点也可换成一批已经过下界认证的有限见证的任意摆法凸包，只须保留
\(L,T\)，把 \(m_0\)
改为该批见证的总顶点数。后一做法初值较好，维数也可能很大。

\textbf{怎样把网写成有限计算。} 取整数
\(N\ge3/\varepsilon_j\)，以弧长参数化路径，短路径末尾补常值。在 \(i/N\)
处取样，连接为折线。把每个增量的两个坐标向零截断到 \(1/N^2\)
的整数倍，长度不会增加。取全部满足逐段长度不超过 \(1/N\)
的此类格点增量序列即可。第一步的逐点误差至多
\(1/N\)，第二步的累计误差至多 \(\sqrt2/N\)，作凸包不增加 Hausdorff
距离。对代数精度，上述有限优化中的边、顶点、法向、面积与刚体摆法都能以实闭域公式表达。分列实际顶点数与循环次序，或允许重合的冗余点后另行列举真实边，便可用量词消去判定有理数阈值。此处仅说明可计算性。网的规模使得实算时仍需寻找局部最有效的见证。

\textbf{形状也同时收敛。} 若 \(\varepsilon_j\to0\)，则（链）和单调性给出
\(q_j\to\alpha\)。取任意一列长度为 \(j\) 的链，末项面积为
\(q_j+o(1)\)，无需各链之间相互嵌套。其 \(H_j\subseteq F_j\)
且二者面积均趋于 \(\alpha\)。两者都包含半径 \(r\) 的圆及固定的
\(L\)，面积有界就给出一致的直径上界。事实上以任一直径为底连接最高和最低点，面积至少为直径乘
\(r\)。由凸体紧性可取共同收敛的子列。内外极限嵌套、等面积且有内点，因而相同。万能性对
Hausdorff
极限封闭，故每个这样的极限都是最优容器。反之从任意最优容器按上面的支撑点规则生成链，则
\(q_j\le |H_j|\le\alpha\)，所生成的内外多边形都收敛到该容器。这给出了全体极限形状的刻画，尚未推出唯一性。

\subsection{每步的面积增量和接触压力}

对某一步固定 \(H=H_{j-1}\)，其边长、法向及预算为
\(\ell_i,u_i,b_i=h_H(u_i)\)。设该层测试折线为 \(W_a\)，定义

\[
 \Delta(H)=
 \min_{(Q_a)\in O(2)^{\#\mathcal W_j}}
 \max_{\substack{\lambda_{ai}\ge0,\ \sum_i\lambda_{ai}u_i=0\ (\forall a)\\
                     \sum_a\lambda_{ai}\le\ell_i\ (\forall i)}}
 \sum_{a,i}\lambda_{ai}
 \left(h_{Q_a W_a}(u_i)-b_i\right).
\]

此处多个测试可以共同分担同一条边的长度。每条测试使用一个朝向来应对全部法向。将最小和最大互换可能损失信息。

固定朝向后，最小化 \(\sum_i\ell_i d_i\)，其中 \(d_i\ge0\)，对每个 \(a\)
存在一个平移 \(t_a\) 使

\[
 b_i+d_i\ge h_{Q_a W_a}(u_i)+t_a\cdot u_i
 \qquad(\forall i).
\]

线性规划对偶正给出上式的内层最大值。\(d_i\ge0\)
产生边长容量，平移自由产生平衡条件。原问题总可行且下有界。最优预算中若有某一项比实际支撑值大，还能将其下降，违反最优性。于是

\[
 \tfrac12\Delta(H)=
 \min_{\substack{P\supseteq H\\P\text{ 能容纳 }\mathcal W_j}}
 \big(V(H,P)-|H|\big).
\]

这里 \(P\)
可取沿上述法向的多边形，因为作这些方向的外接多边形保留混合面积。代回（链）的证明，得到每条可行链必有

\[
 \boxed{\ |H_j|-|H_{j-1}|\ge\tfrac12\Delta(H_{j-1})\ } .
\]

因此在试图把末项面积压到给定阈值以下时，只要有限压力已经超过余下面积预算的两倍，就可删掉对应的前缀。这个判据可以只选部分测试使用，未选测试不会削弱已得到的排除结论。

\subsection{从一条测试的精确代价，到每步只加一条的全局递推}

前面的证明树每一轮都只选一条新折线。这种限制到底会不会丢掉一部分全局下界？下面给出一个定量回答。即使前面的摆法都保留，每轮只许选一条新蚯蚓，只要下一条能看见此前的摆法，最坏误差仍可按轮数的平方倒数趋于零。轮数指一条分支的深度，整棵树的规模是另一个问题。

\textbf{单步的精确压力。} 记
\(H\vee S=\operatorname{conv}(H\cup S)\)，\(H\) 是已有凸包，\(S\)
是下一条路径的凸包。记 \(S_H,S_S\)
为各自的表面积测度，线段或点的情形按连续延拓理解。则

\[
 \boxed{\quad 2(|H\vee S|-|H|)=
 \int (h_S-h_H)_+\,d(S_H+S_S).\quad} \tag{增}
\]

事实上令 \(C=H\vee S\)。两次混合面积公式相减及对称性给出

\[
 2(|C|-|H|)=\int(h_C-h_H)\,d(S_C+S_H).
\]

在开集 \(h_C>h_H\) 上有 \(h_C=h_S\)，所以 \(S_C=S_S\)
在该开集上的限制相同。这也可从分布恒等式 \(dS=h+h''\)
看出。其余方向被积函数为零。这样即得（增）。一个对称写法是

\[
 4|H\vee S|=2|H|+2|S|+\int|h_H-h_S|\,d(S_H+S_S).
\]

设 \(H\) 有内点，并定义单次最小增量

\[
 D(H,S)=\min_{Q\in O(2),\,t\in\mathbb R^2}
                 \bigl(|H\vee(QS+t)|-|H|\bigr).
\]

则

\[
 \boxed{
 2D(H,S)=\min_{Q\in O(2)}
 \max_{\substack{0\le\nu\le S_H+S_{QS}\\\int u\,d\nu=0}}
 \int(h_{QS}-h_H)\,d\nu . } \tag{压}
\]

固定 \(Q\)，记
\(\mu=S_H+S_{QS}\)，\(f(u)=h_{QS}(u)+t\cdot u-h_H(u)\)。平衡测度给出的每个值都不超过
\(\int f_+\,d\mu\)。反向在最优平移处考虑

\[
 \left\{\int u a(u)\,d\mu:
       0\le a\le 1,\quad a=1\text{ 于 }f>0,\quad a=0\text{ 于 }f<0\right\}.
\]

这是一个紧凸集，可由有界函数单位球的弱星紧性得到。它的支撑函数就是
\(\int f_+\,d\mu\)
关于平移的单侧方向导数。最小时各方向导数非负，故该集含零。取对应的
\(\nu=a\mu\) 就取等。最优平移存在，因为 \(H\) 中有固定小圆盘，把 \(S\)
推向无穷远会使面积趋于无穷。

当两者都是多边形时，固定朝向的内层只需一个线性规划，所有法向来自这两个多边形的并。与只用旧凸包边长的压力相比，这里允许新蚯蚓自己的边长也贡献容量，恰好补足了单次扩容的真实面积。

\textbf{平移和角度都可有限消去。} 固定朝向时，将测度 \(\mu\) 的原子记为
\(n_i\)，每项的零线为

\[
 n_i\cdot t=h_H(n_i)-h_{QS}(n_i).
\]

目标在这些直线划出的每个面上仿射。总能选取一个最优平移，使至少两条不平行的零线同时取等。否则沿所在面的一条直线作正负微移，极小性使两侧目标都不变，这与在紧的最优集合中另取
\(|t|^2\) 最大者矛盾。

两种手性分别处理。对多边形数据，把角度按边的平行事件切成区间。其间每个
\(n_i\) 或不动，或和 \(Q\)
一起旋转，右边为至多一次的三角多项式。求两条零线的交点，把它代回第三条时，所得差的分母为两行法向的行列式，分子是三个右端分别乘另两行的行列式再带符号相加。行列式至多一次，故分子至多二次。再沿这些分子的零点切分以后，目标就是二次以内的三角多项式除以一次以内的三角多项式。驻点方程至多三次，半角代换后多项式次数至多六。只需检查端点、驻点和每个常值区间中的代表点。在平行事件和半角代换遗漏的角度直接重算平移即可。恒等为零的方程直接保留对应等式。这样在代数顶点输入下，单步真增量可以精确求出。

还有一个同时取等的后果。对一批有限折线先取全局面积最小摆法，固定全部朝向及一条锚定折线。在剩余所有面积最小的平移摆法中最大化
\(\sum_i |t_i|^2\)。锚定后若已有固定的有内点基底，面积上界保证紧性。更一般地，只要这批固定朝向中有两条不平行的线段，所有摆法的最小宽度就有统一的正下界，也保证紧性。对每个未锚定对象，令
\(H\) 为其余对象的凸包。只要该 \(H\)
有内点，刚才的双向微移论证就说明该对象和其余凸包有两条法向不平行的共同支撑线，并且在每条线上至少一方有整条边。各对象可以在同一个最小摆法中同时满足这一条件。这里不声称任意最小摆法都满足这个附加选择。

\textbf{递推。} 固定一族允许测试的凸包
\(\mathcal W\)，可以是所有长度至多一的路径凸包，也可以限制段数。平移归零以后该族紧致。对全部路径，这来自
\([0,1]\) 上 \(1\)-Lipschitz 参数化的紧性。记

\[
 D(H)=\max_{S\in\mathcal W}D(H,S),\qquad
 U(H)=\min\{|K|:K\supseteq H,\ K\text{ 能容纳 }\mathcal W\}.
\]

以下只考虑 \(H\)
有内点的情形。上述极值存在，所用紧性来自公共内圆、有界面积给出的直径界，以及容纳性对极限封闭。定义作用于面积估计函数的算子

\[
 (\mathcal T f)(H)
 =\sup_{S\in\mathcal W}\inf_{Q,t} f\bigl(H\vee(QS+t)\bigr),\qquad
 B_0(H)=|H|,\quad B_{n+1}=\mathcal T B_n.
\]

取 \(U=U(H)\)，\(\rho=|H|/U\)。则有如下定量不动点定理。当 \(\rho=1\)
时各项相等。当 \(0<\rho<1\) 时，令

\[
 \kappa(\rho)=
 \frac{\sqrt\rho}{3\pi}.
\]

有

\[
 \boxed{\quad |H|\le B_n(H)\le B_{n+1}(H)\le U(H),\qquad
 1-\frac{B_n(H)}{U(H)}
 \le\left((1-\rho)^{-1/2}+\frac{n\kappa(\rho)}2\right)^{-2}.\quad} \tag{逐条}
\]

特别地，\(\mathcal T U=U\)，且 \(U\) 是所有满足
\(f\ge B_0,\ \mathcal T f\le f\)
的函数中最小的一个。证明上界时，对任意新测试都可选在原来的最优扩容中摆放，故
\(\mathcal T U=U\)。单调性随即给出第一个链式不等式。只需证明反向的速率。

\textbf{共同的上界容器。} 令

\[
 I(H,a)=\{x:|\operatorname{conv}(H\cup\{x\})|\le |H|+a\}.
\]

这是紧凸体。用（增）并取 \(S\) 为单点，新增面积就是
\(\frac12\int (x\cdot u-h_H(u))_+\,dS_H(u)\)，关于 \(x\)
凸。固定内圆给出有界性。特别地

\[
 I(H,D(H))\quad\text{能容纳 }\mathcal W.
\]

对每个 \(S\) 取一次单步最优摆法，摆好后的每一点都符合这个定义，整个
\(S\) 便同时落入其中。

\textbf{直接对上界容器作 Steiner 对称化。} 设
\(A=|H|\)，\(a\ge0\)。由以下方程唯一确定 \(0\le\theta<\pi/2\)，

\[
 a=\frac A\pi(\tan\theta-\theta).
\]

则有一个常数精确的不等式

\[
 \boxed{\quad |I(H,a)|\le A\sec^2\theta .\quad} \tag{照}
\]

当 \(H\)
为圆盘或椭圆时取等。这一结论只涉及平面凸体的单点扩容，不限于蚯蚓问题。下面给出自足证明。

取任意过原点的对称轴，称其为横轴。令 \(\sigma\)
表示关于它的反射，\(\mathrm{St}\) 表示沿竖直纤维作 Steiner
对称化。关键包含关系是

\[
 \mathrm{St}\, I(H,a)\subseteq I(\mathrm{St}\,H,a).
\]

任取左侧的一点 \(x\)。在同一条竖线上可以取 \(x_+,x_-\in I(H,a)\)，使
\(x=(x_++\sigma x_-)/2\)。记

\[
 K_+=H\vee\{x_+\},\qquad K_-=\sigma H\vee\{\sigma x_-\}.
\]

二者在横轴上的投影相同。对每条竖线将 \(K_+,K_-\) 的两个截面区间取
Minkowski
平均。所得集合是凸的，因为任意两个截面中点表示可以分别作凸组合。它含有
\(x\) 和 \(\mathrm{St}\,H\)，而按截面积分，它的面积正好是
\(|K_+|,|K_-|\) 的平均，至多
\(A+a\)。故包含关系成立。特别地，作一次对称化不会减小 \(|I(H,a)|\)。

选一个以原点为圆心并包含 \(H\) 的大闭圆盘。在其中面积为 \(A\)、满足
\(|I(J,a)|\ge |I(H,a)|\) 的全部凸体 \(J\) 中，取使 \(\int_J|x|^2\,dx\)
最小者。这个选取由紧性保证。若 \(J_m\) 收敛到面积为 \(A>0\) 的
\(J\)，则从某项起 \(J_m\) 含一个公共内圆，故 \(I(J_m,a)\)
一致有界。任一收敛子列的极限都包含于
\(I(J,a)\)，所以这里的面积条件封闭。

任何一次上述对称化都保持这一类。若某条竖线的原截面长度为
\(l\)，中点高度为 \(c\)，它对二阶矩减少量的贡献就是
\(lc^2\)。因此最小者关于每条过原点的直线对称，只能是同面积圆盘。对半径
\(R=\sqrt{A/\pi}\) 的圆盘，添入距圆心 \(R\sec\theta\)
的点，切线三角形扣除原弓形后的面积为
\(R^2(\tan\theta-\theta)\)，即得（照）。仿射变换保持面积比，所以椭圆也取等。

同一种论证还能给出通常的 Sas 内接估计。对固定的 \(m\)
个横坐标，每个点沿各自竖线作仿射运动时，点集凸包在任一固定竖线上的上端为若干仿射函数的上确界，下端为下确界。事实上凸组合的系数只受横坐标约束。因而面积关于运动参数凸。对
\(\mathrm{St}\,J\) 中的任意 \(m\) 个点，分别加减各自竖线在 \(J\)
中的截面中点高度，就得到 \(J\) 与 \(\sigma J\)
中两列点。由凸性，对称化不能增加最大内接 \(m\)
边形面积。以这个最大面积的上界取代上段的面积条件，同样极小化二阶矩，最后在圆盘中取正
\(m\) 边形，得到最大内接面积比至少为
\(m\sin(2\pi/m)/(2\pi)\)。这里直接对 \(I\)
运用对称化，保留了单点扩容的精确常数。

\textbf{双侧估计。} 令 \(\theta_H\) 满足
\(D(H)=|H|(\tan\theta_H-\theta_H)/\pi\)。上面的共同容器立即给出

\[
 \boxed{
 |H|+D(H)\le U(H)\le |I(H,D(H))|
 \le |H|\sec^2\theta_H .
 } \tag{双}
\]

左边只用到任何万能扩容都得给最难的那一条留出空间。右边给出了真正共同的容器。若已知
\(J\supseteq H\) 且 \(|J|<U\)，记 \(y=1-|J|/U\)。将（双）用于
\(J\)，结合 \(U(J)\ge U\)，得到每一步的全局不等式

\[
 \boxed{
 \frac{D(J)}{U}\ge
 \frac{\sqrt{y(1-y)}-(1-y)\arcsin\sqrt y}{\pi}
 =
 \frac{\sqrt{1-y}\,y^{3/2}}{\pi}
 \int_0^1\frac{t^2\,dt}{1-y(1-t^2)} .
 } \tag{进}
\]

确实，\(\sec^2\theta_J\ge1/(1-y)\) 等价于
\(\theta_J\ge\arcsin\sqrt y\)。积分形式则由
\(\tan\theta-\theta=\int_0^{\tan\theta}z^2/(1+z^2)\,dz\) 换元得到。

\textbf{归纳。} 因为 \(1-y\ge \rho\)，由（进）有
\(D(J)/U\ge\kappa(\rho)y^{3/2}\)。选择一条使 \(D(J,S)\)
最大的测试，无论它被怎样摆放，面积都至少增加
\(D(J)\)。令下一步归一化余差为 \(y'\)，若还为正，就有
\(y'\le y-\kappa y^{3/2}\)，从而
\((y')^{-1/2}\ge y^{-1/2}+\kappa/2\)。一旦面积达到
\(U\)，往后只会增加。归纳得到（逐条）。最后若 \(f\ge B_0\) 且
\(\mathcal T f\le f\)，则 \(B_n\le f\) 对每个 \(n\) 都成立，令 \(n\)
趋于无穷即得最小性。

原问题中还可去掉 \(\sqrt\rho\)。只要 \(0<y\le1/8\)，就有

\[
 \frac{D(J)}U\ge c\, y^{3/2}(1-3y/20),\qquad c=1/(3\pi).
\]

用（进）中的被积函数下界 \(t^2(1+y(1-t^2))\)，再用
\(\sqrt{1-y}\ge1-13y/25\) 即得。将 \((1-z)^{-1/2}\ge1+z/2+3z^2/8\) 用于
\(z=c\sqrt y(1-3y/20)\)，因

\[
 \tfrac34 c(1-3y/20)^2\ge \tfrac3{20}\sqrt y ,
\]

得到只要下一步余差仍为正，就有

\[
 \boxed{\qquad (y')^{-1/2}\ge y^{-1/2}+\frac1{6\pi} .\qquad} \tag{刻度}
\]

\textbf{回到原来的蚯蚓问题。} 仍用
\(H_0=\operatorname{conv}(L\cup T)\)，允许 \(T\)
自由摆放。取所有路径为测试族，定义
\(\beta_n=\inf_{H_0} B_n(H_0)\)。从任一最优万能容器中取开局摆法即可见
\(\beta_n\le\alpha\)。反向，在归纳中直接把目标 \(U\) 换成
\(\alpha\)，因为所有 \(U(J)\ge\alpha\)。由本稿上界篇的
\(\alpha<0.24367\) 和 \(|H_0|\ge\sqrt3/8\)，初始余差只要为正就小于
\(1/8\)。所以

\[
 \boxed{\quad
 \alpha\left(1-\left(\sqrt{\frac{0.24367}{0.24367-\sqrt3/8}}
                       +\frac n{6\pi}\right)^{-2}\right)
 \le\beta_n\le\alpha,\qquad\beta_n\uparrow\alpha .
 \quad}
\]

对固定的 \(k\ge2\) 段问题，限制测试族并把 \(\alpha\) 换成
\(\alpha_k\)，同一结论仍成立。

\textbf{用真实证书起步。}
本章的整数证明树提供了强得多的起点。除了固定线段和三角形，每个分支实际最多只动用
7 条附加见证，包含起始的
\(U_0,Z_0\)。位置区间的二分和收缩不算新一轮。因而
\(\beta_7^{(3)}>0.2417\)。这里计数用的是前面目标 \(0.2417\)
的完整树。各个分支可以选择不同见证，不能据此说事先固定七条就够。

为核清这一步的量词，测试者先选
\(U_0,Z_0\)，看见实际摆法后选择所落的根。每遇二分就沿包含当前摆法的一侧继续，重叠时任取一侧。若初始范围、后续新见证的范围或任何一次收缩已不包含当前摆法，则现有凸包的面积已经超过本根定点阈值，因为这些范围和收缩对面积不超过阈值的现有凸包都成立。否则必走到一个已被严格排除的叶子，同样超过阈值。少用的轮次任意补足，面积只会增加。对所有回答取下确界后，仍至少达到公共定点阈值，它严格大于所列十进制数。

在前七轮之后按（刻度）继续，得到

\[
 \boxed{\quad
 0\le \alpha-\beta_{7+n}
 \le \frac{\alpha}{(\sqrt{24367/197}+n/(6\pi))^2},\qquad n\ge0 .
 \quad} \tag{七}
\]

对于 \(k\ge3\)，将左侧与右侧的 \(\alpha,\beta\) 同时改为
\(\alpha_k,\beta^{(k)}\)
也成立。这里的步数是对抗式选择深度，实际检验全部分支的代价可能很大。

\begingroup\small\begin{longtable}[]{@{}rr@{}}
\toprule\noalign{}
再增加的轮数 \(n\) & \(\alpha-\beta_{7+n}\) 的严格上界 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
100 & \(0.000904\) \\
500 & \(0.000172\) \\
1000 & \(0.0000592\) \\
5000 & \(0.00000320\) \\
\end{longtable}\endgroup

若允许四段见证，还可把（七）的起点提高。证明树中第一次要求指定方向弦时，直接要求安放那条固定的宽折线。它的任一摆法的凸包已含该弦的一个平移，后续指定的其他弦也能从同一份摆法中取出。因而指定方向并未违反逐条问题中每条测试都可自由转动的规则。树中最大同时出现的可动对象数扣除三角形后，给出
\(\beta_{6}^{(4)}>0.24185\)。故对 \(k\ge4\) 及原问题都可采用

\[
 \boxed{\quad 0\le\alpha-\beta_{6+n}
 \le \frac{\alpha}{(\sqrt{24367/182}+n/(6\pi))^2} .\quad}
\]

对有限段问题，式中两侧都使用相应的有限段常数。

\textbf{上界容器也能从同一条逼近路径读出。} 取任一最优万能
\(K\)，在其中选择 \(H_0\)。每一步挑最难的测试，并在 \(K\)
内任选成功摆法形成 \(H_j\)。则 \(H_j\subseteq K\) 且
\(|K|-|H_j|=O(j^{-2})\)。在 \(j=\lfloor n/2\rfloor,\ldots,n-1\)
中，至少有一项 \(D(H_j)=O(n^{-3})\)，因为这些项之和至多是从该段起点到
\(K\) 的面积差。由 \(\tan\theta-\theta\ge\theta^3/3\) 和（双），这时
\(\theta_{H_j}=O(n^{-1})\)，所以 \(I(H_j,D(H_j))\)
是真正万能的容器，面积与 \(|K|\) 相差 \(O(n^{-2})\)。

还可去掉事先知道 \(K\) 的要求。在长度为 \(n\)
的贪心过程中，取末项面积距该过程下确界至多 \(n^{-2}\)
的摆放序列。其末面积至多 \(\alpha+n^{-2}\)，因为在任一最优 \(K\)
内始终有一条可行序列。相同求和论证仍然适用，得到一个面积至多
\(\alpha+O(n^{-2})\) 的共同容器。内外两体共有半径 \(r\)
的圆盘，直径一致有界，嵌套的面积差 \(O(n^{-2})\) 还给出 Hausdorff 距离
\(O(n^{-1})\)。事实上若外体有一点距离内体为
\(d\)，用该点和内圆中垂直于分离方向的直径作三角形，分离线之外的面积至少为
\(rd^2\)
除以外体直径。故近极值子列收敛到最优形状，且从任意最优形状出发都能把该形状作为极限得到。

\subsection{只看相邻两轮就能同时给出上下界}

这里区分两种有限性。一轮只选择一条蚯蚓，但它本身可以有无限多个极点。记限制到至多
\(k\) 段后的逐条值为 \(\beta_n^{(k)}\)。

先说明递推中最优的下一条测试确实存在。在有内点凸体的空间上，\(B_0\)
连续。若 \(B_j\) 连续，计算 \(B_{j+1}\)
时先以零平移给出局部一致的目标上界。因
\(B_j(P)\ge|P|\)，且当前凸包在一个小邻域内含有公共内圆，内层最小化中的平移可统一限制在一个固定紧集。凸包运算连续，取最小、再取最大都保留连续性且能取到极值。归纳即可。

\textbf{相邻两轮的判据。} 对任意 \(n\ge0\)，若能分别证明

\[
 0<\ell\le\beta_n,\qquad \beta_{n+1}\le M,\qquad
 \tan\theta-\theta=\pi(M-\ell)/\ell,\quad 0\le\theta<\pi/2,
\]

则有

\[
 \boxed{\qquad \ell\le\alpha\le \ell\sec^2\theta .\qquad} \tag{邻}
\]

右端同时给出一个实际万能容器的面积上界。这里甚至不必事先知道 \(\alpha\)
的任何上界。对固定段数 \(k\ge2\)，同一命题适用于
\(\beta_n^{(k)},\alpha_k\)。

令测试者按总共 \(n\) 轮的最优策略提问，安放者却按总共 \(n+1\)
轮的最优策略回答，包括安放起始的 \(L,T\)
两条见证。开局最优摆法也可取到，因固定线段后，三角形保证面积有界时直径有界。在第
\(n\) 轮结束时，记当时凸包为 \(H\)。测试者保证
\(A=|H|\ge\beta_n\)，安放者则保留了最后一轮的保证

\[
 A+D(H)=B_1(H)\le\beta_{n+1}.
\]

取真正的共同容器 \(I(H,D(H))\)，记面积为 \(C\)。由（照）反解可知

\[
 M\ge A+D(H)\ge
 F(A,C),\qquad
 F(a,c)=a+\frac{\sqrt{a(c-a)}-a\arccos\sqrt{a/c}}{\pi}
 \quad (0<a\le c).
\]

固定 \(a\) 时，\(F\) 随 \(c\) 严格递增。固定 \(c\) 时，

\[
 \partial_a F=1+
 \frac{\tfrac12\sqrt{(c-a)/a}-\arccos\sqrt{a/c}}{\pi}>
 \frac12 .
\]

所以
\(F(\ell,C)\le F(A,C)\le M=F(\ell,\ell\sec^2\theta)\)，这就证明了（邻）。用精确轮值，立即得到

\[
 \boxed{\quad\beta_n=\beta_{n+1}
 \quad\Longleftrightarrow\quad \beta_n=\alpha.\quad}
\]

即便只是接近相等，令 \(\delta=M-\ell\)，利用
\(\tan\theta-\theta\ge\sin^3\theta/3\)，在 \((3\pi\delta/\ell)^{2/3}<1\)
时也有
\(\alpha\le \ell/(1-(3\pi\delta/\ell)^{2/3})\)。因而相邻两轮的间隙本身就是可检验的误差指标。近似计算时，必须给下一轮的整个安放策略一个上界，只在一条选中的分支上看到新增面积很小并不能代替这个条件。

\subsection{如果有限轮就能取等，临界蚯蚓是否还能全是折线}

\textbf{有限轮取等的后果。} 若对全部路径有
\(\beta_n=\alpha\)，则对任一最优万能容器 \(K\)，至多 \(n\)
条真正全局临界的蚯蚓，加上开局线段和两边折线中的临界者，就能在 \(K\)
中给出整个 \(K\) 的凸包。这里的全局临界指最小容纳倍率
\(\rho_K=1\)，取最小值时允许所有平移、旋转和翻面。

在 \(K\)
里开局，并逐轮选择递推中最优的下一条测试。每次摆放都选最小容纳倍率的摆法。若某条倍率严格小于一，就将它置于以
\(K\) 的内点为中心缩小后的 \(K\)
中。初始线段和两边折线也这样处理，完成后再规范化坐标。递推保证末面积至少为
\(\beta_n\)，包含关系保证至多为 \(\alpha\)。二者相等就迫使末凸包等于
\(K\)。每个极点都属于某条实际路径的像，严格在内部的那些路径可以删去。留下的临界者长度必为一，因为较短者按长度归一后仍须能够放下。

因此，若 \(K\)
不是多边形，有限轮取等就迫使至少一条临界蚯蚓具有非多边形凸包。更强地，若
\(\partial K\)
含有一段正长度的圆弧，选其内部一条闭子弧。弧上各点都是极点，故这条子弧被有限条临界路径的闭像覆盖。有限个相对内部为空的闭集不能覆盖区间，因而至少一条临界路径的像包含一段正长度的同圆圆弧。这里还没有证明原问题有限轮取等，也没有断言每条临界路径都需要弯曲。

\textbf{连摆法都无法避开的接触。}
事实上还能把上面的结论从某个成功摆法强化到全部成功摆法。对每条路径
\(\gamma\) 定义

\[
 F_K(\gamma)=\bigcap_{Q\gamma+t\subseteq K}(Q\gamma+t),
\]

交集取遍所有允许的刚体摆法，括号内是实际路径的像。若
\(\beta_n=\alpha\)，则

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  每个极点 \(x\) 都属于某条临界路径的 \(F_K(\gamma)\)。
\item
  在由极点组成的任意正长度边界弧中，都有一个正长度子弧整个包含在同一条临界路径的
  \(F_K(\gamma)\) 里。
\end{enumerate}

若第一点不成立，安放者从开局起每一次都可选避开 \(x\)
的摆法，末凸包就不可能等于
\(K\)。若第二点不成立，在给定弧内先取一条更小的闭子弧。无论下一条测试是什么，都能选一种摆法使得该闭子弧的内部至少有一点未被路径经过。路径像紧，因而还能留下正长度的更小闭子弧完全避开它。开局的两条见证也依次如此摆放。有限轮后仍有极点从未被经过，再次矛盾。为保留这个避开性质，可以在
\(K\)
的原坐标中作完开局，随后统一变换位置和目标点或目标弧。任何倍率严格小于一的路径都可放入内部，所以这里得到的必是全局临界路径。这个必要条件给出了反向判据。若某条由极点组成的边界弧上，每条路径的这些共同接触点都没有相对内部，就能否定任何有限轮取等。

\textbf{限制段数后可量化。} 任取 \(\alpha_k\) 的一个最优容器 \(K_k\)，记
\(a_m(K_k)\) 为其至多 \(m\)
个顶点的内接多边形最大面积。每次都在其中摆放，给出

\[
 \beta_n^{(k)}\le a_{5+n(k+1)}(K_k).
\]

若 \(\partial K_k\) 上有半径 \(R\)、圆心角 \(0<\theta\le\pi\)
的圆弧，则令 \(m=5+n(k+1)\)，有

\[
 \alpha_k-\beta_n^{(k)}
 \ \ge\ \frac{R^2(m+1)}2
 \left(\frac{\theta}{m+1}-\sin\frac{\theta}{m+1}\right).
\]

最大内接多边形的顶点可以都取在边界，因为固定其余点后，单点增量关于该点凸。再把弧两端加入，弧最多被分成
\(m+1\) 段。每段的弓形都在扩大后多边形之外，面积相加并对 \(x-\sin x\)
用凸性即可。因而对这种固定段数且存在圆弧的情形，上述逐条逼近的
\(n^{-2}\) 误差阶无法再提升。

\textbf{同时控制每条测试的段数。} 取整数 \(m\ge 3\)。任一单位路径凸包
\(S\) 都能由该路径上至多 \(m\) 个实际点的凸包 \(P\) 从内侧逼近，使

\[
 S\subseteq P+\frac{\pi p}{m^2}\mathbb B^2,\qquad
 p=\operatorname{per}(S)\le 2 .
\]

将各方向投影总变差对半圈积分，上界为路径长度的两倍，下界为由投影宽度积分给出的周长。先对周长至多
\(p\) 的内接多边形证明，要求选点全为它的顶点。设
\(\epsilon=\pi p/m^2\)。从一个顶点开始，逐次沿边界取尽可能远的下一个顶点，使中间的边界弧全部落在两端连线的
\(\epsilon\) 邻域内。至多走一圈，末点取回起点。

若共取了 \(N\)
段弧，把除末弧以外的每一段向前多延长一条边。每个延长弧都违反误差要求。记其长为
\(l_i\)、内部顶点处转角之和为 \(\eta_i\)。用两端点线性插值，在弧长 \(t\)
处的误差是两段平均单位切向量之差乘 \(t(l_i-t)/l_i\)，不超过
\(l_i\eta_i/4\)。每条边最多计长两次，每个顶点最多作为内部顶点计角一次。故当
\(N>1\) 时

\[
 2(N-1)\sqrt{\epsilon}
 <\sum_{i=1}^{N-1}\sqrt{l_i\eta_i}
 \le\sqrt{2p\cdot 2\pi},
 \qquad N\le m .
\]

对一般路径，取越来越密的路径采样点所成凸包，所选顶点全是路径上的点。由紧性取极限即可。退化为线段时直接取两端。若只知道周长，且坚持要从多边形的顶点中选择，这个系数渐近不可减小。周长
\(p\) 的正 \(m+1\) 边形必须漏掉一个顶点，沿该顶点的径向检验，误差至少为
\(p\sin(\pi/(m+1))/(m+1)\)，渐近为
\(\pi p/m^2\)。这里的尖锐性针对一般多边形。

按路径上的时间顺序连接所选点，总长至多一。任何能容纳全部 \(m-1\)
段折线的容器加上半径 \(2\pi/m^2\)
的圆盘就能容纳所有单位路径。再用开局三角形的内圆半径 \(r=\sqrt3/12\)
把外扩改成放大，得

\[
 \alpha\le\left(1+\frac{2\pi}{r m^2}\right)^2\alpha_{m-1}.
\]

取 \(m=n\ge7\)，联同（七）给出

\[
 \boxed{\quad
 \frac{1-\bigl(\sqrt{24367/197}+(n-7)/(6\pi)\bigr)^{-2}}
      {(1+2\pi/(rn^2))^2}\,\alpha
 \le\beta_n^{(n-1)}\le\alpha .
 \quad}
\]

因而只用有限维折线，沿每条分支至多 \(5+n^2\) 个顶点标号，也能按
\(O(n^{-2})\)
的面积误差逼近原常数。有限轮、有限段的值可用实闭域量词判定，代价可能极高。该估计只追求统一的收敛阶，不能替代旧稿关于不同取点误差之差的
\(\pi^3/8\) 高阶极限。

\textbf{同一次有限计算给出真正的上下两端。} 仍取 \(k=n-1\)。计算下界
\(\eta_n=\beta_n^{(k)}\)
后，取实现这个值的安放策略。让测试者每步只选择使当前单步代价
\(D_k(H_j)\) 最大的 \(k\)
段测试，其中下标表示限制了测试族。记沿此过程得到的凸包为 \(H_j\)，于是

\[
 |H_n|\le \eta_n,\qquad
 \sum_{j=\lfloor n/2\rfloor}^{n-1} D_k(H_j)
 \le |H_n|-|H_{\lfloor n/2\rfloor}|=O(n^{-2}).
\]

最后一步来自（刻度）的逐步估计，它对每种回答都成立，且不依赖
\(k\)。在这段中选单步代价最小的 \(j\)，有 \(a=D_k(H_j)=O(n^{-3})\)。取
\(P_n=I(H_j,a)\)，则它能容纳所有 \(k\) 段测试，由（照）知
\(|P_n|\le \eta_n+O(n^{-2})\)。关于其中的开局三角形中心，将 \(P_n\) 放大
\(1+44/(7rn^2)\) 倍，记为 \(K_n\)。由
\(\pi<22/7\)，这是原问题的万能容器，满足

\[
 \boxed{\qquad \eta_n\le\alpha\le |K_n|,\qquad |K_n|-\eta_n=O(n^{-2}).\qquad}
\]

这里 \(K_n\) 可取为至多 \(2(5+n(n-1))\) 条边的代数坐标多边形。事实上若
\(H\) 有 \(N\) 条边，\(I(H,a)\) 至多有 \(2N\) 条边。\(a=0\)
时显然。\(a>0\) 时，\(H\) 的每条边所在直线穿过 \(I(H,a)\)
内部，在其边界上留下两个交点。在相邻交点之间，各个正部的符号固定，新增面积等于同一个仿射函数。这个函数在
\(H\) 上非正，在所论边界段上等于
\(a>0\)，故非常值，该边界段是一条直线段。又 \(H_j\) 至多有 \(5+jn\)
个顶点，故得上述边数界。有限段、有限轮的极值条件均可写成实闭域公式，逐次可选代数坐标的最优测试和最优回答，新增面积的分段仿射系数也都是代数数。此处只需要沿实际经过的分支求解，不要求预先写出所有历史上的最优策略。这给出了同时返回下界与外容器的有限算法，边数界不代表算法的运行时间。

\subsection{给定原有凸包后，再放一条指定弦究竟要多大面积}

这里得到一个精确的平面扩容公式。它适用于任意有内点的紧凸体 \(H\)。定义

\[
 E_H(d)=\min\{|K|:K\supseteq H,\ d\in K-K\},\qquad
 \psi_H(x)=2\bigl(|\operatorname{conv}(H\cup\{x\})|-|H|\bigr).
\]

容器 \(K\) 均取紧凸体。向量 \(d\)
的长度和方向已定，线段的中心可任意平移。则

\[
 \boxed{\quad 2(E_H(d)-|H|)=
 \min_{p-q=d}\{\psi_H(p)+\psi_H(q)\} .\quad} \tag{弦}
\]

特别地，\(E_H\) 关于 \(d\) 是偶凸函数。若 \(H\) 是多边形，取外法向
\(n_i\)、边长 \(\ell_i\)、预算 \(b_i=h_H(n_i)\)，则

\[
 \psi_H(x)=\sum_i\ell_i(x\cdot n_i-b_i)_+ .
\]

因此（弦）右侧是一个线性规划。原来凸包加两个点的面积增量通常不能对两个点分别相加。这里是平移取到最优才保证了这个等式。

\textbf{证明。} 对一般 \(H\) 先有

\[
 \psi_H(x)=\int (x\cdot n-h_H(n))_+\,dS_H(n).
\]

对多边形，这是逐个可见边加三角形。对一般凸体可用多边形逼近及表面积测度的弱收敛。因此
\(\psi_H\) 为凸函数。\(H\) 含有一个固定圆盘，所以 \(\psi_H\)
在无穷远处至少线性增长，右侧最小值取到。

先设 \(H\) 光滑且处处正曲率。\(d\in H-H\) 时已经取等，以下设
\(d\notin H-H\)，取（弦）右侧的一个最小点对 \(p,q\)。记

\[
 V_x=\{n:x\cdot n>h_H(n)\},\qquad
 g(x)=\nabla\psi_H(x)=\int_{V_x}n\,dS_H(n).
\]

这里可直接求导，因为对固定 \(x\)，取等的法向集为零测集。自由平移给出
\(g(p)+g(q)=0\)。两个向量均非零，否则由凸性两点都在 \(H\) 中。写
\(g(p)=s u\)，其中 \(s>0\)，\(u\) 为单位向量。

以 \(u\) 为竖直向上方向。从外点 \(p\) 向 \(H\)
引两条切线。沿逆时针可见弧积分外法向，所得向量就是两个切点间的有向弦顺时针转九十度。故两切点在同一水平线上，相距
\(s\)，可见弧为上侧的弧。记两切点的高度为 \(t_+\)。同理 \(q\)
的两切点形成长度也为 \(s\) 的下侧水平弦，其高度为 \(t_-\)。

为什么 \(t_->t_+\) 不可能？将水平截面写为 \([l(y),r(y)]\)，宽度
\(b(y)=r(y)-l(y)\) 为凹函数。上面两条切线相交于弦的上方，因而

\[
 b'(t_+)=-s/(u\cdot p-t_+)<0.
\]

下面两条切线相交于弦的下方，同理 \(b'(t_-)>0\)。于是
\(t_-<t_+\)。特别地，两个可见法向集 \(V_p,V_q\) 不交。

线段 \([p,q]\) 必与 \(H\) 相交。否则严格分离给出同时可见的一条法向。故将
\(p,q\) 都添入的凸包等于分别添入所成两个凸包的并。在含 \(p,q\)
的凸组合中，用 \([p,q]\cap H\) 中一点消掉至少一个端点即可验证。两凸包在
\(H\) 外也不可能相交，否则将交点与 \(H\)
分离，同样会给出同时可见的法向。因此此摆法的面积增量确为
\(\frac12(\psi_H(p)+\psi_H(q))\)。

还须排除别的平移取得更小面积。若 \(K\supseteq H\) 含
\(p+a,q+a\)，由混合面积单调性与可见集不交得

\[
 \begin{aligned}
 2(|K|-|H|)&\ge \int(h_K-h_H)\,dS_H\\
 &\ge \int_{V_p}((p+a)\cdot n-h_H(n))\,dS_H(n)\\
 &\qquad+\int_{V_q}((q+a)\cdot n-h_H(n))\,dS_H(n)\\
 &=\psi_H(p)+\psi_H(q)+a\cdot(g(p)+g(q)).
 \end{aligned}
\]

最后的平移项恰好消掉。

一般情形取有正曲率的光滑凸体 \(H_m\subseteq H\) 依 Hausdorff 距离逼近
\(H\)。例如先平滑支撑函数，加半径趋于零的小圆盘，然后关于内点略缩。两端的极小化都连续。具体地，左侧等于在
\(p-q=d\) 下最小化
\(|\operatorname{conv}(H\cup\{p,q\})|\)，右侧则为两个单点增量的最小和。近似凸体含有公共小圆盘，使两种极小化只需在固定紧集上进行。在该紧集上，凸包与面积连续，目标函数一致收敛。于是（弦）成立。偶性来自交换端点，凸性来自对两点的联合凸优化。

\subsection{从不同方向分别可行，到同一条弦可行}

对面积预算 \(A\ge |H|\) 记

\[
 R_A(H)=\bigcup_{\substack{K\supseteq H\\|K|\le A}}(K-K).
\]

根据（弦），这个并集恰好是凸函数 \(E_H\)
的闭下水平集。它还是有界的，因为 \(H\) 内的固定圆盘和面积上界控制所有
\(K\) 的直径。记 \(w_u(K)\) 为 \(K\) 沿单位向量 \(u\) 的投影宽度，令

\[
 M_H(u,W)=\min\{|K|: K\supseteq H,\ w_u(K)\ge W\}.
\]

则

\[
 \boxed{E_H(d)=\sup_{|u|=1} M_H(u,|u\cdot d|).} \tag{投影}
\]

确实，右边不超过 \(A\) 当且仅当对每个 \(u\) 都有
\(|u\cdot d|\le h_{R_A(H)}(u)\)，由闭凸性这又等价于
\(d\in R_A(H)\)。这里每个投影条件最开始都可以用不同的扩容方案，取遍投影后却保证有一个共同的凸包容得下一整条指定弦。这条结论仅针对给定的一条弦。要求多个不同向量同时属于同一个
\(K-K\) 仍需共同性检验。

\subsection{只看截面就能算出每一个投影代价}

取 \(e\perp u\) 为水平单位向量，\(B\) 为 \(H\) 中最长水平弦的长度。记

\[
 H_s=\{x:x+[0,s]e\subseteq H\},\qquad
 q(s)=w_u(H_s),\quad 0\le s\le B .
\]

\(q(s)\) 是所有水平宽度至少为 \(s\) 的截面所跨的高度。它非增且凹。事实上
\(H_{(1-t)s+tr}\) 包含 \((1-t)H_s+tH_r\)。由依水平宽度分层积分，

\[
 \int_0^B q(s)\,ds=|H|.
\]

于是有精确公式

\[
 \boxed{ M_H(u,W)=\max_{0\le s\le B}
 \left\{\int_s^B q(t)\,dt+\frac{s}{2}\bigl(W+q(s)\bigr)\right\}. } \tag{截面}
\]

\textbf{下界。} 对任何可行的 \(K\)，同样定义 \(q_K\)。有
\(q_K\ge q\)，且 \(q_K(0)\ge W\)。在区间 \([0,s]\) 上用连接
\((0,W),(s,q(s))\) 的直线作下界，之后直接用 \(q\)，积分即得。

\textbf{上界。} 若 \(W\le w_u(H)\)，取 \(K=H\) 并用 \(s=0\) 即可。先设
\(H\) 光滑且处处正曲率，\(W>w_u(H)\)。在 \(u\cdot(p-q)\ge W\) 下最小化
\(\psi_H(p)+\psi_H(q)\)。由（弦），其最小值就是
\(2(M_H(u,W)-|H|)\)。约束必取等，否则两个单点梯度都为零。沿超平面求导，再看向可行方向的单侧导数，得
\(g(p)=s u,\ g(q)=-s u\)，\(s>0\)。前一证明给出的上下两弦长度同为
\(s\)，且 \(t_+-t_-=q(s)\)。

新凸包在 \([t_-,t_+]\) 中的截面不变，外面的两部分分别是底长
\(s\)、顶点为 \(p,q\) 的三角形。原带内的面积为
\(\int_s^B q(t)\,dt+s q(s)\)，两三角形的面积和为
\(s(W-q(s))/2\)。相加就是（截面）右边对应 \(s\) 的值。一般 \(H\)
仍由上述内部光滑逼近得到。对 \(H_m\) 的右边不超过对 \(H\)
的右边，因为每根弦都保留。左边由共同内圆和有界面积所给的紧性收敛到
\(M_H(u,W)\)，所以取等结论保留。最大值存在也可由 \(q\)
在闭定义区间上的上半连续性看出。

\textbf{有限计算。} 多边形的水平截面宽度 \(b(y)\)
是分段仿射凹函数。由其水平集得到的 \(q\)
也分段仿射，分点可在各顶点高度处的 \(b(y)\) 值中找到，另加 \(0,B\)。在
\(q\)
的某个仿射区间上，（截面）右边的二次项恰好消掉，只要检查这些分点即可。

\textbf{一个低面积分支的局部排除。} 取程序
\texttt{certificate/Secant.py} 中按十进制有理数定义的十八点凸包
\(H\)，顶点按逆时针从 \(P_0\) 起编号。它来自搜索过程的一个试探凸包。令
\(e\) 平行 \(P_4-P_3\)。对任意 \(K\supseteq H\)，只要该法向宽度至少
\(0.4382076\)，精确有理计算给出

\[
 0.24199909<|H|<0.242,\qquad
 |K|>0.24237430923267 .
\]

计算以 \(v=P_4-P_3\)，将每点换成 \((v\cdot x,\det(v,x))\)
两个坐标。此时所有分点都是有理数，面积扩大 \(|v|^2\) 倍。宽度要求中的
\(0.4382076|v|\)
用整数平方根向下包围。此局部结论不能代替全局树检验。它显示即使一份试探凸包的面积已经很接近目标，只需再补一个适当方向的宽度条件，就能严格排除整族包含它的容器。

\subsection{同一十八边形的一步压力，精确到两千万分之一以内}

对于上面同一个
\(H\)，沿（压）寻找下一条最有效的测试，得到一条有理坐标的三段折线

\[
 S=U(a,b,c),\qquad
 10^{13}(a,b,c)=(1830925084625,1617999999838,1687645320112).
\]

这里只对这条指定见证验证最小代价，不要求它在全体折线里取到最大。由
\texttt{certificate/Pressure.py} 复核得到

\[
 \boxed{\quad
 0.24277004<|H|+D(H,S)<0.24277006.
 \quad}
\]

相比只加宽度，单独的这条三段测试已经给出更大的必要扩容量。要使判定有效，必须在每个角区间上都满足平衡，不能只用若干采样角度。

对边用顺着逆时针边界的边向量顺时针转九十度作为法向
\(n_i\)，这样它的长度就是该原子的容量。将 \(H\) 和 \(QS\)
的边合在一起，（压）内层变为

\[
 \max\sum_i z_i\bigl(h_{QS}(n_i)-h_H(n_i)\bigr),\qquad
 0\le z_i\le1,\quad \sum_i z_i n_i=0.
\]

折线轴对称，旋转一圈即可。每象限用 \(t\in[0,1]\) 的
\((1-t^2,2t)/(1+t^2)\)
参数化并二分。在一个参数小区间里，先试定一批系数为一，余下除两个待定项外全为零。两个待定项用克拉默法则从平衡方程求出，是关于
\(t\) 的有理函数。若稍有越界，可将全部系数换成
\((z_i+\eta)/(1+2\eta)\)，\(\eta\ge0\)。因为法向总和为零，此举严格保持平衡。

区间两端为 \(t_0,t_1\) 时，令
\(t=t_0 X+t_1Y\)，\(X,Y\ge0\)，\(X+Y=1\)。清掉旋转的正分母后，法向用齐次二次式表示，两个待定项的分子与分母为四次式。检查分母同号，并把
\(\eta\)
取到使全部容量约束逐系数非负。旧边上的支撑差可用新折线的任一个指定顶点作下界。新边上的支撑差是对旧顶点取最小，各个单项式系数分别取最小仍给出下界。最后把压力与目标之差通分，验证六次齐次式所有系数严格为正。共用
\(50\) 个闭角区间，最大二分深度为 \(14\)。

上界则只需一个有理摆法。程序分别用（增）以及排序后直接求凸包的面积计算，要求两份整数结果完全相同。这是一次对单步真实代价的双边检验。它不改变前面已对全体容器证明的数字。

\section{第 24
篇 两条逼近路线共用的曲率积分}

在一条路上，我们允许越来越多条支撑线。在另一条路上，每次看过前面的摆法，再加一条最难放的蚯蚓。本篇说明，支配两个误差的可以是同一个形状量。以下渐近结论均允许最优体不唯一，边界可以有角点。

\subsection{1 结论}

对平面凸体 \(H\) 记 \[
 \Omega(H)=\int_{\partial H}\kappa^{1/3}\,ds,\qquad
 C(H)=\frac{\Omega(H)^3}{24|H|}.
\] \(\kappa\) 是沿弧长转向测度的绝对连续部分的密度。\(\Omega\)
是平面仿射周长，角点转角和奇异连续转向不直接计入积分。记 \(P_m(H)\)
为至多 \(m\) 边外包多边形的面积下确界。沿用逐条递推一篇的
\(I(H,a)\)，即向 \(H\) 增加一个点使凸包面积增加不超过 \(a\)
时，该点的全部可能位置。

\textbf{固定形状的两个精确极限。} 令 \(x=a/|H|\)。有 \[
 \boxed{\lim_{m\to\infty} m^2\left(\frac{P_m(H)}{|H|}-1\right)=C(H),} \tag{65}
\] \[
 \boxed{\lim_{x\downarrow0}
 \frac{|I(H,x|H|)|/|H|-1}{x^{2/3}}=(27C(H))^{1/3}.} \tag{66}
\] 以下需要的是更强的单侧版本。即使左边的 \(H\) 同时沿任意序列趋于
\(K\)，两式的上极限仍不超过右侧在 \(K\)
的值。不能单靠固定体的极限交换两重极限。

\textbf{全局结论。} 记所有最优体上 \(C\) 的下、上确界为
\(C_-,C_+\)。分别取至多 \(m\) 个方向的上、下界
\(u_m,b_m\)，以及逐条递推的下界 \(\beta_n\)，则 \[
 \boxed{\begin{aligned}
 \limsup_m m^2(u_m/\alpha-1)&\le C_-,\\
 \limsup_m m^2(u_m/b_m-1)&\le C_+,\\
 \limsup_n n^2(1-\beta_n/\alpha)&\le108\,C_+,\\
 0\le C_-\le C_+&\le 3(.8583)^2<2.211 .
 \end{aligned}} \tag{67}
\] 故第三行不超过
\(238.684\)。逐条递推一篇的直接估计有显式有限轮保证，而这里的改进是渐近的。只要有一个最优体的转向纯奇异，\(u_m-\alpha=o(m^{-2})\)。若所有最优体都如此，连
\(u_m-b_m\) 和 \(\alpha-\beta_n\)
也分别是相应的衰减小量。反过来，若其中后一组任一归一化误差上极限为正，则至少一个最优体必须有正的仿射周长。这给出了从逼近误差反推最优形状的检验。没有由此断定上极限为正。

这里给出所需平面证明，以便核查随形状变化的步骤。两个固定体极限涉及经典的多边形逼近与照明体理论，本篇不对这些经典公式主张首创。

\subsection{2 从斜率分布读出仿射周长}

在边界局部的普通直角坐标中，设下边界为凸函数 \(y=g(x)\)。记 \(\mu=g''\)
为非负测度，\(k=d\mu_{\rm ac}/dx\)。由图像的速度与曲率公式，该段仿射周长恰为
\(\int k^{1/3}dx\)。只需在单调函数 \(g'\)
可微的几乎处处计算。若用仿射坐标，回到原平面还须乘坐标变换行列式绝对值的三分之一次方，这也可由
\(|\det(r',r'')|^{1/3}\) 直接计算。

取第一篇的任意三个正张成法向和相应的紧外接三角形 \(T\)。对第 \(i\)
个角取 \[
 z=\lambda_j-\lambda_k,\qquad y=\lambda_k,\qquad
 g_i(z)=\sup_{0\le u\le1}(f_i(u)-uz).
\] 在 \([-b_i,a_i]\) 上，\(g_i\)
恰为该角的下边界。区间外继续用此公式，便是斜率 \(-1,0\) 的两条直线。令
\(\mu_i\) 为将 \([0,1]\) 上的 Lebesgue 测度通过 \(Y_i=f'_i\)
推出的概率测度。则 \[
 g_i''=\mu_i .
\] 事实上 \(g_i\) 在 \(z\) 处的右导数为
\(-|\{u:Y_i(u)>z\}|\)，由上确界的最小取等参数即得。端点原子也已包括。设
\(k_i\) 为 \(\mu_i\) 的绝对连续密度，则 \[
 \Omega(H)=(2|T|)^{1/3}\sum_i\int_{-1}^1 k_i(z)^{1/3}\,dz. \tag{68}
\] 三角形的接触直段在此没有贡献。若
\(H_r\to H\)，固定三条外法向，紧外接三角形随之收敛。三个凹函数一致收敛，在极限可微点上，利用左右割线夹住导数可得
\(Y_{i,r}\to Y_i\) 几乎处处。因此各斜率分布弱收敛。

本篇反复使用如下初等事实。对有界区间上的有限正测度
\(\mu\)，取网长趋于零的区间分割，内部端点避开原子，便有 \[
 \sum_J |J|^{2/3}\mu(J)^{1/3}\ \longrightarrow\ \int k^{1/3}. \tag{69}
\]
将每格上的平均密度取三分之一次方。这些函数由测度微分定理几乎处处收敛，且三次方积分一致有界，故一致可积。也可直接先把密度用连续函数作
\(L^1\) 逼近，再把奇异质量的一个大紧子集盖在总长度任意小的开集内，用
Hölder 控制。由 Hölder，每个分割和都从上控制积分。结合
(68)，这还证明仿射周长上半连续。

\subsection{3 平方误差的精确首项}

允许在三份斜率区间上总共放置 \(m\)
个实数，每个属于其中一份区间，每份至少一个。以 \(\mu_i\)
为权，将该份斜率舍入到所属最近实数，三份积分平方误差的最小和记作
\(e_m\)。由第一篇的 (3)， \[
 |T|e_{m+3}\le P_m(H)-|H|\le |T|e_m. \tag{70}
\] 确实，每份分成 \(k_i'\) 个格子，在原参数 \(u\) 上只需要至多
\(k_i'-1\)
条新支撑线，另加最初三条。用格内均值只会更好。反之，对任何外包多边形先收紧各条线再加三条初始线，至多得到
\(m+3\) 个格子。格子上的常数若再允许改成最近值，误差也只会减小。

对三份分布先各取固定的粗分割。宽为 \(L\) 的区间 \(J\) 中放 \(h\ge3\)
个点，以步长 \(L/(h-2)\)
随机平移等距格点，保留内点并加两个端点。预期积分平方误差不超过 \[
 \frac{L^2\mu_i(J)}{12(h-2)^2}.
\]
这是因为舍入到整条无限网格的平均平方误差即步长平方的十二分之一，而越界时取端点只会更近。按
\(|J|^{2/3}\mu_i(J)^{1/3}\)
的比例分配剩余点，每格预留三个名额再取整。这里的权重可使用当前分布。固定分割的所有权重在弱收敛下收敛，余项只损失固定个数的名额。由
(69)，沿变动的 \(H_m\to H\)， \[
 \limsup_m m^2 e_m(H_m)\le
 \frac1{12}\left(\sum_i\int k_i^{1/3}\right)^3 .
\]

固定体的反向如下。由 Lusin 定理，对每份密度取紧集
\(E_i\)，使密度在其上有界连续，使丢掉的 \(\int k_i^{1/3}\)
任意小。在一份区间的每一粗格 \(J\) 中，取
\(b_J=\min_{E_i\cap J} k_i\)，空集时取零。设最近点划分把 \(J\) 分为
\(h_J\) 块。长度为 \(l\) 的任意可测子集到任意定点的积分平方距离都至少为
\(l^3/12\)，比较以该点为中心的区间即可。因此误差至少为 \[
 \frac1{12}\sum_J\frac{b_J|J\cap E_i|^3}{h_J^2}
 \ge\frac{(\sum_J b_J^{1/3}|J\cap E_i|)^3}
 {12(m+\#\{J\})^2}.
\] 求和遍及三份。先让 \(m\) 增大，再缩小粗网长，最后放回丢掉的质量。结合
(68)、(70) 得 (65) 及其变动体上界。

对面积最优体，取极大反射三角形。沿用第六篇 (20)、(21) 的函数
\(g\)、中位数 \(q_i\) 及面积比 \(\rho\)。在每份分布的支撑区间内应用
Hölder， \[
 \left(\sum_i\int k_i^{1/3}\right)^3
 \le\left(\sum_i\int g(z-q_i)\,d\mu_i(z)\right)
 \left(\sum_i\int_{-b_i}^{a_i}\frac{dz}{\sqrt{g(z-q_i)}}\right)^2
 \le \rho(6\cdot .8583)^2.
\] 于是 \(C(H)\le3(.8583)^2\)。这里就用到了偏离中心对称的定量下界。

\subsection{4 单点扩容的局部不等式}

在普通直角坐标的一个下边界图像上，记 \(H\) 的下边界为 \(g\)，\(I(H,a)\)
的下边界为 \(g-d\)。两者在所用横坐标区间都有定义，\(d\ge0\)。对于 \(x\)
和 \(x\pm b\)，将 \((x,g(x)-d(x))\) 分别连到
\((x\pm b,g(x\pm b))\)。两线下方无需计入，线上方到旧下边界之间的面积至多为
\(a\)。即使局部线段落在旧边界之上，带符号的积分仍是下界。因此 \[
 b d(x)\le a+\frac b2(g(x-b)+g(x+b))+b g(x)
             -\int_{x-b}^{x+b}g(u)\,du .
\] 右侧去掉 \(a\) 后，对折点函数 \((x-r)_+\) 直接计算，可写成 \[
 \int \frac{|x-r|(b-|x-r|)_+}{2}\,d\mu(r),\qquad \mu=g''.
\] 核的全积分为 \(b^3/6\)。对任意子区间 \(J\) 得 \[
 \boxed{\int_J d(x)\,dx\le
 \frac{|J|a}{b}+\frac{b^2}{6}\mu(J+[-b,b]).} \tag{71}
\]
只要求右侧涉及的横坐标均在图像内部。曲率没有上界，甚至在某点有正的转角原子时，这个不等式仍成立。

令 \(H_j\to H,\ a_j\downarrow0\)。则
\(I(H_j,a_j)\to H\)，因为公共内圆保证一致有界，任一极限点加到 \(H\)
上都不会增加面积。将原点取在 \(H\)
内部。可用有限条从原点发出的射线将环带分成小扇区。每个小扇区都取向内的纵轴，使极限边界在稍大区间内是一个下边界图像，斜率有界。这里可以直接取扇区的中线为向外的负纵轴。事实上，若内外同心半径为
\(r,R\)，边界点的每个单位外法向与该处径向的内积至少为
\(r/R\)。缩小扇区便得到统一的图像余地。对充分大的 \(j\)
同一选取对两个变化的凸体都有效。

固定扇区的极限弧在横轴上的投影为
\(J_0\)。将它两端各放宽任意小的固定长度，仍在图像内部。该扇区内新增面积至多是放宽区间上
\(d_j\)
的积分。因为新增点都一致靠近该极限弧，且在此邻域两体内部都朝上。反过来，两端各缩短一个固定小长度后，两图之间的全部竖段都落在该扇区。极限图像在所用紧区间上的一致收敛由凸性及
Hausdorff 收敛得到，故 \(g_j''\) 在内部局部弱收敛到 \(\mu=g''\)。

对放宽区间的任一固定小格 \(J\)，端点避开 \(\mu\) 的原子。在 (71) 中取
\(b=v a_j^{1/3}\)，先令 \(j\to\infty\)，再对 \(v>0\)
取下确界。由闭集上界， \[
 \limsup_j a_j^{-2/3}\int_J d_j
 \le\inf_{v>0}\left(\frac{|J|}{v}+\frac{v^2\mu(J)}6\right)
 =\frac{3^{2/3}}2 |J|^{2/3}\mu(J)^{1/3}.
\] 当 \(\mu(J)=0\) 时让 \(v\) 趋于无穷即可。由 (69)
细分，再将放宽量送到零，对扇区求和得到 \[
 \limsup_j\frac{|I(H_j,a_j)|-|H_j|}{a_j^{2/3}}
       \le \frac{3^{2/3}}2\Omega(H). \tag{72}
\] 端点处即使有原子，细分后也不贡献主项。

\subsection{5 固定体的反向}

在 \(g'\) 可微且 \(k=g''(0)>0\) 之处，平移并减去切线，使
\(g(0)=g'(0)=0\)。减切线是行列式为一的剪切，不改变所考察的竖直距离和面积。将
\((0,-d)\) 加到 \(H\) 后的面积增量由逐条一篇的单点公式给出， \[
 \frac12\int(d+g(x)-xg'(x))_+\,dx
 \ \sim\ \frac{2\sqrt2}{3\sqrt k}\,d^{3/2}.
\]
这里只需在原点的小邻域积分。原点外法向唯一，且该法向的支撑点唯一，后者由正二阶项保证。故其他固定远处的支撑线与原点有统一余量。图像上的外法向乘弧长为
\((g',-1)dx\)，即给出被积式。在几乎处处成立的
\(g(x)-xg'(x)=-kx^2/2+o(x^2)\) 中，用 \(k\pm\varepsilon\)
的两个抛物线夹住积分即可。

于是该点 \(d/a^{2/3}\) 趋于
\(3^{2/3}k^{1/3}/2\)，因为扩容体的下端点恰使增量等于 \(a\)。在 \(k=0\)
处只需用非负性。对缩短的扇区投影用 Fatou 引理，再恢复整个扇区，得到 (72)
的固定体反向。改用相对面积即为 (66)。

\subsection{6 把局部积分带回两条递推}

对任一最优体 \(K\)，\(u_m\le P_m(K)\)，故 (65) 立即给出 (67) 第一行。对
\(b_m\) 取离下确界至多 \(m^{-3}\) 的可行体
\(H_m\)。由第六篇末的紧性，每一列都可在平移后取极限为最优体的子列。\(H_m\)
的任一紧外包至多 \(m\) 边形都万能，因此 \(u_m\le P_m(H_m)\)。应用 (65)
的变动体上界即得第二行。这里同一次误差就控制了上下两端之差。

设
\(\Delta_n=\beta_{n+1}-\beta_n\)。若某一步为零，则相邻轮判据已经给出合并。以下设
\(\Delta_n>0\)。可以选到一个紧凸包 \(H_n\)，同时有 \[
 \beta_n\le |H_n|\le |H_n|+D(H_n)\le\beta_{n+1}.
\] 这里 \(D\) 是将下一条最难路径放进来所需的最小新增面积。取开局使
\(B_{n+1}(H_0)=\beta_{n+1}\)。每一步，先用较小下标的递推选一条路径，再按较大下标的递推选这条路径的摆法。这样沿一条分支，下标逐步减少的相邻两项分别不降、不升。第一次比较从
\(B_n(H_0),B_{n+1}(H_0)\) 开始，最后到
\(B_0(H_n),B_1(H_n)\)。具体地，若本步两项是 \(B_l,B_{l+1}\)，就取定义
\(B_l\) 的外层极大者和定义 \(B_{l+1}\)
中针对该路径的内层极小者。各次极值用逐条一篇的紧性，也可取任意精度后取极限。

由于 \(\beta_n\uparrow\alpha\)，\(D(H_n)\le\Delta_n\to0\)。每个
\(I(H_n,D(H_n))\) 都万能，且 \(H_n\)
具有固定内圆和有界直径。因此任一子列经适当平移再取子列后，这两个体趋于同一个最优体。置
\[
 e_n=1-\beta_n/\alpha,\qquad \delta_n=e_n-e_{n+1}.
\] 由 (66) 的变动体上界、\(|H_n|-\beta_n\le\Delta_n\)， \[
 e_n\le\delta_n+\big((27C_+)^{1/3}+o(1)\big)\delta_n^{2/3}. \tag{73}
\] 若 \(M>(27C_+)^{1/3}\)，充分大时便有
\(\delta_n\ge(e_n/M)^{3/2}\)，从而 \[
 e_{n+1}^{-1/2}-e_n^{-1/2}
 \ge\frac{\delta_n}{2 e_n^{3/2}}
 \ge \frac1{2M^{3/2}}.
\] 求和并让 \(M\) 递减至端点，得到 (67) 第三行，即使 \(C_+=0\) 也成立。

\textbf{怎样理解这个共同量。} 固定形状时，最优外包的主项是
\(C\)，允许单点向外增容时，主项的立方是
\(27C\)。由此得到两个全局误差的上限。没有证得两条误差都用尽了同一最优形状的曲率。特别是，若逐条策略可以跳过某些局部最坏的扩容，(73)
就可能严格。这一层松弛仍须和共同朝向的取等条件一起研究。

\section{第 25
篇 给定不对称度时，仿射周长可以多大}

上一节的形状量 \(C(H)=\Omega(H)^3/(24|H|)\)
还可以精确优化。这里只使用不对称度一条信息。在 \(3/2\le s(H)<2\)
时，取等形状由六段椭圆弧组成。最后再从内接方向估计逐条递推，给出固定段数时误差阶的判据。

\subsection{1 锐界和适用范围}

\textbf{定理。} 对任意有内点的平面凸体 \(H\)，若
\(3/2\le s=s(H)\le2\)，则 \[
 \boxed{C(H)\le \mathcal C(s):=
 3\arccos^2\!\left(\frac{s^2-s+1}{4s-s^2-1}\right).} \tag{74}
\] 角度用弧度。对每个这样的
\(s\)，等号体存在且在可逆仿射变换下唯一。\(s=2\)
时它是三角形。右端严格递减，因为分式的导数为
\(3(s^2-1)/(4s-s^2-1)^2\)。因此把条件放宽为
\(s(H)\ge s_0\ge3/2\)，最大值恰为 \(\mathcal C(s_0)\)。

取 \(s_0=307/200\)，得到 \[
 \boxed{C_+<\mathcal C(307/200)
       =3\arccos^2(24283/37117)
       \simeq 2.206609426013.} \tag{75}
\] 由 (17)，每个最优万能体都满足严格的
\(s(H)>307/200\)。最优体族平移归一后紧，\(C\) 由 (68)、(69)
上半连续，因而上确界取到。这说明 (75)
中的不等号是严格的。右侧解决的是只指定不对称度的极值问题。它给出 (67)
第三行的新上限
\(108\,\mathcal C(307/200)<238.314\)，没有断定六弧取等体通过了蚯蚓检验。

\subsection{2 用中位数吸收长区间的误差}

取 \(H\) 的任一极大反射切三角形 \(T\)，沿用 (20)、(68) 的
\(Y_i,\mu_i,k_i,q_i,a_i,b_i\)。其中 \(q_i\) 是 \(f_i\) 在 \(1/2\)
处的任一上梯度，记 \[
 r=\frac{2-s}3,\qquad Q=\sum_i q_i^2,\qquad \rho=|H|/|T|.
\] 有 \(\sum_i\mathbb E|Y_i-q_i|=3r\)。当 \(s=2\) 时三个 \(f_i\)
都在中点为零，凹性迫使它们恒为零，故 \(H=T\)。以下 \(0<r\le1/6\)。

本节重新选择 (20) 的两个参数， \[
 \begin{aligned}
 c&=\frac{(1-r)(1-3r)}{6r(1-2r)}
    =\frac{s^2-1}{2(2-s)(2s-1)},\\
 a&=\frac13-2rc=\frac{r(2-3r)}{3(1-2r)},\\
 g(x)&=a+2c|x|-x^2,\qquad
 F(x)=\int_0^x\frac{dt}{\sqrt{g(t)}}\quad (x\ge0).
 \end{aligned}
\] 这里 \(c\) 随 \(s\) 递增，\(c\ge5/8\)。由
\(a_i,b_i\le 1/s\)、\(|q_i|\le 2-s\)，只用到
\(0\le x\le7/6\)，整个区间上 \(g>0\)。与 (20) 相同的计算给出精确式 \[
 \sum_i\int g(z-q_i)\,d\mu_i(z)
 =3a+6cr-\mathcal E(f)-Q=\rho-Q.
\] 令 \(B=6F(1/2)\)，\(S=\sum_i(F(a_i-q_i)+F(b_i+q_i))\)。由 Hölder， \[
 12\rho\,C(H)=\left(\sum_i\int k_i^{1/3}\right)^3
 \le(\rho-Q)S^2 . \tag{76}
\] 下面证明右端不超过 \(\rho B^2\)。难处在于 \(F\)
在长区间上未必位于中点切线之下。

写 \(L=1/2\)，\(\ell(x)=F(L)+(x-L)F'(L)\)。在 \([0,2c-L]\)
与所用区间的交上，\(F(x)\le\ell(x)\)，且仅在 \(L\) 取等。这是因为
\(g(x)-g(L)=(x-L)(2c-L-x)\)。若 \(2c-L\ge7/6\)，由 \(\sum(a_i+b_i)\le3\)
就有 \(S\le B\)。

其余情形 \(c<5/6\)。在 \(3/4\le x\le7/6\) 上有 \[
 F'(x)-F'(L)\le2(x-3/4).
\] 确实，差值为正处，\(g(x)<g(L)\)。由 \(g(x)=1/3+2c(x-r)-x^2\)，随
\(s\) 增大，\(g(x)\) 的增速不小于
\(g(L)\)，后者为正。因此正差只会减小，取 \(s=3/2\) 即可。此时
\(a=1/8,\ c=5/8\)，\(F'\) 凸，在 \(3/4\) 处等于 \(F'(L)=\sqrt2\)，在
\(7/6\) 处等于 \(3/\sqrt2\)。用两点间的弦即得。积分得到 \[
 F(x)\le\ell(x)+(x-3/4)_+^2 .
\] 每一对 \(a_i-q_i,b_i+q_i\) 的和至多 \(2/s\le4/3\)，故至多一项超过
\(3/4\)。由于 \(a_i,b_i\le2/3\)，这对的额外代价至多 \(q_i^2\)，于是
\(S\le B+Q\)。此时 \(g(L)<1\) 且 \(g\) 在 \([0,L]\) 递增，故
\(B>3\)。函数 \((\rho-Q)(B+Q)^2\) 在 \(Q\ge0\) 上严格递减，因为
\(2\rho<B\)。两种情形合起来给出 \[
 C(H)\le B^2/12=3F(L)^2 .
\]

由 \(g(L)=a(1-2r)^2/(4r^2)\)，原函数用反正弦计算可得 \[
 \begin{aligned}
 F(L)&=\arcsin\frac{c}{\sqrt{a+c^2}}
       -\arcsin\frac{c-L}{\sqrt{a+c^2}},\\
 \cos F(L)&=\frac{\sqrt{a g(L)}+c(c-L)}{a+c^2}
 =\frac{1-3r+3r^2}{1-3r^2}
 =\frac{s^2-s+1}{4s-s^2-1}.
 \end{aligned}
\] 由于 \(0<F(L)<\pi/2\)，这就证明 (74)。数值 (75) 可用
\(\cos(.8576342316732)\) 和 \(\cos(.8576342316733)\)
夹住该有理数。余弦取到二十次项并用下一项控制余量即可。

\subsection{3 构造取等体并核对全部反射方向}

取等必须有 \(Q=0\)，且中点切线在所有半长上取等，故 \(a_i=b_i=L\)。在
(76) 中取等还要求三份分布都没有奇异部分，因为 \(g\) 严格为正。Hölder
的取等条件和概率归一化又要求它们共用同一密度 \[
 \boxed{
 p(z)=\frac{g(z)^{-3/2}}{\int_{-L}^L g(y)^{-3/2}\,dy},
 \qquad -L\le z\le L .} \tag{77}
\] 单调性唯一确定了三个斜率函数，故一旦给定 \(T\)，取等体至多一个。

反过来，取任一三角形，令 \(Y(u)\) 由 \(\int_{Y(u)}^L p(z)\,dz=u\)
确定，取三份相同的
\(f(u)=\int_0^u Y(v)\,dv\)。由对称性，\(f(0)=f(1)=0\)、\(f(1-u)=f(u)\)，两个半长均为
\(L\)。重构定理给出凸体，三边中点都在内。所需的一次矩恰为 \[
 \frac{\int_0^L x g(x)^{-3/2}\,dx}{\int_0^L g(x)^{-3/2}\,dx}=r .
\] 分子、分母的原函数分别是 \((a+cx)/((a+c^2)\sqrt{g(x)})\) 和
\((x-c)/((a+c^2)\sqrt{g(x)})\)，代入 \(g(L)\) 即得。因此
\(f(L)=r/2\)，三角形给出的反射比为 \(2-3r=s\)。

还须验证其他方向不会给出更大的反射比。以三角形重心为反射中心。每个方向经正倍数、平移常数及坐标置换可以写为
\(u\lambda_j+(1-u)\lambda_k\)，其中 \(0\le u\le L\)。其最小值是
\(f(u)\)，最大值为 \[
 M(u)=1-u-(2-3u)f\left(\frac{1-2u}{2-3u}\right).
\] 这由 \(\sum\lambda_i=1\) 直接得到。重心处的值是 \(1/3\)，故只要证明
\[
 \Psi(u)=M(u)+s f(u)-(1+s)/3\le0 .
\] 在 \(0\) 处，\(\Psi=\Psi'=0\)。设 \(v=(1-2u)/(2-3u)\)。在
\(0\le u\le1/3\)，有 \(u\le v\le L\)。由于 \(p\) 在 \([0,L]\)
递减，\(f''(u)=-1/p(Y(u))\) 在 \([0,L]\) 递增且为负。因此 \[
 \Psi''(u)=s f''(u)-\frac{f''(v)}{(2-3u)^3}<0 .
\] 在 \(1/3\le u\le L\)，直接有 \(\Psi(u)\le r-u+sr/2<0\)，因为
\(r\le1/6\) 且
\(s<2\)。这就证明所选三角形确为极大反射三角形，构造体的不对称度恰为
\(s\)。由 (77) 和前节各步取等，它达到 (74)。

最后，在 (68) 的坐标中，\(g_i''(z)=p(z)\)。在 \(z\)
的正、负两个半段上，\(\sqrt{g(z)}\) 的二阶导数都是
\(-(a+c^2)g(z)^{-3/2}\)。所以每一半的下边界都是仿射函数减去
\(\sqrt{g(z)}\)
的正倍数，给出一段椭圆弧。三个角共六段。改变外接三角形只相当于对全体作同一个可逆仿射变换。

\subsection{4 同一个量给出内接极限}

记 \(a_m(H)\) 为 \(H\) 内至多 \(m\) 个点的凸包的最大面积。外包极限 (65)
有如下内接对应式， \[
 \boxed{\lim_{m\to\infty}m^2\left(1-\frac{a_m(H)}{|H|}\right)=2C(H).} \tag{78}
\] 固定体的内接渐近同样是经典公式。这里用 (69)
给出平面论证，保留对奇异转向的处理。

可以要求所有顶点在边界上。事实上，取一个有内点的候选多边形，从它的内点沿顶点方向延长到
\(\partial H\)，新点的凸包仍含该内点，故含原多边形。按边界次序连线即可。沿用
(71)
的有限图像划分，将各段弧的两个端点也指定为顶点。这样至多增加固定个数的顶点，求极限时用前后两个下标夹逼就能去掉这个要求。

对一个下边界凸图像 \(g\)，记 \(\mu=g''\)。把一段 \(I=[a,b]\)
换成连接端点的弦，少掉的面积恰为 \[
 \frac12\int_I(x-a)(b-x)\,d\mu(x).
\]
只须先对折点函数核对，再积分。总面积差等于各弦与原弧间的面积之和。即使端点有原子，核在端点的值也为零。

对每段图像取固定粗分割。在一个长为 \(L_J\) 的粗格 \(J\) 内，以步长
\(L_J/h\)
随机平移等距网格，并加入两端点。任一点到左右相邻格点的距离乘积的期望，在整条实线的网格中为
\(L_J^2/(6h^2)\)，用端点截短后只会减小。于是该粗格的预期缺额至多为
\(L_J^2\mu(J)/(12h^2)\)。如 (70)
之后的分配，预留每格两个名额，将余下名额按 \(L_J^{2/3}\mu(J)^{1/3}\)
的比例分配，向下取整再加一作为 \(h\)。每格至多 \(h+1\) 个小区间。由
(69)，得到 \[
 \limsup_m m^2(|H|-a_m(H))\le\Omega(H)^3/12.
\]
这里各图像的粗格一起分配，坐标都是普通正交坐标。若所有粗格的质量都为零，则图像全是直段，补入分点后缺额已经为零。

反向仍取 (70) 之后的 Lusin 紧集，在每段图像记为 \(E\)。令 \(b_J\) 为
\(E\cap J\)
上绝对连续密度的最小值，空集取零。把粗分割端点补入给定多边形，这只会减小缺额。对于粗格内的一小段
\(I=[a,b]\)，记 \(l=|E\cap I|\)，\(v(x)=|E\cap[a,x]|\)。则 \[
 \int_{E\cap I}(x-a)(b-x)\,dx
 \ge\int_{E\cap I}v(x)(l-v(x))\,dx
 =\int_0^l y(l-y)\,dy=l^3/6 .
\] 若 \(J\) 内有 \(h_J\) 个小区间，由三次方凸性，该格的缺额至少为
\(b_J|E\cap J|^3/(12h_J^2)\)。把所有图像的粗格合在一起，\(\sum_J h_J\le m+O(1)\)，这里固定了粗分割。用
Hölder 后细分粗格，再放回丢掉的密度，得到下极限至少
\(\Omega(H)^3/12\)。这证明 (78)。

\subsection{5 固定段数时，逐条误差有一个双向判据}

固定整数 \(k\ge2\)，仍记 \(\alpha_k\) 为容纳全部至多 \(k\)
段折线的最小面积，\(\beta_n^{(k)}\) 为对应的逐条递推值。令 \[
 C_{+,k}=\max\{C(H):H\text{ 是该问题的面积最优体}\}.
\]
开局的两段折线给出固定内圆。由面积上界和紧性，最优体存在且归一后组成紧集，上半连续性保证右侧的最大值取到。此处不要求这些最优体满足
(17)。

\textbf{定理。} 有 \[
 \boxed{
 \frac{2C_{+,k}}{(k+1)^2}
 \le\liminf_n n^2\left(1-\frac{\beta_n^{(k)}}{\alpha_k}\right)
 \le\limsup_n n^2\left(1-\frac{\beta_n^{(k)}}{\alpha_k}\right)
 \le108\,C_{+,k}.} \tag{79}
\] 上界沿用 (73)。固定 \(k\) 时的递推仍有相邻轮判据和
\(\beta_n^{(k)}\uparrow\alpha_k\)，其余步骤只用 (66)
的变动体上界及最优体族的紧性。

对下界，选任一最优体 \(H\)。开局及每轮都可以在 \(H\)
中回答。开局线段与两段折线一共至多五个顶点，此后每轮至多添入 \(k+1\)
个。由逐条递推中的内接比较， \[
 \beta_n^{(k)}\le a_{5+n(k+1)}(H).
\] 代入 (78) 并在全部最优体上取最大值，即得 (79)。

因此固定 \(k\)
后，\textbf{只要有一个最优体的弧长转向含有非零绝对连续部分，逐条余差就恰为
\(n^{-2}\) 阶}。若全部最优体的转向都是纯奇异的，则余差为
\(o(n^{-2})\)。这包括全体最优体都是多边形的情形，也允许有无限多个极点。左端估计用了每轮新增顶点数的统一上界，不能直接推广到每轮允许任意可求长曲线的原问题。

\subsection{6 近取等时，形状和全部极大反射方向一起稳定}

固定 \(3/2\le s<2\)。设 \(s(H)=s\) 且
\(C(H)\ge(1-\varepsilon)\mathcal C(s)\)，\(0<\varepsilon<1/2\)。将任一极大反射切三角形用仿射变换送到边长一的等边三角形。在这套坐标中记六弧取等体为
\(H_s\)，三个边外法向为 \(n_i\)，全体极大反射法向为
\(\mathcal A(H)\)。则 \[
 \boxed{d_{\rm H}(H,H_s)+\max_{u\in\mathcal A(H)}
 \min_i\angle(u,n_i)=O_s(\sqrt\varepsilon).} \tag{80}
\]

沿用 (76) 的记号。由 \(S\le B\) 或 \(S\le B+Q,\ B>3\)，有 \[
 Q\le3\rho\varepsilon,\qquad S\ge B\sqrt{1-\varepsilon}.
\] 后一种情形用 \((1-Q/\rho)(1+Q/B)^2\le1-Q/(3\rho)\) 即可。六个半长
\(x=a_i-q_i,b_i+q_i\) 中，\(x\le3/4\) 各项的切线余量 \(\ell(x)-F(x)\)
之和至多 \(B-S+Q\)。在 \([0,3/4]\) 上，此余量至少为某个正数乘
\((x-L)^2\)，因为 \(F''(L)<0\) 且其他点严格。若 \(x>3/4\)，则
\(x-L\le3|q_i|\)，由 \(a_i,b_i\le2/3\) 即得。所以
\(a_i,b_i=L+O_s(\sqrt\varepsilon)\)。

把三份斜率区间视为不交的并，在第 \(i\) 份上分别定义两个概率的分量 \[
 dP=\frac{g(z-q_i)}{\rho-Q}\,d\mu_i(z),\qquad
 dR=\frac{\mathbf1_{[-b_i,a_i]}(z)}{S\sqrt{g(z-q_i)}}\,dz .
\] 以下混合积分对任一公共支配测度取密度。由 (76) 和 Hölder， \[
 1-\varepsilon\le
 \frac{12\rho C(H)}{(\rho-Q)S^2}
 =\left(\int (dP)^{1/3}(dR)^{2/3}\right)^3
 \le\left(\int\sqrt{dP\,dR}\right)^2 .
\] 故 \(\int|dP-dR|\le2\sqrt\varepsilon\)，只须对两密度平方根之差与和用
Cauchy 不等式。因 \(g\) 在所用范围有正下界，\(g^{-3/2}\) 是 Lipschitz
函数，移去 \(q_i\) 并把区间端点复原到 \(\pm L\) 的总变差代价为
\(O_s(\sqrt\varepsilon)\)。利用各份 \(\mu_i\) 的质量为一，得到
\(\int|d\mu_i-p(z)dz|=O_s(\sqrt\varepsilon)\)，其中 \(p\) 在区间外补零。

由 (77) 中 \(p\) 在 \([-L,L]\)
上有正下界，比较分布函数的单调逆，并用刚才的端点界，得
\(\|Y_i-Y\|_\infty=O_s(\sqrt\varepsilon)\)，取本质上确界即可。故三个
\(f_i\) 与 \(f\)
的函数值和一阶导数同时有此误差。每个单位方向的支撑值由某个 \(f_i\)
的值乘以绝对值至多二的系数再作平移得到，故形状距离的结论成立。

最后对 \(U=u\lambda_j+(1-u)\lambda_k\)，\(0\le u\le L\)，记 \[
 D_H(u)=\max_H U+s\min_H U-u m_j-(1-u)m_k,
 \qquad m_i=1-2f_i(L).
\] 由 (9)，\(D_H\le0\) 且 \(D_H(0)=0\)。极大反射方向对应 \(-U\)
的线性部分，此时取等。沿用上面求 \(M\) 的公式，只须按指标次序把 \(f\)
换成相应的 \(f_i\) 或 \(f_i(1-\cdot)\)，故
\(\|D_H'-\Psi'\|_\infty=O_s(\sqrt\varepsilon)\)。由 \(\Psi''(0)<0\)
和其余点的严格负值，有 \(\Psi(u)\le-c_s u^2\)，其中
\(c_s>0\)。从零积分即得
\(D_H(u)\le-c_su^2+O_s(u\sqrt\varepsilon)\)。取等要求
\(u=O_s(\sqrt\varepsilon)\)，这就控制了全部极大反射方向。此处的角度取在同一套仿射坐标中。

固定上述三角形时，形状距离中 \(1/2\) 的指数不能再提高。取非零光滑函数
\(h\) 关于 \(L\) 对称，支撑在 \((1/5,2/5)\cup(3/5,4/5)\) 内，把三份
\(f\) 一齐改为 \(f+t h\)。充分小的正负 \(t\) 都保留严格凹性，且 \(\Psi\)
在零附近不变，在余下紧区间仍严格为负，故不对称度不变。面积与仿射周长都关于
\(t\) 二次连续可微，后者可在各段用 \(\int(-f''-t h'')^{2/3}\)
计算，另乘固定坐标因子。因 \(t=0\) 是极大点，\(C\) 的亏损为
\(O_s(t^2)\)，而某一支撑值改变了一个非零常数乘 \(t\)。

\subsection{7 六段椭圆弧为什么仍然不够}

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{73}
\tightlist
\item
  的全部等号体，即使允许任意可逆仿射变换，成为万能容器时的面积也必须\textbf{严格大于
  \(.246\)}。若只要求容纳所有三段折线，面积仍须严格大于
  \(.245\)。这里包括 \(s=2\) 的三角形端点。
\end{enumerate}

先给出一个适用于其他形状的支撑不等式。令 \(3/2\le v\le2\)， \[
 \theta(v)=\arccos\frac{v^2-v+1}{4v-v^2-1},\qquad
 \Phi(v)=\frac{v\theta(v)}{2\sin\theta(v)},\qquad
 \chi=\frac{1+v}{3},
\] 在 \(v=2\) 取 \(\Phi=1\)。对任意三角形 \(T\)，记 \[
 T_\chi=\{X\in T:\lambda_i(X)\le\chi\quad(i=1,2,3)\}.
\] \textbf{必要条件。} 若 \(K\subseteq T_\chi\) 且 \(K\) 万能，则 \[
 \boxed{|T|\Phi(v)>.246.}
\] 若只要求 \(K\) 容纳全部三段折线，右端可换成 \(.245\)。不要求 \(T\)
是极大反射三角形。对给定的外接三角形，直接取
\(\chi=\max(5/6,m_1,m_2,m_3)\) 就有一条可用的检验。

为见此式怎样排除等号体，取 (77) 的形状及其原三角形，令 \(v=s\)。它有
\(m_i=1-r=\chi\)。由 \(Z=\int_{-L}^L g^{-3/2}\)、\(\sqrt{a g(L)}=s/6\)
和前面计算 \(F(L)\) 的公式， \[
 Z=\frac{2\sin F(L)}{\sqrt{a g(L)}},\qquad
 \rho=3\int g\,p=6F(L)/Z=\Phi(s).
\] 这就把左侧变成了等号体自身的面积。对其他形状，切勿把 \(\Phi(s)\)
当作其实际面积比。

\subsubsection{两种面积门槛和三角形端点共用的检验}

设 \((A,W)\) 分别为 \((.246,.438925)\) 或
\((.245,.433)\)。前一行的宽度由第 23 稿见证给出，后一行只用边长 \(1/2\)
的等边三角形。反设 \(|T|\Phi(v)\le A\)，关于重心扩大
\(T\)，可设恰好取等，\(T_\chi\) 只会变大。把最长边沿横轴放置，三个顶点为
\[
 (0,0),\qquad (d,0),\qquad (p d,h),\qquad
 0\le p\le1/2,\qquad h=\frac{2A}{d\Phi(v)} .
\] 有 \(d\chi\ge1\) 和 \(h\chi\ge W\)。确实，\(T_\chi\)
内任意两点的三项重心坐标差之和为零，每项绝对值至多
\(\chi\)，所以正部和至多 \(\chi\)。两点之差便是 \(T\) 内两点的差乘不超过
\(\chi\) 的数，给出直径上界 \(d\chi\)。竖向宽度至多 \(h\chi\)。又
\(\Phi(v)\ge v/2\)，故 \[
 1\le d\le \frac{2A\chi}{W\Phi(v)}
 \le\frac{2A}{W}\frac{10}{9}<\frac32 .
\]

对一条转好但尚未平移的折线，记顶点为 \((x_i,y_i)\)。置
\(A_1=1/d,\ B_1=p/h,\ V_1=1/h\)。若能放入 \(T_\chi\)，则对所有 \(i,j,k\)
有 \[
 A_1(x_i-x_j)-B_1(y_i-y_j)+V_1(y_i-y_k)
 \le
 \begin{cases}
 1,&i,j,k\text{ 两两不同},\\
 \chi,&\text{至少两个指标相同}.
 \end{cases}
\] 因为左端等于
\(1-\lambda_0(i)-\lambda_1(j)-\lambda_2(k)\)，平移项完全相消，三项坐标均非负。任意两指标相同时又等于同一项坐标在两个点之差。这里临时按所列三个顶点编号
\(0,1,2\)。

程序 \textbf{SharpNo.cjs} 前两轮用六条见证，编号沿用四边形一篇。编号
\(0\) 为两段等腰折线，\(1,31,48,5\) 为三段同侧形，\(21\)
为三段异侧形，各自重新验证长度。三个参数盒从
\([3/2,2]\times[1,3/2]\times[0,1/2]\) 出发，以 \(2^{-20}\)
为格，二分最长维。先由直径或宽度排除，再寻找一条对全部朝向都违反上述必要式的见证。角度处理同
(63)，轴对称形状查整周，中心对称的异侧形两种手性各查半周。每个小转角区间的两端用同一组指标，以整数重查最不利的三个系数端点、正号与平方比较，并检查各段首尾相接。允许一律使用右端
\(1\)，只有两个指标确实相同时才允许使用较小的 \(\chi\)。

唯一新的数值函数用下式包围。令 \(t=1-\cos\theta(v)\)，则
\(0\le t\le4/11\)，并且 \[
 \frac{\theta(v)}{\sin\theta(v)}
 =\int_0^1\frac{dx}{1-2t x(1-x)}
 =\sum_{j=0}^\infty \frac{(2t)^j(j!)^2}{(2j+1)!}.
\] 第一式用 \(2x-1\) 换元，第二式逐项积分。相邻项比为
\(t(j+1)/(2j+3)\)，取前八项，余量至多为下一项的两倍。此函数随 \(v\)
递减。各项按 \(2^{-40}\) 向下取整，上界再补足取整误差。将其与 \(v/2\)
分别取端点相乘，即可包围 \(\Phi\)。

最后单独检查 \(v=2\)，即 \(T_\chi=T\)，此时
\(\Phi(2)=1\)。仍用相同的初始 \(d,p\) 区间，取
\((A,W)=(.250875,.433)\)，上面的 \(d<3/2\) 仍然成立。增加编号 \(11\)
的同侧三段见证，其他步骤不变。

\begingroup\small\begin{longtable}[]{@{}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1429}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1429}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1429}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1429}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1429}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1429}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1429}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedleft
\(v\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(A\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
节点
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
最大深度
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
直径或宽度排除叶
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
见证排除叶
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
复查的转角小段
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\([3/2,2]\) & \(.246\) & 20813 & 29 & 4139 & 6268 & 125450 \\
\([3/2,2]\) & \(.245\) & 7927 & 23 & 1402 & 2562 & 48017 \\
\(2\) & \(.250875\) & 953 & 25 & 2 & 475 & 9709 \\
\end{longtable}\endgroup

最后一行给出独立结论，\textbf{任何能容纳全部三段折线的三角形面积都严格大于
\(.250875\)}。对面积不超过 \(.243674\) 的万能体
\(H\)，取任一极大反射切三角形 \(T\)。由 (10)， \[
 \frac{2(s-1)}s\le\frac{|H|}{|T|}
 <\frac{.243674}{.250875}.
\] 结合 (17)，就把不对称度从两端夹住， \[
 \boxed{1.535<s(H)<\frac{.501750}{.501750-.243674}<1.944195.}
\]

还可得到一个统一的严格间隙。所有面积不超过 \(.243674\)
的万能体平移归一后构成紧集，\(s\)
在此连续，因为有内点凸体的收敛可由从同一内点出发的 \(1\pm o(1)\)
倍位似夹住。在刚才的不对称度范围内，\(C(H)/\mathcal C(s(H))\)
上半连续并取到最大值。由六弧体的排除，此最大值严格小于一。即存在统一的
\(\eta>0\) 使 \[
 C(H)\le(1-\eta)\mathcal C(s(H)).
\] 这里没有用紧性估算 \(\eta\) 的数值。前面 \(.246\) 和 \(.245\)
则是对整类支撑外框直接核验的有限面积门槛。

\section{第 26
篇 有限轮取等会把曲率中心限制在有限集内}

这里把逐条递推的强制接触与 (57) 结合起来。沿最优体 \(K\)
的边界按逆时针弧长 \(s\) 参数化，记位置为 \(p\)，单位切向为
\(T\)，外法向为 \(N=-JT\)。把转角测度分为 \[
                  d\theta=\kappa\,ds+\sigma+\sum_j a_j\delta_{s_j},
\] 其中 \(\sigma\) 为奇异连续部分。在 \(N\) 可微且
\(N'=\kappa T,\ 0<\kappa<\infty\) 的正则点定义曲率中心
\(O(p)=p-N(p)/\kappa(p)\)，这些点记作 \(B_+\)。取一个承载 \(\sigma\)
的弧长零集 \(B_s\)，删去所有角点、直边及直边端点，并从 \(B_+\) 中删去
\(B_s\)。这不改变各自的有效测度。再取 \(B_0\) 为 \(B_s\)
之外法向可微、曲率为零的正则极点。以下测度无原子且集中在极点上， \[
 B=B_+\cup B_0\cup B_s,\qquad \nu=ds|_{B_+\cup B_0}+\sigma,\qquad
 Z(p)=\begin{cases}O(p)&p\in B_+,\\p&p\in B_0\cup B_s.\end{cases}
\]

\textbf{定理。} 若有某个有限的 \(n\) 使
\(\beta_n=\alpha\)，则每个最优体都有以下性质。 \[
 \boxed{\sigma=0,\quad |B_0|_1=0,\quad \exists\text{ 有限集 }F_K,\quad
       O(p)\in F_K\ \text{在 }B_+\text{ 上弧长几乎处处成立。}} \tag{81}
\] 用 \(F_K\) 表示有限中心集仅限于本篇，不表示前面定义的强制点集。这里
\(|\cdot|_1\)
是弧长。若该体只有有限多个角点或只有有限条极大直边，包括没有角点的情形，则整个边界都由有限条直段与圆弧组成。只要某个最优体整体正则
\(C^2\)，就必有 \[
               \boxed{\beta_n<\beta_{n+1}<\alpha\qquad(n\ge0).} \tag{82}
\]
一段圆弧有正仿射周长，却只给中心测度一个原子。这个区别决定了为什么需要另一个几何量。

\subsection{1 非零刚体速度的切向接触}

设 \(V(p)=b+\omega Jp\) 不恒为零。令
\(D=\{p\in B:N(p)\cdot V(p)=0\}\)。则 \(\nu|_D\) 在 \(Z\)
下的像测度至多集中于一个点。

在 \(B_+\) 上，沿零集的非孤立点求导得到 \(0=\kappa T\cdot V-\omega\)。若
\(\omega=0\)，则 \(b\) 同时垂直于 \(N,T\)，矛盾。若 \(\omega\ne0\)，令
\(V=\omega J(p-c)\)，便有 \(V=(\omega/\kappa)T\)，所以
\(Z(p)=c\)。孤立点是可数的。

在 \(B_0\) 上，同样求导给出
\(\omega=0\)。此时只可能涉及两条平行支撑线上的至多四个极点，故对测度没有贡献。

在 \(B_s\) 上，用弧长加累计转角作参数 \(m\)，在跳角对应的间隔中令 \(p\)
不动、法向匀速转过该角。于是 \(p,N\) 都对 \(m\) 为 Lipschitz
函数。\(s,\theta\) 单调且相加就是 \(m\)，对应 \(B_s\) 的参数集在 \(s\)
轴上的像为零测集，故其上几乎处处 \(s'_m=0,\theta'_m=1\)，进而
\(p'_m=0,N'_m=T\)。去掉跳角间隔后，参数长度对应于 \(ds+d\theta\)
的连续部分，这由对任意弧区间扣掉跳跃长度直接得到。在零集上求导遂得
\(T\cdot V=0\)，从而 \(V(p)=0\)。非零速度场至多有一个零点，而 \(\sigma\)
没有原子。

\subsection{2 有限摆法的临界路径}

设一条临界路径在 \(K\) 中只有 \(M\)
个不同的成功刚体运动。\textbf{它在任一摆法下实际经过的 \(B\) 上，\(Z\)
按 \(\nu\) 几乎处处至多取 \(M\) 个不同的值。}

固定其中任一摆法，将其作为路径本身。以单位速 \(\gamma(t)\)
记这条路径，\(U=\gamma'\)。在 (57)
中，对每个刚性类型只保留一个至多四点的组。对每个非刚性类型，固定一个非零允许速度
\(V_l\)，都写在这条路径的坐标中。由逐接触非正及总功为零，来自该类型的每个正权接触
\((t,u)\) 均满足 \[
 u\cdot V_l(\gamma(t))=0 .
\] 令 \(D_l\)
为存在这样一个接触法向的时刻集合，允许不出现在实际混合中。接触对紧，故这些集合闭。(57)
表明在有限多个刚性时刻和所有 \(D_l\) 的并之外，\(DU\)
为零，路径在补集的每个开区间上都是直线段。直线与极点集至多有两个交点，所以这部分只覆盖可数个点。

还要留意，时刻集合为零测集不意味着它的像具有零 \(\sigma\) 测度。这里
\(U\)
有界变差，左右迹都是单位向量，除可数多个跳点外两迹相同。由积分表示，路径在每个这样的内时刻都可微且速度为一。因而只须另删去可数多个点。

在这样的剩余时刻，若 \(\gamma(t)\in B\) 且
\(t\in D_l\)，路径在相应拉回容器中，故 \(u\cdot U(t)=0\)。同一路径在
\(K\) 中，故
\(N(\gamma(t))\cdot U(t)=0\)。两个法向平行，不必判别正负号。因而
\(N(\gamma(t))\cdot V_l(\gamma(t))=0\)。每种类型至多给出一个中心，第 1
节即证断言。

\subsection{3 面对一列路径的统一选取}

称 \(E\subset B\) 有无限多个中心，是指把限制到 \(E\) 的 \(\nu\)
推到中心平面后，所得测度不集中于有限集。这一定义不受改动零测集的影响。下面都取可测集，允许把它换成等测度的
Borel 子集。

\textbf{选摆法引理。} 设 \(E\) 有无限多个中心，给任意一列允许放入 \(K\)
的单位路径 \(\Gamma_j\)。只要 \(K\) 万能，沿某个子列就能从 \(E\)
删去有限多个完整的中心纤维，得到固定的 \(E'\)，使可选取的摆法满足 \[
                       \nu(E'\cap g_j\Gamma_j)\longrightarrow0 .
\]

把路径的起点归零，记所有成功摆法的集合为
\(G_j\subset O(2)\times K\)。如果有无限多次可以放入内部，结论显然。其余都按临界路径处理。分两种情形。

\textbf{个数一致有界。} 若子列上
\(|G_j|\le M\)，每条任取一个成功摆法。第 2
节的证明中，每个非刚性类型贡献至多一个中心，刚性类型只留下有限个时刻。因此每份覆盖在
\(E\) 上除去零测集只涉及至多 \(M\)
个中心。非原子处的单个中心没有质量。对中心测度的原子逐一枚举，取对角子列，使每个原子是否在这份至多
\(M\) 个中心的清单中最终稳定。删掉最终保留的至多 \(M\)
个原子对应的纤维，余下可覆盖质量趋于零，因为原子质量之和有限。

\textbf{个数无界。} 取子列后，可以在第 \(j\) 项中选出 \(j\)
个同手性的互异成功摆法 \(g_{j,1},\ldots,g_{j,j}\)，使任意 \(k<l\)
的相对运动 \(g_{j,l}g_{j,k}^{-1}\)
一致趋于恒等，用平移长度与小转角绝对值之和归一化后，速度场一致趋于同一个非零的
\(V\)。

为此，先按紧性用有限多个直径小于 \(1/j\)
的同性分支小盒覆盖运动参数。在某一盒内选取很多互异摆法，事先编号。每对按编号由小到大取相对运动，把归一化的
\((b,\theta)/(|b|+|\theta|)\) 按落在哪个直径小于 \(1/j\)
的有限分块里着色。由有限 Ramsey 定理可以选出 \(j\)
个顶点，使所有边同色。这里每个 \(j\)
所需的有限门槛可以预先指定，因为是在无界序列上取子列。这一步也可直接证明，反复取一个点并保留它同色邻点中最大的一类，若有
\(r\) 色，起点数足够大即可得到 \(r(j-1)+1\) 个依次选出的点，其中至少
\(j\) 个保留时用了同一色。最后对颜色对应的归一化向量再取收敛子列。

从 \(E\) 中删去 \(V\) 唯一可能的转动中心所对应的纤维，平移时不删，仍记作
\(E'\)。令 \(L_{j,k}=E'\cap g_{j,k}\Gamma_j\)。则 \[
                 \max_{k<l}\nu(L_{j,k}\cap L_{j,l})\longrightarrow0.
\] 确实，如果 \(p\) 是两份覆盖的共同点，令 \(A=g_{j,l}g_{j,k}^{-1}\)，则
\(Ap,A^{-1}p\) 都在 \(K\) 内。以 \(p\)
处的支撑线检验二者，除以相对运动量，得
\(|N(p)\cdot V(p)|\le o(1)\)，误差对所有这些点一致。由第 1 节，\(E'\)
上该内积的零集为零测集，故得结论。

把 \(j\) 个指示函数平均，记平均值为 \(f_j\)。展开平方， \[
 \int_{E'} f_j^2\,d\nu\le \nu(E')/j+\max_{k<l}\nu(L_{j,k}\cap L_{j,l})=o(1).
\] 故由 Cauchy
不等式，平均覆盖质量趋于零，至少可选出一份达到要求。引理证毕。

\subsection{4 有限次归纳}

对任何还含无限多个中心的 \(E\) 和任意固定的提问次数 \(d\)，存在一个正数
\(\epsilon(E,d)\)，使得面对每一种自适应提问策略，都可逐步回答，在 \(K\)
中留下至少 \(\epsilon(E,d)\) 的 \(E\) 质量未被实际路径覆盖。\(d=0\)
时直接成立。否则若结论失败，取一列无论怎样回答都能把剩余质量压到趋零的策略。对它们提出的首条路径用选摆法引理，在固定的
\(E'\) 上首轮只覆盖 \(o(1)\)。针对每个后续策略应用 \(d-1\)
的归纳假设，后续回答可以在 \(E'\) 上漏掉至少
\(\epsilon(E',d-1)\)。加回第一步仍有正的统一余量，矛盾。这里每个后续策略都已固定此前的回答，允许完全不同。

若 \(Z_\#\nu\) 不集中在有限集，令
\(E=B,d=n+2\)，两次开局也计入。取每轮外层极大都达到的策略，开局规范化时一起移动
\(K\) 和 \(E\)。末凸包必漏掉一个极点，故严格包含于 \(K\)
且面积更小，与取等矛盾。因此 \(Z_\#\nu\) 集中于有限集。在
\(B_s\cup B_0\) 上 \(Z\) 为恒等，\(\nu\) 不含原子，故 \(\sigma=0\) 且
\(B_0\) 弧长为零。由此得到 (81)。

\subsection{5 从有限中心到有限圆弧与直段}

若只有有限多个角点，切开这些点，转角在每个开段上绝对连续。设
\(F_K=\{c_1,\ldots,c_m\}\)。若
\(m=0\)，余下全是直段。否则再用法向平行于某一差 \(c_i-c_j\)
的有限个方向切分。对每个这样的方向，先单独取出相应的支撑面，可能是点或直段。因凸性，每个方向只产生一面。在余下每个开段内，\(c_i\cdot T\)
的严格次序固定。

记 \(Z_i=\{s:(p-c_i)\cdot T=0\}\)，它们相对闭且两两不交。由
(81)，正曲率点几乎处处在其并集内。在补集的每个开区间，\(\kappa=0\)
几乎处处，利用转角绝对连续知它是直线段。若该区间的两端在
\(Z_i,Z_j\)，则沿此段的常切向有 \[
                c_j\cdot T-c_i\cdot T=\text{该段长度}>0.
\]
因此穿过一个空隙，指标必向固定次序的更高处移动。为排除无穷次切换，先取任意紧子区间，其中不同标签的闭集距离为正，故标签只可能有限次切换。每次切换之间必有上述空隙，且同一标签不能隔一段空隙再次出现。因此任一紧子区间上总共至多有
\(m\) 段标签，进而整个开段也如此。在 \(Z_i\) 的连续区间内，\(|p-c_i|^2\)
导数恒零，故其非退化部分是真圆弧。这就得到有限拼接结论，特别适用于正则
\(C^1\) 边界。

若边界有正则 \(C^2\) 的连通弧，在 \(\kappa>0\) 的开集上 \(O\) 连续。(81)
迫使 \(O\)
在每个连通分量恒定，因而半径、正曲率恒定。由曲率连续性，该分量不可能在原弧内部终止于曲率零点。因此即使别处的角点数未知，该弧也只能是直段或一段圆弧。若整体正则
\(C^2\)，闭合边界不可能是直线，圆盘又违反
\(s>1.535\)，结合相邻轮判据即得 (82)。

这里没有预设最优体有有限多个角点，也没有证明 \(\beta_n\)
必然在某一步等于 \(\alpha\)。两种限制可以分别检验。

\subsection{6 直边有限、角点数未知时}

在去掉直边后的各段上，几乎每个点都在 \(B_+\)
中。因为法向由单调转角决定，几乎处处可微，(81) 又排除了 \(B_0\)
的弧长。若这类开段非空，则中心集非空。在第 5
节的特殊方向上重新切分，法向若落在角点的法锥内，便在该角点切开。再切掉
\(p=c_i\)
的点。每个开段内各中心的切向投影仍有固定的严格次序，即使经过角点也不改变，因为跳过的全部方向都已纳入切分。

弧长几乎处处 \(p-c_i=rN\)，其中
\(r>0\)。在任意一点的左、右，分别有一个稳定的标签。确实，沿某一侧趋近的法向有极限，只有一个中心能落在该极限法线上，否则法向平行于两个中心之差。由标签有限，锁定了这一侧充分近处几乎所有标签。在光滑点两侧相同。在角点
\(p\)，设从 \(i\) 转到 \(j\)，两侧极限为 \[
 p-c_i=r_-N_-,\qquad p-c_j=r_+N_+,\qquad r_\pm>0.
\] 记转角 \(0<\Delta\theta<\pi\)，有 \[
                  (c_j-c_i)\cdot T_-=-r_+\sin\Delta\theta<0.
\]
因此每次切换，标签严格下降。各点两侧都有稳定标签，在紧子区间内只能切换有限次，总数不超过
\(m-1\)。同一界适用于开段。每段上 \(|p-c_i|^2\)
绝对连续且导数几乎处处为零，仍是真圆弧。故直边有限也能推出有限拼接，包括严格凸的情况。两种证明的方向相反，直段使标签上升，角点使标签下降。若两者都无穷，尚不能靠单调性终止。

\subsection{7 零弧长的极点也有一个限制}

取 \(X\) 为外法向唯一的极点全体。若 \(\beta_n=\alpha\) 在有限步成立，则
\[
 \boxed{\text{除去至多可数个点，所有 }p\in X\text{ 的法线都经过同一个有限集中的某一点。}} \tag{83}
\] 对非零刚体速度 \(V\) 记
\(P_V=\{p\in X:N(p)\cdot V(p)=0\}\)。纯平移只涉及两条平行支撑线上的至多四个极点。转动对应法线经过转动中心。两不同中心的集合交集至多两点，因为相应点落在两个中心的连线上。

先在 \(X\) 上放任意有限无原子测度 \(\lambda\)。重做第 2 至 4
节。有限摆法时，第 2
节排除的例外时刻和直线段覆盖的极点合计至多可数，故覆盖按 \(\lambda\)
集中于至多 \(M\) 个 \(P_V\)。正 \(\lambda\)
质量的转动中心至多可数，因为相应集合两两交集零测。对角取子列时只用这份可数清单。在无界摆法数的情形，删去同色子列的极限速度
\(V\) 对应的整个 \(P_V\)，余下的同覆测度照样趋零。因此若 \(\lambda\)
不集中于任何有限多个 \(P_V\) 的并，每次删去有限个仍保留这一性质，第 4
节的有限次归纳将产生矛盾。

这里 \(X\) 是边界中的 \(G_\delta\)
集。角点至多可数，非极点可写成可数多个闭集的并，例如用两端点距离至少
\(1/j\) 的体内线段的中点表示。法向在 \(X\) 上连续，故 \(P_V\) 在 \(X\)
内相对闭。若有无穷多个各自不可数的中心集合，从中取可数无穷多个，在第
\(j\) 个上选一个无原子概率，以 \(2^{-j}\)
加权相加。不同集合交集有限，这个测度不可能集中于有限个，矛盾。若只有有限个不可数的中心集合，但删去它们后仍不可数，在余集上取无原子概率同样矛盾。

上述集合都是 \(G_\delta\)
集。在任一不可数的这类集合上可以取无原子概率。直接做法是写成开集的可数交，在每一层取两个闭包互不相交且直径趋零的相对开小球，闭包还须落在此前所有开集内，每个小球仍与目标集有不可数交。这样的两个中心总能找到，因为可数拓扑基保证不具有这一性质的点至多可数。二叉分支极限点均在目标集内，把公平二进制序列的概率推过去即可。

\subsection{8 若能有限轮取等，一段圆弧会强制多少个摆法}

以下把第 5、6
节中仍然可能出现的圆弧单独拿出来。这里的圆弧属于容器边界。其余部分暂时允许任意形状。

若 \(\beta_n=\alpha\)，则最优体 \(K\)
边界的每一段开圆弧都含有一个更小的开圆弧
\(A\)，使得\textbf{存在一条路径，它在每一个成功摆法中都实际经过整段
\(A\)}。事实上，按取等策略依次把路径放入 \(K\)，末凸包必须是
\(K\)，故所有极点都必须由有限条路径实际经过。若当前提问的路径能用某个摆法漏掉所留开弧上的一点，由闭性可留下一个非空开子弧给下一轮。持续做下去会使末凸包漏掉极点。故必有一轮做不到。两条开局路径也可如此处理，坐标固定的开局用同时刚体运动还原。这里不要求一条路径负责整个边界。

现在只假设这种强制开弧存在。写
\(A=\{O+R e_t:t\in I\}\)，\(e_t=(\cos t,\sin t)\)，\(I\) 是长 \(a>0\)
的开角区间，角以 \(2\pi\) 为周期。记原路径像为
\(\Gamma\)。它无法严格放入
\(K\)，长度必为一。因为较短路径可先放大到长度一再以容器内点为中心缩回。令
\(O_1,\dots,O_h\) 为所有成功摆法 \(g\) 所给出的
\(g^{-1}O\)。这个集合确为有限集。每个中心都贡献长 \(Ra\)
的圆弧，异圆只交于至多两点，而 \(\mathcal H^1(\Gamma)\le1\)。

对每个 \(i\) 及手性 \(\eta\in\{1,-1\}\)，用 \(S_{i,\eta}\)
记满足下式的一切成功摆法的角参数 \(s\)， \[
 g(O_i+r e_t)=O+r e_{\eta t+s}.
\] 这些集合紧，允许某一手性为空。定义 \[
 B_i=\operatorname{int}\{t:O_i+R e_t\in\Gamma\},\qquad
 T=\partial_{\mathbb S^1}\{t:O+R e_t\in\partial K\}.
\] 则有两侧夹逼 \[
 \boxed{\displaystyle
 \bigcup_\eta\eta(I-S_{i,\eta})\ \subseteq\ B_i\
 \subseteq\ \bigcup_\eta\eta(T-S_{i,\eta}).} \tag{A}
\]
左侧来自整弧强制。右侧说，同一段路径上的每一个方向都还要有一个摆法把它送到接触角集的边界。这个摆法允许依赖该方向。

\textbf{缩短引理。} 固定 \(t\in B_i\) 及
\(p=O_i+R e_t\)。存在某个成功摆法 \(g\) 使 \(gp\in\partial K\)，且以
\(gO_i\) 为圆心的这个圆并未在 \(gp\) 的整个邻域上与边界重合。

取 \(p\)
的半径趋零的球，每个球内都能找一段可用弦严格缩短的子路径。否则原路径落入该球的参数开集的每个连通分支都为直段或一点，至多可数条直线不可能覆盖一段开圆弧。把这段换成弦，所得较短路径能按某个
\(g_j\) 严格放进 \(K\)。由紧性取子列使
\(g_j\to g\)，极限对原路径成功。若 \(gp\) 为内点，则大 \(j\)
时被替换的整段也严格在内，矛盾。

再设该圆在 \(gp\) 附近与边界重合。由凸性，局部 \(K\)
等于圆盘，可由相邻弧的切线及弧与弦的凸包夹出。在原弧上固定紧靠 \(p\)
两侧的两个点，取小于半圆的夹角，使它们在极限下落于这个邻域。它们在大
\(j\) 时保持不变，随 \(g_j\) 严格入内。写 \(v_j=g_jO_i-gO_i\)，它们在
\(g_j\) 下的两个单位径向为 \(n_1,n_2\)，故 \[
             2R\,v_j\cdot n_l<-|v_j|^2\qquad(l=1,2).
\]
夹在中间的每个单位向量都是两者的非负组合，系数和至少为一。所以上式对这些方向同样严格成立。原来被换掉的那段上每一点，在
\(g\) 下到 \(gO_i\) 的距离不超过 \(R\)，在 \(g_j\) 下到 \(g_jO_i\)
的距离也就不超过 \(R\)，径向落在上述夹角内。因 \(g_jO_i\)
在极限圆盘内部，沿半径作凸组合可知整段在 \(g_j\)
下也严格落入极限圆盘。它又在 \(gp\) 的小邻域内，因而严格落入
\(K\)，仍是矛盾。引理得证。

\textbf{由引理推出 (A)。} 同一 \(i\)
的摆法若满足引理，直接得到右侧。对于另一个 \(j\ne i\) 的一族摆法，先删掉
\(S_{j,\eta}\)
中不能从两侧逼近的点。这种点至多可数，是补集开区间的端点。每个删掉的摆法，只能在
\(B_i\)
内一个相对无处稠密集上见证引理，因为它必须落在相对闭接触集的边界上。

在其余摆法，若 \(gp\)
接触，取该点任一支撑线。让摆法角从两侧逼近，得到法向垂直于绕 \(O\)
的瞬时速度。另一方面，\(p\)
处路径含有一小段双侧圆弧，法向还垂直于该弧的切向。拉回原平面便知
\(p,O_i,O_j\) 共线，包括 \(p=O_j\)
的可能。这至多给出两个方向。因此除去第一纲集，必由本中心的摆法来见证引理。(A)
右端为闭集，由 Baire 定理即得整个包含。

\subsection{9 有限拼接情况下的长度代价}

若 \(K\) 由有限条圆弧及直段拼接，\(T\)
是有限集。不同圆、直线与这一个圆都只有有限交点，重圆只贡献有限个端点。由
(A)，\(M=\#T\) 不可能为零，且每个 \(i\) 至少有一个 \(S_{i,\eta}\)
含开区间，否则有限个无处稠密集不能盖住
\(B_i\)。于是这条临界路径有一整段连续的合法转角。记角长度
\(b_i=|B_i|\)。则 \[
 b_i\le M\sum_\eta |S_{i,\eta}|,\qquad
 b_i\ge\min\{2\pi,a+\max_\eta |S_{i,\eta}|\}.
\] 后一式只用到给非空紧角集加一个长 \(a\)
的开区间，会把每个互补间隙的长度削去它与 \(a\) 中的较小者。因此 \[
 \boxed{\displaystyle 1\ge R\sum_{i=1}^h b_i
 \ge Rh\min\left\{2\pi,\frac{2Ma}{2M-1}\right\}.} \tag{B}
\] 这里没有把整个最大圆弧的角长代进
(B)。有限轮取等首先给出某段开子弧，只有确定同一条路径对更长的弧负有强制责任时，才能相应增大
\(a\)。另一个限制是 (A)
的右端用的是接触角集的边界，其中可能含有孤立相切角，不能只数圆弧端点。

\subsection{10 圆心在容器内}

\begin{enumerate}
\def\labelenumi{(\Alph{enumi})}
\tightlist
\item
  还有一个不要求有限拼接的推论。\(T\)
  是闭集的边界，故无处稠密。若对应某一中心的两种 \(S_{i,\eta}\)
  都至多可数，则 (A) 右端是第一纲集，不能覆盖非空开集
  \(B_i\)。因此有一族成功转角不可数，特别有能够从它的两侧逼近的成功转角。
\end{enumerate}

固定这样的摆法。对任意实际接触 \(y\ne O\)，其每个外单位法向 \(u\) 都满足
\[
 u\cdot J(y-O)=0,\qquad u\cdot (y-O)>0.
\] 第一式由固定支撑线，沿两侧成功转角取极限得到。若第二式不成立，\(u\)
只能正对圆心，此时任意小非零转角都会让 \(y\)
严格越出该支撑线。这里利用的是转动的精确余弦项。

假若 \(O\notin K\)，则可用一条直线严格分离 \(O\) 与
\(K\)，所有上述法向都同某一固定向量有严格正内积。沿反向小平移可使路径严格进入内部，矛盾。最后这一步可把接触点与支撑法向作为紧参数，先在取等集附近取得统一的负移动量，再用补集的严格余量。因此
\[
                \boxed{O\in K.} \tag{C}
\]
也就是说，在有限轮取等的假设下，最优边界上每一段非退化圆弧的圆心都在体内或边界上。即使强制结论只涉及其某个小子弧，圆心却由这一小段唯一决定。

\subsection{11 有限轮取等至少需要两条直边}

\textbf{定理。} 若 \(\beta_n=\alpha\) 对某个有限 \(n\)
成立，则每个最优体 \(K\)
至少有两条不同的极大直边。更精确地，若其角点或直边中有一类为有限集，则
\[
 \boxed{\displaystyle\sum_{\text{极大直边 }e}|e|>1.02\,\operatorname{diam}K.} \tag{D}
\]
特别地，只要存在一个严格凸的最优体，无论是否光滑，\(\beta_n<\beta_{n+1}<\alpha\)
对所有 \(n\)
成立。若角点和直边同时无穷，第一句自动成立，这里不声称已经证明 (D)。

\textbf{对所有竞争容器的无条件版本。} 取面积不超过 \(.243674\)
的任一万能体，任选一条直径，长为 \(d\)。取垂直于直径的单位向量 \(e\)，记
\(H\) 为在 \(e\) 上的投影宽度。按正则点的曲率和单位外法向，定义 \[
              Z_e=\{p:\ \kappa(p) H < |N(p)\cdot e|\}.
\]
这里只取弧长几乎处处有定义的密度。把两端点之间的两段边界分别向直径投影，记其中
\(Z_e\) 的两个投影长度为 \(X_+,X_-\)。则 \[
 \boxed{\min(X_+,X_-)>.309d,\qquad
 X_++X_->.9913d,\qquad \mathcal H^1(Z_e)>1.02d.} \tag{D'}
\] 允许两侧投影重合，第二式分别计数。\(Z_e\)
包含直边内部，也包括满足严格曲率限制的弯曲部分。正曲率点若其曲率中心在体内，则中心和接触点的竖直距离至多为
\(H\)，故不在 \(Z_e\)。在 (D) 的假设下，第 5、6
节将边界化成有限条直段与圆弧，再用 (C) 排除其中的圆弧，(D') 立即给出
(D)。

\textbf{证明 (D')。} 令 \(d=\operatorname{diam}K\)，把图形按 \(1/d\)
缩放，使一条直径从 \((0,0)\) 到
\((1,0)\)。上、下边界分别取到此轴的非负高度函数，二者皆为端点值为零的凹函数。固定每个函数的一处最高点，把这条边界分为两段，分别从左、右端出发。每段以水平走过的距离
\(x\) 为参数，记高度 \(f(x)\)，跨度 \(l\)，末高度
\(a\)。允许零跨度，相关积分记零。令两个最高点高度之和为
\(h\)，缩放后面积为 \(A\)，记 \[
 E=A-h/2=\sum E_l,\quad
 E_l=\int_0^l(f(x)-ax/l)\,dx.
\] 由第 23 稿的宽度见证，\(h\ge W/d\)，其中 \(W=.438925\)。又
\(A\le A_*/d^2\)，\(A_*=.243674\)。因此 \[
 12hE\le12W(A_*-W/2)<.127525,\qquad .92h-4E>.30695 . \tag{E}
\]

由 \(E\ge0\) 知 \(Wd\le2A_*\)。第一式先用 \(h>A\) 和
\(h\ge W/d\)，所得上界的导数与 \(Wd-3A_*\) 同号。第二式所用的下界
\(2.92W/d-4A_*/d^2\) 的导数与 \(8A_*-2.92Wd\) 同号。故两个估计均取
\(d=1\) 即可。

缩放不改变 \(Z_e\) 的判定，此时 \(h=H/d\)。记 \(C_l\) 为各段中 \(Z_e\)
补集的水平投影。在内部任一紧区间，凹函数的斜率有界且几乎处处可微。在
\(C_l\) 上几乎处处有 \(\kappa h\ge1/\sqrt{1+f'^2}\)，故 \[
             -f''=(1+f'^2)^{3/2}\kappa\ \ge\ (1+f'^2)/h.
\] 对每一段作两次分部积分，\(-f''\) 的奇异部分为非负测度，得到 \[
 12hE\ge 6\sum_l\int_{C_l}x(l-x)\,dx+
          6\sum_l\int_{C_l}x(l-x)f'(x)^2\,dx . \tag{F}
\] 端点从内部取极限。由凹性 \(0\le xf'(x)\le f(x)\)
在可微点成立，左端的乘积趋零，右端斜率有界。

记缩放后 \(Z_e\) 在四段上的水平投影长度之和为 \(X\)，竖直投影长度之和为
\(Y\)，均不带符号。先看 (F) 的第一项。设 \(b=|C_l|\)，\(L=l-b\)。把长
\(b\) 的集合尽量放在区间两端各长 \(b/2\) 处，给出 \[
                 6\int_{C_l}x(l-x)\,dx\ge b^3+\tfrac32 L b^2.
\]

对同一侧的两段，令两个 \(b\) 的和为 \(s\)，则两个 \(L\) 的和为
\(1-s\)。把所有 \(L\) 放到较小的 \(b\) 处下估，得到这一侧至少贡献 \[
 \min_{0\le y\le s}\left\{y^3+\tfrac32(1-s)y^2+(s-y)^3\right\}
 =\frac{s^3(2-s)}{2(1+s)}
 \ge \frac1{16}+\frac7{24}(s-\tfrac12).
\] 极小点为 \(y=s^2/(1+s)\)，最后的差乘以 \(12(1+s)\) 后恰为
\((2s-1)^2(-3s^2+3s+2)/2\)。上下相加，第一项至少为 \(1/8+(7/24)(1-X)\)。

单侧函数 \(s^3(2-s)/(2(1+s))\) 在 \([0,1]\) 上递增，在 \(.691\) 处大于
\(.127525\)。于是每侧 \(s<.691\)。且 \(1/8+(7/24)(1-X)<.127525\)，故
\(X>.9913\)。这证明 (D') 的前两式。

再看第二项。上、下各选跨度较长的一段，均有 \(l\ge1/2\)，只在其中间
\([.04l,.96l]\) 上积分。由于 \(f-ax/l\) 凹且端点为零，它的高度至多为
\(2E_l/l\)。因此这一段的中间部分至少升高 \(.92a-4E_l\)。两段中间部分在
\(C_l\) 上累计升高至少为 \(.92h-4E-Y\)。由 Cauchy 不等式和 \[
 \sum_{\text{选取的两段}}\int_{.04l}^{.96l}\frac{dx}{x(l-x)}
 \le8\log24<25.6 ,
\] 第二项至少为 \((6/25.6)(.30695-Y)_+^2\)。其中 \(\log24<3.2\)
可用指数级数前九项验证。

最后取 \(p=7/24\)，\(q=.055\)。用
\((6/25.6)v_+^2\ge qv-25.6q^2/24\)，联立 (E)、(F) 即得 \[
 pX+qY>\tfrac18+p+.30695q-25.6q^2/24-.127525
 >1.02\sqrt{p^2+q^2}.
\] 沿四段对切向两个分量的绝对值积分，再用三角不等式，可知缩放后的
\(Z_e\) 弧长至少为
\(\sqrt{X^2+Y^2}\)。这里用到单调凹高度函数在闭区间上连续且绝对连续，后者由在内部紧区间积分其非负导数再取端点极限得到。缩放还原便得
(D')，从而也得到有限拼接情形的
(D)。一条直边绝不比直径长，故至少要有两条。

(D')
对平缓部分的限制是无条件的，将它换成真正直边则用到了有限轮取等。反向来看，若有人能从共同朝向出发证明某个最优体没有直边，甚至只有一条直边，便能一次排除所有有限轮精确取等策略。

\section{第 27
篇 把最大内接四边形之外的面积用在两个误差上}

反射三角形给了三个法向的结构，也给出了只知道不对称度时的精确仿射周长上界。现在换一个只需四个点的量。对有内点的凸体
\(H\)，记 \[
 A=|H|,\quad Q=\max_{x_i\in H}|\operatorname{conv}\{x_1,x_2,x_3,x_4\}|,\quad
 q=Q/A .
\] 最大值由紧性取到。记 \(d\) 为直径，\(W\)
为最小宽度的下界。直径两端和两侧最远点已给出
\(2Q\ge d W\)。所以面积在上界附近的万能容器至少有九成面积在一个四边形内。以下共同使用余下的四块面积。

\subsection{1 四块各画成一个凸函数图像}

取达到 \(Q\)
的凸四边形，退化时用一条边上的点补成四点。每个顶点都在与另一条对角线平行的支撑线上。确实，四点按序的有向二倍面积就是两条对角向量的行列式，若替换一个点能使其更大，四点凸包的面积也随之超过
\(Q\)。即使换点后次序改变，有向面积绝对值也至多为四点凸包面积，可以按对角线两侧的三角形看出。

用保持面积的线性变换将两条对角线变为坐标轴方向，四条支撑线即为面积
\(2Q\)
的矩形。选其中一个角，以沿邻边指向矩形内部的两个方向为局部坐标轴。相邻的内接顶点为
\((l,0),(0,r)\)。四角的 \(lr\) 加起来正好
\(2Q\)。零宽或零高的角贡献为零，略去。

写 \[
             z=(1+x/l-y/r)/2,\qquad v=y/r,\qquad J=2lr .
\] 从 \((z,v)\) 回到原平面的面积因子为 \(J\)。这段边界是 \(0\le z\le1\)
上的凸函数图像 \(v=f(z)\)，端点值 \(1,0\)。把 \(f\) 向左右分别以斜率
\(-2,0\) 延伸，正是矩形两条边的约束。记
\(\mu=f''\)，端点处斜率跳跃也计入，故 \(\mu([0,1])=2\)。在四个角求和，有
\[
 \boxed{\sum J\int d\mu=8Q,\qquad
 \sum J\int z(1-z)\,d\mu=2(A-Q).} \tag{84}
\] 第二式因为
\(\int_0^1(1-z-f(z))\,dz=\tfrac12\int z(1-z)\,d\mu\)，可分部积分。内接四边形与外矩形间四个角三角形的内部不交，故四次计算给出全部面积差。

\subsection{2 直接限制仿射周长}

令 \(t>0\)，记 \(g_t(z)=z(1-z)+t^2/4\) 和 \[
 L_t=\int_0^1 g_t(z)^{-1/2}dz=\pi-2\arctan t .
\] 用 (68) 同样的图像公式和 Hölder， \[
 \Omega(H)^3\le\left(\sum J\int g_t\,d\mu\right)(4L_t)^2.
\] 即 \[
 \boxed{C(H)\le\frac43 L_t^2(1-q+t^2q).} \tag{85}
\] 对最优体，\(W=.438925\)，\(d\ge1\)，由二十七边形已知
\(A<A_*=.2436643\)。取 \(t=.077\)，则 \[
 \boxed{ C_+<1.24586,\quad
          \limsup_n n^2(1-\beta_n/\alpha)<134.553 .} \tag{86}
\] 第二项使用 (67)。只给定不对称度时，(74)
是锐的。加入单位长与最小宽度以后，(85) 在本问题中的数值更小。

\subsection{3 不等距切线的有限项公式}

还可以把 (85) 直接做成外包算法。令 \(m>4\)，\(\lambda>0\)，并记 \[
 \begin{aligned}
 h&=4L_t/(m-4),& S&=\tfrac12(1-\sin h/h),& c&=\frac{\sin(h/2)}{h/2},\\
 F&=1-2\lambda c+\lambda^2(1-S),& G&=\lambda^2 S.
 \end{aligned}
\] 证明下面的有限不等式， \[
 \boxed{\frac{P_m(H)}A-1\le
      (2q-1)F+(1-q+t^2q)G .} \tag{87}
\] 这里 \(P_m(H)\) 仍为最小外包面积。\(\lambda\)
只用于选择两条近似切线在何处交接计费，真实外包取逐点较高者，代价只会更小。

在每一块上置 \[
 z=\psi(u)=\tfrac12(1+\sqrt{1+t^2}\,\sin u),\qquad
                  -L_t/2\le u\le L_t/2.
\] 它恰将参数区间递增映到
\([0,1]\)。四段首尾相接，零面积的块也可保留其参数段。用步长 \(h\)
的均匀随机平移网格，每个内部格点对应一条支撑线，另用矩形的四条边，总共至多
\(m\) 条。概率一的情形下，内部格点避开 \(f\) 的全部斜率跳点。

考虑任一格与当前块的相交部分，映到原坐标后为
\([z_-,z_+]\)。在此区间内，前半使用左端切线，后半使用右端切线，交接点为
\(v\)。若端点为零或一，则用延伸侧切线，即原矩形的相应边。这样估计的面积误差为
\[
                 \frac J2\int_{[z_-,z_+]}(z-v)^2\,d\mu(z).
\] 只要对一个折点 \((x-z)_+\)
积分便可验证。内部分界几乎必然无原子，最外两端处的原子按上面规定计一次。真实外包仍在矩形内，且每一块都能用这些切线控制，故可相加。

取当前格\textbf{完整区间}在 \(u\) 坐标中的中点 \(u_0\)，将 \[
 v_*=\tfrac12(1+\lambda\sqrt{1+t^2}\sin u_0)
\] 投影到 \([z_-,z_+]\) 得
\(v\)。即使中点超出本块，仍使用这个公式，投影只会减小平方误差。对每个固定的
\(z=\psi(u)\)，\(e=u_0-u\) 均匀分布于 \([-h/2,h/2]\)。于是 \[
 \mathbb E (z-v_*)^2=(z-\tfrac12)^2 F+g_t(z)G .
\] 这是将 \(\sin(u+e)\) 展开，使用
\(\mathbb E\cos e=c,\ \mathbb E\sin^2 e=S\)，奇项为零。最后由 (84)， \[
 \frac12\sum J\int (z-\tfrac12)^2\,d\mu=2Q-A,\qquad
 \frac12\sum J\int g_t\,d\mu=A-Q+t^2Q.
\] 所以平均代价不超过 (87)，必有一次选取达到要求。

\subsection{\texorpdfstring{4 对原来的 \(b_m\)
也有明确门槛}{4 对原来的 b\_m 也有明确门槛}}

现在只假设 \(H\) 通过原定义的 \(m\) 方向检验，\(m\ge12\) 且
\(A\le A_*\)。对任意一对相反方向，条带必须装下第 23
稿的宽度见证，故最小宽度仍至少为
\(W\)。直径却不能直接写成至少一，需要给有限方向留下误差。记
\(k=\lfloor m/2\rfloor\)。取无向角度等分的 \(k\)
个方向，每个都用两条支撑线。将单位线段放入它们的交，某个方向与线段夹角不超过
\(\pi/(2k)\)。故 \[
 d\ge\cos(\pi/(2k))\ge\cos(\pi/12).
\] 以一条直径为水平轴，则竖向宽度至多
\(2A/d<\sin(.53)\)。下一张检验表取一对水平支撑线，再取 \(k-1\)
对支撑线，法向分别在 \([-.53,.53]\)
弧度等分的各小区间中点。由于那对水平支撑线，单位线段的无向角必在该区间之内。因此
\[
 d\ge\cos(.53/(k-1)),\qquad q\ge q_m=\frac{W\cos(.53/(k-1))}{2A_*}.
\] 两张检验表容许不同的单位线段摆法。

下表的参数均有 \(2F<(1-t^2)G\)，故 (87) 的右侧随 \(q\) 递减。把 \(q_m\)
代入即得严格上界。任意这样的 \(H\) 的紧外包 \(m\) 边形都万能。用
\(b_m\le\alpha<A_*\) 取极小化列，得到 \[
              \boxed{ b_m\le\alpha\le u_m<(1+E_m)b_m.} \tag{88}
\]

\begingroup\small\begin{longtable}[]{@{}rrrrr@{}}
\toprule\noalign{}
\(m\) & \(1000t\) & \(10^5\lambda\) & \(10^6 E_m\) & 最大相对误差 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
12 & 146 & 105345 & 26543 & 2.6543\% \\
14 & 120 & 103787 & 15454 & 1.5454\% \\
15 & 113 & 103207 & 12410 & 1.2410\% \\
16 & 107 & 102760 & 10123 & 1.0123\% \\
17 & 103 & 102383 & 8469 & 0.8469\% \\
18 & 99 & 102086 & 7161 & 0.7161\% \\
19 & 96 & 101833 & 6162 & 0.6162\% \\
20 & 94 & 101625 & 5342 & 0.5342\% \\
24 & 88 & 101061 & 3313 & 0.3313\% \\
27 & 85 & 100810 & 2471 & 0.2471\% \\
28 & 85 & 100744 & 2260 & 0.2260\% \\
30 & 84 & 100636 & 1914 & 0.1914\% \\
32 & 83 & 100550 & 1642 & 0.1642\% \\
40 & 81 & 100335 & 982 & 0.0982\% \\
50 & 79 & 100206 & 597 & 0.0597\% \\
100 & 78 & 100048 & 137 & 0.0137\% \\
\end{longtable}\endgroup

以 \(m=18\) 为例，\(u_{18}/1.007161<\alpha\le u_{18}\)。这一次没有对
\(b_m\) 附加不对称度条件。本稿全局区间的相对宽度约
\(0.7497\%\)，因此若能精确解出这一规模的任一端，单用 (88)
的区间已经更窄。这里没有声称解出了 \(18\) 方向问题。

\textbf{复核。} 计算文件 \textbf{Caps.py} 用 Machin 公式及 26
项反正切交错和，给 \(\pi\) 与 \(\arctan t\) 作有理数包围。\(\sin x/x\)
用 12 项和下一项作界，\(h<2\)，故在两个端点按单调性计算。先上估
\(F,G\)，验证替换后的线性函数递减，再下估
\(q_m\)。表中最后一列是向上留余的保证值。

\subsection{追加 用两对相邻切线代替两条矩形边}

四角公式还可以少付两条矩形边的代价。沿用 (84) 的 \(H,A,Q,q\)
和四个局部坐标。保留矩形的一对相对边，用两个角各自最靠近另一条边的切线，控制删去那条边后可能多出的三角形。以此得到

\[
\boxed{\qquad b_m\le\alpha\le u_m<(1+E_m^{\,\prime})b_m .\qquad}\tag{89}
\]

\begingroup\small\begin{longtable}[]{@{}rrrrr@{}}
\toprule\noalign{}
\(m\) & \(10^8a_m\) & \(10^8b'_m\) & \(10^6 E_m^{\,\prime}\) &
相对误差上界 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
15 & 10811 & 7354656 & 7852 & 0.7852\% \\
16 & 9739 & 6339507 & 6735 & 0.6735\% \\
17 & 9703 & 5394133 & 5782 & 0.5782\% \\
18 & 7529 & 4675620 & 4961 & 0.4961\% \\
\end{longtable}\endgroup

这里 \(b'_m\) 仅为线性函数的系数。特别地，只要解出 \(16\)
方向问题的任意一端，就能将另一端的相对差距控制在 \(0.6735\%\)
以内。没有在此求出这两端的值。

\subsubsection{1 让首格承担矩形外的全部损失}

若 \(H\)
是三角形，取自身即可。否则最大内接四边形有四个真正的顶点，因为若只取到三角形，总可加上三角形外的一点增大面积。两对角线交于各自内部，所以四角的
\(l,r\) 都正。

先删去矩形的两条竖边。每个角都以被删边为 \(x=0\)，保留边为 \(y=0\)。沿用
\(z=(1+x/l-y/r)/2\)，\(v=y/r\)，\(v=f(z)\)，\(J=2lr\)。为该角选 \(d\)
个代表数

\[
0=w_0<w_1<\cdots<w_{d-1}\le1,\qquad w_1\le3/4,
\]

并定义计费函数

\[
D_w(z)=\min\left\{4z^2,\ (z-w_1)^2,\ldots,(z-w_{d-1})^2\right\}.
\]

分界点依次为 \(u=w_1/3\) 和
\((w_i+w_{i+1})/2\)，\(1\le i\le d-2\)。在每个分界点取下边界图像的右切线。这些都是真正的支撑线。最后一格右端用保留的矩形边。所用直线总数至多
\(2+\sum(d-1)\)。我们将证明，若 \(P\) 是这些支撑半平面的交，则

\[
|P|-A\le \frac12\sum J\int_{[0,1]} D_w(z)\,d\mu(z). \tag{89a}
\]

\textbf{矩形内部。} 在首格 \([0,u]\) 只用 \(u\)
处的切线。其余格用两端切线，在该格的代表数 \(w_i\)
处交接。每个代表数都在所属格内。沿用 (87)
的折点积分，矩形内多出面积在首格至多为
\(J\int_{[0,u]}z^2\,d\mu/2\)，其余各格至多为相应的
\(J\int(z-w_i)^2\,d\mu/2\)。这里把内部分界点的原子全部归给左格，因为在该点取了右切线。直线
\(y=0\) 恰给出 \(z=1\) 处的延伸侧切线。

\textbf{矩形外部。} 令 \[
F(z)=f(z)-1+2z=\int_{[0,z]}(z-s)\,d\mu(s),\quad
\rho=\mu([0,u]),\qquad
\bar z=\rho^{-1}\int_{[0,u]}s\,d\mu(s).
\] 若 \(\rho=0\)，首条切线已经是被删边，不产生这一侧的外部损失，以下假定
\(\rho>0\)。因 \(F(1)=1\)，且 \(u\le1/4\)，有
\(\rho\le 1/(1-u)\le4/3\)。在 \(u\) 处的右切线方程为
\(F=\rho(z-\bar z)\)。由
\(x=lF,\ y=r(1-2z+F)\)，它在原矩形的局部坐标中写成 \[
x=-a(y-r+\delta),\qquad
a=\frac{l\rho}{r(2-\rho)},\qquad
\delta=2r\bar z .
\]

同一条被删竖边的两个相邻角以同一个内接顶点为接触点。以此点为纵坐标零点，记纵坐标为
\(Y\)，另一角的参数加撇。两条切线要求 \(x\ge-a(Y+\delta)\) 和
\(x\ge a'(Y-\delta')\)。于是 \(x<0\)
的新增部分局限于一个三角形，其面积至多为 \[
\frac{aa'}{2(a+a')}(\delta+\delta')^2
\le \frac12 a\delta^2+\frac12 a'{\delta'}^2 .
\] 这也证明了外包有界。把第一项分给这一角，用 Cauchy 不等式得 \[
\frac12 a\delta^2
=\frac{J\rho\bar z^2}{2-\rho}
\le\frac{J}{2-\rho}\int_{[0,u]}z^2\,d\mu
\le\frac{3J}{2}\int_{[0,u]}z^2\,d\mu .
\] 加上矩形内部的首格，恰由 \(4z^2\) 计费。在
\(z=u\)，\(4u^2=(u-w_1)^2\)，原子分配无损。两条被删边分别这样处理，得到
(89a)。

\subsubsection{2 有限张表的平均误差}

从水平、竖直两对中等概率选一对删去。两种选择互换时，每一角的坐标参数变为
\(1-z\)，\(J\) 不变，\(\mu\) 相应地反射。这也可由交换 \(x/l,y/r\)
后新函数为 \(f(1-z)+1-2z\) 看出。

再从四角中等概率选出 \(m-14\) 个角配五个代表数，其余配四个。故线数至多
\(2+12+(m-14)=m\)。对每个 \(m\)，核验文件 \textbf{EndGain.py}
提供十八行，每行有四点表和五点表各一份，两表开头的零均省略，其余数用千分数记。等概率选一行，各角按所分配的表长取用。选择角、选择行与选择删边方向相互独立。设一行的两张表为
\(w^4,w^5\)，则每角的平均计费函数是

\[
D_m(z)=\frac1{144}\sum_{\rm 行}
\left[
 (18-m)\bigl(D_{w^4}(z)+D_{w^4}(1-z)\bigr)
 +(m-14)\bigl(D_{w^5}(z)+D_{w^5}(1-z)\bigr)
\right].
\]

逐行的四点表和五点表仅负责给出一组可核验的数。搜索时曾在离散区间上反复提高误差较大处的权重，再用一维动态规划选择分组，最后调整到千分网格。以下核验覆盖整个连续区间。

\[
D_m(z)\le a_m+b'_m z(1-z)\qquad (0\le z\le 1). \tag{89b}
\]

事实上，将所有用到的分界点、反射分界点及 \(0,1\)
合并。相邻两点间左侧减右侧为凸二次式，故只要核验端点。所有端点都是
\(1/6000\) 的整数倍，四行参数分别只要检验 \(228,230,240,140\)
个点。脚本把两边同乘 \(144\cdot 6000^2\cdot10^8\)，直接比较整数。将
(89b) 代入 (89a) 并用 (84)，至少有一种选法满足

\[
\frac{P_m(H)}{A}-1\le4qa_m+(1-q)b'_m . \tag{89c}
\]

\subsubsection{3 用长弦方向的跨度下估直径}

对通过原 \(m\) 方向检验且 \(A\le A_*\) 的 \(H\)，记
\(k=\lfloor m/2\rfloor\)。由 (88) 的第一张检验表，直径
\(d\ge\cos(\pi/12)>\cos(.265)\)。现在若
\(d<1\)，将直径放水平，考察所有长至少 \(r_0=\cos(.265)\)
的弦。任两条这样的弦可以作为四点有向面积公式中的对角线，故其无向角差满足
\[
 r_0^2|\sin\Delta|\le 2Q\le 2A_*<r_0^2\sin(.551).
\] 每条弦相对直径的角可取在 \([-.551,.551]\) 内。此区间全长小于
\(\pi/2\)，所以全部这些角的最小闭包区间 \([a,b]\) 满足
\(a\le0\le b\)、\(b-a\le.551\)。

第二张检验表先用一对水平支撑线，使单位线段的方向处在 \((-.53,.53)\)
内，因为竖向宽度至多 \(2A_*/d<\sin(.53)\)。再用法向分别为
\(a-.265,b+.265\) 的两对支撑线。每对的宽度至多为
\(r_0\)。短弦的投影显然不超过它，长弦与所取方向夹角绝对值在
\([.265,.816]\) 内，且长不超过 \(d<1\)。于是这两对排除了 \((a-.53,a)\)
和 \((b,b+.53)\)。剩余 \(k-3\) 对的法向取 \([a,b]\) 等分小区间的中点。若
\(a=b\)，保留该方向即可。能通过这张表的单位线段必有一个投影长至少为
\(\cos(.551/(2(k-3)))\)。所以包括 \(d\ge1\) 的情形， \[
q\ge\frac{W}{2A_*}
\left(1-\frac12\left(\frac{.551}{2(k-3)}\right)^2\right).
\]

由于 \(4a_m<b'_m\)，将此下界代入 (89c) 即得到一个严格小于表中
\(E_m^{\,\prime}\) 的统一常数。沿 \(b_m\) 的极小化列取极限，得到
(89)。整个论证只要求有限条支撑线的半平面交能够容纳见证，没有要求 \(H\)
本身能容纳它们。

\subsubsection{4 单独求下端时，十五个方向也够}

若只需要控制 \(\alpha/b_m\)，延后一步代入面积上界会更有利。写 \[
d_0=1-\tfrac12\left(\frac{.551}{2(k-3)}\right)^2,\qquad
q_0=\frac{Wd_0}{2A_*},\qquad D=b'_m-4a_m>0.
\] 把 (89c) 乘以 \(A\)。利用 \(Q\ge Wd_0/2=q_0A_*\) 后，再沿 \(b_m\)
极小化列取极限，得到 \[
\alpha\le u_m\le (1+b'_m)b_m-Dq_0A_* .
\] 由于 \(\alpha<A_*\)，最后一项用 \(\alpha\) 替换 \(A_*\)
即得更便于单独求解下端时使用的形式。另一方面，若只求解上端
\(u_m\)，直接对最优万能体用 (89c)，此时 \(d\ge1\)。两式分别是 \[
\boxed{\quad
\frac{\alpha}{b_m}<\frac{1+b'_m}{1+Dq_0},
\qquad
\frac{u_m}{\alpha}<1+b'_m-D\frac{W}{2A_*} .
\quad} \tag{89d}
\]

\begingroup\small\begin{longtable}[]{@{}rrr@{}}
\toprule\noalign{}
\(m\) & \(\alpha/b_m-1\) 上界 & \(u_m/\alpha-1\) 上界 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
15 & 0.7367\% & 0.7695\% \\
16 & 0.6373\% & 0.6648\% \\
17 & 0.5515\% & 0.5708\% \\
18 & 0.4761\% & 0.4916\% \\
\end{longtable}\endgroup

特别地，若能求出 \(b_{15}\)，则
\(b_{15}\le\alpha<1.007367\,b_{15}\)。这个相对区间已经比本稿的全局数值区间窄。该结论单独比较原常数与一个有限方向问题，没有将
\(u_{15}/b_{15}-1\) 也压到同一数值。

\section{第 28
篇 二十八边形的新上界与九边形附近的面积限制}

第 7 至 9 节及第 11 节给出新的普适上界 \(0.243663182145183423\)。第 1 至
6 节研究哪些形状能接近这一面积，以及容器若进一步缩小到
\(0.2423006785807\)，必须以何种程度偏离原来的九边形外框。

\subsection{1 固定九边形内，任意重画边界能省多少}

设 \(P=\bigcap_{i=0}^8\{x:n_i\cdot x\le h_i\}\) 是第 27 稿上界所用的原始
Choi 九边形，三列整数都除以 \(10^{10}\)。第 1 至 6
节下标模九，法向保留原始尺度。

\begingroup\small\begin{longtable}[]{@{}rrrr@{}}
\toprule\noalign{}
\(i\) & \(10^{10}n_{ix}\) & \(10^{10}n_{iy}\) & \(10^{10}h_i\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
0 & 8105253091 & 5857036138 & 10099719019 \\
1 & -3777221168 & 9259190043 & 594530123 \\
2 & -4191334247 & 9079246512 & 220298634 \\
3 & -4450421600 & 8955096179 & 0 \\
4 & -3997717587 & -9166147178 & -2167344040 \\
5 & -3421530218 & -9396442463 & -2009845846 \\
6 & -2837818210 & -9588888768 & -1807431469 \\
7 & -1748798451 & -9845897825 & -1131596229 \\
8 & 0 & -10000000000 & 0 \\
\end{longtable}\endgroup

\textbf{定理。} 设紧凸集 \(K\)
能容纳全部长度至多一的平面曲线，允许各自平移、转动和翻面。若 \(K\)
经一次刚体运动能放进 \(P\)，则

\[
 \boxed{|K|>0.24356018.}
\]

特别地，对第 27 稿十七边形 \(D_6\)
作任意内削，即使允许曲边，只要仍然通用，面积再降也少于
\(0.000113653\)。这里没有规定 \(K\) 的边数或接触路径的形状。第 14
稿原来的固定外框门槛是 \(0.2435478847415\)。

限定切割方向可得下表。\([i,j]\) 表示从 \(n_i\) 逆时针转到 \(n_j\)
的整个方向区间。每行都允许把 \(P\)
与任意多个所列方向的闭半平面求交，也允许移动区间端点的支撑线。

\begingroup\small\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
允许新增的全部外法向
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
通用时面积严格大于
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
从 \(D_6\) 再削可省面积小于
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\([4,8]\) & \(0.24363045\) & \(0.000043383\) \\
\([1,3]\cup[4,8]\) & \(0.24360283\) & \(0.000071003\) \\
\end{longtable}\endgroup

这两类都容许越过原来的
\([4,6]\)。本节得到的是依赖外框的面积限制，尚不能作为无限制问题的下界。为得到第一项结论，下文把\textbf{整只容器}在外框里转到可行角的端点。由此取到的非正力矩条件直接控制边长测度的一阶矩。

\subsection{2 把面积缺额写成一维积分}

写 \(V_i\) 为面 \(i,i+1\) 的交点，\(J\) 为逆时针直角转动。设

\[
 D_i=\det(n_i,n_{i+1}),\quad
 V_i-V_{i-1}=L_iJn_i,\quad
 B_i=\frac{\det(n_{i-1},n_{i+1})}{D_{i-1}D_i}.
\]

所有 \(D_i,L_i\) 均为正。固定一次 \(K\subseteq P\) 的摆法，令

\[
 n_i(t)=(1-t)n_i+tn_{i+1},\quad
 d_i(t)=(1-t)h_i+th_{i+1}-h_K(n_i(t)),\quad e_i=d_i(0).
\]

于是 \(d_i\) 非负且凹。用 \(S_K\) 表示平面边长测度。令 \(\ell_i\)
为面法向 \(n_i\) 的原子质量除以 \(|n_i|\)。在开区间
\(0<t<1\)，沿单位法向 \(n_i(t)/|n_i(t)|\) 拉回 \(S_K\)，再除以
\(|n_i(t)|\)，记所得测度为 \(\mu_i\)。下式同时处理线段、角点和光滑边界。

\[
 \begin{aligned}
 d_i(s)&=(1-s)e_i+se_{i+1}
       +D_i\int G(s,t)\,d\mu_i(t),\\
 G(s,t)&=\min\{s(1-t),t(1-s)\}.
 \end{aligned} \tag{A}
\]

确实，若 \(K\) 为多边形，支撑直线通过整条边时 \(h_K(n_i(t))\)
的斜率跃升量是边向量与 \(n_{i+1}-n_i\) 的内积，即 \(D_i\) 乘以对应的
\(\mu_i\)
质量。一般凸体用多边形逼近，在开区间内依支撑函数的一致收敛与边长测度的弱收敛有
\(-d_i''=D_i\mu_i\)。积分并代入两端值即得 (A)。

再记 \(X_i^+\) 为 \(K\) 在 \(n_i\)
方向的逆时针末端支撑点。把各原面高度换成 \(h_i-e_i\)，相邻两线交点记为
\(W_i\)。由 (A) 的右导数，

\[
 X_i^+=W_i-Jn_i\int(1-t)\,d\mu_i(t).
\]

同理另一端为
\(W_{i-1}+Jn_i\int t\,d\mu_{i-1}(t)\)。把两点相减，再由两直线求交公式整理可得

\[
 \ell_i+\int t\,d\mu_{i-1}+\int(1-t)\,d\mu_i
 =L_i+B_i e_i-e_{i-1}/D_{i-1}-e_{i+1}/D_i. \tag{B}
\]

最后利用平面混合面积对称性，令 \(\delta=h_P-h_K\)，有
\(2(|P|-|K|)=\int\delta\,d(S_P+S_K)\)，故

\[
 2(|P|-|K|)=
 \sum_i L_i e_i+\sum_i \ell_i e_i+\sum_i\int d_i(t)\,d\mu_i(t). \tag{C}
\]

关键是同时控制 (C)
中的被积函数和积分测度。只知道强制内含的多边形，会丢失两者之间的关系。

\subsection{3 额外的力矩条件}

先考虑不限制切割方向的情形。\(K\) 内有单位线段，而 \(P\)
的竖直跨度小于一。旋转 \(K\)
并允许平移时，可行角构成非空真闭集。取某个不可行开区间的右端点，固定此时的可行摆法。

法向间没有反向平行的一对。消去平移后只须检验正相关的三个法向，逐一取行列式可见全为
\(I=(0,i,j)\)，\(1\le i\le3,\ 4\le j\le8\)。取权 \(w_r\)
为其余两法向按循环次序的行列式。每一组的可行条件为相应支撑和不超过
\(\sum_{r\in I}w_r h_r\)。有一组在从左趋近的不可行角序列上反复超限，故在端点取等，左导数非正。由于
\(w_r>0\)，该组有 \(e_r=0\)。左导数取逆时针末端的值，所以

\[
 \sum_{r\in I} w_r\det(X_r^+,n_r)\le0 .
\]

以 \(T_I=\sum_{r\in I}w_r\det(V_r,n_r)\) 记外框端点处的力矩。此时
\(W_r=V_r-Jn_r e_{r+1}/D_r\)，代入即有

\[
 \boxed{
 \sum_{r\in I}w_r|n_r|^2
 \left(\frac{e_{r+1}}{D_r}+\int(1-t)\,d\mu_r(t)\right)\le -T_I.
 } \tag{D}
\]

左侧非负。按整数输入逐一检查 \(T_I\)，只余 \(018,028,035,036,037,038\)
六组。这里不必认定某条蚯蚓同时触及这三个面。

两种限制法向的情形保留原摆法，不施加 (D)。设 \(S\)
为允许的开区间编号，即 \(\{4,5,6,7\}\) 或 \(\{1,2,4,5,6,7\}\)。若
\(i\notin S\)，则
\(\mu_i=0\)。这一点对无穷多刀也成立，可用有限交递减逼近并取边长测度弱极限。若
\(i-1,i\) 均不在 \(S\)，则 (B)
的右侧由下一节给出的支撑缺额上限仍严格为正，所以
\(\ell_i>0\)。该方向与所有新增方向有正角距，故此边只能来自原面，\(e_i=0\)。

\subsection{4 旧见证提供哪些信息}

本节使用第 14 稿的两组不等式，并在本次复核中重放。附录 Barrier.md 的 666
条折线逐一给出 \(d_i(s)\le q\)。具体地，若沿 \(n_i(s)\) 把高度降低
\(q\)，该行折线在两种手性下都没有可行角。附录 DoubleArc.md
的圆弧见证再给出三行，参数 \((i,s,10^{12}q)\) 为

\[
 (1,1/2,332377170),\qquad(6,1/2,453318272),\qquad(7,1/4,553888359),
\]

以及 \(10^{12}e_1\le37607164,\ 10^{12}e_7\le104052981\) 和

\[
 \frac{e_1}{0.000037625}+\frac{e_7}{0.0001041}\le1 . \tag{E}
\]

以 \(E_i\) 记 \(e_i\) 当前的上界。第 \(i\) 组内每行 \(d_i(s)\le q\) 给出
\(E_i\le q/(1-s), E_{i+1}\le q/s\)
的取值规则，另并入上面的单面限制及已知为零的面。数值复核用这些上限检验
\(L_i+\min(B_i,0)E_i-E_{i-1}/D_{i-1}-E_{i+1}/D_i>0\)。

以下三种估计都用于给 \(d_i(t)\) 找分段仿射上界。

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  由凹性和端点非负，在 \(t\le s\) 可用 \(q(1-t)/(1-s)\)，在 \(t\ge s\)
  可用 \(qt/s\)。所有同侧记录可取最小值。
\item
  用 \(K\) 在法向 \(n_i\) 的支撑点估计 \(n_i(t)\)。记 \(j=i+1\)，则
\end{enumerate}

\[
 d_i(t)\le(1-t)E_i+t\left(D_iL_i+
 \max\left(0,\frac{\det(n_{i-1},n_j)}{D_{i-1}}\right)E_i\right).
\]

这是因为在直线 \(n_i\cdot x=h_i-e_i\) 上，面 \(i-1\) 的限制使 \(n_j\)
的投影不小于该直线与面 \(i-1\) 交点处的投影。另一方向也有对称估计，用
\(t\) 换成 \(1-t\)，括号内换成
\(D_iL_j+\max(0,\det(n_i,n_{j+1})/D_j)E_j\)，第一项换成 \(tE_j\)。 3.
取第 8 组 \(s=0.64\)、\(q=0.0000344722\) 的一行。一个真实支撑点对面 8 和
0 的松弛量 \(x,y\) 满足 \(0.36x+0.64y\le q\)。于是总有 \(\xi\in[0,1]\)
使

\[
 d_8(t)\le (1-t)\frac{\xi q}{0.36}+t\frac{(1-\xi)q}{0.64}.
\]

用一个共同参数约束整个区间，避免两端分别使用同一松弛量预算。对 (E)
同理引入 \(\eta\)，令
\(e_1\le0.000037625\,\eta\)、\(e_7\le0.0001041(1-\eta)\)。证书用覆盖
\([0,1]^2\) 的闭矩形分支，在每个矩形内分别向上放宽两项。

令 \(U_i(t)\) 为上述可用上界的最小值。各分支内将 (C) 的第二项中 \(e_i\)
换成 \(E_i\)，第三项中 \(d_i(t)\) 换成 \(U_i(t)\)，便得到对非负量
\(e_i,\ell_i,\mu_i\) 的线性估计。

\subsection{5 有理对偶证书}

以下说明何以有限个数能控制无穷多个方向。把 (B)
中的变量移到左侧，每行配乘子 \(F_i\)。将 \(e_i\le E_i\) 配乘子
\(g_i\)，把 \(e_1+(37625/104100)e_7\le0.000037625\) 配乘子 \(m\)，各行
(A) 的右端不超过对应 \(q\) 配乘子 \(c_{i,s}\)，最后 (D) 配乘子
\(\tau\)。有相同参数的记录仍按行分别编号。所有乘子均为非负有理数，未用
(D) 时取 \(\tau=0\)。

加权后的每个 \(e_i\) 系数应不小于 \(L_i\)，每个 \(\ell_i\) 系数 \(F_i\)
应不小于 \(E_i\)。再令 \(b_i=w_i|n_i|^2\)（\(i\notin I\)
时取零）。每个允许的开区间还要检验

\[
 F_i(1-t)+F_{i+1}t
 +D_i\sum_s c_{i,s} G(s,t)+\tau b_i(1-t)
 \ge U_i(t). \tag{F}
\]

这一步逐段精确执行。在相邻两个观测参数之间，左侧是仿射函数，右侧是几条仿射函数的最小值。逐条计算右侧候选减去左侧得到的两端差值。若有一行两端都非正则通过。否则只须找到两行
\((a,b),(c,d)\) 满足 \(a,d\le0\)、\(b,c>0\) 且
\(ad\ge bc\)，因其各自的非正区间覆盖整段。这一检验也用于最左和最右的参数区间。

于是 \(2(|P|-|K|)\) 不超过

\[
 \sum_i(F_iL_i+g_i E_i)
 +0.000037625\,m+\sum_{i,s} c_{i,s}q-\tau T_I.
\]

用 \(2|P|=\sum_i h_iL_i\) 复算得到下表，各值都向下截到十四位小数。

\begingroup\small\begin{longtable}[]{@{}lr@{}}
\toprule\noalign{}
情形 & 面积下界 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
仅 \([4,8]\) & 0.24363045776473 \\
仅 \([1,3]\cup[4,8]\) & 0.24360283697110 \\
任意内削，取等组 \(018\) & 0.24356018822996 \\
取等组 \(028\) & 0.24356022441724 \\
取等组 \(035\) & 0.24358077991401 \\
取等组 \(036\) & 0.24356488683523 \\
取等组 \(037\) & 0.24356050718268 \\
取等组 \(038\) & 0.24356030814230 \\
\end{longtable}\endgroup

在 Fan 目录中执行
\texttt{node\ CheckFan.cjs}。程序先重放两组旧见证，再读取 Fan.json.gz 的
16 条加权记录。每条依次给出 \(S\) 的编号串、取等组编号串、\(\xi\)
的两个端点乘 16、\(\eta\) 的两个端点乘 8、上述乘子按 \(10^{13}\)
放大的整数表。程序按每一情形核对 \(16\times8\)
个参数小格是否均有覆盖，并以有理运算验证共 10285
个闭区间。有限小格只用于覆盖两项共同预算，曲线的所有支撑方向仍由 (F)
整段控制。

\subsection{6 允许外框放大后，上述排除仍然有效}

记
\(\sigma_P(K)=\min\{\lambda:\exists Q\in O(2),\ t,\ QK+t\subset\lambda P\}\)。只要
\(\sigma_P(K)\le\lambda\)，就可以选取等距像，将其缩小到
\(K'\subset P\)。这里 \(|K|=\lambda^2|K'|\)。本节各 \(\lambda\)
下，\(K'\) 仍含长 \(1/\lambda\) 的线段，超过 \(P\) 的竖直跨度。因此第 3
节的取等组与力矩结论 (D) 继续适用。

对单个记录 \((i,s,q)\)，令
\(H=P\cap\{x:n_i(s)\cdot x\le h_i(s)-q\}\)。若有一条长不超过一的折线不能摆入
\(\lambda H\)，就有
\(d_i^{K'}(s)<q\)。本次重新计算每个比例对应的折线和缺额，逐一作精确检验。没有用到
(E)，也没有假定旧折线放宽容器后仍能排除。

具体地，按整数向量 \(z_j\) 记录路径步长，将每步乘以

\[
 \frac{10^{10}}{\sum_j \left\lceil 10^{10}|z_j|\right\rceil}.
\]

记顶点集为 \(X\)。对两种手性 \(\epsilon=\pm1\)，对 \(H\)
的每个正相关三元组 \(I\) 和任取 \(x_j\in X\)，令
\(F_\epsilon=\operatorname{diag}(1,\epsilon)\)，构造向量

\[
 v=\frac{\sum_{j\in I}w_j\left(n_j\cdot F_\epsilon x_j,\ n_j\cdot JF_\epsilon x_j\right)}
 {\sum_{j\in I}w_jh_j}.
\]

这里新增加的半平面也参加编号。若这些向量的凸包内含闭圆盘 \(\lambda B\)
且边界与该圆盘不交，则每个角度总有一条三元组不等式超限。程序先在四个坐标方向取支撑向量。对于相邻两向量
\(u,v\)，若

\[
 \det(u,v)>0,\qquad \det(u,v)^2>\lambda^2 |v-u|^2 ,
\]

就保留该弦。否则沿弦的右法向取最远点插入再检验，相同点跳过。最终闭合折线的每个非零边都满足上述两式。沿每条边辐角严格增加，故折线绕原点至少一周，每个方向均有投影严格超过
\(\lambda\)。

再用第 5 节的有理组合，取 \(m=0\)，仅使用第 4
节前两种分段仿射上界。把所得下界乘以 \(\lambda^2\)，得到

\begingroup\small\begin{longtable}[]{@{}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedleft
\(\sigma_P(K)\) 的假设上限
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
排除用的折线数
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
缺额记录数
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
面积严格下界
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(1.00001\) & 547 & 963 & 0.2435513319652 \\
\(1.0001\) & 486 & 931 & 0.2434383737671 \\
\(1.0005\) & 312 & 891 & 0.2429191098833 \\
\(1.001\) & 282 & 854 & 0.2423006785807 \\
\(1.002\) & 238 & 831 & 0.2412101841959 \\
\end{longtable}\endgroup

特别地，若存在面积至多 \(0.2423006785807\)
的万能凸容器，其任何摆法都不能放入 \(1.001P\)。表中最后一行的数值已被第
23 篇的全局下界超过。

在 Fan 目录执行 \texttt{node\ CheckScaled.cjs}。每个 Scale 文件依次存
\(10^{10}(\lambda-1)\)、整数步长表、\((i,10^8s,10^{10}q,\text{折线编号})\)
表、六个取等组各自的有理组合。复核只需 Node.js 的标准模块。

\subsection{7 跨出原切割区间的三条新支撑线}

以下回到全体单位路径。沿用第 27 稿的十七边形 \(D_6\)
覆盖引理，依赖链也沿用该稿。将第六刀的面 11 改号为 17。以
\(R_i=(n_i,h_i)\) 表示原九行，面 \(9,10\) 是
\(0.505R_j+0.495R_{j+1}-(0,0,0.000491)\)，\(j=4,5\)。以下各面均取相应两行的均值再将高度减
\(d\)。

\begingroup\small\begin{longtable}[]{@{}rcr@{}}
\toprule\noalign{}
面 & 相应两行 & \(10^9 d\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
12 & 4,9 & 175000 \\
13 & 9,5 & 180000 \\
14 & 5,10 & 162400 \\
15 & 10,6 & 164200 \\
16 & 15,6 & 50000 \\
17 & 10,15 & 46000 \\
\end{longtable}\endgroup

记 \(D_9\) 为在 \(D_6\) 上增加三行

\[
 R_{a}=t_a R_3+(1-t_a)R_4-(0,0,d_a),
 \qquad
 \begin{array}{c|rr}
 a&t_a&d_a\\\hline
 34&0.032&0.000538\\
 35&0.020&0.000436\\
 36&0.010&0.000275
 \end{array}
\]

后的二十边形。面序为
\(0,1,2,3,34,35,36,4,12,9,13,5,14,10,17,15,16,6,7,8\)。对一个给定多边形，以面
\(i\) 与其下一面交点标为顶点
\(i\)。程序逐一验证相邻行求交后各约束均成立。鞋带公式给出

\[
 |D_6|-|D_9|>0.00000739009310736.
\]

我们证明凡长不超过一且能放进 \(D_6\)
的平面路径，仍能经正交变换和平移放进 \(D_9\)。因而

\[
 \boxed{\alpha\le |D_9|<0.243666442377882703.}
\]

\subsubsection{7.1 用一条辅助支撑线控制三处接触}

令 \(G_*\) 是在 \(D_6\) 上只增添
\(R_{11}=0.02R_3+0.98R_4-(0,0,0.00055)\) 得到的十八边形。以下
\(W_i,V_i,Y_i\) 分别是 \(D_6,G_*,D_9\) 的顶点。逐顶点核对得到
\(G_*\subset D_9\subset D_6\)。令
\(C_0=W_3\)，\(T_*=\operatorname{conv}\{C_0,V_3,V_{11}\}\)
是辅助支撑线从 \(D_6\) 切下的闭三角形。这里不主张 \(G_*\) 覆盖所有路径。

若存在反例，由摆法紧致性，取逐渐稠密的有限样本后，已有某一有限样本的凸包
\(Q\) 不可摆入 \(D_9\)。因 \(|V_3-V_8|>1\)，该凸包必有内点。将三个
\(d_a\) 同时乘 \(\lambda\)，从零增至一。取最后可摆入的 \(\lambda\)
及一个成功摆法，此时没有任何朝向能严格放入。某个支撑顶点 \(C\)
落在新面上，否则还能增大 \(\lambda\)。

对新面 \(a\)，以 \(E_a^-,E_a^+\) 表示该面在 \(D_9\)
的两端点。因为三条新直线在 \(\lambda=0\) 时都经过 \(C_0\)，与原面 3、4
一起形成的截切折线随 \(\lambda\) 关于 \(C_0\) 等比缩放。所有端点在
\(\lambda=0,1\) 时都满足其余旧行，中间也成立。故新面 \(a\)
上的接触点属于

\[
 T_a=\operatorname{conv}\{C_0,E_a^-,E_a^+\}\subset T_* .
\]

取 \(Q\) 对 \(n_{11}\) 的支撑顶点 \(C'\)。因
\(n_{11}\cdot C'\ge n_{11}\cdot C\)，可知
\(C'\in T_*\)。大多数分支可统一使用 \(C'\)，仅在最后两类次序中改回
\(C\)。

消去平移后所有正相关三元组都是 \((0,i,j)\)，\(i=1,2,3\)，\(j\)
为面序中面 3 之后的任一面，包含三条新面。没有一对平行面。取循环行列式权
\(a_0,a_i,a_j\)，即各自另两法向的行列式。将加权支撑和除以同权高度和得到该组所需倍率，分母因有内点而为正。各组倍率的最大值在当前角度取极小，值为一。其左导数是活跃项左导数的最小值，所以某组三元组的接触点
\(B,D,A\) 在对应面 \(0,i,j\) 上，且

\[
 a_0\det(B,n_0)+a_i\det(D,n_i)+a_j\det(A,n_j)\le0 .
\]

支撑方向遇到一条边时取逆时针末端，使导数公式取左导数。若 \(j\)
为新面，则 \(A\in T_*\)。程序在面 0 的旧端点 \(W_8,W_0\)、面 \(i\)
的旧端点 \(W_{i-1},W_i\) 及三角形 \(T_*\)
三个顶点的全部组合上检验上式左端严格为正，矛盾。这样 \(j\)
只剩十三条旧面。

对 \(Q\)
的顶点取最短开放遍历路径，其长至多一。两边不能真交，否则反向中间一段可缩短。其每个顶点前缀在凸包边界上连续。归纳地，若从已访问区间的端点跳到未访问区间的内部，则两侧还有未访问点，后续路径必穿过刚作的弦。将同一顶点对应的所有支撑标签按圆周次序从已访问一侧依次插入，可以保持每个标签前缀连续。首末顶点可任选一个方向插入。删除不用的标签也保持这一性质。因而对初始四标签
\(C',B,D,A\)，每组只须检查八种次序，正反视为同一类。先固定上述标签插入规则，之后再加标签时沿用它，这保证所有次序兼容。

\subsubsection{7.2 固定角的排除}

在每个固定角节点，取一个内接试验多边形 \(G\subset G_*\)，也可直接取
\(G_*\)。所用弦都连接两个
\(V_i\)。程序核对试验多边形的顶点、包含和正相关三元组。取有理正交变换
\(M\)，对 \(G\) 的三元组 \(T\) 定义

\[
 \Phi_T=\frac{\sum_{i\in T}a_i h_{Q-C'}(M^{\mathsf T}n_i)}
 {\sum_{i\in T}a_i h_i},
\]

这里各行和各权改用 \(G\) 的数据。反例给出 \(\max_T\Phi_T>1\)。证书节点 A
枚举取最大值的三元组，引入其三个支撑标签。只换一个面的竞争三元组，可用已有标签在该方向的投影下估，得到附加线性比较。节点
S 分支判断两个标签谁先访问。叶 L
允许使用以上条件、原接触与力矩、旧容器包含、各标签在所标方向的支撑条件。叶
R 可先删去部分测试。

以 \(C'\) 为原点，使 \(p_m=X_m-C'\)，标签 0 对应 \(C'\)。令
\(C'=C_0+v(V_3-C_0)+w(V_{11}-C_0)\)，其中
\(v,w\ge0,\ v+w\le1\)。非负整数加权得到

\[
 \sum_m f_m\cdot p_m+u v+z w\ge b .
\]

因 \(p_0=0\)，可调整 \(f_0\) 使总力为零。沿路径求和，若长度不超过一，则

\[
 b-\max(0,u,z)\le
 \max_I\left\|\sum_{m\in I} f_m\right\| . \tag{G}
\]

右侧枚举所有可作前缀或补前缀且避开标签 0
的连续区间。程序按两端增删标签的递推检查所有先后限制。若有合法次序，叶证书严格证明上式反向。各行力分量在
\(10^{-36}\) 网格向下取整，因
\(|p_m|\le1\)，每个向量在右端常数处先扣两个网格单位。常数向下、\(u,z\)
向上取整。最后比较正数平方，全部使用整数运算。

有四个分支须另加连续测试。按 \(C',B,D,A\) 编为 \(0,1,2,3\)，它们都是
\((i,j)=(3,8)\)，因此 \(A_y=0\)。

\begin{itemize}
\tightlist
\item
  次序 1 和 2 分别为 \((1,3,2,0)\) 和 \((2,0,3,1)\)。固定角部分分别施加
  \(B_y\ge0.095\) 和 \(B_y\ge0.08\)，其余范围由下节处理。
\item
  次序 6 和 7 分别为 \((3,1,0,2)\) 和
  \((3,1,2,0)\)，直接交给下节处理，并将 \(C'\) 替换为
  \(C\)。事实上，两类均先访问 \(A,B\) 再访问 \(C'\) 和 \(D\)。由
  \(B_x>0.9\) 及 \(C_x,C'_x<0.3\)，若 \(C\) 在 \(B\)
  之前，路径长度至少为 \(2B_x-C_x-C'_x>1\)。所以改用 \(C\) 后仍是 6 或
  7。此时按新面 \(a\) 分开，用 \(T_a\) 替换 \(T_*\)，以 \(E_a^-,E_a^+\)
  替换 \(V_3,V_{11}\)，三角坐标和不等式 (G) 完全相同。
\end{itemize}

\subsection{8 把三个连续旋转同时纳入一个长度不等式}

若每次只试一个固定角，两端略弯而中段很直的路径会产生许多细小的角度分支。以下方法让三次摆放各自选择临界角，再把三次失败所需的支撑点放回同一条路径上。三个角度不必相同，长度预算只有一份。

下文以 \(C\) 统一表示当前使用的原点标签，即次序 1、2 中的 \(C'\) 或次序
6、7 中的实际接触点。对任意正交阵 \(M\)，把 \(M(Q-C)\) 平移到恰好贴紧面
0 和 3 的位置，这两个条件唯一确定平移。若 \(n_j=x n_0+y n_3\)，平移后第
\(j\) 方向的超出量为

\[
 \Delta_j(M)=h_{M(Q-C)}(n_j)-x h_{M(Q-C)}(n_0)
 -y h_{M(Q-C)}(n_3)-(h_j-xh_0-yh_3).
\]

令 \(R(t)\) 表示转角 \(2\arctan t\)
的旋转，\(F=\operatorname{diag}(1,-1)\)。对同一个 \(Q\) 考虑
\(M_0=-R(t_0)\)、\(M_1=R(t_1)F\)、\(M_2=-R(t_2)F\)。每个试验单独选
\(t_h\)，范围如下。

\begingroup\small\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
初始条件
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(t_0\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(t_1\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(t_2\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
次序 1、2 且 \(B_y\le0.08\)，或次序 6、7 全部 & \([-0.045,0.045]\) &
\([-0.145,-0.080]\) & \([-0.137,-0.064]\) \\
次序 1，\(0.08\le B_y\le0.095\) & \([-0.049,0.015]\) &
\([-0.121,-0.052]\) & \([-0.129,-0.060]\) \\
\end{longtable}\endgroup

\subsubsection{8.1 每个试验的十一种记录}

记每个试验区间为 \([l,r]\)。在以下三种情形中总有一种成立。

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  右端 \(\Delta_8\ge0\)。
\item
  左端 \(\Delta_8\le0\)，另有某点在 \(D_9\) 外。
\item
  区间内某处 \(\Delta_8=0\)，另有某点在 \(D_9\) 外。
\end{enumerate}

若前两种都不成立，连续性给出第三种中的根。由于始终不能放进
\(D_9\)，根处必有超出。后两种情形贴紧面 0、3，满足面 8。取
\(O_*=(0.8,0.2)\)，从它向任选的外点发射射线。这条射线离开 \(D_9\)
时必经过以下五段边界之一。

\begingroup\small\begin{longtable}[]{@{}ll@{}}
\toprule\noalign{}
边界 & 初始测试用的直线 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
三个新面 34、35、36 & 辅助直线 11 \\
面 4 & 面 4 \\
从 \(V_4\) 到 \(V_{10}\) & 弦 \(V_4 V_{10}\) \\
从 \(V_{10}\) 到 \(V_7\) & 弦 \(V_{10} V_7\) \\
从 \(V_0\) 到 \(V_2\) & 弦 \(V_0 V_2\) \\
\end{longtable}\endgroup

这里弦从前一顶点指向后一顶点，外法向为顺时针转直角后的方向。程序验证
\(O_*\)
在所有测试线内侧，所选边界段上各点都在相应测试线外侧或线上。故外点在测试线严格外侧，从而相应
\(\Delta_j>0\)。这给出 \(1+5+5=11\) 种记录。

需要更精细时，用节点 C
把三个新面分开，其余多面边界按边数近似二等分，子段各用自己的弦，直至单面。由于固定的是那条射线的出界位置，二分后在某个子段仍有严格超出。这里只在需要的记录上细分，其余记录的超出量条件不变。三轮试验合计
\(11^3\) 个初始组合。

\subsubsection{8.2 怎样检验整段角度}

每个试验引入面 \(0,3,8\)
及所需测试线的支撑标签。即使三个试验在不同角度失败，各支撑标签仍对应最初路径上的点。把它们与四个原始标签一起施加圆周次序及访问前缀条件。选中标签在其方向的投影须不小于相邻标签。次序
1、2
可省去原点标签自身的投影条件。加入所有记录中的超出量条件，严格不等式只按非严格使用。加权后的
(G) 中，各区间的合力变成

\[
 \sum_{m\in I}f_m=u_I+\sum_{h=0}^2 M_h(t_h)^{\mathsf T}v_{h,I}.
\]

其余常数与角度无关。这一步使连续参数可以只在合力上进行估计。

在 \([l,r]\) 内，旋转矩阵由其第一列确定，而

\[
 c(t)=\frac{(1-t^2,2t)}{1+t^2}
 \in\operatorname{conv}\left\{c(l),c(r),
       \frac{(1-lr,l+r)}{1+lr}\right\}.
\]

将 \((1-t^2,2t,1+t^2)\) 写成双线性式 \((1-xy,x+y,1+xy)\) 在 \(x=y=t\)
时的值，对两坐标分别插值即可。第三分量均为正，除去它便得到上述凸组合。端点重合时只用一个矩阵。三个区间独立，所以在至多
\(3^3\) 组顶点上检验 (G) 的反向严格不等式，就覆盖整个参数盒。节点 T
允许把其中一个区间分成两个闭区间。按上节方式向下舍入力分量，各角点矩阵的算子范数小于二，每个向量在常数端扣四个网格单位便足够。

在一个参数盒上先验每个法向纵坐标符号固定。对同在上半圆或下半圆的法向，若在同一变换下，行列式符号固定。若属于不同变换，在角点矩阵上检验行列式符号，一致且非零就可排定先后。其余情形枚举所有符合已知先后的排列。两个法向重合时这样也包括所需的排序。节点
X
只允许在区间缩小后精确证明指定圆序已不可行时结束。每个剩余叶同时检查所有标签前缀的合力界。

\subsubsection{8.3 独立复核}

在 Universal9 目录中执行 \texttt{node\ Check9.cjs}。只需 Node.js
的标准模块和同目录 Shape9.json.gz，不需要求解器。压缩数据的 SHA-256 为
\texttt{e7316c7e20f93552d02c009d35bedc5568851c5ee75aeabcf05c8dbd4f833dd2}。文件中编号
1、2、3 对应固定角部分的 \(i\)，T1、T2 对应次序 1、2 的第一行范围，N1
对应次序 1 的第二行范围。C06、C07、C16、C17、C26、C27 对应新面
34、35、36 各自的次序 6 和 7。每个叶给出线性条件的编号和正整数乘子。

\begingroup\small\begin{longtable}[]{@{}lr@{}}
\toprule\noalign{}
检验 & 计数 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
必需的初始四标签次序 & \(3\cdot13\cdot8=312\) \\
固定角测试节点 A & 1375 \\
固定角叶 & 10244 \\
固定角合力比较 & 3977317 \\
扫角初始组合 & \(9\cdot11^3=11979\) \\
射线出界段细分 C & 456 \\
参数盒二分 T & 65186 \\
排除不可能圆序 X & 6756 \\
扫角先后分支 S & 20015 \\
扫角合力叶 L & 98654 \\
扫角角点合力比较 & 105677730 \\
\end{longtable}\endgroup

固定角的程序保留了辅助面 \(j=11\) 的 24
个多余次序，上表固定角节点和叶的统计含这些额外检验。面积输出中带 Proxy
字样的两行只对应辅助多边形。实际容器满足
\(\lfloor10^{35}|D_9|\rfloor=24366644237788270228136211940306370\)。全部初始分支的反例均被排除，完成覆盖传递。第
1 节的结论也可用于
\(D_9\)，所以继续在这个二十边形内部重画边界，最多还可节省不到
\(0.000106263\)
的面积。这个剩余量依赖外框，不能用于排除伸出该外框的形状。

\subsection{9 十次覆盖传递得到二十七边形}

把 \(D_9\) 的面 \(34,35,36\) 依次改号为 \(18,19,20\)，辅助直线仍记为
11。按下表顺序添加面 \(c\)，每次按原尺度取
\(R_c=(R_p+R_q)/2-(0,0,d)\)。依次记得到的容器为
\(D_{10},\ldots,D_{19}\)。

\begingroup\small\begin{longtable}[]{@{}rcr@{}}
\toprule\noalign{}
\(c\) & \((p,q)\) & \(10^6d\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
21 & 4,12 & 12 \\
22 & 12,9 & 59 \\
23 & 9,13 & 58 \\
24 & 13,5 & 55 \\
25 & 5,14 & 53 \\
26 & 14,10 & 45 \\
27 & 10,17 & 25 \\
28 & 17,15 & 7 \\
29 & 15,16 & 7 \\
30 & 16,6 & 30 \\
\end{longtable}\endgroup

在最终容器中，面 9、5、10 的约束已冗余。保留下来的面依次为

\[
0,1,2,3,18,19,20,4,21,12,22,23,13,24,25,14,26,27,17,28,15,29,16,30,6,7,8 .
\]

这里每一步都传递全部单位长度预算的路径覆盖，结论为

\[
 \boxed{\alpha\le |D_{19}|<0.243664296793231623.}
\]

相对 \(D_9\) 又减少了 \(0.00000214558465107\) 以上。以下给出相对第 7、8
节的全部变化。

\textbf{起始接触。} 每次只将当前 \(d\) 乘 \(\lambda\)
从零增至一，其余已添加的行保持不动。反例在最后可摆入的 \(\lambda\)
下，必有支撑顶点 \(C\) 接触当前面。设 \(W_p\) 是原 \(D_9\) 上面 \(p,q\)
的交点，\(E^-,E^+\) 是满深度新直线与 \(p,q\) 各自的交点。始终有

\[
 C\in\operatorname{conv}\{W_p,E^-,E^+\}.
\]

这个包含只用到旧面 \(p,q\)
的两条不等式，即便其中一面在此步前后退化，仍然成立。初始标签用
\(C,B,D,A\)，其余三个点按第 7 节的左导数选取。若 \(j\) 就是当前面，则取
\(A=C\)。此时同向标签按编号排序，程序允许的次序覆盖所有实际次序。面
\(18,19,20\) 仍可通过严格正的力矩检验排除，程序用 \(D_9\)
的边端点逐一检验。其余旧面、此前添加的面和当前面均纳入枚举，包括可能已经冗余的约束。非退化反例的理由同前，取最终容器中顶点
3 和 8 之间的线段即可。

\textbf{测试容器和朝向。} 每一步的反例都不能放入
\(D_{19}\)，因为它包含于该步的目标容器。因此全部步骤都能用同一批内接于
\(D_{19}\) 的多边形作固定角测试，也能用同一条 \(D_{19}\)
的边界作连续测试。下面以 \(V_i\)
指最终二十七边形的顶点。出界的五段边界依次是面 18 至 20、面 4、从
\(V_4\) 至 \(V_{26}\)、从 \(V_{26}\) 至 \(V_7\) 以及从 \(V_0\) 至
\(V_2\)。第一段仍可用辅助直线 11，末三段用弦。

仅对 \((i,j)=(3,8)\) 的下列次序使用连续测试，编号与第 7
节相同。阈值以下含等号，固定角部分在其余范围内检查，阈值处允许重叠。

\begingroup\small\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
次序
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
连续测试范围
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
变换及其参数区间
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
1，即 \((1,3,2,0)\) & \(B_y\le0.13\) 用于 \(c=22,23\)，其余步骤为
\(B_y\le0.11\) & \(M_1\) 取 \([-0.145,-0.05]\)，\(M_2\) 取
\([-0.137,-0.045]\) \\
2，即 \((2,0,3,1)\) & 仅 \(c=21,\ldots,25\) 且 \(B_y\le0.085\) & \(M_0\)
取 \([-0.045,0.045]\)，\(M_1\) 取 \([-0.145,-0.05]\) \\
6，即 \((3,1,0,2)\) & 全部 & \(M_0\) 取 \([-0.1,0.05]\) \\
\end{longtable}\endgroup

每次只用表中列出的一个或两个变换，仍可逐一列出每个变换的十一种记录，再用
(G) 在同一条路径上作合力比较。

\textbf{复核。} 在 Universal19 目录运行
\texttt{node\ Check19.cjs}，同目录 Shape19.json.gz 的 SHA-256 为
\texttt{bb15c04ce22a1568d9e182df7e90c3c4bb9e42fc588649720524128a51996243}。十组数据依次对应表中十行。每组编号
1、2、3 对应固定角的 \(i\)，X、Y、S
对应上表三个连续测试。程序单独重算面积，并核对新旧目标几何包含所需的全部顶点和法向。复核所得

\[
 \lfloor10^{35}|D_{19}|\rfloor=24366429679323162264410005640147981.
\]

\begingroup\small\begin{longtable}[]{@{}lr@{}}
\toprule\noalign{}
检验 & 计数 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
初始四标签次序 & 4440 \\
固定角测试节点 A & 10439 \\
固定角叶 & 42576 \\
固定角合力比较 & 5669266 \\
扫角初始组合 & \(15\cdot11^2+10\cdot11=1925\) \\
出界段细分 C & 147 \\
参数盒二分 T & 5268 \\
排除不可能圆序 X & 691 \\
扫角先后分支 S & 7916 \\
扫角合力叶 L & 15157 \\
扫角角点合力比较 & 2920775 \\
\end{longtable}\endgroup

第 1 节还说明，在这一二十七边形内部继续优化的面积降幅小于
\(0.000104117\)。

\subsection{10 强制路径的两次交接}

沿第 6、7 面法向之间插值，取

\[
 n(t)=(1-t)n_6+tn_7,\quad h(t)=(1-t)h_6+th_7,\quad
 d_K(t)=h(t)-h_K(n(t)).
\]

对任何通用凸容器 \(K\subseteq P\)，一族中心对称的三段 Z
形、两组两端带弧的 U 形和一条不对称的 34 段折线 \(V\) 分别给出

\[
 d_K(t)\le d_Z(t),\quad
 d_K(t)<\min\{d_V(t),d_{U_1}(t),d_{U_2}(t)\},\qquad 0\le t\le1 .
\]

第一组 U 形给出 1002 条直线的下包络，第二组再利用第 2
面给出一条直线。只比较这三类旧界时，交接顺序是 \(Z,U_2,U_1\)。加入 \(V\)
后，第二组 U 形的必要界整段被严格改进，新的交接顺序是
\(Z,V,U_1\)，两个切换点满足

\[
 \boxed{0.0006779035<t_1<0.0006779036,\quad 0.0730523030<t_2<0.0730523031.}
\]

这两个点是已证必要界的交点。所有路径共同允许的最大切深仍可能更低。下表列出
\(Z,U_1\) 两界。中间区间显著更强的直线为
\(10^{12}d_V(t)=62609581+2418678141t\)。

\begingroup\small\begin{longtable}[]{@{}rrr@{}}
\toprule\noalign{}
\(t\) & \(10^6d_Z(t)\) 的上界 & \(10^6d_{U_1}(t)\) 的上界 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
0 & 46.945104 & 151.699430 \\
0.005 & 174.438348 & 158.186422 \\
0.01 & 301.616182 & 164.600927 \\
0.05 & 1307.683000 & 213.315854 \\
0.1 & 2536.872045 & 267.747222 \\
0.2 & 4900.574832 & 355.342521 \\
0.5 & 11234.016181 & 453.318277 \\
1 & 19265.713464 & 104.052986 \\
\end{longtable}\endgroup

\subsubsection{10.1 一条 U
形路径同时限制全段方向}

附录 Join 中 Arc.json 的每行给出九个路径参数和两个有理数。前六个参数除以
\(10^{15}\) 得 \(r,u,v,w,h,Y\)，后三个除以 \(10^{11}\) 得
\(p,q,g\)，另两个数除以 \(10^{12}\) 得 \(c_6,c_7\)。先用未缩放坐标，取
\(e(t)=(1-t^2,2t)/(1+t^2)\)。按次序连接

\[
 A=(0,0),\quad B=(w,0),\quad C=H-YJ e(g),\quad D=(r,h),
 \quad E=(u,v),\quad F=Y e(p),\quad G=Y e(q),\quad H=(w,Y).
\]

\(J\) 为逆时针直角旋转。\(BC\) 沿 \(H-YJ e(t)\) 从 \(t=0\) 到
\(g\)，\(FG\) 沿 \(Y e(t)\) 从 \(p\) 到
\(q\)，其余相邻点用线段。统一除以
\(\rho=1+10^{-14}\)。用有理平方根上界及 \(\arctan x\) 截到 \(x^{21}/21\)
的交错级数上界，对 \(g\) 和 \((q-p)/(1+pq)\)
计算弧长，程序验证每条缩放后长度不超过一。

\textbf{全段结论。} 仅假设容器满足旧面 0、1、8 并能容纳该行路径，便有

\[
 d_K(t)< (1-t)c_6+t c_7,\qquad 0\le t\le1 .
\]

例如从零开始编号的第 500 行给
\((10^{12}c_6,10^{12}c_7)=(489991737,416644815)\)。这里任意一个方向的违反都足以排除该路径，即使可以自由翻面和旋转。

证明时把右端减去上述线性切深后的行暂记作面
9。取一组三个面和三个顶点的配对，用正行列式权 \(w_i\) 消去平移。用
\(P_i\) 表示所配顶点的未缩放坐标，翻面时先取 \((x,-y)\)，构造

\[
 z=\frac{\sum_i w_i(n_i\cdot P_i,n_i\cdot JP_i)}{\sum_i w_i h_i}.
\]

若在角度 \(\theta\) 下可放入，则每个这样的 \(z\) 都须满足
\(z\cdot(\cos\theta,\sin\theta)\le\rho\)。按``面号、顶点''配对，未翻面和翻面各用一条闭合链。

\begin{verbatim}
0A1A8G 0A1A8F 0A1A8E 0H1A8E 0H1H8D 0E1H8B 0D1E8A 0D1E9H 0B1D8H 0A1A8H
0H1H8B 0H1H8C 0H1H8D 0A1H8D 0A1H8E 0A1A8E 0D1A8G 0E1D8H 0E1D8A 0H1E8A 0H1H8A
\end{verbatim}

两链都按上述顺序返回首项。第一对相邻顶点随相应圆弧的支撑标签连续变化，扫出以原点为心的逆时针短弧，程序检验半径严格大于
\(\rho\)。其余相邻顶点用线段。程序验证相邻两向量的行列式严格为正，且其直线离原点的距离严格大于
\(\rho\)。于是沿闭链极角连续增加，覆盖所有射线。对给定角度，若该射线与一条线段相交，则至少有一个端点投影超过
\(\rho\)。若与第一段圆弧相交，弧上对应点即给出超限。这排除了所有角度。

上述检验在整段 \(t\) 上成立。写齐次点为 \((x,H)\)，表示
\(x/H\)。只有配对 0D1E9H 的齐次坐标会依赖
\(t\)，且各分量仿射，分母为正。对相邻点
\((x,H),(y,L)\)，所需的两个不等式为

\[
 \det(x,y)>0,\qquad \det(x,y)^2-\rho^2\|Hy-Lx\|^2>0.
\]

前者仿射，后者至多二次。把后者写在基 \((1-t)^2,2t(1-t),t^2\)
中，逐系数验证严格正，即得全段结论。定义 \(d_{U_1}\)
为所有这些线性切深的最小值。

\textbf{利用第 2 面。} 用同样的缩放约定，另取九个参数 \[
\begin{gathered}
368313572526545,\ 404260399628198,\ 265139408378431,\\
86053203638412,\ 1281046623578,\ 442184529236443,\\
54413824040,\ 67418759289,\ 227737730 .
\end{gathered}
\]

未翻面链在 0H1A8E 后插入 0H1A8D，将 0D1E8A、0D1E9H 改为
0D2E8A、0D2E9H。翻面链将 0E1D8H、0E1D8A 改为 0E2D8H、0E2D8A。同法得 \[
 d_{U_2}(t)=10^{-12}\big((1-t)143486717+t3273213837\big).
\]

这条证书使用第 0、1、2、8 面及新的第 9 面。

\textbf{一条打破两组原预测的折线。}
试图证明两处更深切口仍然通用时，连续出现同一类难以排除的记录。它们依次接触面
8、0、3 和新切面。由临界位置反推，一段短弧上的支撑点控制面
2，其前后发生面 1、3
的交换。将弧段离散为很短的弦，并保留两端切线，得到附录 CheckV.cjs 中的
35 个有理点，坐标分母为 \(10^{15}\)。按 \(P_1,P_2,\ldots,P_{34},P_0\)
的次序连接，得到折线 \(V\)。逐段取有理长度上界，合计不超过 \[
 \frac{999999999998891792705403448}{10^{27}}<1.
\]

这条折线同时给出 \[
 \boxed{d_K(t)<d_V(t)=10^{-12}\big((1-t)62609581+t2481287722\big).}
\]

例如在 \(t=0.005\) 和 \(0.01\) 分别得到 \(10^6d_K(t)<74.702971705\) 和
\(10^6d_K(t)<86.79636241\)，排除了切入 \(110\) 和 \(100\)
个百万分之一的两个尝试。它们原先都满足 \(Z,U_1,U_2\) 所给的必要条件。

复核方法仍是闭链检验，只须把比较半径换为一，且全程使用直线段。文件中每个记录
\((m,a,b,c)\) 若 \(m\ne9\)，表示三组配对 \((0,P_a),(m,P_b),(8,P_c)\)。若
\(m=9\)，则表示 \((0,P_a),(3,P_b),(9,P_c)\)，其中面 9 是削去 \(d_V(t)\)
的新面。未翻面链有 41 项，翻面链有 8 项。只有一项含面
9，所以前述仿射和二次式检验可以原样使用。这是折线本身的证书，无须假设弧段正好属于某条极值曲线。

\subsubsection{10.2 Z
形的支持点与两次交接}

为便于独立复核，以下重述第 27 稿的 Z 形引理并扩展其使用区间。记
\(a=n_0,b=n_3,e=n_8\)，\(s=-b_x/a_x,\ k=b_y+sa_y,\ g=b-ke,\ H=s h_0\)。令
\(m_y=-y a-b\)。第 4 至 7 面之间的所有法向都可唯一写成
\(\lambda m_y\)，其中 \(\lambda>0\)，\(y_7\le y\le y_4\)，\(y_i\) 对应
\(n_i\)。这一整段在原验证区间 \([0.85,1.51]\) 内。

取唯一正解 \(S,z\) 和对应向量

\[
 |Sg+b|=2z,\qquad |Sb-ya|=z,\qquad E=\frac{Sg+b}{2z},\quad L=\frac{Sb-ya}{z}.
\]

消去 \(z\) 的二次式首项正、常数负。取

\[
 r=\frac{H-b\cdot L}{g\cdot E-2b\cdot L},\quad U=rE,\quad V=(1-2r)L,\quad
 A_0=\left(\frac{h_0-a\cdot U}{a_x},0\right).
\]

记 \(X(y)=A_0+U+V,\ F(y)=z-SH-yh_0\)。由 \(0<r<1/2\)，折线
\(Q=(0,U,U+V,2U+V)\) 长为一。对它的支撑函数采用

\[
 H_Q=s h_Q(a)+h_Q(b)+k h_Q(e),\qquad
 G_Q=y h_Q(a)+h_Q(b)+h_Q(m_y).
\]

直接用第 2、4、1 个顶点和第 2、4、3 个顶点分别下估，得到 \(H_Q\ge H\) 及
\(G_Q\ge z-SH\)。第 27 稿的角度检验给出，对每个正交变换
\(M\ne\pm I\)，都有 \(H_{MQ}>H\) 或 \(G_{MQ}>z-SH\)。程序仍在
\(10^{-26}\)
的区间网格上复核这一检验。用中心对称将转角限于半圆，按半角正切细分。固定
\(y\) 后，两支撑和的顶点下估和目标值都随 \(r\)
仿射。分别在其区间两端检验，角区间内可将单位方向写为两端的非负组合，系数和至少一。近零角用转动差
\(2t(d-th)/(1+t^2)\) 的符号，其中 \(h\) 是零角值，\(d\)
是角导数。其余区间的检验使用两个差的同一非负组合。此次共通过 1985 个
\(y\) 区间。

因为 \(H_K\le H\)，且 \(K\) 可容纳 \(Q\)，必有
\(h_K(m_y)\ge F(y)\)。这个界在各方向间相容。用参数 \(v\) 生成的
\(U_v,V_v\) 满足 \(g\cdot U_v+b\cdot V_v=H\)，从而

\[
 \begin{aligned}
 m_y\cdot X(v)+yh_0+SH
 &=(Sg+b)\cdot U_v+(Sb-ya)\cdot V_v\\
 &\le z(2|U_v|+|V_v|)=z .
 \end{aligned}
\]

当 \(v=y\) 取等。因此若 \(n(t)=\lambda m_y\)，则

\[
 d_Z(t)=h(t)-\lambda F(y)
 =\min_v\bigl(h(t)-n(t)\cdot X(v)\bigr)
\]

是凹函数。这里 \(v\) 取遍 \([y_7,y_4]\)。令 \(t_0=0.02\)。在 \(t_0\)
取等的直线斜率大于 \(0.02\)，\(d_{U_2}\) 的斜率在 \((0.003,0.004)\)
中，\(d_{U_1}\) 各直线的斜率都小于 \(0.002\)。由凹性，\(d_Z-d_{U_2}\) 在
\([0,t_0]\) 上严格递增，另有 \(d_{U_2}-d_{U_1}\)
在全段严格递增。直接代入得这两对界的交点分别在
\((0.0043150479,0.0043150480)\) 和 \((0.0044839682,0.0044839683)\)
中。在 \([t_0,1]\) 上，凹函数 \(d_Z\) 两个端点均高于
\(0.0005\)，而第一组 U 形第 500 行的两端均低于此数。故此后 \(Z\)
始终弱于 \(U_1\)。若去掉第二组，原有的 \(Z\) 与 \(U_1\) 交点在
\((0.0043278836,0.0043278837)\) 中，恰落在第二组 U 形发挥作用的区间内。

加入 \(V\) 后，其直线两端均比 \(d_{U_2}\) 小，斜率在 \((0.002,0.003)\)
中。因此同一个斜率论证成立，把 \(d_{U_2}\) 换成 \(d_V\)
即可。代入节首给出的四个有理端点，分别验证两对差异号，即得新的两个切换点。

\subsubsection{10.3 允许整段法向任意切割的面积门槛}

若 \(K\) 由原九边形 \(P\) 与任意多条外法向落在
\(\operatorname{cone}(n_4,n_7)\) 的闭半平面相交得到，且 \(K\) 通用，那么

\[
 \boxed{|K|>0.24364922030147188.}
\]

若在此基础上允许预先加入第 7 节的三条固定直线，即本节的面
18、19、20，则有

\[
 \boxed{|K|>0.24364366957438003.}
\]

这两式分别适用于第八稿十一边形及本节二十七边形作为起始外框，因为其余新增法向已在允许的范围内。

证明使用实际被迫保留的点。对第 \(l\) 条 U 形证书或折线 \(V\) 的证书，令
\(P_l\) 为 \(n_6,n_7\) 两行分别减去 \(c_6,c_7\) 后的直线交点。则
\(n(t)\cdot P_l\le h_K(n(t))\)。在第 4 至第 6 面间，程序另检查
\(n_4,n_6\) 对 \(P_l\) 的投影都小于对 \(X(y_6)\)
的投影，所以这段新增半平面也都保留 \(P_l\)。所有 \(X(v)\)
则直接由上面的柯西不等式保证。

用 \(m_{y_4}\cdot x=F(y_4)\) 截原面 3，若已有三条固定直线则改截面
20。另一端以第 1000 条 U 形的 \(n_7\) 直线截面
8。把这两个交点和上部、右部其余固定顶点保留。分别用
\(X(y_4)\)、\(P_{1000}\) 在 \(n_4,n_7\)
的投影支配相应端的固定顶点，故它们也均被保留。程序还逐点检查所用点满足所有外框约束。

沿边界依次采用固定顶点、从 \(y_4\) 到 \(t=0.0006779035\) 对应参数等分
3072 段所得的 3073 个 \(X(v)\)、折线 \(V\) 的点、第一组第 73 至 1000 条
U 形的点和最后的固定顶点。以 \((0.66,0.16)\)
为中心检验相邻射线行列式为正且向上过轴仅一次，保证所得多边形无自交。其凸包包含于
\(K\)，故鞋带面积给出下界。两个下界在 \(10^{26}\) 倍后分别至少为
24364922030147188622486548 和 24364366957438003883214334。

\textbf{复核。} 在 Join 目录执行 \texttt{node\ CheckJoin.cjs} 会同时检查
CheckU.cjs、Arc.json、CheckV.cjs、Z
形的全角度条件、两次切换和面积。Arc.json 的 SHA-256 为
\texttt{9b087739ddc8e6e9ad36224329f50039b7d440a5fe4fe92a9fb65527d038df17}。

\subsubsection{10.4 同时压缩两侧的代价}

令

\[
 b_K(s)=(1-s)h_1+s h_2-h_K((1-s)n_1+s n_2).
\]

对任何通用凸容器 \(K\subseteq P\)，下表每格均给出一个严格不等式

\[
 \boxed{10^{12}\big(b_K(s)+\tfrac12 d_K(t)\big)<C(s,t).}
\]

\begingroup\small\begin{longtable}[]{@{}rrrr@{}}
\toprule\noalign{}
\(s\backslash t\) & 0 & 0.0044 & 0.01 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
0.1 & 170661900 & 174052301 & 178210991 \\
0.25 & 271572227 & 275504863 & 280502307 \\
0.5 & 332379170 & 337349023 & 343628013 \\
0.75 & 264057277 & 270018854 & 277559625 \\
1 & 72156812 & 79053669 & 87784475 \\
\end{longtable}\endgroup

例如，若法向 \(0.99n_6+0.01n_7\) 切入 \(0.0001\)，则第 2
面的剩余可切深度小于
\(0.000037784475\)。分别优化两边时若忘记这项代价，可能把两套互不相容的切口叠加。

\textbf{证明。} 设新面 9 沿 \((1-s)n_1+s n_2\) 切入 \(x\)，将面 6 换为沿
\(n(t)\) 切入 \(y\)。对固定 \((s,t)\)，文件 Joint.json 每行给出一个整数
\(A_k\) 及第 10.1 节约定的九个路径参数。自 \(k=0\) 起，取

\[
 x_k=A_k10^{-12},\qquad y_k=k10^{-5},\qquad x_k+y_k/2\le C(s,t)10^{-12}.
\]

\(t=0\) 时有 6 行，由 \(d_Z(0)<0.00005\) 得 \(d_K(0)\) 在表中 \(y\)
范围内。另两列各有 18 行，分别由 \(d_{U_2}(0.0044)\) 与
\(d_{U_1}(0.01)\) 小于 \(0.00017\)
得到同样结论。若某格不等式失效，在相邻两行之间线性插值得
\(y=d_K(t)\)，则相应的 \(x\le b_K(s)\)。容器必须位于这两条插值半平面内。

以同一权重逐点线性插值两条路径，各段分别使用共同的单位区间参数，弧段采用等角速率。由三角不等式，插值路径长度不超过一。未翻面与翻面的两条排除链改用

\begin{verbatim}
0A1A8G 0A1A8F 0A1A8E 0H1A8E 0H1A8D 0H1H8D 0E1H8C 0D8A9E 0D6H9E 0C1D8H 0A1A8H
0H1H8B 0H1H8C 0H1H8D 0A1H8D 0A1H8E 0A1A8E 0D1A8G 0E8H9D 0E8A9D 0H1E8A 0H1H8A
\end{verbatim}

除首段圆弧外，第 10.1 节的齐次坐标各分量对插值参数 \(\theta\)
仿射。行列式和直线距离比较分别是二次和四次多项式。将其展开到
\((1-\theta)^{m-i}\theta^i\)，逐系数验证正性。

首段两端的行列式也如此验证。为保证中间弧段，令 \(T=10^{11}\)，\(m\)
为两行所存三个角参数整数差的最大绝对值。对应两点的相位差至多
\(2m/T\)，故沿两相位中线的投影至少为各自模长乘
\(1-m^2/(2T^2)\)。程序对每一端的圆弧半径 \(R\) 检查

\[
 R(1-m^2/(2T^2))>\rho .
\]

由于分母正，插值后的归一化向量仍是这两向量的凸组合，模长也严格超过
\(\rho\)。两弧均在共同的直角扇区中，故插值曲线连续覆盖其首尾间的所有方向。由闭链排除全部转角，矛盾。

\textbf{复核。} 在 Join 目录执行 \texttt{node\ CheckJoint.cjs}。

\subsubsection{10.5 对一切通用凸容器成立的五方向不等式}

本节去掉 \(K\subseteq P\)。选定坐标系后，记

\[
 e_i=h_i-h_K(n_i),\quad
 \alpha_i=-\frac{n_{ix}}{n_{0x}},\qquad
 \beta_i=n_{iy}+\alpha_i n_{0y},\qquad
 E_i=e_i+\alpha_i e_0+\beta_i e_8,\quad i=1,2,6 .
\]

这里 \(n_i+\alpha_i n_0+\beta_i n_8=0\)，故 \(E_i\) 与平移无关。\(e_i\)
可以为负。再记 \(\eta=E_1,\ \nu=E_6,\ \kappa=-\beta_2/\beta_6\)，取

\[
\begin{aligned}
 f(\eta)&=\begin{cases}
 -0.112\eta+6\eta^2,&\eta\le0,\\
 \max(-0.110\eta,-0.0000363),&\eta\ge0,
 \end{cases}\\
 g(\nu)&=\max\{-\kappa\nu-0.000060(\kappa-0.503),\ -0.503\nu,\ -0.000042252\}.
\end{aligned}
\]

\textbf{定理。} 任意通用凸容器，在任意正交变换后的坐标系中，均满足

\[
 \boxed{E_2<0.0000723+f(E_1)+g(E_6).}
\]

三个平移不变量由同一个容器取值，三项共同使用同一个坐标系。其中央线性段给出一个更容易使用的推论。若
\(K\subseteq P\)，则

\[
 \boxed{e_2+0.110 e_1+0.503 e_6+c_0 e_0+c_8 e_8<0.0000723,}
\]

其中
\(c_0=\alpha_2+0.110\alpha_1+0.503\alpha_6\in(0.7444864543,0.7444864544)\)，\(c_8=\beta_2+0.110\beta_1+0.503\beta_6\in(0.9635030433,0.9635030434)\)。特别地，向内移动面
0 或 8 时，也会消耗面 2 的余量。

\textbf{矩形上的证明。} 将 \(K\) 平移到面 0 和 8 的实际支撑值恰好为
\(h_0,h_8\)，面 1、2、6 的切深正好是 \(\eta,E_2,\nu\)。先考虑矩形

\[
 -0.009\le\eta\le0.00033,\qquad -0.000060\le\nu\le0.000084 .
\]

沿 \(\eta\) 轴，负半段取程序中列出的 42 个节点，单位
\(10^{-6}\)，最后一个为零。非负半段取 12 个等距小区间。沿 \(\nu\) 轴取
12 个等距小区间。共 \(53\cdot12=636\) 个矩形。每个网格点选一条第 10.1
节定义的 U 形，数据在 Balance.json 中。面 9 改为沿 \(n_2\) 切入
\(x\)。面 1、6 分别切入 \(\eta,\nu\)。网格点取

\[
 x=0.0000723+f_0(\eta)-0.503\nu.
\]

非负半段 \(f_0(\eta)=-0.110\eta\)。负半段令 \(r=-10^6\eta\)，取
\(10^{12} f_0(\eta)=111800r+\lfloor23r^2/4\rfloor\)。区间内线性插值。程序检查二次式的最小值，验证每段均有
\(f_0\le f\)。

对任一矩形，以相同凸组合插值四个角点的路径和高度，使参数等于给定的
\(\eta,\nu\)。路径长度仍不超过一。对第 10.4
节相同的两条标签链，每个齐次坐标仍对组合系数线性。把行列式和距离用到的向量写为

\[
 d=\det(X,Y),\qquad v=H Y-L X ,
\]

其中相邻的齐次点是 \((X,H),(Y,L)\)。把 \(d,v\)
展成组合系数的二次式。对每个单项式，其系数分别记为
\(d_{ij},v_{ij}\)。程序在每一非弧段上直接验证
\(d_{ij}>\rho\|v_{ij}\|\)，由三角不等式即有
\(d>\rho\|v\|\)。角点使用的正齐次尺度若不同，二次交叉项只会乘以两个尺度的乘积，不影响比较。首段的行列式也逐项验证，弧段投影则用四个角点中相位参数的最大差，沿最小和最大相位的中线作第
10.4 节的检验。由此若 \(E_2\ge x\) 就不可能放入该路径。

\textbf{矩形外的证明。} 若 \(\eta>0.00033\)，可直接放宽面 1 的要求，若
\(\nu>0.000084\)，同样可放宽面 6。对 \(\nu<-0.000060\)，两条链中只有标签
0D6H9E 用到面 6。该组三元组的正权中面 6 和 2 之比是
\(\kappa\)，所以对高度的要求仅用到 \(E_2+\kappa\nu\)。取端点
\(\nu_0=-0.000060\) 的证书。只要 \(E_2\) 比端点门槛再增加
\(\kappa(\nu_0-\nu)\)，则该组三元组和其余各组的加权高度都不增，仍会导出矛盾。这里
\(\kappa>0.503\)，正好得到上述 \(g\)。

最后，若 \(\eta<-0.009\)，写 \(n_1=A n_0+B n_2\)，其中
\(A,B>0\)。支撑函数次可加性给出

\[
 B E_2\le\eta+A h_0+B h_2-h_1<\eta+0.009<0 .
\]

此时定理右端严格为正。至此完成全域证明。

\textbf{内切情形的线性推论。} 若推论失效，由 \(e_i\ge0\)
可等比例缩小五项切深，得到左端恰为 \(0.0000723\)
的一组数。只需对缩小后的五条半平面使用上述证书，实际容器仍在这五条半平面内。以
\(10^{-6}\) 为单位，缩小后有 \(e_0<98,\ e_8<76\)。第 10.4 节的第一格给出
\(0.9e_1\le b_K(0.1)<170.6619\)，第 10.2 节给出
\(e_6<47\)，所以缩小后仍有 \(e_1<190,\ e_6<47\)。代回即得
\(0\le \eta<330,\ -60<\nu<84\)，恰在线性部分。于是五条半平面不可能容纳所有路径，矛盾。

\textbf{复核。} 在 Join 目录执行
\texttt{node\ CheckBalance.cjs}。线性推论还引用了同目录 CheckJoint.cjs
和 CheckJoin.cjs 得到的两个单项上界。

\subsubsection{10.6 交接界共用的三方向支撑和}

原框的四个面也可以一起移动。沿用 \(e_i,E_i\) 的定义并增添 \(i=3\)。对
\(i=1,2,3\) 分别解

\[
 n(t)+A_i(t)n_0+B_i(t)n_i=0.
\]

两系数在 \([0,1]\) 上均为正，且都是仿射函数。它们是第 10.1
节的行列式权除以面 9 所得权。因此

\[
 D_i(t)=d_K(t)+A_i(t)e_0+B_i(t)e_i
\]

是平移不变量。对任意通用凸容器，若同一坐标系中有
\(E_1,E_2,E_3\ge0\)，则在同一整段上同时成立

\[
 \boxed{
 D_3(t)\le d_Z(t),\qquad D_3(t)<d_V(t),\qquad
 D_1(t)<d_{U_1}(t),\qquad D_2(t)<d_{U_2}(t).
 }
\]

这条推论允许容器跨过原框的一些边。证明只用到各标签的加权高度。对于使用面
\(0,i,8\) 的标签，实际加权高度不超过原值正好等价于
\(E_i\ge0\)。对于使用面 \(0,i,9\) 的标签，若 \(D_i(t)\)
达到对应证书的切深，实际加权高度也不超过该证书的值。因此同一排除链依然适用，得到三个严格不等式。对
Z 形，条件 \(E_3\ge0\) 给出 \(H_K\le H\)。第 10.2
节的角度检验于是直接给出 \(G_K\ge z-SH\)。因
\(A_3=\lambda y,\ B_3=\lambda\)，这就是第一式。

特别地，\(Z\) 和 \(V\) 约束完全相同的支撑和。在 \(K\subseteq P\)
时，若同时收紧面 0 或面
3，相应切深预算在整个区间上减少同一个仿射函数，二者相互切换的位置保持不动。

\subsection{11 第 6、7
面之间的覆盖传递}

第 10 节已给出 \(t=0.005\) 处的严格必要界
\(d<0.000074702971705\)。现在从可行的一侧考察同一方向。令

\[
 R_{11}=0.995 R_6+0.005R_7-(0,0,0.0000352),\qquad
 D_{20}=D_{19}\cap\{x:n_{11}\cdot x\le h_{11}\}.
\]

这是一个二十八边形。我们证明

\[
 \boxed{\alpha\le |D_{20}|<0.243663182145183423.}
\]

\textbf{覆盖传递。} 将 \(R_{11}\) 的切深换成 \(0.000110\) 得到测试多边形
\(G\)。由第 10 节，\(G\) 放不下折线 \(V\)。这里只用到
\(G\subset D_{20}\)，所以任何无法放入 \(D_{20}\) 的路径都无法放入 \(G\)
的任何内接多边形。

记 \(W_i,V_i\) 分别为 \(D_{19},G\) 第 \(i\) 个面的末端点。将 \(D_{20}\)
的切深从零连续增加到目标值。若有反例，依照第 7、9
节选取四个初始标签。第一个标签 \(C\) 满足

\[
 C=W_6+u(V_6-W_6)+v(V_{11}-W_6),\qquad
 u,v\ge0,\quad u+v\le 0.32 .
\]

这是因为实际切下的三角形与 \(G\) 对应的三角形关于 \(W_6\) 位似，比例为
\(0.32\)。其余三个标签按左导数选取。当 \(j=11\) 时仍取
\(A=C\)。程序逐一复核正相关三元组、面 18 至 20 的正力矩排除以及
\(|V_3-V_8|>1\)。剩下的初始次序共有 \(3\cdot21\cdot8=504\) 个。

这一次无需扫角。把第 7.2 节的固定角试验全部改在 \(G\)
或其内接多边形上执行。部分试验用弦
\(V_3V_{30},V_{26}V_{30},V_3V_6,V_{30}V_7\)
代替一段折线，程序逐顶点核对内含性。为了与第 7.2
节的记号区分，若加权后得到

\[
 \sum_m f_m\cdot p_m + a u+b v\ge c,
\]

则原有的合力比较左端换成
\(c-0.32\max(0,a,b)\)。程序对实际扣去的量向上舍入至整数网格。每个叶的条件都与长度预算或先后次序矛盾，故全部路径覆盖从
\(D_{19}\) 传递到 \(D_{20}\)。

\textbf{复核。} 在 Universal20 目录执行
\texttt{node\ Check20.cjs}。同目录 Shape20.json.gz 的 SHA-256 为
\texttt{963d26bb910b2eeec79bb80905ce244e53ffdbbaf4577eabb06f7d00e1d9b278}。检验中固定角节点
A 共 48926 个，先后分支 S 共 47438 个，叶共 367279 个，合力比较
213855026 次。程序还用有理数验证面积差恰为试验三角形面积的 \(0.32^2\)
倍，并给出

\[
 \lfloor10^{35}|D_{20}|\rfloor=24366318214518342294813084266632664.
\]

\subsection{12 同一棵树容许最后一刀再走多远}

固定第 11 节的测试多边形 \(G\)、所有角度和所有叶的权。把 \(u+v\le .32\)
放宽为 \(u+v\le r\)，\(.32\le r\le1\)，实际切深是
\(.000110r\)。记所得容器为 \(D_{20}(r)\)。它始终包含
\(G\)，切线法向不变，四个初始标签及其所有后续检验不变。只有第一个标签所允许的三角形在变。

对仍有可用次序的每个叶，令 \(B\) 为扣除 \(u,v\)
项前按检查器向下估计的截距，\(P\)
为两个向上估计的系数与零的最大值，\(M\)
为该叶全部允许的区间合力平方的最大值。这三个数使用检查器的同一整数尺度，平方项相应使用平方尺度。于是足够条件为
\[
                B-rP>0,\qquad (B-rP)^2>M .
\] 此处保留分数 \(rP\)，不用再向上取整。对 \(P=0\) 的叶，比较与 \(r\)
无关。对 \(P>0\) 的叶，一个 \(r\) 通过则任意更小的非负值也通过。取
\(r=j/10^{15}\)，从 \(j=10^{15}\)
开始扫描所有叶。仅在当前叶不通过时用整数二分降低
\(j\)，同时检验降低后该叶通过而再加一不通过。已经排除的次序和已通过的叶均仍有效。

逐叶复算得到 \[
 r_*=.320002041927929,\qquad
 \left\lfloor10^{35}|D_{20}(r_*)|\right\rfloor
 =24366318213095818393357247428671479 .
\] 相应叶编号为 \(345101\)，自一计数。面积用 \[
 |D_{20}(r)|=|D_{19}|-r^2(|D_{19}|-|G|)
\] 直接以有理数复核。因而 \[
 \boxed{\alpha\le |D_{20}(r_*)|<.243663182130958184 .}
\] 程序为同目录下的 \texttt{Max20.cjs}。较第 11 节只再省约
\(1.42\times10^{-11}\)。这里的极限仅指固定证书、固定舍入方案及上述网格。超过这个数，首先失效的是某个叶所用的长度不等式，仍然可能另选乘子或改分支。它没有给出一条不能放入再小一点容器的路径。

\subsection{13 在新上界上重新选择全部外包方向}

回到第 3 篇的自由外包问题，把起始形状从 \(D_6\) 换为本篇第 11
节已证万能的 \(D_{20}=D_{20}(.32)\)。记外包它的至多 \(m\)
边多边形的最小面积为 \(C_m(D_{20})\)。这里可以转动所有边。结果是 \[
 u_{11}\le C_{11}(D_{20})<.243672486086086,\qquad
 u_{15}\le C_{15}(D_{20})<.243665825459916 .
\] 用十一条边已经超过第 27 稿十七边形的成绩。以 \(D_{20}\)
本身为参照，要求外包面积损失小于 \(10^{-6}\)，恰需至少十八边。若改为
\(10^{-7}\)，恰需至少二十三边。

\textbf{复算方法。} 面号采用第 11 节检查器的最终编号。面 \(11\)
专指实际新增的最后一刀，旧版的同号面改记为 \(17\)。最后一刀用
\(.0000352\) 的实际切深。二十八个面沿边界的次序是 \[
 0,1,2,3,18,19,20,4,21,12,22,23,13,24,25,14,26,27,17,28,15,29,16,30,6,11,7,8 .
\]

取第 3 篇的射线，对 \(0,3,8\) 分别用
\(\theta=.50,.85,.50\)。两种偏离代价的较小者分别严格大于
\(.06730,.00285,.00993\)。但 \(0,3,6,8\) 四面外包只多用不到
\(.002591\)。所以 \(m\ge4\) 时最优外包必含 \(0,3,8\)
三个面。其余用阶梯函数分段递推，四边、五边结果同第 3
篇，其余如下。表中每个面积向下截到小数点后十五位，加 \(10^{-15}\)
即给出严格上界。最后一列省略三个必有面，列出一种达到最小值的选法。

\begingroup\small\begin{longtable}[]{@{}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3636}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3636}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.2727}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedleft
边数
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(C_m(D_{20})\) 截断值
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
除去 \(0,3,8\) 后的面号
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
6 & .243797637687206 & 1, 22, 6 \\
7 & .243750076011126 & 1, 20, 24, 6 \\
8 & .243715241513784 & 1, 2, 20, 24, 6 \\
9 & .243692305555318 & 1, 2, 20, 24, 6, 7 \\
10 & .243677969221896 & 1, 2, 20, 23, 26, 6, 7 \\
11 & .243672486086085 & 1, 2, 19, 12, 13, 26, 6, 7 \\
12 & .243669406318780 & 1, 2, 19, 12, 13, 14, 28, 6, 7 \\
13 & .243668129926425 & 1, 2, 19, 12, 23, 24, 14, 28, 6, 7 \\
14 & .243666940107964 & 1, 2, 18, 20, 12, 23, 24, 14, 28, 6, 7 \\
15 & .243665825459915 & 1, 2, 18, 20, 12, 23, 24, 14, 28, 6, 11, 7 \\
16 & .243665005332209 & 1, 2, 18, 20, 12, 23, 24, 14, 17, 30, 6, 11,
7 \\
17 & .243664463975661 & 1, 2, 18, 20, 12, 23, 24, 25, 26, 28, 30, 6, 11,
7 \\
18 & .243664082962857 & 1, 2, 18, 20, 12, 22, 23, 24, 25, 26, 28, 30, 6,
11, 7 \\
19 & .243663794101335 & 1, 2, 18, 20, 12, 22, 23, 24, 25, 26, 27, 15,
30, 6, 11, 7 \\
20 & .243663588433802 & 1, 2, 18, 19, 20, 12, 22, 23, 24, 25, 26, 27,
15, 30, 6, 11, 7 \\
21 & .243663445109016 & 1, 2, 18, 19, 20, 12, 22, 23, 13, 24, 25, 26,
27, 15, 30, 6, 11, 7 \\
22 & .243663308724073 & 1, 2, 18, 19, 20, 12, 22, 23, 13, 24, 25, 14,
26, 27, 15, 30, 6, 11, 7 \\
23 & .243663260739665 & 1, 2, 18, 19, 20, 12, 22, 23, 13, 24, 25, 14,
26, 27, 28, 29, 30, 6, 11, 7 \\
24 & .243663232076733 & 1, 2, 18, 19, 20, 21, 12, 22, 23, 13, 24, 25,
14, 26, 27, 28, 29, 30, 6, 11, 7 \\
25 & .243663206031357 & 1, 2, 18, 19, 20, 21, 12, 22, 23, 13, 24, 25,
14, 26, 27, 28, 15, 29, 30, 6, 11, 7 \\
26 & .243663193395795 & 1, 2, 18, 19, 20, 21, 12, 22, 23, 13, 24, 25,
14, 26, 27, 17, 28, 15, 29, 30, 6, 11, 7 \\
27 & .243663182500845 & 1, 2, 18, 19, 20, 21, 12, 22, 23, 13, 24, 25,
14, 26, 27, 17, 28, 15, 29, 16, 30, 6, 11, 7 \\
28 & .243663182145183 & 1, 2, 18, 19, 20, 4, 21, 12, 22, 23, 13, 24, 25,
14, 26, 27, 17, 28, 15, 29, 16, 30, 6, 11, 7 \\
\end{longtable}\endgroup

复核文件为
\texttt{main28/Outer20.py}。它直接用有理数重建边界，并把每行递推值与相邻支撑线交点所得鞋带面积逐一比较。注意``至少十八边''只约束必须完整包住
\(D_{20}\) 的多边形。若可以改变所有路径的摆法，\(u_m\) 仍有可能更小。

\subsection{14 怎样只检验逃出外框的容器}

本篇的内侧下界已经很强，下一步可以把目标改成一个带余量的外侧问题。以下给出这个问题的双侧有限估计。记
\[
 \sigma_P(K)=\min\{\lambda:\exists Q\in O(2),z,\ QK+z\subseteq\lambda P\},
 \qquad B(t)=\inf_{\substack{K\ {\rm 万能}\\\sigma_P(K)\ge t}} |K|.
\] 固定 \(t>0\)。一方面，只要 \(B(t)\)
严格超过一个已证普适上界，每个最优体都落入 \(tP\)
的某个刚体像中。反之，若每个最优体都满足 \(\sigma_P(K)<t\)，则
\(B(t)>\alpha\)，因为有面积上界且内含固定等边三角形的容器在摆正后形成紧族，\(\sigma_P\)
连续。这也明确了对``每个最优体''所需的严格性。

另一方面，只希望提高面积下界时，不需要先证明这个形状猜想。若 \(A\)
严格低于内侧证书，证明 \(B(t)>A\) 就足够了。例如取
\(t=1.001\)、\(A=.2423\)，由第 6 节，已可把面积至多 \(A\)
的候选全部交给外侧问题处理。至于 \(B(t)\) 本身，缩放给出 \[
 B(t)\le B(t')\le (t'/t)^2 B(t)\quad(t'\ge t>0).
\]

\textbf{一个有限检验。} 固定截断面积 \(M>0\)，如
\(.243674\)。加上开局线段和两边折线。取有限路径表
\(\mathcal W\)，要求每条单位路径经平移后都在某个表内路径的 \(\epsilon\)
邻域内，表内路径长均至多一。这样的表可以显式生成。按弧长补停到
\([0,1]\)，分成 \(k\) 段，每段位移先乘 \(1-2/k\)，再舍入到步长
\(k^{-2}\) 的方格，\(k\ge3\)。每步长至多 \(1/k\)，累计顶点误差至多
\(3/k\)，取 \(\epsilon=4/k\) 足够。也可用更好的表替换。

每种手性取 \(N\) 个等间隔转角。对每个网格变换 \(Q\)，另给出至多三个点
\(x_i\) 和一个支撑在至多三个模板面上的平衡概率 \(p\)，使 \[
             \sum_i p_i n_i\cdot Qx_i\ \ge\ t\sum_i p_i h_i .
\] 模板面法向用表首原尺度，满足 \(\sum_i p_i n_i=0\)。各个 \(Q\)
允许独立取点。将这些点和每条表内路径的一份成功摆法共同取凸包，面积取下确界再与
\(M\) 取小，记作
\(L\)。面组只需取有限个极端平衡概率。上述方格表的路径全是折线，因而这是有限变量问题。即使不构造完整表，只取部分见证，仍可用下面的下端。

令 \(r=\sqrt3/12\) 为开局三角形的内半径，\(\rho\)
为模板内任一圆盘的正半径，\(D=2M/r\)，\(\Delta=\pi D/(N\rho)\)。若
\(t>\Delta\)，则 \[
 \boxed{L\le\min\{B(t),M\}\le
 L\max\{1+\epsilon/r,\ t/(t-\Delta)\}^{2}.}
\]

下端由消去平移立即得到。对于任何外侧容器，网格上每个 \(Q\)
的最小包容倍率至少为
\(t\)，取达到最大比值的极端平衡组及相应支撑点即可。反过来，取一个小于截断面积的可行凸包。因为包含半径
\(r\) 的圆盘，用一条直径作底、圆盘较远端作顶即得其直径至多为
\(D\)。原点置于凸包内。每个正交变换距同手性某个网格变换至多差 \(\pi/N\)
弧度，各个点移动至多
\(\pi D/N\)。把模板原点置于内圆中心，\(\sum p_i h_i\ge\rho\sum p_i|n_i|\)。故网格上的不等式保证全方向最小倍率至少为
\(t-\Delta\)。再把凸包以开局内圆中心为中心放大上述两个因子的较大者，既保留外侧条件，又覆盖整个
\(\epsilon\) 邻域，从而得到万能容器。取下确界即证。若
\(L=M\)，两端显然相等。

这个检验和第 9
篇的区别在于，逃出一份指定朝向的模板时已把所有平移一起排除。每个角只需增加至多三个点，可以根据当前参数盒选角，不需要一开始就开出整张表。全局缺口仍在于以可接受的计算量让下端跨过
\(.2423\)。

\section{第 29
篇 两段圆弧对上、下边界的共同限制}

沿用九边形 \(P\) 的编号及归一化 \(n_i,h_i\)。下标模九。对紧凸集
\(K\subseteq P\)，记

\[
 n(i,t)=(1-t)n_i+tn_{i+1},\qquad H(i,t)=(1-t)h_i+th_{i+1},
\]

\[
 d(i,t)=10^6\bigl(H(i,t)-h_K(n(i,t))\bigr),\qquad d_i=d(i,0).
\]

这里的微单位作用在右端高度上。每条曲线可独立选择平移、旋转和反射。

\textbf{定理。} 若 \(K\) 可容纳全部长度不超过一的曲线，则

\[
 \boxed{\frac{d_1}{37.625}+\frac{d_7}{104.1}<1.}
 \tag{1}
\]

此外，以下五个数各是相应切深的严格上界。

\begingroup\small\begin{longtable}[]{@{}lrr@{}}
\toprule\noalign{}
方向 & 切深 & 严格上界 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
面 1 & \(d_1\) & 37.607164 \\
\(V_1\) 两相邻法向的平均 & \(d(1,1/2)\) & 332.377170 \\
\(V_6\) 两相邻法向的平均 & \(d(6,1/2)\) & 453.318272 \\
面 7 & \(d_7\) & 104.052981 \\
从面 7 向面 8 插值四分之一 & \(d(7,1/4)\) & 553.888359 \\
\end{longtable}\endgroup

只假定可容纳所有有限段折线，以上结论仍然成立。对任意一条指定的可求长曲线，取逐次加密的内接折线。若每一条都可放入，正交群紧性与平移量有界性便给出整条曲线的摆放。这里没有指定统一的段数上限，也未断言表中数值可以达到。

\subsection{1 首尾各作一次圆心}

构造曲线时先用未缩放的坐标，最后将所有点除以 \(T=1+10^{-14}\)。设 \(J\)
为逆时针直角旋转，

\[
 e(t)=\frac{(1-t^2,2t)}{1+t^2}.
\]

取 \(r,u,v,w,h,Y>0\)，\(0<p<q<1\)，\(0<g<1\)，定义

\[
 \begin{aligned}
 A&=(0,0),&B&=(w,0),&H&=(w,Y),\\
 C&=H-YJe(g),&D&=(r,h),&E&=(u,v),\\
 F&=Ye(p),&G&=Ye(q).
 \end{aligned}
\]

依次经过 \(A,B,C,D,E,F,G,H\)。其中 \(B\) 到 \(C\) 取 \(H-YJe(s)\)，\(s\)
从零到 \(g\)。\(F\) 到 \(G\) 取 \(Ye(s)\)，\(s\) 从 \(p\) 到
\(q\)。其余五段取直线。第一段圆弧以终点为圆心，第二段圆弧以起点为圆心。

独立核验文件 DoubleArc.cjs 的 CASES 按定理表格的顺序列出五条曲线。每例的
params 按照 \(r,u,v,w,h,Y,p,q,g\) 排列，前六数除以
\(10^{15}\)，后三数除以 \(10^{11}\)。整数 i、j、D 表示在 \(P\) 内再加第
9 面

\[
 n(i,j/4)\cdot X\le H(i,j/4)-D\,10^{-12}.
\]

此处的整数 D 与点 \(D\)
只在程序的输入说明中共用字母。逐例排除在该容器中的任何摆放，便证明了表中严格上界。

例如第一条曲线的参数为

\[
\begin{aligned}
(r,u,v)&=10^{-15}(402552114135339,440606848067530,211689217647012),\\
(w,h,Y)&=10^{-15}(100747646745227,32942562492638,442153160377953),\\
(p,q,g)&=10^{-11}(47592706759,62885431216,5958337172).
\end{aligned}
\]

五段直线长度之和再加

\[
 2Y\left(\arctan g+\arctan\frac{q-p}{1+pq}\right)
\]

即得缩小前的长度。两次反正切的参数都在 \((0,1)\)，故用
\(z-z^3/3+\cdots+z^{21}/21\)
作上界。直线段长度用整数平方根向上界定。程序以 \(10^{-25}\)
为计量单位向上取整，五例的长度上界都小于 \(T\)。

\subsection{2 每种手性各挡住一圈角度}

视平面为复数域，写 \(X^+=X,\ X^-=\overline X\)。任一摆放为
\(X\mapsto \eta X^\sigma/T+c\)，\(|\eta|=1\)。标签 \(iXjYkZ\)
表示选择三行及三个点。相应行的权重取

\[
 (\lambda_i,\lambda_j,\lambda_k)=
 ([n_j,n_k],[n_k,n_i],[n_i,n_j])
\]

或把它们同时变号，\([a,b]=\det(a,b)\)。下列使用的权重均可取正。由于加权法向之和为零，令

\[
 V^\sigma_{iXjYkZ}
 =\frac{\lambda_i n_i\overline{X^\sigma}
       +\lambda_j n_j\overline{Y^\sigma}
       +\lambda_k n_k\overline{Z^\sigma}}
 {\lambda_i h_i+\lambda_j h_j+\lambda_k h_k}.
\]

分母为正。若能放入，三个支撑条件加权相加即得
\(\eta\cdot V^\sigma\le T\)。

对每例，程序的 tags
依次列出保向与翻面两圈向量。每圈十个标签，按所列顺序首尾相接。例如第一例为

\begin{verbatim}
+   0A8G9A 0A8F9A 0A8E9A 0H8E9A 0H8D9H 0E8B9H 0D8A9E 0D7H9E 0B8H9D 0A8H9A
-   0H8B9H 0H8C9H 0H8D9H 0A8D9H 0A8E9A 0D8G9A 0E8H9D 0E8A9D 0H8A9E 0H8A9H
\end{verbatim}

对相邻向量 \(U,V\) 均检查
\([U,V]>0\)。除每圈第一条边外，均用直线段相接，核验

\[
 [U,V]^2>T^2\|V-U\|^2 .
 \tag{2}
\]

这使整条直线都在半径 \(T\) 的闭圆盘外。每例共 18 个这样的比较。

第一条边的构造用到了两段圆弧。令 \(a=n_0\)，上边法向 \(\nu\)
在第一例取面 9，其他各例取面 1。记

\[
 R=\frac{a_xh_\nu-\nu_xh_0}{[a,\nu]}.
\]

这就是面 0 与该上边交点的纵坐标。三行 \(0,\nu,8\) 的平衡给出
\(\lambda_0 h_0+\lambda_\nu h_\nu+\lambda_8 h_8=\lambda_8R\)。

保向链的第一边令面 8 上选的点 \(X\) 从 \(G\) 反向走到 \(F\)，另两行都选
\(A\)。向量为 \(-i\overline X/R\)。翻面链的第一边令 \(X\) 从 \(B\)
正向走到 \(C\)，另两行都选 \(H\)。向量为
\(-i(X-H)/R\)。两条向量弧的极角都严格增加，模均为
\(Y/R\)，程序用有理数核验其平方严格大于 \(T^2\)。

两条闭链的每一边极角都严格增加，因而各绕原点至少一周。在任意单位方向
\(\eta\)
上取射线与相应闭链的交点。交点在圆弧上时，它直接给出投影严格大于 \(T\)
的合法标签。交点在直线段上时，至少一个端点投影严格大于
\(T\)。这就排除了所有角度和两种手性。

\subsection{3 从两个端点推广到整段内移比例}

对 \(0\le s\le1\)，只把 \(P\) 的面 1、面 7 高度分别减去

\[
 10^{-6}(1-s)\,37.625,\qquad 10^{-6}s\,104.1 .
 \tag{3}
\]

若 (1) 失败，因 \(d_1,d_7\ge0\)，总有这样的 \(s\) 使 \(K\)
包含于修改后的九边形。以下给出在每个 \(s\) 都放不进去的曲线。

程序的 MIX 列出两组参数，尺度、顺序同第 1 节，分别用于
\(s=0,1\)。在两条端点曲线之间逐段取线性插值。每一对直线按相同比例取点，每一对圆弧也按各自圆心角走过的相同比例取点。记未缩放端点曲线为
\(\gamma_0,\gamma_1\)，取
\(\gamma_s=(1-s)\gamma_0+s\gamma_1\)。长度的凸性给出

\[
 L(\gamma_s)\le(1-s)L(\gamma_0)+sL(\gamma_1)<T.
\]

在两个端点与中间都用同样的标签。这里直接修改原行，不再另加面 9。

\begin{verbatim}
+   0A1A8G 0A1A8F 0A1A8E 0H1A8E 0H1H8D 0E1H8B 0D1E8A 0D1E7H 0B1D8H 0A1A8H
-   0H1H8B 0H1H8C 0H1H8D 0A1H8D 0A1A8E 0D1A8G 0E1D8H 0E1D8A 0H1E8A 0H1H8A
\end{verbatim}

\textbf{直线段。} 法向与平衡权重都固定。每个向量写成
\(U=X/a\)，其分子向量及正分母都对 \(s\) 仿射。相邻的另一个向量记为
\(V=Z/b\)。清分母后需验

\[
 [X,Z]>0,\qquad
 [X,Z]^2-T^2\|aZ-bX\|^2>0 .
\]

分别是二次、四次多项式。脚本先把两组点坐标写到相同公分母下，再对每个仿射量用端点值作为
\((1-s),s\) 的系数。多项式乘法直接卷积，得到以 \((1-s)^{m-j}s^j\)
为基的系数。全部严格为正，故两个不等式在整个闭区间上成立。对每圈的第一边只用第一个不等式。

\textbf{两条曲线边。} 中间曲线的两段弯曲部分不必是圆弧。令

\[
 \delta=\max(|p_0-p_1|,|q_0-q_1|,|g_0-g_1|).
\]

这里用已经除过 \(10^{11}\) 的参数。由于 \(\arctan\)
是一利普希茨函数，端点曲线上对应半径的辐角相差至多
\(2\delta\)。沿每段弧，辐角又是走过比例的仿射函数，所以此界处处成立。

从各自圆心起算，对应半径的线性插值在角平分线上的投影至少为

\[
 (1-\delta^2/2)\big((1-s)Y_0+sY_1\big).
\]

式中 \(Y_0,Y_1\) 为两端点的半径。面 0 与面 1 的交点高度 \(R_s\)
也是仿射函数。脚本核验

\[
 (1-\delta^2/2)Y_j>T R_j,\qquad j=0,1.
\]

于是两条向量曲线的模在中间始终严格大于
\(T\)。保向曲线仍在第三象限，翻面曲线在第三象限及负横轴上。第一条边的首尾行列式为正，故这段连续边的极角净增量为正。无需断言中间处处单调。各圈仍绕过原点至少一周，沿用第
2 节的射线论证得到 (1)。

\textbf{四个方向就够了。} 条件 (1) 及 \(d_1,d_7\)
的两个单面上界可用于任意位置的万能凸体。固定任一正交坐标标架，把凸体唯一平移到
\(h_K(n_0)=h_0,\ h_K(n_8)=h_8\)。只要此时 \(d_1,d_7\)
均非负，上述三个结论就成立。因为联合判据以及第一、第四例的标签只使用
\(0,1,7,8\)
这四个方向。各曲线排除的是在相应四个半平面交内的所有摆放，所以无需另外限制其余五个方向。

这个检验也可完全免去平移。对 \(i=1,7\)，令
\(\beta_i=[n_i,n_0]/[n_8,n_0],\ \gamma_i=[n_8,n_i]/[n_8,n_0]\)。对原位置的凸体，平移后应使用的切深为

\[
 10^6\bigl(h_i-h_K(n_i)
 -\beta_i(h_8-h_K(n_8))-\gamma_i(h_0-h_K(n_0))\bigr).
\]

这是由 \(n_i=\beta_i n_8+\gamma_i n_0\) 直接得到的。

\subsection{4 接触方程与见证的来源}

这里说明选取参数的方法。前三节的整数证明独立于搜索过程。

把外形摆到面 8 是横轴的位置。设面 0 为 \(a\cdot X\le h_0\)，记
\(J_0=a_y/a_x,\ X_8=h_0/a_x\)。让首点 \(A\) 和尾点 \(H\)
分别在两种手性下尝试贴住最上方交点。为挡住这样的一段角度，绕 \(A,H\)
分别取半径 \(Y=R\) 的弧。两个切点对之间的直段与弧相切时，令

\[
 z_D=\sqrt{(r-w)^2+(h-Y)^2-Y^2},\qquad
 z_E=\sqrt{u^2+v^2-Y^2}.
\]

分别写出两段的角宽 \(\gamma,\beta-\alpha\)，有

\[
 \begin{aligned}
 \gamma&=\frac{\pi}{2}+\arg\big((r-w)+i(h-Y)\big)-\arctan(z_D/Y),\\
 \alpha&=\arg(u+iv)+\arctan(z_E/Y),\\
 \beta&=\arg(w+iY)-\arctan(w/Y),\\
 L&=2w+z_D+z_E+\|(r,h)-(u,v)\|+Y(\gamma+\beta-\alpha).
 \end{aligned}
\]

相应半角参数是
\(g=\tan(\gamma/2),\ p=\tan(\alpha/2),\ q=\tan(\beta/2)\)。每段圆弧可以用等角分割对应的外切折线近似。一段角宽
\(\theta\) 等分成 \(m\) 份时，取分割处的 \(m+1\) 条切线，长度式中的
\(Y\theta\) 即改为 \(2mY\tan(\theta/(2m))\)。两段各取 \(m,n\)
份，整条折线有 \(m+n+3\) 段。

另外两种关键摆法都用到上侧法向 \(b\) 和下侧法向
\(f\)。在定理表格的五例中，\((b,f)\) 的行号依次为
\((9,7),(9,6),(1,9),(1,9),(1,9)\)。

保向时 \(A\) 贴底，\(D\) 贴面 0，\(H\) 贴下侧面。记转角余弦、正弦为
\(c,s\)，横向平移量为 \(x_1\)。从三个条件得到

\[
 \begin{aligned}
 x_1&=X_8-r(c+J_0s)-h(J_0c-s),\\
 (f_x(w-r-J_0h)+f_yY)c+(f_yw-f_x(Y+J_0r-h))s&=h_f-f_xX_8,\qquad
 c^2+s^2=1.
 \end{aligned}
\]

取 \(c<0<s\) 的解。此时 \(E\) 距上侧面的支撑余量为

\[
 Q_1=h_b-b\cdot(x_1+cu-sv,su+cv).
\]

翻面时 \(A,H\) 同贴底，\(E\) 贴面 0。以 \((c',s')=(w,Y)/\sqrt{w^2+Y^2}\)
记转角，点 \(D\) 的余量为

\[
 x_2=X_8-u(c'+J_0s')-v(s'-J_0c'),\qquad
 Q_2=h_b-b\cdot(x_2+c'r+s'h,s'r-c'h).
\]

在 \(L=1\) 上压低 \(\max(Q_1,Q_2)\)，使用 \(Q_1=Q_2\) 及

\[
 \nabla_{r,u,v,w,h}\big(\mu Q_1+(1-\mu)Q_2+\lambda L\big)=0
\]

寻找候选。再调节切深使两项都接近零。实际整数例留出严格的余量，圆弧和直线在相接处也不要求精确相切。该方程组只用于找例子，没有用于断言驻点唯一或所有曲线均能放入某个容器。

\section{第 30
篇 固定外框内的面积障碍}

\subsection{任意重画曲边也要付出的面积}

沿用本稿的九边形 \(P\)，它的各行是
\(n_i\cdot p\le h_i\)。本章下标模九。这里的容器只假设是紧凸集，允许任意边数及曲边。容器若仅在某个刚体运动后才包含于
\(P\)，对它的结论也一样。

\textbf{定理。} 存在显式的 666 条长度至多一的折线组成的集合
\(\mathcal F\)，每条至多 67 段。若 \(K\subseteq P\) 能分别容纳它们，则

\[
 |K|\ge 0.243547884741512203450173776.
\]

特别地，这也是限制在 \(P\) 内的万能凸容器的面积下界。证明同时给出一个
196 边形 \(H\)，每个这样的 \(K\) 都必须包含它。只用 \(|H|\) 会损失约
\(0.00002473\)。最后一步把支撑函数中尚未使用的信息换回面积。

\subsection{每个方向给出一个必须到达的区域}

记 \(n(t)=(1-t)n_i+t n_{i+1},\ h(t)=(1-t)h_i+t h_{i+1}\)。见证数据
\texttt{Barrier.json} 的 \texttt{T} 中每行是 \([i,u,d,z]\)。令
\(s=u/10^8,\ q=d/10^{10}\)，且 \(0<s<1,\ q>0\)。把整数列表 \(z\)
分成二维步向量 \(z_j\)。从零出发，每步为 \(10^{10}z_j/L\)，其中

\[
 L=\sum_j\left\lceil\sqrt{10^{20}|z_j|^2}\right\rceil.
\]

由此得到长度至多一的有理折线。每行的折线都无法放进下列多边形

\[
 P\cap\{p:n(s)\cdot p\le h(s)-q\}.
\]

为验证这一点，将此多边形的十行记为
\((a_l,b_l,c_l)\)。选任意三个法向，取另外两法向的循环行列式为权
\(\lambda_l\)，只保留权同号且非零的三元组，必要时整体改号。权为正且三法向的加权和为零。对每个手性
\(g=\pm1\)，独立选三个折线顶点 \((X_l,Y_l)\)，作点

\[
 V=\frac{\sum_l\lambda_l(a_lX_l+g b_lY_l,\ b_l X_l-g a_lY_l)}
 {\sum_l\lambda_l c_l}.
\]

分母检查为正。若折线经反射选择 \(g\)、旋转角
\(\theta\)、再平移后放入，则加权相加消去平移，得到
\(V\cdot(\cos\theta,\sin\theta)\le1\)。

对每个手性，程序在这些点中构造一条闭链。由四个坐标轴方向上的极大点起步，相邻点若相同就合并。对相邻不同点
\(V,W\)，直接检验

\[
 \det(V,W)>0,\qquad \det(V,W)^2>|V-W|^2 .
\]

若暂未通过，就在弦的右法向上找一个更远的极大点插入并继续。最后每条弦到原点的距离都严格大于一，且沿链极角的每一步增量都在
\((0,\pi)\)
内。非空闭链至少绕原点一周，每条射线都遇到一段弦，故至少一个端点在该射线方向的投影大于一。这排除了全部角度。此处无需假设闭链就是完整凸包，也无需假设所用搜索一定终止。证书实际终止于
13,265 条通过检查的弦，两个手性都在内。

由此，任何满足定理的 \(K\)，对每一行都至少有一点 \(p\in K\) 满足

\[
 x=h_i-n_i\cdot p\ge0,\quad y=h_{i+1}-n_{i+1}\cdot p\ge0,\qquad
 (1-s)x+sy<q .
\]

\textbf{不同的行可以用完全不同的点。} 这里也解释了限制 \(K\subseteq P\)
的作用。去掉它，就不能保证 \(x,y\) 非负。

\subsection{从离散方向推到整个圆周}

固定 \(i\) 并将记录按 \(s_r\) 严格递增排列，置
\(A_r=q_r/(1-s_r),\ B_r=q_r/s_r\)。九组记录数依次为
52、52、76、108、89、94、62、80、53。记 \(\sigma_K\)
为支撑函数，由上节可知

\[
 h(t)-\sigma_K(n(t))\le\max\{(1-t)A_r,tB_r\}.
\]

确实，这是在小三角形 \(x,y\ge0,\ (1-s_r)x+s_r y\le q_r\) 上最大化
\((1-t)x+ty\)。当 \(s_r\le t\le s_{r+1}\)，前后两行分别给出 \(tB_r\) 和
\((1-t)A_{r+1}\) 两个上界。

考虑一点 \(v\)，设其在两个原始面上的松弛量为 \(X,Y\)。设本组有 \(m\)
行。若

\[
 X\ge A_1,\qquad Y\ge B_m,\qquad
 \frac X{A_{r+1}}+\frac Y{B_r}\ge1\quad(1\le r<m),
\]

则在两行之间
\((1-t)X+tY\ge\min\{(1-t)A_{r+1},tB_r\}\)。在两端区间，分别用
\(X\ge A_1\) 和 \(Y\ge B_m\) 即可。因此所有 \(0\le t\le1\) 都有
\(n(t)\cdot v\le \sigma_K(n(t))\)。

九组正锥覆盖全部方向。\texttt{hull} 中给出的 196 个点以 \(10^{13}\)
为分母。程序验证它们按逆时针构成严格凸多边形
\(H\)，又逐点逐组检查以上条件。由凸集的支撑半平面表示，\(H\subseteq K\)。

\subsection{将额外支撑量换回面积}

设 \(E_j\) 是 \(H\) 的第 \(j\)
条有向边顺时针转直角所得的向量，不把它单位化。平面混合面积给出

\[
 |K|\ge\frac12\sum_j\sigma_K(E_j),\qquad
 |H|=\frac12\sum_j\sigma_H(E_j).
\]

为看清第一式，先令 \(K\) 为多边形。把 \(H+tK\)
的边按方向归并，鞋带公式给出关于 \(t\) 的二次式，首尾项为 \(|H|\) 与
\(t^2|K|\)。一次项是 \(t\sum_j\sigma_K(E_j)\)，因为 \(t\)
从零增加时，每条旧边外移的有向距离为
\(t\sigma_K(E_j)/|E_j|\)，顶点附近的误差为二阶。用多边形逼近可推广到紧凸集。再由
\(H+tK\subseteq(1+t)K\) 比较一次项，令 \(t\to\infty\) 即得。

证书 \texttt{use} 的一行 \([j,l,k,a,b]\) 指定边 \(j,l\) 的份额
\(c=a/10^{11},\,d=b/10^{11}\)，以及见证行
\(k\)。全部份额非负，每条边的总份额不超过一。把 \(F=cE_j+dE_l\) 写成
\(X n_i+Y n_{i+1}\)，这里 \(i,s,q\) 来自见证行 \(k\)。即使 \(X,Y\)
有负号，仍有

\[
 \begin{aligned}
 \lambda&=\max\{0,X/(1-s),Y/s\},\\
 c\sigma_K(E_j)+d\sigma_K(E_l)&\ge\sigma_K(F)
 \ge Xh_i+Yh_{i+1}-\lambda q .
 \end{aligned}
\]

第一步用支撑函数次可加性，第二步在该行保证存在的点上代入
\(Xx+Yy\le\lambda((1-s)x+sy)\)。当 \(\lambda=0\)
时同样成立。用这个下界减去对应的
\(c\sigma_H(E_j)+d\sigma_H(E_l)\)，若为正就把差值的一半加回面积。其余份额仍用
\(H\subseteq K\)。这样可把不在同一条边法向上的信息一并使用，且没有重复计入任何份额。

\subsection{核验结果}

\texttt{Barrier.cjs} 只用整数进行几何判定。鞋带项和 196
组非负补偿分别向下截到小数点后 27 位。结果如下。

\begingroup\small\begin{longtable}[]{@{}lr@{}}
\toprule\noalign{}
项目 & 保证值 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
强制内含的多边形 & \(0.243523155328354400033487270\) \\
支撑函数补偿 & \(0.000024729413157803416686506\) \\
合计 & \(0.243547884741512203450173776\) \\
\end{longtable}\endgroup

这一结论还适用于把每一条折线都归一至恰好长一的版本。凸容器能放下放大后的版本，围绕起点同心收缩便能放下原版本。下章采用同一批步向量，给出去掉外框约束时的反向例子。

\end{document}